\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{edgeink}{RGB}{24,58,86}
\definecolor{accentink}{RGB}{160,65,16}
\tikzset{
  wire/.style={draw=edgeink,line width=.85pt},
  marked/.style={draw=accentink,line width=1.1pt,densely dashed},
  vertex/.style={circle,draw=edgeink,thick,inner sep=0pt,minimum size=5mm,font=\small},
  plus/.style={vertex,fill=edgeink,text=white},
  minus/.style={vertex,fill=white,text=edgeink}
}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\newcommand{\papertitle}{Critical Zeros of Ising Antiferromagnets on Random Lifts with the Same Limiting Pressure}
\hypersetup{pdfauthor={Yusuke Watanabe},pdftitle={\papertitle}}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\R}{{\mathbb R}}
\newcommand{\C}{{\mathbb C}}
\newcommand{\Z}{{\mathbb Z}}

\newcommand{\PP}{{\mathbb P}}
\newcommand{\EE}{{\mathbb E}}
\newcommand{\bone}{{\mathbf 1}}
\newcommand{\bs}{{\boldsymbol s}}
\newcommand{\bz}{{\boldsymbol z}}

\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\spr}{\operatorname{spr}}
\newcommand{\atanh}{\operatorname{atanh}}
\newcommand{\dTV}{d_{\mathrm{TV}}}
\newcommand{\tocP}{\xrightarrow{\ \PP\ }}
\newcommand{\Gh}{{\widehat G}}           
\newcommand{\lawA}{{\mathbb P}^{\mathrm A}_M}        
\newcommand{\lawB}{{\mathbb P}^{\mathrm B}_M}        
\newcommand{\lawBt}{{\mathbb P}^{\widetilde{\mathrm B}}_M} 
\newcommand{\tst}{t_*}                    
\newcommand{\cz}{c_0}
\newcommand{\Bz}{B_0}
\newcommand{\Dc}{D}

\title{\small Statistical Mechanics on the Space of Graph Covers, V\\[1ex]
\Large \papertitle}
\author{Yusuke Watanabe}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Can two Ising antiferromagnets have the same limiting pressure at every
real field and different Lee--Yang zeros near zero field?
We compare uniform random lifts of a finite connected non-bipartite
$d$-regular graph and of its bipartite double cover. Both lifts have
$N$ vertices. At the tree uniqueness threshold $-\tanh J=1/(d-1)$,
$d\ge3$, they have the same real-analytic limiting pressure.
Their zeros in the activity $\zeta=e^{2h}$ also give the same limiting
power sums $N^{-1}\sum_{i=1}^N\zeta_i^j$ for every fixed integer $j$.

With high probability the first lift has a fixed zero-free disc about
$h=0$. For the bipartite lift the nearest zero is at distance of order
$N^{-1/4}$. In discs $|h|<R$ with $R\to0$ and $NR^4\to\infty$,
the zeros concentrate in equal proportions along four directions. Flipping
one colour class turns the uniform field into an alternating field
that couples to the critical mode at quadratic order. The resulting
quartic integral also explains why the fourth derivative of the pressure
at zero fails to converge to the derivative of the limit and the sixth
grows in magnitude like $\sqrt N$. We then study how the zeros move
when bipartiteness is broken.
\end{abstract}

\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{A first comparison: the tetrahedron and the cube}\label{sec:intro-example}

The complete graph $K_4$ and the cube graph $Q_3$ are both $3$-regular, and both have
the $3$-regular tree $\mathbb T_3$ as universal cover. In fact $Q_3=K_4\times K_2$ is
the bipartite double cover of $K_4$ (Figure~\ref{fig:double-cover}).
We compare two random graphs on $N=8M$ vertices.
\begin{itemize}
 \item $H_G$: a uniformly random $2M$-sheeted lift of $K_4$, obtained by placing an
 independent uniform permutation of $\{1,\dots,2M\}$ on each of the six edges;
 \item $H_{\Gh}$: a uniformly random $M$-sheeted lift of $Q_3$, with an independent
 uniform permutation of $\{1,\dots,M\}$ on each of the twelve edges.
\end{itemize}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
  \begin{scope}
    \draw[wire] (-1,1) rectangle (1,-1) (-1,1)--(1,-1) (1,1)--(-1,-1);
    \foreach \x/\y/\i in {-1/1/1,1/1/2,1/-1/3,-1/-1/4}
      \node[minus] at (\x,\y) {$\i$};
    \node at (0,-1.85) {$K_4$};
  \end{scope}
  \draw[wire,<-] (1.7,0)--node[above,font=\small]{forget the sign} (4.4,0);
  \begin{scope}[xshift=6.55cm]
    \draw[wire] (-1.35,1.35) rectangle (1.35,-1.35)
                (-.57,.57) rectangle (.57,-.57);
    \foreach \x/\y/\i/\j/\outersign/\innersign in
       {-1/1/1/3/plus/minus,1/1/2/4/minus/plus,1/-1/3/1/plus/minus,-1/-1/4/2/minus/plus}{
      \draw[wire] (1.35*\x,1.35*\y)--(.57*\x,.57*\y);
      \node[\outersign] at (1.35*\x,1.35*\y) {$\i$};
      \node[\innersign] at (.57*\x,.57*\y) {$\j$};
    }
    \node at (0,-1.85) {$Q_3=K_4\times K_2$};
  \end{scope}
\end{tikzpicture}
\caption{Each vertex of $K_4$ has two preimages, one filled $(+)$ and
one open $(-)$. Each cube vertex has three neighbours of the opposite
colour, one for each of the other labels.}
\label{fig:double-cover}
\end{figure}

Both graphs are $3$-regular, both are connected with high probability, and both converge
locally to $\mathbb T_3$. Put the Ising antiferromagnet with coupling
$J=-\tfrac12\log 3$, i.e.\ $-\tanh J=\tfrac12$, on every edge, and a common external
field $h$ on every vertex:
\[
 Z_H(h)=\sum_{\sigma\in\{\pm1\}^{V(H)}}
 \exp\Big(J\sum_{ij\in E(H)}\sigma_i\sigma_j+h\sum_{i\in V(H)}\sigma_i\Big).
\]
The value $-\tanh J=\tfrac12=1/(d-1)$ is the uniqueness threshold of the
antiferromagnet on $\mathbb T_3$. Table~\ref{tab:intro} summarizes what the results of
this paper say about the two random graphs. Write $p_N(h)=N^{-1}\log Z_H(h)$ for the pressure per
vertex and $\nu_H$ for the normalized counting measure of the zeros in the
activity $\zeta=e^{2h}$, with multiplicity.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.26}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Observable & Lift of $K_4$ & Lift of $Q_3$\\
\midrule
Local limit & $\mathbb T_3$ & $\mathbb T_3$\\
$p_N(h)$, real $h$ & $\to p(h)$ & $\to p(h)$\\
$\int\zeta^j\dd\nu_H$, fixed $j\in\Z$ & $\to a_j$ & $\to a_j$\\
\midrule
Nearest zero to $h=0$ (distance) & $\ge\delta>0$ & $\sim\rho_*N^{-1/4}$\\
$\nu_H\{|\zeta-1|<s\}$ & $\to0$ & $\to H_3(s)$\\
$p_N^{(4)}(0)-p^{(4)}(0)$ & $\to0$ & $\to\frac{81}{32}\Var(X^2)$\\
$N^{-1/2}p_N^{(6)}(0)$ & $\to0$ & $\to-240D^3\mu^3$\\
\bottomrule
\end{tabular*}
\caption{At $-\tanh J=1/2$, the first three observables agree in the limit.
Limits are in probability as $M\to\infty$ and the gap holds with high probability.
Take $s>0$ small and fixed, then $H_3(s)\sim27s^4/(4096\pi)$ as $s\downarrow0$.
Here $X$ has density proportional to $e^{-x^4}$, $\mu=\EE X^2$ and $D^2=27/128$.
The numerical estimate $\rho_*\approx3.0884$ assumes that the closest
computed zero has minimal modulus (Appendix~\ref{app:comp}).}
\label{tab:intro}
\end{table}

Both graphs have the same limiting pressure for every real field and
the same limiting power sums in the activity. Among the derivatives of
the pressure at zero, the first difference occurs at fourth order.
In the complex field plane the distinction is sharper. With high probability
the lift of $K_4$ has a fixed gap about $h=0$, while the closest zeros for
the lift of $Q_3$ are at distance of order $N^{-1/4}$. In the activity plane the same
point is $\zeta=1$. Near that point the limiting zero measure for the
cube lifts is supported on four arcs and gives positive mass to every
neighbourhood of $1$.

The graph laws themselves are easy to distinguish. Every lift of $Q_3$ is bipartite. A
uniform $2M$-lift of $K_4$ is bipartite with probability only
$(1+o(1))/(2\binom{2M}{M}^2)$ (Proposition~\ref{prop:conditioning}).

\newpage
\subsection{Setting}\label{sec:intro-setting}

Throughout, $G$ is a finite connected \emph{non-bipartite} $d$-regular loopless
multigraph with $d\ge3$, $n=|V(G)|$ vertices and $m=dn/2$ edges. Parallel edges are
distinct objects and keep their identities: each edge carries its own permutation.
The bipartite double cover $\Gh=G\times K_2$ has vertices $(i,\pm)$ and, for each edge
$ij$ of $G$, the two edges $(i,+)(j,-)$ and $(i,-)(j,+)$; it is connected because $G$
contains an odd cycle. We consider three laws on graphs with $N=2nM$ vertices.
\begin{itemize}
 \item Law~A: a uniform labelled $2M$-sheeted lift of $G$, i.e.\ independent uniform
 permutations of $\{1,\dots,2M\}$, one for each edge of $G$.
 \item Law~$\widetilde{\mathrm B}$: a uniform labelled $M$-sheeted lift of $\Gh$; as a
 graph it is a $2M$-sheeted lift of $G$, and we relabel each fibre over $G$ by an
 independent uniform bijection to $\{1,\dots,2M\}$ (the relabelling does not change
 $Z_H$).
 \item Law~B: law~A conditioned on the event that the lift is bipartite.
\end{itemize}
Lifts are not conditioned to be connected; connectivity holds with high probability
for all three laws (Proposition~\ref{prop:conditioning}). On every edge we put the
same antiferromagnetic coupling $J<0$ and write $t=-\tanh J$. The critical value is
\[
 t=\tst=\frac1{d-1},\qquad\text{equivalently}\qquad (d-1)t=1,
\]
the uniqueness threshold of the antiferromagnet on the $d$-regular tree. Note that
$(d-1)\tst^2=1/(d-1)<1$. The field $h\in\C$ is the same at every vertex; the
\emph{activity} is $\zeta=e^{2h}$. Then
$Z_H(h)=e^{JdN/2-Nh}P_H(e^{2h})$ with a monic polynomial $P_H$ of degree $N$ and
constant term $1$, and
\[
 \nu_H=\frac1N\sum_{P_H(\zeta)=0}\delta_\zeta
\]
is its zero measure, with multiplicity. The \emph{mean polynomial} $\EE P_H$, the
\emph{averaged measure} $\EE\nu_H$ and the zero measure $\nu_H$ of a \emph{typical
sample} are different objects; all theorems below concern typical samples unless the
mean is mentioned explicitly. Limits are taken as $M\to\infty$ with $G$, $J$ fixed;
additional limits are specified in each statement. Finally we put
\[
 \cz=\frac{(d-1)(d-2)}{12d^2},\qquad \Bz=\frac{1-\tst}8,\qquad
 \Dc=\frac{\Bz}{\sqrt{\cz}},\qquad
 F(T)=\int_\R e^{-x^4+Tx^2}\dd x,
\]
and we let $X$ be a random variable with density $e^{-x^4}/F(0)$, $Y=X^2$ and
$\mu=\EE Y=\Gamma(\frac34)/\Gamma(\frac14)$. For $d=3$, $\Dc^2=27/128$.

\subsection{Main results}\label{sec:intro-results}

The first theorem says that the three laws cannot be told apart by real-field
pressures or by power sums of zeros.

\begin{maintheorem}[Same real pressure and same power sums]\label{thm:A}
There is a real-analytic function $p:\R\to\R$, depending only on $d$, with the
following properties for each of the laws~A, $\widetilde{\mathrm B}$ and~B.
\begin{enumerate}[label=(\alph*)]
 \item With high probability $H$ is connected; it converges locally in probability to
 the $d$-regular tree.
 \item For every compact $K\subset\R$,
 $\sup_{h\in K}|N^{-1}\log Z_H(h)-p(h)|\to0$ in probability.
 \item All zeros of $P_H$ lie in the annulus $r_d\le|\zeta|\le r_d^{-1}$, where
 $r_d=(\sqrt{1+b^2}-b)^d$ and $b=e^{-2J}=d/(d-2)$. For every fixed $j\in\Z$ there is
 $a_j\in\C$, the same for the three laws, such that $\int\zeta^j\dd\nu_H\to a_j$ in
 probability.
\end{enumerate}
Moreover, $p(h)$ is the Bethe pressure of the unique positive solution of the belief
propagation equations of the tree; it is the same for $G$ and for $\Gh$.
\end{maintheorem}

The next theorem is the core of the paper. Let $p$ also denote the holomorphic
extension of the real-analytic function $p$ to a complex neighbourhood of $0$; this is
the only identification of the real limit with a complex function that we use.

\begin{maintheorem}[Critical function]\label{thm:B}
Put $h=N^{-1/4}w$ and
\[
 Q_H(w)=e^{-N(p(h)-p(0))}\,\frac{Z_H(h)}{Z_H(0)} .
\]
Then, uniformly on compact subsets of $w\in\C$, in probability,
\[
 Q_H(w)\longrightarrow
 \begin{cases}
 1 & \text{under law A},\\[1mm]
 \dfrac{F(-\Dc w^2)}{F(0)} & \text{under laws }\widetilde{\mathrm B}\text{ and B}.
 \end{cases}
\]
Under law~A there is moreover $\delta>0$ such that with high probability $Z_H$ has no
zero in $\{|h|<\delta\}$.
\end{maintheorem}

The limit $F(-Dw^2)/F(0)$ is an entire function of $w$ with infinitely many zeros, all
simple and off both coordinate axes. The functional convergence alone controls
zeros only in windows $|h|\le CN^{-1/4}$. Counting zeros in larger discs requires a
separate argument with the logarithmic potential, and this is the content of the
next theorem.

\begin{maintheorem}[Critical zeros]\label{thm:C}
Let $T_1,T_2,\dots$ be the zeros of $F$, and let $H$ be distributed by law~B or
$\widetilde{\mathrm B}$.
\begin{enumerate}[label=(\alph*)]
 \item \emph{Fixed rank.} $N^{1/4}\min\{|h|:Z_H(h)=0\}\to\rho_*=(\min_j|T_j|/\Dc)^{1/2}$
 in probability. More precisely, for every $R>0$ such that no zero of
 $F(-\Dc w^2)$ has modulus $R$, the zeros of $w\mapsto Z_H(N^{-1/4}w)$ in $|w|<R$
 converge in probability, as a finite multiset, to the zeros of $F(-\Dc w^2)$ in
 $|w|<R$; none of the latter lies on $\R\cup\ii\R$.
 \item \emph{Shrinking discs.} Let $R=R_N\to0$ with $NR^4\to\infty$. Then
 \[
 \frac{\#\{h:\ Z_H(h)=0,\ |h|<R\}}{NR^4}\longrightarrow\frac{\Dc^2}{2\pi},
 \]
 and the empirical distribution of the arguments of these zeros converges to the
 uniform distribution on $\{3\pi/8,5\pi/8,11\pi/8,13\pi/8\}$, in probability. With high
 probability there is no zero on the segment $\ii[-R,R]$.
 \item \emph{Fixed discs.} Let $B_s=\{\zeta:|\zeta-1|<s\}$. There are $s_0>0$ and a
 continuous non-decreasing function $H_d$ on $[0,s_0]$, depending only on $d$, such
 that $\nu_H(B_s)\to H_d(s)$ in probability for every $0<s\le s_0$, and
 $H_d(s)\sim C_ds^4$ as $s\downarrow0$ with $C_d=\Dc^2/(32\pi)$. If $s=s_N\to0$ with
 $Ns^4\to\infty$, then $\nu_H(B_{s_N})/s_N^4\to C_d$.
\end{enumerate}
Under law~A, by contrast, there is $\delta>0$ such that $\nu_H(B_\delta)=0$ with high
probability.
\end{maintheorem}

In (b) the four directions are a statement about the bulk of the many zeros in a
shrinking disc; we do not assign these angles to zeros of fixed rank, which lie at the
points $\pm(-T_j/D)^{1/2}$ and only approach the four directions as $j\to\infty$.

We can also detect the difference on the real axis. For a fixed graph $H$,
$Np_N^{(j)}(0)$ is the $j$-th cumulant of the total magnetization at zero field,
where $p_N(h)=N^{-1}\log Z_H(h)$.

\begin{maintheorem}[Real-field response]\label{thm:D}
For every fixed integer $r\ge1$, in probability,
\[
 N^{1-r/2}\big(p_N^{(2r)}(0)-p^{(2r)}(0)\big)\longrightarrow
 \begin{cases}
 0 & \text{law A},\\
 \dfrac{(2r)!}{r!}(-\Dc)^r\kappa_r(Y) & \text{laws }\widetilde{\mathrm B},\ \mathrm B,
 \end{cases}
\]
where $\kappa_r(Y)$ is the $r$-th cumulant of $Y=X^2$; under law~A the bracket is
$O_\PP(N^{-1})$. Odd derivatives at $0$ vanish identically. In particular, under
laws~$\widetilde{\mathrm B}$ and~B,
\[
 \sqrt N\big(p_N''(0)-p''(0)\big)\to-2\Dc\mu,\qquad
 p_N^{(4)}(0)\to p^{(4)}(0)+12\Dc^2\Var(Y),\qquad
 \frac{p_N^{(6)}(0)}{\sqrt N}\to-240\Dc^3\mu^3 .
\]
Thus $p_N\to p$ uniformly on compact subsets of $\R$, but under laws
$\widetilde{\mathrm B}$ and~B the fourth derivative at $0$ does not converge to that of
the limit.
\end{maintheorem}

The sixth-order coefficient is also a sum over the limiting zeros: with
$\mathcal W=\{w:F(-\Dc w^2)=0\}$, $\sum_{w\in\mathcal W}w^{-6}=2\Dc^3\mu^3$, the
series being absolutely convergent, whereas $\sum_{\mathcal W}|w|^{-4}=\infty$
(Theorem~\ref{thm:response-sums}). Theorem~\ref{thm:C} also separates the two laws by
an explicit finite combination of mixed moments
$\int\zeta^i\bar\zeta^j\dd\nu_H$ (Corollary~\ref{cor:mixed}); we do not identify a
single monomial that separates them.

\paragraph{Breaking bipartiteness.}
How much of the bipartite behaviour survives the loss of bipartiteness?
We study two ways of creating defects.

\emph{Prescribed switches.} Start with a uniform lift of $\Gh$ and switch
$r$ pairs of edges over a fixed edge of $G$ as in Definition~\ref{def:switch}.
If $1\le r=o(\sqrt N)$, the graph is connected and non-bipartite with
high probability, yet it retains the bipartite limit in Theorem~\ref{thm:B}.
For $r/\sqrt N\to\ell_\infty<\infty$ the limit becomes
\[
 \frac{F(-E\ell_\infty-Dw^2)}{F(-E\ell_\infty)},
\]
where $E$ is given in \eqref{eq:switch-constants} and we normalize at zero
field on the switched graph. For $\sqrt N\ll r\ll N$ a gap of order
$\sqrt{r/N}$ opens. The centre of the critical window is the reciprocal
spectral radius of a weighted non-backtracking matrix on $G$
(Theorem~\ref{thm:switch-centre}). It can depend on the position of the
switched edge.

\emph{Conditioning on the cost.} Instead, sample from law~A given that
the minimum number of edges to delete to make the graph bipartite is $k$.
When $k/(2\sqrt N)\to\ell_\infty<\infty$, the same limit holds.
On a larger scale, a second feature becomes visible. If $k\to\infty$
and $k=O(\sqrt N)$, the imbalance between the colour classes of an optimal
cut produces zeros on the imaginary axis at distance of order $k^{-1/8}$
(Section~\ref{sec:cuts}).

\subsection{Mechanism}\label{sec:intro-mechanism}

Let $H$ be bipartite with colouring $\epsilon:V(H)\to\{\pm1\}$. Substituting
$\sigma_i=\epsilon_i\tau_i$ turns the antiferromagnet with uniform field into a
ferromagnet with \emph{alternating} field (Lemma~\ref{lem:gauge}):
\[
 Z_H^{J}(h)=\sum_{\tau}\exp\Big(-J\sum_{ij}\tau_i\tau_j+h\sum_i\epsilon_i\tau_i\Big).
\]
At $-J=\atanh\tst$ the ferromagnet is critical on the tree, and its critical mode is
the uniform magnetization of $\tau$, i.e.\ the \emph{staggered} magnetization $s$ of
$\sigma$. The alternating field is orthogonal to this mode, so it does not shift it at
linear order. It moves the stable (uniform) mode of $\sigma$, and the coupling between
the two modes produces, per vertex, the reduced free energy
\[
 \cz s^4+\Bz h^2s^2+\cdots .
\]
Set $x=(N\cz)^{1/4}s$ and $w=N^{1/4}h$. The two terms in the exponent
become $-x^4-Dw^2x^2$, giving $F(-Dw^2)$ after integration. If $w$ is
real or purely imaginary, the argument $T=-Dw^2$ is real and $F(T)>0$.
For large $|T|$, the zeros of $F$ approach the directions $\arg T=\pm\pi/4$.
Each direction has two preimages under the quadratic map
(Figure~\ref{fig:directions}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
  \foreach \cx/\lab in {0/w,7/T}{
    \begin{scope}[xshift=\cx cm]
      \draw[->,black!50] (-1.65,0)--(1.7,0) node[right,text=black] {$\Re \lab$};
      \draw[->,black!50] (0,-1.66)--(0,1.73) node[above,text=black] {$\Im \lab$};
    \end{scope}
  }
  \foreach \a/\b/\side/\ink in {67.5/3/right/edgeink,112.5/5/left/accentink,247.5/11/left/edgeink,292.5/13/right/accentink}{
    \draw[draw=\ink,very thick] (0,0)--(\a:1.55)
      node[\side,text=\ink] {$\b\pi/8$};
  }
  \draw[->,semithick] (2.65,0)--node[above] {$T=-Dw^2$} (5,0);
  \begin{scope}[xshift=7cm]
    \draw[accentink,very thick] (0,0)--(45:1.55) node[right] {$\pi/4$};
    \draw[edgeink,very thick] (0,0)--(-45:1.55) node[right] {$-\pi/4$};
  \end{scope}
\end{tikzpicture}
\caption{Limiting directions in Theorem~\ref{thm:C}(b).
The field $h$ and $w=N^{1/4}h$ have the same argument. The rays describe
the angular distribution in shrinking discs with $NR^4\to\infty$.
Individual zeros of fixed rank need not lie on the rays.}
\label{fig:directions}
\end{figure}

On the connected non-bipartite base $G$ there is no staggered mode.
The reduced Hessian at $h=0$ is a positive multiple of $dI+A$,
which is positive definite on $G$ and has a one-dimensional kernel
on $\Gh$ (Section~\ref{sec:laws}).

\subsection{How to read the paper}\label{sec:intro-reading}

Section~\ref{sec:laws} proves Theorem~\ref{thm:A} and the comparison between laws~B
and~$\widetilde{\mathrm B}$. Section~\ref{sec:critical} proves a general theorem on
critical windows at a degenerate Bethe minimizer (Theorem~\ref{thm:degenerate}),
keeping the random amplitude so that no division by a mean with zeros is needed, and
deduces Theorem~\ref{thm:B}. Section~\ref{sec:zeros} counts zeros in fixed and
shrinking discs (Theorem~\ref{thm:C}) and proves the corollary on mixed moments.
Section~\ref{sec:response} proves Theorem~\ref{thm:D}. These sections form the
main line. Sections~\ref{sec:switch} and~\ref{sec:cuts} treat perturbations of
bipartiteness with the latter using the conditioned law from the former.
Section~\ref{sec:open} lists open problems, including the conjectured area component of
the zeros of a strongly antiferromagnetic $K_4$. Appendix~\ref{app:comp} contains the coefficient computations,
Appendix~\ref{app:lattice} proves the type-sum and small subgraph estimates,
and Appendix~\ref{app:sc} gives the proofs for switches and cuts.

\paragraph{Scope of the Lean formalization.}
The library (Lean and Mathlib 4.37.0) verifies the gauge transformation,
the kernel criterion in Lemma~\ref{lem:laws-hessian} and the differential
equation for $F$. It proves that the zeros of $F$ are simple and that
one has minimum modulus.

Given the bipartite convergence in Theorem~\ref{thm:B}, local holomorphy
and the normalization identities, Lean verifies fixed-window zero matching
and the nearest-zero limit in Theorem~\ref{thm:C}(a), and the responses of
orders two, four and six in Theorem~\ref{thm:D}. In
Example~\ref{ex:switch-cancellation}, the $5/6$ threshold for the linear
centre assumes total-preserving rounding with error below one per edge
and a positive eigenvector equation for the rounded weights.
The proofs of Theorems~\ref{thm:B} and~\ref{thm:C}(b,c) and the random
graph estimates in Sections~\ref{sec:switch} and~\ref{sec:cuts} remain
outside the formalization.
\begin{center}
\url{https://github.com/ywatanabex/ising-graph-covers-lean/tree/v1.4.0}
\end{center}

\subsection{Relation to previous work}\label{sec:intro-prior}

\paragraph{Relation to Parts I--IV.}
The state in each paper is a labelled cover $H$ of a fixed graph.
Parts~I, II and IV \cite{coversI,coversII,coversIV} study how weighting
the covers by $Z_H^q$ changes which wirings are typical.
Part~III \cite{coversIII} relates large deviations of ferromagnetic
Lee--Yang zeros to local graph statistics. Here we start with uniform
covers ($q=0$) and ask what the zeros of a typical antiferromagnet
reveal when the real pressures and the activity power sums agree.

The zero-field quartic law, the two-replica comparison and the Poisson
limits for short cycles in Part~IV \cite[Appendix~B]{coversIV} also enter
the analysis here. For a complex field the mean partition function
itself can vanish in the critical window. We therefore retain the random
amplitude until we normalize at zero field. The proofs below are
independent of the earlier papers.

\paragraph{Same local limit, different free energy.}
The closest known phenomenon is the comparison between random $k$-regular graphs and
random bipartite $k$-regular graphs for the antiferromagnet beyond the uniqueness
threshold. Montanari and Ren \cite[Proposition~3.4]{montanariRen2026spectral} (arXiv
v1) state that for every $\delta>0$ there are two sequences of graphs with the same
local limit and with spectra in a common interval of length $2+\delta$ whose limiting
free energy densities differ. Their proof (Appendix~B.4, equations (90)--(96)) takes
coupling $\beta<0$ at zero field with
$\atanh(1/(k-1))<|\beta|<1/(4\sqrt{k-1})$; the free energy of the bipartite sequence is
the supremum over a scalar cavity field $\eta\ge0$ (denoted $h$ in their paper; it is a
variational variable and not an external field) of a function
$\Psi(\eta;\beta)=\varphi(\beta)+\frac{k\theta}2[(k-1)\theta-1]\eta^2+O(\eta^4)$,
$\theta=\tanh|\beta|$, their equation~(95). In our notation $\theta=t$ and $k=d$. The
$\eta^2$-coefficient vanishes exactly at $(k-1)\theta=1$ (we checked this by
substituting into (95); the paper itself does not discuss this boundary case, which is
excluded by the strict inequality (90)). This paper is about exactly this boundary.
There the real free energies agree, not only at zero field but for every real uniform
field (Theorem~\ref{thm:A}), and the difference reappears in the complex field, in
finite-size corrections of the fourth derivative, and in the zeros. Bencs, Huang, Lee,
Liu and Regts \cite[Theorem~1.2 and footnote~2]{bencsEtAl2026ks} (arXiv v1) study
zero-freeness in a complex neighbourhood of the interval from zero
to any fixed inverse temperature strictly below the Kesten--Stigum
threshold for random regular graphs. They remark that beyond the uniqueness threshold the real free
energies of ordinary and bipartite random regular graphs differ, which obstructs a
common zero-free region; our variable is the field and our point is the threshold
itself.

\paragraph{Zero-freeness and accumulation.}
Peters and Regts \cite[Theorem~B]{petersRegts2019bounded} (arXiv v3) prove, for graphs
of maximum degree $\Delta$ and edge weight $b=e^{-2J}$ with
$1<b<\Delta/(\Delta-2)$, i.e.\ $(\Delta-1)t<1$, a zero-free sector around the positive
real activity axis common to all such graphs, and that zeros of the class accumulate at
its boundary on the unit circle. The equality case $(\Delta-1)t=1$, which is ours, is
outside their hypothesis. Bencs, Buys, Guerini and Peters
\cite[Theorem~1.4]{bencsEtAl2019afm} show that for $b\ge\Delta/(\Delta-2)$
the closure of the union of the zero sets of finite Cayley trees of branching
$\Delta-1$ contains the unit circle. These are statements about the union over a class of graphs; ours are about
the zeros of one typical lift of a fixed base, and at the threshold the relevant zeros
of law~B leave the unit circle. Theorem~\ref{thm:B} for law~A gives a fixed zero-free
disc for typical lifts of a non-bipartite base at the threshold, which is not covered
by \cite{petersRegts2019bounded}.

\paragraph{Real free energy on locally tree-like graphs.}
For bipartite-type sequences Sly and Sun \cite[Theorem~4(b)]{slySun2012twospin} (arXiv
v1) identify the limit of the expected free energy of non-degenerate antiferromagnetic
two-spin systems with the Bethe prediction of the two-coloured tree. Coja-Oghlan,
Loick, Mezei and Sorkin \cite[Theorem~1.1]{cojaEtAl2020maxcut} (arXiv v2) show for the
uniformly random $d$-regular graph at zero field that the free energy equals the
replica symmetric value when $(d-1)\tanh^2(\beta/2)<1$ and is strictly smaller beyond;
in our notation this is the condition $(d-1)t^2<1$, which holds at $t=\tst$. Our
Theorem~\ref{thm:A}(b) is proved directly for lifts of a fixed base and all real
fields; the square condition $(d-1)t^2<1$ enters through the stability of the overlap
directions in the second moment, while the uniqueness threshold $(d-1)t=1$ makes the
first moment degenerate. Montanari and Ren \cite[Theorems~1 and~1$'$]{montanariRen2026spectral}
determine the real free energy from local data for bounded fields and
uniformly bounded absolute row sums when the interaction spectra lie in
a common interval of length less than $1$. Here the adjacency matrix
$A_H$ has largest eigenvalue $d$ and trace zero, so the spectral width
of $J A_H$ is at least $d|J|>1$ at the threshold. For bipartite lifts
it is exactly $2d|J|$. Thus the spectral condition fails for both laws.

\paragraph{Critical windows and quartic integrals.}
The quartic integral is classical in mean-field theory. For the Curie--Weiss model,
Krasnytska, Berche, Holovatch and Kenna
\cite[\S3.1, (24)--(25) and (28)]{krasnytska2015zeros} (arXiv v1)
write the finite-size scaling function as $\int\exp(-x^4-zx^2)\dd x$
with $z=\sqrt{3N}t$, $t=T-1$. They attribute the asymptotics of the
large-index zeros to Glasser, Privman and Schulman
\cite{glasserPrivmanSchulman1986zeros}. In the variable $T=-z$ the
directions $\arg z=\pm3\pi/4$ become $\arg T=\pm\pi/4$.
Substituting $T=-\Dc w^2$
gives the four directions of Theorem~\ref{thm:C}(b). Thus the four directions
themselves are not new; what is new is that a uniform \emph{field} enters a quartic
critical window \emph{quadratically}, for typical lifts of fixed degree, and that the
zeros of a typical sample follow this integral both at fixed rank and in growing
discs. Shamis and Zeitouni \cite[Claim~1.4, Corollaries~1.5--1.6]{shamisZeitouni2019temperature}
(arXiv v2) treat complex temperatures in the Curie--Weiss model on fixed annuli and
fixed discs; Li, Hu and Wang \cite[(23)--(25)]{liHuWang2026plancherel} (arXiv v1, a
preprint of December 2026) describe the Lee--Yang zeros of the Curie--Weiss model at
criticality through a Pearcey-type integral with a quartic, a quadratic
(temperature) and a linear (field) term. We compare with this in
Section~\ref{sec:zeros-compare}: our integral is the section of theirs with
vanishing linear term, the field playing the role of the temperature. In the
Curie--Weiss model the field is parallel to the critical mode and enters linearly.

For the ferromagnet at criticality on random regular graphs, Can
\cite[Theorem~1.3]{can2017critical} (arXiv v3) proves the quartic law of the annealed
magnetization, and Prodromidis and Sly \cite{prodromidisSly2026critical} (arXiv v1)
treat the magnetization of typical samples. In our setting the quartic variable is the
staggered magnetization and the observable field is orthogonal to it.

\paragraph{Normalization by the mean.}
Chen, Wang and Zhang \cite[Theorem~3.2]{chenWangZhang2026rssc} (arXiv v2) give a
general theorem for random holomorphic functions on random regular graphs under small
cycle conditioning; their assumption (B0) requires the expectation to be non-vanishing
on the domain. In the non-degenerate case (law~A) such a normalization is available,
and our argument for law~A is of the same type. For the uniform lifts of $\Gh$
(law~$\widetilde{\mathrm B}$), the mean $\EE Z_H$ itself has zeros in the
critical window. Theorem~\ref{thm:degenerate} retains the random amplitude
at the origin and normalizes by $Z_H(0)>0$. We transfer the typical-sample
statement to law~B by Proposition~\ref{prop:conditioning}(c).
For positive real parameters Vontobel
\cite[Definition~32, Theorem~33]{vontobel2012countingv2} identifies the
Bethe partition function with $\limsup_{M\to\infty}(\EE Z_M)^{1/M}$
for the uniform $M$-cover ensemble. Lattice sums over types for random
lifts go back to Greenhill, Janson and
Ruci\'nski \cite[Theorem~2.3]{greenhillEtAl2009lifts}.

\paragraph{Moments do not determine zero distributions.}
That local limits determine holomorphic or harmonic moments of root distributions but
not the planar distribution is known for chromatic roots: paths and cycles have the
same local limit and different limiting chromatic root distributions
(Ab\'ert and Hubai \cite{abertHubai2013chromatic}, arXiv v3; see also
Csikv\'ari and Frenkel \cite[Theorem~1.10(a)]{csikvariFrenkel2015moments}). Here the
three conditions are imposed simultaneously for one fixed Ising interaction: the same
regular base (up to the double cover), the same universal cover, and the same real
pressure at every real field.

\paragraph{Antiferromagnetic mean-field pictures.}
Sedik, Bhat, Dhar and Shastry \cite{sedikEtAl2023yang} (arXiv v3, Figs.~8--9) observe
numerically that in a bipartite mean-field antiferromagnet the curve of Lee--Yang
zeros touches the real axis at criticality. We do not use their figures; our results
concern typical sparse samples, and they show that the touching is compatible with a
real-analytic real pressure.

\paragraph{Averaging over graphs.}
Wiesmann \cite{wiesmann2026phenomena} and Borinsky, Ren and Wiesmann
\cite{borinskyRenWiesmann2026bicolored} study partition functions summed over regular
graphs with weights $1/|\mathrm{Aut}|$, and the saddle points contributing to their
zeros. There the sum over graphs is taken before the zeros; here the zeros of one
random lift are studied.

\section{Two uniform lifts with the same real pressure}\label{sec:laws}

\subsection{The gauge transformation}

For a finite multigraph $H$, couplings $(J_e)_{e\in E(H)}$ and fields $(h_i)_{i\in V(H)}$,
real or complex, write
$Z_H(J,h)=\sum_\sigma\exp(\sum_{e=ij}J_e\sigma_i\sigma_j+\sum_ih_i\sigma_i)$.

\begin{lemma}[Gauge transformation]\label{lem:gauge}
Let $\epsilon:V(H)\to\{\pm1\}$ be a proper two-colouring of $H$. Then for all complex
$J_e$ and $h_i$,
\[
 Z_H(-J,h)=Z_H(J,\epsilon h),\qquad (\epsilon h)_i=\epsilon_ih_i .
\]
\end{lemma}

\begin{proof}
The map $\sigma\mapsto\tau=\epsilon\sigma$ is a bijection of $\{\pm1\}^{V(H)}$. Since
$\epsilon_i\epsilon_j=-1$ on every edge, $-J_e\sigma_i\sigma_j=J_e\tau_i\tau_j$ and
$h_i\sigma_i=\epsilon_ih_i\tau_i$. The identity holds termwise, so it holds for
complex parameters.
\end{proof}

\subsection{Bipartite lifts and the double cover}

Recall the laws A, $\widetilde{\mathrm B}$ and B of Section~\ref{sec:intro-setting}.
For a graph $H$ let $W(H)$ be the number of proper two-colourings of $H$; thus
$W(H)=2^{c(H)}$ if $H$ is bipartite with $c(H)$ components, and $W(H)=0$ otherwise.

\begin{proposition}[Conditioning on bipartiteness]\label{prop:conditioning}
\begin{enumerate}[label=(\alph*)]
 \item Under law~A, $\EE W=\binom{2M}{M}^{n-m}$. The law $\widetilde{\mathrm B}$ is law~A
 reweighted by $W$, i.e.\ $\mathrm d\lawBt/\mathrm d\lawA=W/\EE_{\mathrm A}W$.
 \item Under each of the three laws the lift is connected with probability
 $1-O(M^{-1})$.
 \item $\lawA(H\text{ bipartite})=\tfrac12\binom{2M}{M}^{n-m}(1+O(M^{-1}))$ and
 $\dTV(\lawB,\lawBt)=O(M^{-1})$.
\end{enumerate}
\end{proposition}

For $G=K_4$ the probability in (c) is $(1+O(M^{-1}))/(2\binom{2M}{M}^2)$. Thus law~B
lives on an exponentially rare event of law~A, and laws~A and $\widetilde{\mathrm B}$
are far apart; only laws~B and $\widetilde{\mathrm B}$ are close. We use (c) solely to
transfer statements holding with high probability, or in probability, from
$\widetilde{\mathrm B}$ to B; we never use it to compare expectations of unbounded
functionals.

\begin{proof}
(a) Consider pairs $(H,\epsilon)$ where $H$ is a $2M$-lift of $G$ and $\epsilon$ a
proper colouring of $H$. Let $b_i$ be the number of black points in the fibre over
$i\in V(G)$. Along each edge $ij$ the lift is a perfect matching between the fibres,
and black points are matched to white points, so $b_i+b_j=2M$. Around an odd cycle of
$G$ this forces $b_i=M$, and by connectivity $b_i=M$ for all $i$. Conversely, given
black sets of size $M$ in every fibre, the edge permutation over $ij$ must map the
black set of $i$ onto the white set of $j$; the number of such permutations is
$(M!)^2$ out of $(2M)!$. Hence
\[
 \EE_{\mathrm A}W=\binom{2M}{M}^n\prod_{e\in E(G)}\frac{(M!)^2}{(2M)!}
 =\binom{2M}{M}^{n-m}.
\]
The uniform law on pairs $(H,\epsilon)$ is obtained by choosing a uniform black set of
size $M$ in each fibre and then, for each edge $ij$ and each of the two directions
(black of $i$ to white of $j$, white of $i$ to black of $j$), an independent uniform
bijection. Forgetting $\epsilon$, the marginal of $H$ is law~A weighted by $W$. On the
other hand, identifying the black points of fibre $i$ with $\{(i,+)\}\times[M]$ and the
white points with $\{(i,-)\}\times[M]$, the two bijections are exactly the
permutations of a uniform $M$-lift of $\Gh$ on the edges $(i,+)(j,-)$ and $(i,-)(j,+)$,
and the uniform choice of the black set is the uniform relabelling of the fibre. This
is law~$\widetilde{\mathrm B}$.

(b) Let $\Gamma$ be a connected multigraph of cycle rank $r(\Gamma)\ge2$ and consider a
uniform $q$-lift. Fix a spanning tree and relabel fibres so that the permutations on
tree edges are the identity; the remaining $r(\Gamma)$ permutations are independent
and uniform. If the lift is disconnected, some subset $S\subset[q]$ with
$1\le|S|\le q/2$ is invariant under all of them, in particular under two of them. For
a fixed $S$ of size $j$ this has probability $\binom qj^{-2}$; summing over $S$ gives
$\sum_{1\le j\le q/2}\binom qj^{-1}=O(q^{-1})$. Both $G$ ($r=n(d-2)/2+1\ge2$) and $\Gh$
($r=n(d-2)+1\ge2$) qualify, which proves (b) for laws~A and~$\widetilde{\mathrm B}$;
law~B follows from (c).

(c) Under $\widetilde{\mathrm B}$ the graph is bipartite, so $W\ge2$, and $W=2$ when it
is connected. By (a),
\[
 \lawA(W>0)=\EE_{\mathrm A}\big[W\cdot W^{-1}\mathbf 1_{W>0}\big]
 =\EE_{\mathrm A}W\cdot\EE_{\widetilde{\mathrm B}}[W^{-1}],
\]
and $\EE_{\widetilde{\mathrm B}}[W^{-1}]=\frac12(1+O(M^{-1}))$ by (b) and $W^{-1}\le\frac12$.
The density of law~B with respect to $\widetilde{\mathrm B}$ is
$W^{-1}/\EE_{\widetilde{\mathrm B}}W^{-1}$, which equals $1+O(M^{-1})$ on the event
that the graph is connected, and is bounded by $1+O(M^{-1})$ everywhere; this gives the
bound on the total variation distance.
\end{proof}

\subsection{The common real pressure}

Let $\Gamma$ be a finite $d$-regular loopless multigraph (we use $\Gamma=G$ and
$\Gamma=\Gh$), with all couplings $J=-\atanh t$, $t=\tst$, and a common real field $h$.
The belief propagation (BP) equations in terms of cavity fields $u_\alpha$ on directed
edges $\alpha=(i\to j)$ read
\begin{equation}\label{eq:laws-bp}
 u_{i\to j}=-\phi\Big(h+\sum_{k\in\partial i\setminus j}u_{k\to i}\Big),
 \qquad \phi(x)=\atanh(t\tanh x),
\end{equation}
where the sum runs over the $d-1$ directed edges entering $i$ other than the reversal
of $i\to j$ (parallel edges are distinct).

\begin{lemma}\label{lem:laws-bp-unique}
For every real $h$, \eqref{eq:laws-bp} has exactly one real solution. It is constant,
$u_\alpha=u(h)$, where $u(h)$ is the unique root of $u+\phi(h+(d-1)u)=0$, and $u$ is
real-analytic on $\R$.
\end{lemma}

\begin{proof}
We have $0<\phi'(x)=t(1-\tanh^2x)/(1-t^2\tanh^2x)\le t$ with equality only at
$x=0$. Hence for distinct reals $x\ne y$, $|\phi(x)-\phi(y)|<t|x-y|$. Let $u,u'$ be
two solutions and let $\alpha$ maximize $\Delta_\alpha=|u_\alpha-u'_\alpha|$; if
$\max\Delta>0$ then the arguments of $\phi$ in \eqref{eq:laws-bp} for $\alpha$ differ
(otherwise $\Delta_\alpha=0$), so
$\Delta_\alpha<t(d-1)\max\Delta=\max\Delta$, a contradiction. The function
$u\mapsto u+\phi(h+(d-1)u)$ has derivative at least $1$ and tends to $\pm\infty$, so it
has a unique root, which is a constant solution; analyticity follows from the implicit
function theorem.
This proves the finite-graph claim. To identify the tree pressure below,
we also need uniqueness on the infinite regular tree. There we take $\Delta=\sup_\alpha|u_\alpha-u'_\alpha|$,
finite since every message is bounded by $\atanh t$. All inputs of $\phi$
belong to a fixed compact interval. If $\Delta>0$, the maximum of
$|\phi(x)-\phi(y)|$ there subject to $|x-y|\le(d-1)\Delta$ is strictly
less than $\Delta$ by the same strict inequality, a contradiction.
\end{proof}

Write the Bethe free energy of $\Gamma$ in terms of vertex and edge beliefs. Since all
factors are positive and finite, every global minimizer of the Bethe free energy over the
local polytope has positive entries and is a stationary point, hence corresponds to a
positive BP fixed point (Lemma~\ref{lem:lat-interior} in Appendix~\ref{app:lattice}; in
terms of cavity fields the messages of that lemma are \eqref{eq:laws-bp}; for the
correspondence between interior stationary points and BP fixed points see also
\cite{yedidia2005bethe}). By Lemma~\ref{lem:laws-bp-unique} the minimum is
therefore unique and is the constant (translation-invariant) point. Its value per
vertex is a vertex term plus $d/2$ edge terms which depend only on $d$, $t$ and $h$.
We define $p(h)$ to be minus this value per vertex. Thus $p$ is real-analytic on $\R$
and is the same for $\Gamma=G$ and $\Gamma=\Gh$, because both are $d$-regular.
Explicitly, $p'(h)=\tanh(h+du(h))$ is the magnetization per vertex, and
differentiating the fixed-point equation gives $u'(0)=-t/(1+(d-1)t)=-\tst/2$ and
\begin{equation}\label{eq:laws-chi}
 p''(0)=1+du'(0)=\frac{1-\tst}{2}=\frac{d-2}{2(d-1)} .
\end{equation}

\begin{lemma}[Reduced Hessian at zero field]\label{lem:laws-hessian}
At $h=0$ the minimizer has all magnetizations $0$. After the edge beliefs are
eliminated (for fixed vertex magnetizations), the Hessian of the Bethe free energy in
the vertex magnetizations $(m_i)$ is
\[
 \frac{(1+(d-1)t^2)I+tA_\Gamma}{1-t^2}=\frac{\tst}{1-\tst^2}\,(dI+A_\Gamma)
 \qquad\text{at } t=\tst,
\]
where $A_\Gamma$ is the adjacency matrix with multiplicities. Its quadratic form is a
positive multiple of $\sum_{ij\in E(\Gamma)}(x_i+x_j)^2$. It is positive definite for
$\Gamma=G$ (non-bipartite) and has a one-dimensional kernel, spanned by the
alternating vector $(\epsilon_i)$, for $\Gamma=\Gh$.
\end{lemma}

\begin{proof}
At zero magnetization the edge belief with correlation $\tanh J=-t$ is optimal, and
the second variation of the edge term in $(m_i,m_j)$ after optimizing the edge
correlation is the inverse of the covariance matrix $\begin{psmallmatrix}1&-t\\-t&1\end{psmallmatrix}$,
i.e.\ $(1-t^2)^{-1}\begin{psmallmatrix}1&t\\t&1\end{psmallmatrix}$. Summing $d$ edge
terms per vertex and subtracting $(d-1)$ times the vertex entropy Hessian (which is
$1$ at $m=0$) gives $(1-t^2)^{-1}[(d-(d-1)(1-t^2))I+tA_\Gamma]$, i.e.\ the stated
matrix; with $(d-1)t=1$ we have $1+(d-1)t^2=1+t=dt$. The quadratic form
$x^\top(dI+A)x=\sum_{ij}(x_i+x_j)^2$ vanishes iff $x_i=-x_j$ on every edge, which has a
non-zero solution iff the graph is bipartite.
\end{proof}

The uniform field is orthogonal to the kernel in Lemma~\ref{lem:laws-hessian}, since
$\sum_i\epsilon_i=0$ on $\Gh$. This is the whole difference between the two bases.

\subsection{Proof of Theorem~\ref{thm:A}}

\paragraph{(a)} Connectivity is Proposition~\ref{prop:conditioning}(b). Local
convergence to the $d$-regular tree holds for uniform lifts of any fixed $d$-regular base: the
number of cycles of length at most $2\ell+1$ in a uniform lift has bounded expectation
(see the moment bound below), so the fraction of vertices whose $\ell$-neighbourhood
is not a tree tends to $0$ in probability. Law~B follows by
Proposition~\ref{prop:conditioning}(c).

\paragraph{(b)} Fix $\Gamma\in\{G,\Gh\}$, a uniform $q$-lift ($q=2M$ for $G$, $q=M$
for $\Gh$), and a real $h$. Let $\Phi_1,\Phi_2$ be the Bethe functionals (minus the Bethe
free energies) of the Ising model on $\Gamma$ and of its two-fold replica. By the
discussion before Lemma~\ref{lem:laws-hessian}, $\Phi_1$ has a unique maximizer, of value
$|V(\Gamma)|p(h)$. Let $\mathcal B$ be the non-backtracking matrix of
$\Gamma$ on directed edges. A step may use any outgoing edge at the
head of the current edge except its reversal. Each row thus sums to $d-1$.
The spectral radius is therefore $d-1$. Since
$\rho(\mathcal B\tanh^2|J|)=(d-1)\tst^2<1$, Proposition~\ref{prop:lat-product}
gives $\max\Phi_2=2|V(\Gamma)|p(h)$. By the type expansion (Lemma~\ref{lem:lat-types},
applied to $\Gamma$ and to the replicated model on the same lift), with constants depending
only on $\Gamma$,
\[
 \EE Z_H(h)\ge (q+1)^{-C}e^{-C}e^{q|V(\Gamma)|p(h)},\qquad
 \EE Z_H(h)^2\le(q+1)^{C}e^{2q|V(\Gamma)|p(h)};
\]
the lower bound uses the lattice point nearest to the (interior, stationary) maximizer,
at which $\Phi_1$ is within $O(q^{-2})$ of its maximum. By the Paley--Zygmund inequality,
$\PP(Z_H(h)\ge\frac12\EE Z_H(h))\ge(q+1)^{-3C}e^{-2C}/4$. On the other hand $\log Z_H(h)$ is
concentrated: a uniform permutation of $[q]$ is the product $(q\,U_q)\cdots(2\,U_2)$ of
transpositions with independent $U_k$ uniform on $\{1,\dots,k\}$, changing one $U_k$ changes
the permutation by composition with at most two transpositions, and composing with one
transposition changes the energy of every configuration by at most $4|J|$, hence
$\log Z_H$ by at most $4|J|$. McDiarmid's bounded differences inequality, with
$|E(\Gamma)|(q-1)$ independent variables of influence at most $8|J|$, gives
$\PP(|\log Z_H-\EE\log Z_H|\ge x)\le2\exp(-x^2/(32J^2|E(\Gamma)|q))$. Taking
$x=\sqrt{q}\log q$ and comparing with the Paley--Zygmund bound shows
$\EE\log Z_H\ge\log\EE Z_H-\log2-\sqrt q\log q$ for large $q$, while
$\EE\log Z_H\le\log\EE Z_H$ by Jensen. Hence
$\log Z_H(h)=q|V(\Gamma)|p(h)+O_\PP(\sqrt q\log q)$, i.e.\ $N^{-1}\log Z_H(h)\to p(h)$ in
probability, for laws~A and~$\widetilde{\mathrm B}$; law~B follows by
Proposition~\ref{prop:conditioning}(c). Since $|\partial_hN^{-1}\log Z_H|\le1$, convergence
at the points of a finite grid implies uniform convergence on compacts.

For $h$ in a sufficiently small real neighbourhood of zero, the sharper statement
$\EE Z_H(h)^2\le C\,(\EE Z_H(h))^2$, with the Gaussian constants,
is the case $l=2$ of Lemma~\ref{lem:two-replica} below (and of its non-degenerate form);
it is not needed for (b).

\paragraph{(c)} The annulus bound is classical for Ising models in a uniform field.
The edge polynomial $1+c(\xi+\eta)+\xi\eta$ with $c=e^{-2J}$ has no zero in
$|\xi|,|\eta|<s:=\sqrt{1+c^2}-c$ (since $2cs+s^2=1$). Here is the disc case of the Asano--Ruelle contraction.
If $A+Bx+Cy+Dxy$ is nonzero for $|x|<r$, $|y|<q$, then
$|A+Bx|\ge q|C+Dx|$ for $|x|<r$. Square and average on circles tending
to radius $r$ to get $|A|^2+r^2|B|^2\ge q^2|C|^2+r^2q^2|D|^2$.
Adding the inequality with the variables exchanged gives $|A|\ge rq|D|$.
Since $A\ne0$, the contraction $A+Dz$ is nonzero for $|z|<rq$.
Apply this repeatedly to the product of the edge polynomials with the other
variables fixed in their discs. At each vertex only the terms choosing all
or none of its incident variables survive. This gives $P_H$ with no zero
when $|\zeta|<s^d$. The outer bound follows from the symmetry
$P_H(\zeta)=\zeta^NP_H(1/\zeta)$. For the power sums, note that for $k\ge1$
\[
 \int\zeta^{-k}\dd\nu_H=-\frac kN[\zeta^k]\log P_H(\zeta),
\]
and $\zeta\partial_\zeta\log P_H(\zeta)$ is the sum over vertices of the occupation
probabilities in the representation $P_H(\zeta)=\sum_{S\subseteq V(H)}\zeta^{|S|}c^{|\partial S|}$.
Giving each vertex its own activity, every monomial of $\log P_H$ has connected support:
setting all activities outside a disconnected support to zero makes $P_H$
factor over its components. Thus the coefficient of $\zeta^k$ in the occupation of a root vertex depends only on the
connected sets of at most $k$ vertices containing the root and their boundary edges.
If the $k$-neighbourhood of the root is a tree, summing from the leaves inward
gives the coefficient of the formal solution of the tree recursion, which is the same
for every vertex of every lift of a $d$-regular graph; call $-a_{-k}$ the resulting
coefficient in the root occupation. Indeed, the sum of the occupations is
$\zeta\partial_\zeta\log P_H$, which already includes the factor $k$ at degree $k$. The number $T_k$ of vertices whose $k$-neighbourhood is not a
tree has bounded moments of every fixed order: each such vertex is within distance $k$
of a cycle of length at most $2k+1$, and for any fixed union pattern of $\ell$ such
cycles with $v$ vertices and $e\ge v$ edges, the expected number of copies is
$O(M^vM^{-e})=O(1)$. Hence
$\int\zeta^{-k}\dd\nu_H=a_{-k}+O_{L^p}(M^{-1})$ for every fixed $p<\infty$. The
symmetry $\zeta\mapsto1/\zeta$ gives positive powers. The constants depend only on the
$d$-regular tree, hence agree for laws~A and~$\widetilde{\mathrm B}$, and law~B follows by
Proposition~\ref{prop:conditioning}(c). For instance
$a_{\pm1}=-e^{-2dJ}$ for every $M$.
\qed

\begin{remark}
In (b) we used only $(d-1)\tst^2<1$ for the second moment, not the uniqueness threshold.
The uniqueness threshold $(d-1)t=1$ is the point where the one-replica Hessian of
$\Gh$ becomes degenerate (Lemma~\ref{lem:laws-hessian}); the square condition keeps
the two-replica overlap directions non-degenerate. Both facts are used in the next
section.
\end{remark}

\section{Critical windows at a degenerate Bethe minimizer}\label{sec:critical}

This section proves Theorem~\ref{thm:B}. We first state a general result for one
degenerate Bethe minimizer (Theorem~\ref{thm:degenerate}), in which the random
amplitude at the base point is kept, then compute the coefficients for bipartite
regular bases (Proposition~\ref{prop:quartic-coeffs}), and finally treat the
non-degenerate side (law~A).

\subsection{Framework}\label{sec:critical-framework}

Let $\Gamma$ be a finite connected loopless multigraph with $n_\Gamma$ vertices and
consider the uniform labelled $M$-lift $H$ of $\Gamma$. Let $J_e(z)$ and $h_v(z)$ be
holomorphic in a complex parameter $z$ near $0$, real for real $z$; the lift carries
the pulled-back parameters, and $Z_M(z)=Z_H(J(z),h(z))$. We write $\mathcal F(b;z)$ for
the Bethe free energy of $\Gamma$ over the local polytope. Eliminating the edge beliefs
at fixed vertex magnetizations, and then the directions transverse to a chosen kernel
direction by their stationary point, we obtain the \emph{reduced free energy}
$f(s,z)$ of one real variable $s$; $f_0(z)=f(0,z)$ is the value on the transverse stationary branch at $s=0$
(after the translation below). We do not require $\partial_s f(0,z)=0$ for $z\ne0$. We assume:
\begin{itemize}
 \item[(H1)] At $z=0$ the Bethe free energy has a unique global minimizer $b^*$; the
 reduced Hessian (after eliminating edge beliefs) has a one-dimensional kernel, and
 $f(s,0)=f_0(0)+cs^{2k_0}+O(s^{2k_0+1})$ with $c>0$, $2k_0=:\mathsf D\ge4$ even.
 \item[(H2)] At $z=0$ the global maximizers of the two-replica Bethe functional (two
 configurations on the same lift) are exactly $b^*\otimes b^*$.
 \item[(H3)] The standardized edge correlations $\beta_e$ of $b^*$ satisfy
 $\rho(\mathcal B\operatorname{diag}\beta_e^2)<1$, where $\mathcal B$ is the
 non-backtracking matrix of $\Gamma$.
\end{itemize}
Under (H1), (H2) and (H3) follow from $\rho(\mathcal B\operatorname{diag}\tanh^2J_e(0))<1$:
every maximizer of the two-replica functional is a product
(Proposition~\ref{prop:lat-product}), and $|\beta_e|\le|\tanh J_e|$
(Lemma~\ref{lem:lat-corr}). For the bipartite double cover $\Gamma=\Gh$ with
$t=\tst$ and the uniform field, (H1) holds with $\mathsf D=4$ by
Lemma~\ref{lem:laws-hessian} and Proposition~\ref{prop:quartic-coeffs} below, and
$\rho(\mathcal B\operatorname{diag}\tst^2)=(d-1)\tst^2<1$.

Translate $s$ so that $\partial_s^{\mathsf D-1}f(0,z)=0$ (the translation is
holomorphic and vanishes at $z=0$). Then
\[
 f(s,z)=f_0(z)+c(z)s^{\mathsf D}-\sum_{j=1}^{\mathsf D-2}a_j(z)s^j+O(s^{\mathsf D+1}),
 \qquad c(0)=c,\quad a_j(0)=0 .
\]

\begin{lemma}[One- and two-replica integrals]\label{lem:two-replica}
Assume (H1); for $l=2$ assume also (H2)--(H3). Let $\kappa=\frac12-\frac1{\mathsf D}$ and
$Y_M(z)=M^{-\kappa}e^{Mf_0(z)}Z_M(z)$. There are $a,\delta>0$ and a neighbourhood $U$
of $0$ such that for $l\in\{1,2\}$ and $z_1,\dots,z_l\in U$ (possibly distinct, possibly
complex conjugate)
\begin{equation}\label{eq:two-replica}
 \EE\prod_{i=1}^lY_M(z_i)=M^{l/\mathsf D}\int_{[-a,a]^l}
 e^{-M\sum_i(f(s_i,z_i)-f_0(z_i))}A_{l,M}(\bs,\bz)\dd\bs+O(e^{-\delta M}),
\end{equation}
where $A_{l,M}$ is holomorphic in a fixed complex neighbourhood of the box,
$A_{l,M}=A_l+O(M^{-1/2})$ uniformly, and $u_l:=A_l(0,0)>0$.
\end{lemma}

\begin{proof}
The proof is given in Appendix~\ref{app:lattice}, Section~\ref{sec:lat-proof-two}. We
summarize the steps. The expectation is a sum over types of multinomial coefficients
(Lemma~\ref{lem:lat-types}). Types outside a small box around the maximizer
($b^*$ for $l=1$, $b^*\otimes b^*$ for $l=2$, by (H1)--(H2)) are exponentially negligible,
uniformly for small $z_i$, because the modulus of a term at complex parameters is the
term at the real parts of the parameters. Inside the box, Stirling's formula gives a
holomorphic interpolation, and the lattice sum is converted into an integral by a
cotangent kernel whose contour is moved to height $\eta$ (Lemma~\ref{lem:lat-cot}); the
real part of the exponent on the shifted plane is at most $C(\eta^2+|\bz|)$ above its
value on the real box, so choosing first $\eta$ and then $U$ makes the errors
exponentially small. The transverse stationary point of the two-replica functional is
the product of the one-replica transverse stationary points, because the gradient of the
two-replica functional at a product point is separable; this holds for distinct complex
$z_1,z_2$ and gives the exponent $-\sum_if(s_i,z_i)$ exactly. The transverse Hessian is
positive definite: after eliminating the edge interiors and whitening, the vertex block
splits into three channels, two copies of the one-replica matrix $\mathsf K_\beta$ and an
overlap matrix $\mathsf K_{\beta^2}$ (equation~\eqref{eq:lat-channels}), and
$\mathsf K_{\beta^2}$ is positive definite by (H3) and the weighted Ihara--Bass identity
(Lemma~\ref{lem:lat-bass}). Finally the transverse integral is evaluated on a contour
translated by the complex stationary point, where the real part of the quadratic form is
positive definite; this gives $A_{l,M}=A_l+O(M^{-1/2})$ and the power
$p/2-(p-l)/2-l\kappa=l/\mathsf D$.
\end{proof}

\begin{lemma}[Amplitude at the base point]\label{lem:amplitude}
Under (H1)--(H3), $Y_M(0)$ converges in distribution to a random variable which is
almost surely positive. More precisely
$Y_M(0)/\EE Y_M(0)\Rightarrow W=\prod_c(1+\delta_c)^{X_c}e^{-\gamma_c\delta_c}$, where $c$
runs over the non-backtracking cyclic words of $\Gamma$ modulo rotation and
reversal (including powers), $X_c$ are independent Poisson
variables with means $\gamma_c$ (the limiting numbers of the corresponding cycles of the
lift), $\delta_c=\prod_{e\in c}\beta_e$, and $|\delta_c|<1$.
\end{lemma}

\begin{proof}
This is the small subgraph conditioning method (Janson \cite{janson1995contiguity}); the
proof is in Appendix~\ref{app:lattice}, Section~\ref{sec:lat-ssc}. The cycle counts
converge jointly to independent Poisson variables, and inserting a cycle $c$ multiplies
the first moment by $1+\delta_c+o(1)$ (Lemma~\ref{lem:lat-planted}).
Lemma~\ref{lem:two-replica} with $l=2$, $z_1=z_2=0$ gives
$\EE Y_M(0)^2/(\EE Y_M(0))^2\to u_2/u_1^2$ (the integrals in the kernel direction cancel), and the Gaussian constants in the transverse directions give
$u_2/u_1^2=\det(I-\mathcal B\operatorname{diag}\beta^2)^{-1/2}=\exp(\sum_c\gamma_c\delta_c^2)$
(Step~6 of Section~\ref{sec:lat-proof-two} and \eqref{eq:lat-trace}). Since
$\sum_c\gamma_c\delta_c^2<\infty$ by (H3), the method applies. Each factor $1+\delta_c$ is
positive.
\end{proof}

\subsection{The critical window}\label{sec:critical-window}

Write $a_j(z)=b_jz^{k_j}+\cdots$ for the coefficients that do not vanish identically, and
\begin{equation}\label{eq:critical-L}
 \alpha=\max_j\frac{1-j/\mathsf D}{k_j},\qquad
 I=\Big\{j:\frac{1-j/\mathsf D}{k_j}=\alpha\Big\},\qquad
 L(w)=\int_\R\exp\Big(-cu^{\mathsf D}+\sum_{j\in I}b_jw^{k_j}u^j\Big)\dd u .
\end{equation}

\begin{theorem}[Degenerate critical window]\label{thm:degenerate}
Assume (H1)--(H3). Let $P_M=Z_M$ (a typical sample) or $P_M=\EE Z_M$ (the mean).
If some $a_j$ is not identically zero, then with $z=M^{-\alpha}w$,
\begin{equation}\label{eq:critical-limit}
 e^{M(f_0(z)-f_0(0))}\frac{P_M(z)}{P_M(0)}\longrightarrow\frac{L(w)}{L(0)}
\end{equation}
uniformly on compact subsets of $w\in\C$; for samples the convergence is in probability.
The entire function $L$ has infinitely many zeros. Consequently $M^\alpha$ times the
distance from $0$ to the nearest zero of $P_M$ converges (in probability for samples)
to the smallest modulus of a zero of $L$, and the numbers of zeros of $P_M$ in
$M^{-\alpha}\Omega$ converge to those of $L$ in $\Omega$, for bounded piecewise smooth
$\Omega$ with $L\ne0$ on $\partial\Omega$. If all $a_j$ vanish identically, then for
every $R_M\to0$ there is with high probability no zero in $\{|z|<R_M\}$.
\end{theorem}

\begin{proof}
Substitute $s_i=M^{-1/\mathsf D}u_i$ in \eqref{eq:two-replica}. For $w$ in a compact
set, $M^{1-j/\mathsf D}a_j(M^{-\alpha}w)\to b_jw^{k_j}$ for $j\in I$ and $\to0$ otherwise,
and (after shrinking the box) the higher-order terms are absorbed into the
$\mathsf D$-th order term, so the real part of the exponent is at most
$-\frac c2\sum_i|u_i|^{\mathsf D}+C$. By dominated convergence,
\[
 \EE\prod_{i=1}^lY_M(M^{-\alpha}w_i)\longrightarrow u_l\prod_{i=1}^lL(w_i).
\]
For $l=1$ this gives \eqref{eq:critical-limit} for the mean. For samples, apply the
case $l=2$ to the pairs $(w,\bar w)$, $(w,0)$ and $(0,0)$:
\[
 \EE\Big|Y_M(M^{-\alpha}w)-Y_M(0)\frac{L(w)}{L(0)}\Big|^2\longrightarrow
 u_2\Big(|L(w)|^2-2\frac{|L(w)|^2}{L(0)}L(0)+\frac{|L(w)|^2}{L(0)^2}L(0)^2\Big)=0,
\]
using $L(\bar w)=\overline{L(w)}$ and $L(0)>0$. The convergence is uniform on compacts,
and by the sub-mean-value inequality for $|Y_M-Y_M(0)L/L(0)|^2$ on a slightly larger disc
it holds for the supremum over compacts. Since $Y_M(0)^{-1}$ is tight by
Lemma~\ref{lem:amplitude}, dividing by $Y_M(0)$ gives \eqref{eq:critical-limit}.
If all $a_j\equiv0$, the same domination shows that $e^{Mf_0}Z_M M^{-\kappa}$ has bounded
local second moments on a fixed disc, hence (Cauchy estimates) its derivative is
tight, while its value at $0$ has tight inverse; so it has no zero in $|z|<R_M$ with high
probability.

It remains to show that $L$ has infinitely many zeros. Put $p_0=1/\alpha$. Absorbing
lower-order terms gives $|L(w)|\le C\exp(C|w|^{p_0})$, so $L$ has finite order. For real
$w=\tau\to+\infty$, substituting $u=\tau^{p_0/\mathsf D}v$,
\[
 L(\tau)=\tau^{p_0/\mathsf D}\int_\R e^{\tau^{p_0}P(v)}\dd v,\qquad
 P(v)=-cv^{\mathsf D}+\sum_{j\in I}b_jv^j .
\]
Let $m$ be the largest order of vanishing of $\max P-P$ at a global maximum point of $P$
on $\R$. If $m=\mathsf D$, then $P$ would be a constant minus $c(v-v_0)^{\mathsf D}$, and
since $P$ has no $v^{\mathsf D-1}$ term, $v_0=0$, contradicting $I\neq\varnothing$. So
$m<\mathsf D$, and Laplace's method gives
$\log L(\tau)=\tau^{p_0}\max P+p_0(\frac1{\mathsf D}-\frac1m)\log\tau+O(1)$. If $L$ had
finitely many zeros, Hadamard's theorem would give $L=Pe^Q$ with polynomials $P,Q$, and
$\log|L(\tau)|$ would be a real polynomial plus a non-negative integer multiple of
$\log\tau$ plus $O(1)$, incompatible with the negative coefficient of $\log\tau$. The
statements on zeros follow from \eqref{eq:critical-limit} and Rouch\'e's theorem.
\end{proof}

\begin{remark}
When some $a_j$ is nonzero, $\EE Z_M$ itself has zeros in the window. Thus
dividing by the mean, as in theorems that assume a non-vanishing expectation
(e.g.\ assumption (B0) of \cite[Theorem~3.2]{chenWangZhang2026rssc}), is not
available. We divide only by $Z_M(0)>0$.
\end{remark}

\subsection{Bipartite regular bases}\label{sec:critical-coefficients}

Let $\Gamma$ be a connected $d$-regular bipartite multigraph with $n_\Gamma$ vertices,
classes $V_+,V_-$ of equal size, all couplings $\tanh J=-t$, and fields $e+o$ on $V_+$
and $e-o$ on $V_-$ (two complex scalars). By Lemma~\ref{lem:gauge}, flipping the spins
on $V_-$ gives a ferromagnet with fields $o+e$ on $V_+$ and $o-e$ on $V_-$. In the
\emph{original} variables, let $v$ be the uniform magnetization and $s$ the staggered
magnetization, so that the two classes have magnetizations $v\pm s$. The kernel of
Lemma~\ref{lem:laws-hessian} is the $s$-direction. The transverse stationary point is
constant on each class: if the magnetizations are constant on classes then so is the
gradient, so it suffices to make the $v$-derivative vanish, and by local uniqueness of
the transverse stationary point this gives all of it. No automorphism of $\Gamma$
exchanging the classes is needed; the restriction of the Bethe functional to
class-constant magnetizations depends only on $d$ and $n_\Gamma$.

\begin{proposition}[Coefficients]\label{prop:quartic-coeffs}
Up to its constant term, the Bethe free energy per vertex restricted to class-constant magnetizations $v\pm s$
at zero field has the expansion
\[
 \frac{k_s}2s^2+\frac{k_v}2v^2+\cz s^4+\frac{1}{2(1-\tst)}s^2v^2+O(v^4+|s|^5+|v|^5),
 \qquad
 k_s=\frac{1-(d-1)t}{1+t},\quad k_v=\frac{1+(d-1)t}{1-t},
\]
at $t=\tst$ (so $k_s=0$, $k_v=2/(1-\tst)$), and there are no terms of odd degree in
$s$ or of odd degree in $v$. Consequently, after eliminating $v$, with
$\delta=t-\tst$,
\begin{equation}\label{eq:critical-reduced}
 \frac{f(s)-f(0)}{n_\Gamma}=-os+\big[-A_0\delta+\Bz e^2+O((|\delta|+|e|^2)^2)\big]s^2
 +\big(\cz+O(|\delta|+|e|^2)\big)s^4+O(s^6),
\end{equation}
with $\cz=\frac{(d-1)(d-2)}{12d^2}$, $\Bz=\frac{1-\tst}8$ and
$A_0=\frac{d-1}{2(1+\tst)}$.
\end{proposition}

\begin{proof}
The quadratic part is Lemma~\ref{lem:laws-hessian} evaluated on $x_i=v\pm s$; the
eigenvalues of $(1-t^2)^{-1}((1+(d-1)t^2)I+tA_\Gamma)$ on the constant and alternating
vectors are $(1+(d-1)t^2\pm dt)/(1-t^2)$, which are $k_v$ and $k_s$. The parity
statements: exchanging the two classes acts by $(s,v)\mapsto(-s,v)$.
Composing this exchange with a global spin flip acts by $(s,v)\mapsto(s,-v)$.
Both preserve the restricted functional at zero field. The quartic coefficients are computed in
Appendix~\ref{app:comp} (Lemma~\ref{lem:comp-quartic}). The field enters only through
$-n_\Gamma(ev+os)$. Minimizing in $v$ gives $v=e/k_v+O((|s|+|e|)^3)$ and the
$s^2$-coefficient $\frac{1}{2(1-\tst)}e^2/k_v^2=\frac{1-\tst}8e^2$; the cubic error in
$v$ does not affect terms of order $4$ after completing the square. The coefficient of
$s^2$ in $\delta$ is $\frac12\partial_tk_s(\tst)=-\frac{d}{2(1+\tst)^2}=-A_0$, since
$d/(1+\tst)=d-1$.
\end{proof}

\begin{corollary}[Quartic normal form for the uniform field]\label{cor:critical-normal}
At $t=\tst$, $e=h$, $o=0$, the reduced free energy of $\Gamma$ is an even function of $s$
and has the form $f=f_0(h)+x^4-\tau(h)x^2$ in a holomorphic odd coordinate
$x=(n_\Gamma\cz)^{1/4}s+\cdots$, with
\[
 \tau(h)=-\Dc_\Gamma h^2+O(h^4),\qquad \Dc_\Gamma=\frac{n_\Gamma\Bz}{\sqrt{n_\Gamma\cz}}
 =\sqrt{n_\Gamma}\,\Dc .
\]
\end{corollary}

\begin{proof}
Evenness follows from the class-exchange symmetry at $o=0$ (which now maps $(s,v,e)$ to
$(-s,v,e)$). Writing $f=\psi(s^2,h)$ with $\psi_{tt}(0,0)=2n_\Gamma\cz>0$ and
completing the square in $s^2$ holomorphically (Lemma~\ref{lem:zeros-normal} below gives
the explicit change of variables) yields the normal form; the coefficient of $x^2$ is
read off from \eqref{eq:critical-reduced}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:B}}\label{sec:critical-proofB}

\paragraph{Law $\widetilde{\mathrm B}$.} Apply Theorem~\ref{thm:degenerate} to
$\Gamma=\Gh$, $n_\Gamma=2n$, $M$ sheets, $z=h$, with $\mathsf D=4$. The only
non-vanishing coefficient is $a_2(h)=\tau(h)$ in the coordinate $x$ (the Jacobian of
$s\mapsto x$ is absorbed into the amplitude), with $k_2=2$, $b_2=-\Dc_{\Gh}$, so
$\alpha=\frac{1-2/4}{2}=\frac14$ and $L(w)=F(-\Dc_{\Gh}w^2)$. The stationary value at
$s=0$ is the uniform BP point, so $f_0(h)=-2np(h)$ for real $h$, and hence for the
holomorphic germ. Then $Mf_0(h)=-Np(h)$ and, with $w'=M^{1/4}h$,
\[
 \Dc_{\Gh}w'^2=\sqrt{2n}\,\Dc\,M^{1/2}h^2=\Dc N^{1/2}h^2=\Dc w^2,\qquad w=N^{1/4}h .
\]
So \eqref{eq:critical-limit} reads $e^{-N(p(h)-p(0))}Z_H(h)/Z_H(0)\to F(-\Dc w^2)/F(0)$.
Note the sign: for real $h$, $\tau(h)<0$, so the quartic potential is confining and the
real pressure near $0$ is $-f_0(h)/(2n)=p(h)$; for imaginary $h$, $\tau>0$.

\paragraph{Law B.} The statement is a convergence in probability of a functional of the
graph, so it transfers from $\widetilde{\mathrm B}$ by Proposition~\ref{prop:conditioning}(c).

\paragraph{Law A.} Here the Bethe minimizer of $G$ at $h=0$ is unique and
non-degenerate (Lemma~\ref{lem:laws-hessian}) and $(d-1)\tst^2<1$. We use the
non-degenerate analogue of Lemma~\ref{lem:two-replica} ($\kappa=0$, no kernel
coordinate):

\begin{proposition}[Non-degenerate phase]\label{prop:critical-nondeg}
Let $R_M(h)=e^{-Np(h)}Z_H(h)$ for law~A. There is a fixed disc $U=\{|h|<\delta_0\}$ on
which $R_M$ converges in distribution, in the topology of uniform convergence on
compacts, to the random holomorphic function
\[
 A(h)=C(h)\exp\Big(\sum_c\big\{X_c\log(1+\delta_c(h))-\gamma_c\delta_c(h)\big\}\Big),
\]
where $X_c,\gamma_c$ are as in Lemma~\ref{lem:amplitude}, $\delta_c(h)=\prod_{e\in c}\beta_e(h)$
is built from the continued standardized correlations, $|\delta_c(h)|<1$ on $U$, and
$C(h)=\det(I-\mathcal B\operatorname{diag}\beta(h))^{-1/2}$. The series converges locally
uniformly almost surely, and $A$ has no zero in $U$.
\end{proposition}

\begin{proof}
The proof is in Appendix~\ref{app:lattice}, Section~\ref{sec:lat-ssc}. In outline:
Lemma~\ref{lem:two-replica} in its non-degenerate form with $l=2$, $z_2=\bar z_1$ gives
$\sup_{M,h\in U}\EE|R_M(h)|^2<\infty$, hence tightness in the space of holomorphic
functions; the series defining $A$ converges almost surely locally uniformly because
$\sum_c\gamma_c\sup_U|\delta_c|^2<\infty$; at real $h$ small subgraph conditioning gives
$R_M(h)\Rightarrow A(h)$ jointly at finitely many points, with the Gaussian constant
$C(h)=\det(I-\mathcal B\operatorname{diag}\beta(h))^{-1/2}$ obtained from the weighted
Ihara--Bass identity; and a random holomorphic function is determined in law by its
finite-dimensional distributions on a real segment.
\end{proof}

By Hurwitz's theorem and Proposition~\ref{prop:critical-nondeg}, with high probability
$Z_H$ has no zero in a smaller fixed disc.
Moreover $R_M(0)^{-1}$ is tight and, by the Cauchy estimates, $\sup_{|h|\le
CN^{-1/4}}|R_M(h)-R_M(0)|\to0$ in probability. Hence
$Q_H(w)=R_M(N^{-1/4}w)/R_M(0)\to1$ uniformly on compacts. This completes the proof of
Theorem~\ref{thm:B}. \qed

\begin{remark}\label{rem:critical-scope}
Local uniform convergence of $Q_H$ on compacts of $w$ does not by itself give the fixed
gap of law~A (this used Proposition~\ref{prop:critical-nondeg} on a fixed disc) nor the
counts in growing windows of law~B (these require the logarithmic potential argument of
Section~\ref{sec:zeros}).
\end{remark}

\addtocontents{toc}{\protect\newpage}
\section{Fixed rank, growing rank and density of the critical zeros}\label{sec:zeros}

\subsection{The quartic integral}

\begin{lemma}[Zeros of $F$]\label{lem:F-zeros}
The function $F(T)=\int_\R e^{-x^4+Tx^2}\dd x$ is entire, positive on $\R$, satisfies
$4F''-2TF'-F=0$, and has infinitely many zeros $T_j$. All of them are simple,
non-real, and satisfy $\operatorname{Re}T_j>2$. Let
\[
 U(T)=\begin{cases}\operatorname{Re}(T^2)/4,&|\arg T|<\pi/4,\\ 0,&\text{otherwise}.\end{cases}
\]
Then, as $|T|\to\infty$ in closed sectors avoiding $\arg T=\pm\pi/4$,
\begin{equation}\label{eq:zeros-F-asym}
 F(T)\sim\sqrt{2\pi}\,T^{-1/2}e^{T^2/4}\ \ (|\arg T|<\pi/4),\qquad
 F(T)\sim\sqrt\pi\,(-T)^{-1/2}\ \ (|\arg T|>\pi/4),
\end{equation}
with principal square roots. Consequently $|T|^{-2}\log|F(T)|-U(T)/|T|^2\to0$ in these
closed sectors, and the zeros of $F$ satisfy
$\#\{j:|T_j|<\varrho\}\sim\varrho^2/(4\pi)$, with arguments tending to $\pm\pi/4$.
\end{lemma}

\begin{proof}
Differentiation under the integral and $\int\partial_x(xe^{-x^4+Tx^2})\dd x=0$ give the
equation. A double zero would make both initial values vanish, forcing $F\equiv0$. The
bound $|F(T)|\le Ce^{|T|^2/2}$ shows $F$ has order at most $2$. If $F$ had finitely many
zeros, $F=Pe^Q$ with polynomials $P$ and $\deg Q\le2$; but $F(-\varrho)\sim\sqrt{\pi/\varrho}$
as $\varrho\to+\infty$ (substitute $x=u/\sqrt\varrho$), and
$\log|P(-\varrho)e^{Q(-\varrho)}|=\operatorname{Re}Q(-\varrho)+\deg P\log\varrho+O(1)$
cannot have $\log\varrho$-coefficient $-\frac12$. For $\operatorname{Re}T>2$: write
$T=a+\ii b$, $b>0$, and substitute $u=x^2$; then $\operatorname{Im}F(T)$ is the sine
transform $\int_0^\infty g_a(u)\sin(bu)\dd u$ of $g_a(u)=u^{-1/2}e^{-u^2+au}$. If
$a\le2$, then $(\log g_a)'=a-2u-\frac1{2u}\le0$ with equality at most at one point, so
$g_a$ is strictly decreasing, and grouping half-periods of length $\pi/b$ in pairs
shows $\operatorname{Im}F(T)>0$. The lower half-plane follows by conjugation.

For \eqref{eq:zeros-F-asym}, rotate the contour to $x=e^{\ii\gamma}v$ with
$|\gamma|<\pi/8$ (the arcs at infinity contribute nothing since $\cos4\gamma>0$). If
$|\arg T|<\pi/4$, take $\gamma=\frac12\arg T$ and $v=\sqrt{|T|}y$: the exponent becomes
$T^2(\frac14-(y^2-\frac12)^2)$, with two non-degenerate maxima $y=\pm1/\sqrt2$, giving the
first formula by Laplace's method. If $|\arg T|>\pi/4$, choose $\gamma$ with
$\operatorname{Re}(Te^{2\ii\gamma})<-c|T|$; only $x=0$ contributes and the second formula
follows. The potential $U$ is continuous and harmonic off the two rays; the jump of
its normal derivative across the ray $\arg T=\pi/4$ at radius $\varrho$ is $\varrho/2$,
so $\frac1{2\pi}\Delta U$ has density $\varrho/(4\pi)$ on each ray, and the zero count
follows from the convergence of $|T|^{-2}\log|F|$ (as in Lemma~\ref{lem:zeros-logconv}
below, applied to $F(\varrho T)$, $\varrho\to\infty$).
\end{proof}

The large zeros of $F$ thus lie asymptotically on $\arg T=\pm\pi/4$. In the variable
$z=-T$ these are the directions $\pm3\pi/4$ of the mean-field
complex-temperature zeros in \cite[(28)]{krasnytska2015zeros}.
See Section~\ref{sec:zeros-compare} for the attribution and normalization.

\subsection{Two tools}

\begin{lemma}[Even quartic normal form]\label{lem:zeros-normal}
Let $f(s,z)$ be holomorphic near $(0,0)$, even in $s$, and put $f_0(z)=f(0,z)$.
Assume $f(s,0)=f_0(0)+cs^4+O(s^6)$ with $c>0$. Then there are a holomorphic odd local coordinate $x=x(s,z)$ with
$\partial_s x(0,0)=c^{1/4}$ and a holomorphic $\tau(z)$ with $\tau(0)=0$ such that
$f=f_0(z)+x^4-\tau(z)x^2$. The leading term of $\tau$ is the leading term of
$-[s^2]f$ divided by $\sqrt c$.
\end{lemma}

\begin{proof}
Write $f=\psi(t,z)$, $t=s^2$; then $\psi_{tt}(0,0)=2c>0$. Let $t_*(z)$ be the
stationary point of $\psi(\cdot,z)$ and
$\eta(t,z)=(t-t_*)\big[(\psi(t,z)-\psi(t_*,z))/(t-t_*)^2\big]^{1/2}$, so that
$\psi=\psi(t_*,z)+\eta^2$. Put $x=s\,[(\eta(t,z)-\eta(0,z))/t]^{1/2}$ and
$\tau=-2\eta(0,z)$; both quotients have removable singularities and the square roots
are positive at the real base point. Then $\eta=x^2-\tau/2$ and
$f-f_0=\eta(t,z)^2-\eta(0,z)^2=x^4-\tau x^2$, with $f_0(z)=f(0,z)$.
\end{proof}

We use the sub-mean inequality for subharmonic functions
(see e.g.\ \cite[Ch.~3]{hormander1994convexity}) to pass from pointwise
lower bounds to convergence of zero measures.

\begin{lemma}[Convergence of logarithms]\label{lem:zeros-logconv}
Let $\Omega\subset\C$ be a domain, $g_M$ random holomorphic functions on $\Omega$
almost surely not identically zero, $K_M\to\infty$, and $u$ continuous on $\Omega$.
Put $v_M=K_M^{-1}\log|g_M|$. Suppose that (i) $(v_M-u)_+\to0$ locally uniformly
in probability, and (ii) $v_M(z)\to u(z)$ in probability for each $z$ in a
dense subset of $\Omega$. Then $v_M\to u$ in $L^1_{\rm loc}(\Omega)$ in probability,
and the zero counting measures of $g_M$, divided by $K_M$, converge vaguely in
probability to $\frac1{2\pi}\Delta u$.
\end{lemma}

\begin{proof}
Fix a compact set $Q\subset\Omega$ and $\epsilon>0$. Cover $Q$ by finitely
many discs $D_j$ centred at points $z_j$ of the dense set, with closures in
$\Omega$, oscillation of $u$ at most $\epsilon$ on each disc and total area
bounded independently of $\epsilon$. To do so use a sufficiently fine square
grid of mesh $a$, taking a centre within $a/4$ of the centre of every square
meeting $Q$, and radius $2a$. With probability tending to one,
$v_M\le u+\epsilon$ on the union and $v_M(z_j)\ge u(z_j)-\epsilon$
at every centre. The sub-mean inequality gives
\[
 \frac1{|D_j|}\int_{D_j}|u-v_M|
 =\frac1{|D_j|}\int_{D_j}\big(u-v_M+2(v_M-u)_+\big)
 \le u(z_j)+3\epsilon-v_M(z_j)\le4\epsilon .
\]
Summing and then letting $\epsilon\downarrow0$ proves the first assertion.
Taking distributional Laplacians gives convergence against smooth compactly
supported functions. Positivity and a smooth cutoff equal to one on each
compact set give local tightness of the masses, hence vague convergence.
\end{proof}

\subsection{Zero measures at an even quartic degeneracy}

Return to the framework of Section~\ref{sec:critical-framework} with $\mathsf D=4$ and
$f$ even in $s$; Lemma~\ref{lem:zeros-normal} gives $f=f_0+x^4-\tau(z)x^2$, and we
assume $\tau(z)=bz^k+O(z^{k+1})$ with $k\ge1$, $b\ne0$. Let $n_M$ be the zero counting
measure of $P_M=Z_M$ or $P_M=\EE Z_M$ in $z$.

\begin{theorem}[Even quartic degeneracy]\label{thm:zeros-even}
Assume (H1)--(H3).
\begin{enumerate}[label=(\alph*)]
 \item \emph{Fixed disc.} On some fixed disc around $0$, in probability,
 \[
 \frac1M\log|P_M(z)|\to-\operatorname{Re}f_0(z)+U(\tau(z))\ \text{in }L^1_{\rm loc},\qquad
 \frac{n_M}M\to\frac1{2\pi}\Delta_zU(\tau(z))\ \text{vaguely}.
 \]
 The limit measure is supported on the curves $\arg\tau(z)=\pm\pi/4$ (it has no atom at
 $0$), with density $|(\tau^2)'(z)|/(8\pi)$ with respect to arc length.
 \item \emph{Shrinking discs.} For every $R_M\to0$ with $K_M=MR_M^{2k}\to\infty$,
 \[
 \frac1{K_M}\sum_{P_M(z)=0}\delta_{z/R_M}\to\frac1{2\pi}\Delta_wU(bw^k),\qquad
 \frac{n_M(\{|z|<R_M\})}{K_M}\to\frac{k|b|^2}{4\pi},
 \]
 and the limit is equidistributed on the $2k$ rays $\arg(bw^k)=\pm\pi/4$.
 \item \emph{Exclusion.} In every closed sector (in the variable $\tau$) at positive
 angular distance from $\arg\tau=\pm\pi/4$, for $L$ large and every $R_M\to0$, with
 high probability there is no zero with $|z|\le R_M$ and $\sqrt M|\tau(z)|\ge L$. In the
 remaining region $\sqrt M|\tau|<L$ the limit is $F(bw^k)/F(0)$, $w=M^{1/(2k)}z$, by
 Theorem~\ref{thm:degenerate}.
\end{enumerate}
\end{theorem}

\begin{proof}
Change variables in \eqref{eq:two-replica} by Lemma~\ref{lem:zeros-normal},
absorbing $\prod_i(\partial s_i/\partial x_i)$ into the amplitude.
Use a smaller fixed segment $[-a,a]$ in each $x_i$. At $z_i=0$ the discarded
ends have strictly negative exponent per sheet. For small complex parameters
the connecting segments at the ends still have this property for the full
real exponent by continuity, so the error is exponentially small by
contour deformation. The constants at the origin acquire the common
factor $c^{-l/4}$, which cancels in the second-moment ratio.

\emph{Upper bound.} Put $u=M^{1/4}x$ and $T=\sqrt M\tau$. On a
rotated contour $u=e^{\ii\gamma}v$, the maximal real part of the exponent is
$H_\gamma(T)=(\operatorname{Re}(Te^{2\ii\gamma}))_+^2/(4\cos4\gamma)$. The two choices in the
proof of Lemma~\ref{lem:F-zeros} give $H_\gamma=U$; near the boundary directions
$|\arg T|\ge\pi/4-\eta$ we take $\gamma=\operatorname{sgn}(\arg T)(\pi/8-\eta)$, for which
$H_\gamma(T)=O(\eta|T|^2)$, and the arcs joining the rotated contour to the original
endpoints have exponent at most $-Ma^4\cos(4\gamma')/2$ because
$(\cos(\phi+2\gamma'))_+\le C\cos4\gamma'$ for the intermediate angles $\gamma'$; this
keeps the disc independent of $\eta$. Thus the absolute integral is at most
$C_\eps(1+|T|)^Ce^{U(T)+\eps|T|^2}$, and the two-replica case of
\eqref{eq:two-replica} with $(z,\bar z)$ bounds $\EE|Y_M(z)|^2$ by the square of this.
The sub-mean-value inequality on small discs and Markov's inequality give hypothesis
(i) of Lemma~\ref{lem:zeros-logconv} with $u=U(\tau)$ for $\log|Y_M|/M$; in the shrinking
case, $z=R_Mw$, $T/\sqrt{K_M}\to bw^k$ and $\log(1+|T|)/K_M\to0$.

\emph{Lower bound.} Away from the boundary rays and for $T=0$ or $|T|\ge L$, let
$V_M(z)=Y_M(z)/F(T)$ and $e_M(z)=|z|+|\tau(z)|^{1/2}+M^{-1/4}$. Replacing the amplitude by
its value at the base point in \eqref{eq:two-replica} costs a factor
$1+O(\sum_i(|z_i|+M^{-1/4}|u_i|)+M^{-1/2})$, and by \eqref{eq:zeros-F-asym} the integrals
divided by $F(T_i)$ are bounded; hence
\begin{equation}\label{eq:zeros-V}
 \EE|V_M(z)|^2\le C,\qquad \EE|V_M(z)-V_M(0)|^2\le Ce_M(z),
\end{equation}
the second by combining the conjugate pair with the origin. In the shrinking case
$V_M(R_Mw)-V_M(0)\to0$ in probability at every $w$ off the limit rays, and
$V_M(0)=Y_M(0)/F(0)$ converges to a positive limit (Lemma~\ref{lem:amplitude}); with
\eqref{eq:zeros-F-asym} this gives (ii) of Lemma~\ref{lem:zeros-logconv}. For a fixed
disc, use the coordinate $\zeta=z(\tau/(bz^k))^{1/k}$, in which $\tau=b\zeta^k$ and every
component of the complement of the boundary curves is a sector. On compacts of each
component the $V_M$ are tight (by \eqref{eq:zeros-V} and the sub-mean-value inequality);
take a joint subsequential limit $(V,V_0)$ with $V_0>0$. Each component contains points
$z_j\to0$ at a fixed angular distance from the boundary, and
$\EE|V(z_j)-V_0|^2\le C(|z_j|+|\tau(z_j)|^{1/2})\to0$, so $V\not\equiv0$ on each component
almost surely; by Fubini $V(z)\neq0$ almost surely for almost every $z$, which gives
(ii) along the subsequence. Lemma~\ref{lem:zeros-logconv} yields (a) and (b) (the
exponential prefactor $e^{-Mf_0}$ is non-vanishing and contributes the harmonic term).
The density on the arcs is the jump of the normal derivative of $U(\tau)$, namely
$|(\tau^2)'|/(8\pi)$; on each ray of (b) the measure is $k|b|^2r^{2k-1}\dd r/(4\pi)$.
Each ray contributes $|b|^2/(8\pi)$ in the unit disc, giving $k|b|^2/(4\pi)$ in total.

(c) On dyadic annuli $r\le|z|\le2r$ use \eqref{eq:zeros-V} on slightly larger sectors;
after enlarging $L$ by a constant factor, \eqref{eq:zeros-F-asym} gives a lower bound
for $|F(T)|$ on neighbourhoods proportional to the radius, and the sub-mean-value
inequality gives $\EE\sup|V_M-V_M(0)|^2\le C(r+r^{k/2}+M^{-1/4})$. Summing over dyadic
annuli from $r\asymp M^{-1/(2k)}$ to $R_M$ gives $o(1)$; since $V_M(0)^{-1}$ is tight,
$V_M\neq0$ on the whole region with high probability. For the mean, the one-replica
estimates suffice throughout.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:C}}\label{sec:zeros-proofC}

We work under law~$\widetilde{\mathrm B}$ and transfer to law~B at the end by
Proposition~\ref{prop:conditioning}(c). By Corollary~\ref{cor:critical-normal},
Theorem~\ref{thm:zeros-even} applies to $\Gamma=\Gh$ with $z=h$, $k=2$, $b=-\Dc_{\Gh}$,
$\Dc_{\Gh}^2=2n\Dc^2$, $M$ sheets.

(a) By Theorem~\ref{thm:B} and Lemma~\ref{lem:F-zeros}, the zeros of $F(-\Dc w^2)$ are
the simple points $\pm(-T_j/\Dc)^{1/2}$; they are not on the axes, since $-\Dc w^2$ is
real for $w\in\R\cup\ii\R$ and $F$ has no real zeros. Rouch\'e's theorem on small circles
around them, together with the non-vanishing of the limit on the rest of $\{|w|\le R\}$,
gives the convergence of the zeros in $|w|<R$; in particular the smallest modulus
converges to $\rho_*$.

(b) Theorem~\ref{thm:zeros-even}(b) with $K_M=MR^4$ gives the count
$\frac{2|b|^2}{4\pi}MR^4=\frac{\Dc_{\Gh}^2}{2\pi}MR^4=\frac{\Dc^2}{2\pi}NR^4$. The rays are
$\arg(-w^2)=\pm\pi/4$, i.e.\ $\arg w\in\{3\pi/8,5\pi/8,11\pi/8,13\pi/8\}$, with equal
masses. Since the limit measure gives no mass to the unit circle in $w$, the count in
the closed or open disc and the empirical distribution of arguments converge. On the
imaginary axis $h=\ii y$ the quantity $\tau(\ii y)$ is real and positive for small
$y\ne0$ (it is even with real Taylor coefficients and $\tau(\ii y)=\Dc_{\Gh}y^2+O(y^4)$),
so $\arg\tau=0$ lies at angular distance $\pi/4$ from the boundary; by
Theorem~\ref{thm:zeros-even}(c) there is no zero with $\sqrt M\tau\ge L$, and for
$\sqrt M\tau<L$ the limit $F(T)/F(0)$ is positive for real $T$, so by
Theorem~\ref{thm:degenerate} there is no zero there either, with high probability.

(c) By Theorem~\ref{thm:zeros-even}(a), on a fixed small disc in $h$ the measure
$\frac1M\sum\delta_{h_j}$ converges to the measure with density
$|(\tau^2)'|/(8\pi)$ on the four arcs $\arg\tau(h)=\pm\pi/4$. Dividing by $2n$ (to
normalize by $N$) and using $\tau=-\Dc_{\Gh}h^2+O(h^4)$, the density on each arc is
$|(\tau^2)'|/(16\pi n)=\Dc^2|h|^3/(2\pi)\,(1+O(|h|))$. The function $\tau/\sqrt{2n}$ is the
same for all bases with the given $d$ (the restricted functional of
Proposition~\ref{prop:quartic-coeffs} is per vertex), so the limit measure in $h$ depends
only on $d$. Near $h=0$ the map $h\mapsto\zeta=e^{2h}$ is biholomorphic and maps
$\{|h|<\delta\}$ into a neighbourhood of $1$; the zeros of $P_H$ near $1$ correspond to the
zeros of $Z_H$ near $0$. Let $H_d(s)$ be the mass of the image measure on $B_s$. The
limit has no atom at $0$, and each arc moves away from $0$ monotonically near its
endpoint, so circles $\partial B_s$ carry no mass for small $s$; hence
$\nu_H(B_s)\to H_d(s)$ in probability, and $H_d$ is continuous and non-decreasing. Since
$|e^{2h}-1|=2|h|(1+O(|h|))$, integrating the density gives
$H_d(s)=\frac{\Dc^2}{2\pi}(s/2)^4(1+O(s))=C_ds^4(1+O(s))$. For $s_N\to0$ with
$Ns_N^4\to\infty$, the preimage of $B_{s_N}$ is sandwiched between the discs
$|h|<\frac{s_N}2(1\pm Cs_N)$, and (b) applies to both.

Under law~A, Theorem~\ref{thm:B} gives a fixed zero-free disc in $h$, hence some
$\delta>0$ with $\nu_H(B_\delta)=0$ with high probability. \qed

\begin{remark}
By the symmetry $h\mapsto-\bar h$ (which maps the zero set of the real, even function
$Z_H$ to itself), the zeros in the disc of (b) are split evenly between
$\operatorname{Re}h>0$ and $\operatorname{Re}h<0$, i.e.\ between the outside and the
inside of the unit circle in the activity.
\end{remark}

\subsection{Mixed moments}\label{sec:zeros-mixed}

All power sums $\int\zeta^j\dd\nu_H$ have the same limits under the three laws
(Theorem~\ref{thm:A}). The difference is visible in a finite linear combination of
mixed moments $\int\zeta^i\bar\zeta^j\dd\nu_H$. Fix $L>1+r_d^{-1}$ and put
\[
 T_k(\nu)=\int\Big(1-\frac{|\zeta-1|^2}{L^2}\Big)^k\dd\nu(\zeta),\qquad k\ge1 .
\]
Each $T_k$ is a finite linear combination of $\int\zeta^i\bar\zeta^j\dd\nu$,
$0\le i,j\le k$, and its integrand lies in $[0,1]$ on the annulus of
Theorem~\ref{thm:A}(c).

\begin{corollary}[Separation by mixed moments]\label{cor:mixed}
\begin{enumerate}[label=(\alph*)]
 \item Under law~A there is $\delta>0$ such that with high probability
 $T_k(\nu_H)\le(1-\delta^2/L^2)^k$ for all $k$ simultaneously.
 \item Under laws~$\widetilde{\mathrm B}$ and~B, for every $\eps>0$,
 \[
 \lim_{k\to\infty}\limsup_{M\to\infty}\PP\big(|k^2T_k(\nu_H)-2C_dL^4|>\eps\big)=0 .
 \]
 \item Consequently there is a fixed $k$ and two disjoint closed intervals containing
 $T_k(\nu_H)$ with high probability under law~A and under law~B respectively. There
 exist two sequences of connected lifts of $G$ with the same number of sheets whose
 zero measures converge weakly, with the same limits of all pure power sums and the
 same real pressure, but with different limits of some mixed moment
 $\int\zeta^i\bar\zeta^j$ with $i,j\ge1$.
 \item If $k=k_M\to\infty$ under law~$\widetilde{\mathrm B}$ or~B, then in probability
 \[
 k^2T_k\to2C_dL^4\ \ (k=o(\sqrt N)),\qquad
 NT_k\to\sum_{w:F(-\Dc w^2)=0}e^{-4a|w|^2/L^2}\ \ (k/\sqrt N\to a\in(0,\infty)),
 \]
 where the series over all zeros, with multiplicity, converges. Under law~A both left-hand
 sides tend to $0$ in the respective ranges.
\end{enumerate}
\end{corollary}

We do not determine which monomial $\int\zeta^i\bar\zeta^j$ separates the limits in (c);
in particular we do not claim that $i=j=1$ works.

\begin{proof}
(a) follows from Theorem~\ref{thm:C} (law~A): the integrand is at most
$(1-\delta^2/L^2)^k$ outside $B_\delta$.

(b) Fix $s_0$ small. Outside $B_{s_0}$ the integrand is at most $(1-s_0^2/L^2)^k$,
exponentially small in $k$. Inside, by Theorem~\ref{thm:C}(c), $\nu_H$ restricted to
$B_{s_0}$ and pushed forward by $\zeta\mapsto|\zeta-1|$ converges in
probability to the measure with distribution function $H_d$. With
$u=|\zeta-1|^2/L^2$ and integration by parts,
$k^2\int_0^{s_0^2/L^2}(1-u)^k\dd H_d(L\sqrt u)$ is, up to a boundary term exponentially
small in $k$, $k^3\int(1-u)^{k-1}H_d(L\sqrt u)\dd u$, and $H_d(L\sqrt u)\sim C_dL^4u^2$ with
$k\int_0^1(1-u)^{k-1}u^2\dd u=2/((k+1)(k+2))$. The relative error of the asymptotics can
be made small by choosing $s_0$ small, which gives (b).

(c) For a large fixed $k$, the integral over $B_{s_0}$ alone converges in probability to
a number larger than $C_dL^4/k^2$, and the rest is non-negative, while the bound in (a)
is less than half of it. To obtain the sequences, choose recursively samples from
laws~A and~B (both with $2M$ sheets of $G$) that are connected, have $j$-neighbourhoods
that are trees except for a fraction $1/j$ of vertices, have power sums of degrees
$|i|\le j$ and real pressures on $[-j,j]$ within $1/j$ of their limits, and satisfy the
separation; by compactness of the annulus pass to a common subsequence along which both
zero measures converge weakly. All pure moments (and their conjugates) agree in the
limit. Expanding the polynomial in $T_k$ therefore gives a mixed moment
with $i,j\ge1$ on which they differ. The second sequence belongs to an
exponentially rare event under law~A.

(d) Work under $\widetilde{\mathrm B}$. Let $Y(h)=M^{-1/4}e^{-Np(h)}Z_H(h)$ and
$E_\eta=\{Y(0)\ge\eta\}$, whose complement has small probability for small $\eta$ by
Lemma~\ref{lem:amplitude}. On a fixed small disc, Lemma~\ref{lem:two-replica} with the
conjugate pair and $-x^4+\operatorname{Re}\tau\,x^2\le-x^4/2+C|h|^4$ give
$\EE|Y(h)|^2\le Ce^{CN|h|^4}$. For small $s$, the local inverse of the activity
map sends $B_s$ into $|h|<s$. On $E_\eta$, Jensen's formula thus bounds
$N\nu_H(B_s)\log2$ by the circle average of $\log^+|Y|$ at radius $2s$
plus $|\log\eta|$. Taking expectations and using
$\EE\log^+|Y|\le\tfrac12\log(1+\EE|Y|^2)$ gives
\begin{equation}\label{eq:zeros-jensen}
 \EE\big[\mathbf 1_{E_\eta}\nu_H(B_s)\big]\le C_\eta(s^4+N^{-1}),\qquad0<s\le s_0 .
\end{equation}
Substitute $x=\sqrt k|\zeta-1|$. In the first range multiply the measure by $k^2$: the
mass below a fixed $x$ converges to $C_dx^4$ by Theorem~\ref{thm:C}(c) (the shrinking
version), the integrand converges to $e^{-x^2/L^2}$ uniformly on bounded sets, and
$\int e^{-x^2/L^2}\dd(C_dx^4)=2C_dL^4$. In the second range multiply by $N$; by
Theorem~\ref{thm:C}(a) the point configuration in bounded ranges converges to the image
of the zeros $w$ under $x=2\sqrt a|w|$ (truncation radii avoid limit points). In both
cases the tails are uniformly small: by \eqref{eq:zeros-jensen} the expected normalized
mass in $j\le x<j+1$ on $E_\eta$ is at most $C'_\eta(1+(j+1)^4)$ while the integrand is at
most $e^{-j^2/L^2}$, and outside $B_{s_0}$ the contribution is $O(k^2)e^{-ks_0^2/L^2}$.
This also shows that the limiting series is Cauchy. Transfer to law~B by
Proposition~\ref{prop:conditioning}(c).
\end{proof}

\subsection{Comparison with mean-field critical zeros}\label{sec:zeros-compare}

\paragraph{Complex temperature in the Curie--Weiss model.}
Krasnytska, Berche, Holovatch and Kenna \cite[(24)--(25)]{krasnytska2015zeros} write the
finite-size scaling function of the Curie--Weiss partition function in the temperature
as $\int_\R\exp(-zx^2-x^4)\dd x$ with $z=\sqrt{3N}(T-1)$, and their formula (28) gives the
large-index zeros $z_j\simeq2(2\pi j)^{1/2}e^{3\pi\ii/4}$; they attribute this formula to
Glasser, Privman and Schulman \cite{glasserPrivmanSchulman1986zeros}. In our variable
$T=-z$ this is Lemma~\ref{lem:F-zeros}: zeros near $\arg T=\pm\pi/4$ with
$|T_j|^2\approx8\pi j$, consistent with the count $\varrho^2/(4\pi)$. Shamis and Zeitouni
\cite[Claim~1.4, Corollaries~1.5--1.6]{shamisZeitouni2019temperature} describe the
complex-temperature zeros of the Curie--Weiss model on fixed annuli and in fixed small
discs around the critical point. In those works the variable of the quartic integral is
the temperature, the sum is over the magnetization of the complete graph, and the
field is zero. Here the variable is $T=-\Dc w^2$, the temperature is fixed at its
critical value, the field is the complex variable, and the graph is a sparse random
lift; the four directions of Theorem~\ref{thm:C}(b) arise as the preimages of the two
directions $\arg T=\pm\pi/4$ under $w\mapsto-\Dc w^2$.

\paragraph{Lee--Yang zeros of the critical Curie--Weiss model.}
Li, Hu and Wang \cite[Theorem~3, (23)--(25)]{liHuWang2026plancherel} (arXiv v1, December
2026) obtain, at the critical temperature of the Curie--Weiss model, an asymptotic
formula for the partition function with complex field in terms of
\[
 P(\alpha,\beta)=\int_{-\ii\infty}^{\ii\infty}\exp\big[-(s^4/4+\beta s^2/2+\alpha s)\big]\dd s,
\]
a Pearcey-type integral in which $\beta$ is the rescaled deviation of the temperature and
$\alpha$ the rescaled field. Substituting $s=\ii\sqrt2x$ gives
$P(\alpha,\beta)=\ii\sqrt2\int_\R\exp(-x^4+\beta x^2-\ii\sqrt2\alpha x)\dd x$, so that
$P(0,\beta)=\ii\sqrt2F(\beta)$: our critical function is the section $\alpha=0$ of their
integral, with $\beta=T=-\Dc w^2$. The two settings differ in how the field enters. In
the Curie--Weiss model the field is parallel to the critical mode and appears in the
linear term $\alpha$; the zeros in the field variable lie on the unit circle of the
activity (Lee--Yang). In our setting the uniform field is orthogonal to the critical
(staggered) mode; its linear coupling vanishes and it enters only through the quadratic
term, which is why the critical zeros leave the unit circle, approaching $h=0$ along
four directions off both axes. Matching the two requires the change of variables above
and the identification of the quadratic coefficient; the coefficient $\Dc$, i.e.\ the
fact that the square of the field enters with a definite sign and size, is proved here
(Proposition~\ref{prop:quartic-coeffs}) and is not part of the Curie--Weiss computation.

\section{What the real axis detects}\label{sec:response}

Let $p_N(h)=N^{-1}\log Z_H(h)$ for a fixed graph $H$. Then $Np_N^{(j)}(0)$ is the $j$-th
cumulant of the total magnetization $A=\sum_i\sigma_i$ under the Gibbs measure of $H$ at
zero field, so $p_N^{(2r)}(0)$ is a \emph{per-vertex} normalization of the cumulant of the
\emph{total} magnetization. All quantities below are for one fixed sample; variances over
the Gibbs measure of one sample and fluctuations between samples are kept apart.

\subsection{Proof of Theorem~\ref{thm:D}}

By spin-flip symmetry $Z_H(-h)=Z_H(h)$, so odd derivatives vanish. Let
\[
 Q_H(w)=e^{-N(p(h)-p(0))}Z_H(h)/Z_H(0),\qquad h=N^{-1/4}w,
\]
as in Theorem~\ref{thm:B}. Its
limit is $1$ (law~A) or $F(-\Dc w^2)/F(0)=\EE e^{-\Dc w^2Y}$ (laws~$\widetilde{\mathrm B}$
and~B). Both limits equal $1$ at $w=0$, so on a small fixed closed disc $|Q_H-1|<\frac12$
with high probability, and $\log Q_H$ (principal branch) converges uniformly there. By
Cauchy's formula $\partial_w^{2r}\log Q_H(0)$ converges in probability to the
corresponding derivative of the limit, namely $0$ or
\[
 \partial_w^{2r}\sum_{q\ge1}\kappa_q(Y)(-\Dc w^2)^q/q!\,|_{w=0}=(2r)!(-\Dc)^r\kappa_r(Y)/r!.
\]
On the other hand, by the chain rule,
\[
 \partial_w^{2r}\log Q_H(0)=N^{-r/2}\partial_h^{2r}\big(\log Z_H-Np\big)(0)
 =N^{1-r/2}\big(p_N^{(2r)}(0)-p^{(2r)}(0)\big).
\]
Under law~A the stronger statement $O_\PP(N^{-1})$ follows from
Proposition~\ref{prop:critical-nondeg}: $\log R_M$ is tight as a holomorphic function on
a fixed disc, so each fixed derivative of $\log Z_H-Np$ at $0$ is $O_\PP(1)$.

For the explicit values, substituting $u=x^4$ gives
$\EE Y^j=\Gamma(\frac{2j+1}4)/\Gamma(\frac14)$, i.e.\ $\EE Y=\mu$, $\EE Y^2=\frac14$,
$\EE Y^3=\frac34\mu$; hence $\kappa_1=\mu$, $\kappa_2=\frac14-\mu^2$ and
$\kappa_3=\frac34\mu-3\cdot\frac14\mu+2\mu^3=2\mu^3$. With $r=1,2,3$ this gives the three
displayed limits. Finally $\Var(Y)=\frac14-\mu^2>0$ (numerically $\mu=0.33799\ldots$), so
the limit of $p_N^{(4)}(0)$ under laws~$\widetilde{\mathrm B}$ and~B differs from
$p^{(4)}(0)$, although $p_N\to p$ uniformly on compacts of $\R$
(Theorem~\ref{thm:A}). For $d=3$, $12\Dc^2=81/32$. \qed

The second derivative converges to the same limit $p''(0)=(1-\tst)/2$ under all three
laws (\eqref{eq:laws-chi}); the bipartite correction is visible at order $N^{-1/2}$. The
total magnetization has variance of order $N$ in both cases, but its sixth cumulant is
of order $N^{3/2}$ under law~B.

\subsection{Inverse power sums of the critical zeros}

Under law~$\widetilde{\mathrm B}$ or~B choose representatives $h_j$ of the zeros of $Z_H$
with $-\pi/2<\operatorname{Im}h_j\le\pi/2$, and put $w_j=N^{1/4}h_j$. Let
$\mathcal W=\{w:F(-\Dc w^2)=0\}$, with multiplicity.

\begin{theorem}[Sixth order from the zeros]\label{thm:response-sums}
For every fixed integer $r\ge3$, in probability,
\[
 \sum_{j=1}^Nw_j^{-2r}\longrightarrow\sum_{w\in\mathcal W}w^{-2r}
 =-\frac{2r}{r!}(-\Dc)^r\kappa_r(Y),
\]
the limit series converging absolutely; for $r=3$ it equals $2\Dc^3\mu^3$. On the other
hand $\sum_{w\in\mathcal W}|w|^{-4}=\infty$, and
$\#\{w\in\mathcal W:|w|<R\}\sim\Dc^2R^4/(2\pi)$ as $R\to\infty$.
\end{theorem}

\begin{proof}
\emph{Finite identity.} From $Z_H(h)=e^{JdN/2-Nh}P_H(e^{2h})$ and
$P_H(\zeta)=\prod_j(\zeta-e^{2h_j})$ we get $Z_H(h)=c_H\prod_j\sinh(h-h_j)$ with $c_H\ne0$.
Near $0$, $\log(\sinh u/u)$ has bounded derivatives of each fixed order; for the other
roots, the annulus bound of Theorem~\ref{thm:A}(c) and the choice of imaginary parts keep
$h_j$ in a compact set at distance at least $\pi/2$ from $\ii\pi\Z\setminus\{0\}$, so the
fixed derivatives of $\log\sinh(h-h_j)$ at $h=0$ are bounded when $|h_j|$ is bounded
below. Hence
\[
 N^{1-r/2}p_N^{(2r)}(0)=-(2r-1)!\sum_{j=1}^Nw_j^{-2r}+O(N^{1-r/2}),
\]
and for $r\ge3$ the error and $N^{1-r/2}p^{(2r)}(0)$ vanish in the limit; Theorem~\ref{thm:D}
gives the convergence of the left side, hence of the sum, to
$-\frac{(2r)!}{(2r-1)!\,r!}(-\Dc)^r\kappa_r(Y)$.

\emph{Identification with the limit zeros.} The count of $\mathcal W$ follows from
Lemma~\ref{lem:F-zeros}: $|T|=\Dc|w|^2$ and each $T_j$ gives two points $w$, so
$\#\{|w|<R\}\sim2(\Dc R^2)^2/(4\pi)$. Summing over dyadic shells shows that
$\sum|w|^{-2r}$ converges absolutely for $r\ge3$ and that $\sum|w|^{-4}$ diverges. For
any fixed $R$ with no point of $\mathcal W$ on $|w|=R$, Theorem~\ref{thm:C}(a) gives
convergence of the finite sums over $|w_j|<R$. For the tail work first under $\widetilde{\mathrm B}$. We use, on the event
$E_\eta$ of the proof of Corollary~\ref{cor:mixed}(d), the bound
$\EE[\mathbf 1_{E_\eta}\#\{j:|w_j|<u\}]\le C_\eta(1+u^4)$ for $1\le u\le cN^{1/4}$, which follows
from \eqref{eq:zeros-jensen} and $|e^{2h}-1|\le C|h|$. Summing $|w_j|^{-2r}$ over dyadic
shells from $R$ to $cN^{1/4}$ gives an expected contribution $C'_\eta R^{4-2r}$, and the
roots with $|h_j|\ge c$ contribute $O(N^{1-r/2})$ deterministically. Choosing $\eta$, then
$R$, and applying Markov's inequality proves convergence. Transfer this
convergence in probability to law~B by Proposition~\ref{prop:conditioning}(c).
\end{proof}

At fourth order the sum over zeros does not converge absolutely, and the finite-size
correction of Theorem~\ref{thm:D} with $r=2$ is obtained from the logarithm of the critical
function, not from a sum over zeros.

\subsection{Two exact identities for numerical observation}

The following identities are exact for every fixed bipartite graph and are meant as
checks; we make no claim about the mixing time of any sampler.

\begin{proposition}[Random-cluster form]\label{prop:response-fk}
Let $H$ be bipartite with colouring $\epsilon$, at zero field and coupling $J<0$. Open each
edge whose endpoints have equal $\tau=\epsilon\sigma$ independently with probability
$q=1-e^{-2|J|}$ (at $t=\tst$, $q=2/d$). For the open clusters $C$ (including isolated
vertices) put $S_j=\sum_C(\sum_{i\in C}\epsilon_i)^j$. Then, with expectation and variance
under the joint law of spins and open edges on the fixed graph $H$,
\[
 Np_N''(0)=\EE S_2,\qquad Np_N^{(4)}(0)=3\Var(S_2)-2\EE S_4 .
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:gauge} the model is a ferromagnet in $\tau$ with coupling $|J|$, and
$e^{|J|\tau_i\tau_j}=e^{|J|}(1-q+q\mathbf 1_{\tau_i=\tau_j})$. Given the open edges, the
clusters carry independent uniform signs, and the original magnetization
$A=\sum_i\epsilon_i\tau_i$ is the sum over clusters of the colour difference times the
sign. Its conditional second and fourth moments are $S_2$ and $3S_2^2-2S_4$; averaging and
subtracting three times the square of the second moment gives the fourth cumulant.
\end{proof}

\begin{proposition}[Direct estimators]\label{prop:response-estimators}
Fix a sample $H$ of any of the three laws, and suppose $m\ge2$ independent exact samples
of the zero-field Gibbs measure are available. Let $U_i=A_i^2/N$, $\chi_N=p_N''(0)$,
$\chi=p''(0)=(1-\tst)/2$, and
\[
 L_2=\sqrt N(\overline U-\chi),\qquad
 L_4=N\Big(\overline{U^2}-\frac3{m(m-1)}\sum_{i\ne j}U_iU_j\Big).
\]
Conditionally on $H$, $L_2$ and $L_4$ are unbiased for $\sqrt N(\chi_N-\chi)$ and
$p_N^{(4)}(0)$, respectively, and
\[
 \Var(L_2)=\frac{NV}m,\qquad
 \Var(L_4)=N^2\Big(\frac Wm+\frac{18V^2}{m(m-1)}\Big),
\]
with $V=\Var(U)\to2\chi^2$ and $W=\Var(U^2-6\chi_NU)\to24\chi^4$ in probability. Hence the
conditional mean square errors tend to $0$ in probability if and only if $m/N\to\infty$
for $L_2$, and $m/N^2\to\infty$ for $L_4$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:D}, the $2r$-th cumulant of $A/\sqrt N$, namely $N^{1-r}p_N^{(2r)}(0)$,
tends to $\chi$ for $r=1$ and to $0$ for $2\le r\le4$, and odd cumulants vanish; so the
moments of $U$ up to order four converge to $(\chi,3\chi^2,15\chi^3,105\chi^4)$. Writing
$U_i=\chi_N+v_i$, the centred $L_4/N$ is the centred sample mean of $U_i^2-6\chi_NU_i$
plus $-3$ times the average of $v_iv_j$ over unordered pairs; these terms are
uncorrelated, and the second has variance $9V^2/\binom m2$. Substituting the limiting
moments gives the limits of $V$ and $W$.
\end{proof}

\providecommand{\Psw}{{\mathbb P}^{\mathrm{sw}}_{M,r}}
\providecommand{\Pcut}{{\mathbb P}^{\mathrm{cut}}_{M,k}}
\providecommand{\Bnb}{{\mathcal B}}
\providecommand{\Ucal}{{\mathcal U}}
\section{Breaking bipartiteness by switching or conditioning}
\label{sec:switch}

A uniform lift under law~A is typically far from bipartite
(Proposition~\ref{prop:switch-combinatorics}(c)). Yet just one switch
can destroy bipartiteness while preserving the critical limit of
Theorem~\ref{thm:B}. To see when the zeros start to move, we compare
two experiments.
\begin{enumerate}[label=(\alph*)]
\item \emph{Switching.} Start from a lift of $\Gh$. Exchange endpoints
of $r$ pairs of edges over a prescribed base edge, or distribute the
switches according to a prescribed allocation. The original colouring
now has $2r$ monochromatic edges (Figure~\ref{fig:switch}).
\item \emph{Conditioning.} Start from law~A and prescribe only the minimum
number $k=b(H)$ of edges to delete to make the lift bipartite. The
locations of the defects and the sizes of the two colour classes remain
random.
\end{enumerate}

The common scale is the square root of the number of vertices.
Write $\rho=r/N$ for switches and $\rho=k/(2N)$ for conditioning.
Throughout Sections~\ref{sec:switch} and~\ref{sec:cuts} we use
$\ell_N=\sqrt N\rho$ and denote its limit, when finite, by $\ell_\infty$.
Table~\ref{tab:switch-regimes} compares the two experiments at this scale.
For prescribed switches we also determine the window when $\ell_N\to\infty$
and $\rho\to0$.

Two estimates explain the common scale. A weighted non-backtracking
matrix gives a first-order shift proportional to $\rho$ in a window
of width $N^{-1/2}$ (Theorem~\ref{thm:switch-centre}). For two replicas
on the same switched lift, the non-additive part of the reduced exponent
is divisible by $\rho^2s_1^2s_2^2$
(Proposition~\ref{prop:switch-integral}).

\subsection{Setting and notation}
\label{sec:switch-setting}

Throughout, $G$ is as in Section~\ref{sec:laws}: a finite connected non-bipartite
$d$-regular loopless multigraph, $d\ge3$, $n=|V(G)|$, $m=|E(G)|=dn/2$, parallel edges
distinct, one independent uniform permutation per edge ID. All couplings are equal,
$t=-\tanh J$, the field $h\in\C$ is common to all vertices, and
$\tst=1/(d-1)$. We write $\delta=t-\tst$ and $p(t,h)$ for the per-vertex pressure of
the uniform belief-propagation branch on the $d$-regular tree, continued
holomorphically to a fixed complex neighbourhood of $(\tst,0)$; at $t=\tst$ this is
the function $p(h)$ of Theorem~\ref{thm:A}. We do not assume that this branch is the
global optimum in the whole neighbourhood. For a finite graph $H$,
\[
 Y_H(t,h)=N^{-1/4}e^{-Np(t,h)}Z_H(t,h).
\]
Here $Y_H$ denotes the partition function with its bulk exponential and
critical power removed. We reserve $\spr$ for the spectral radius.
Besides $\cz,\Bz,\Dc$ and $F$ of Section~\ref{sec:critical} we use
\begin{equation}\label{eq:switch-constants}
 A_0=\frac{d-1}{2(1+\tst)},\qquad
 \gamma=\frac{4\tst}{(1+\tst)^2},\qquad
 a=\frac{A_0}{\sqrt{\cz}},\qquad
 E=\frac{\gamma}{\sqrt{\cz}} .
\end{equation}
Thus $E/a=\gamma/A_0=8/(d(d-1))$ and $a/\Dc=A_0/\Bz=4(d-1)/(1-\tst^2)$; for $d=3$,
$a/\Dc=32/3$, $E/a=4/3$, $E/\Dc=128/9$. The constant $A_0$ is the coefficient of
$-\delta s^2$ in the reduced free energy: at $h=0$ the alternating mode has
Hessian eigenvalue $(1-(d-1)t)/(1+t)$ per vertex, whose $t$-derivative at $\tst$ is
$-2A_0$ (compare Proposition~\ref{prop:quartic-coeffs}). Consequently the one-replica
quartic normal form of Section~\ref{sec:critical} reads, with coupling,
\[
 f_0(s;t,h)-f_0(0;t,h)=x^4-\tau_0(t,h)x^2,\qquad
 \tau_0(t,h)=a\delta-\Dc h^2+O\big((|\delta|+|h|^2)^2\big),
\]
where $x=x(s;t,h)$ is the odd holomorphic quartic coordinate with
$\partial_sx=\cz^{1/4}$ at the base point. We also use the function
\[
 \Ucal(T)=\begin{cases}\operatorname{Re}(T^2)/4,&|\arg T|<\pi/4,\\
 0,&\text{otherwise}.\end{cases}
\]
Three quantities describe the behaviour at $\tst$. These are the scaled distance $g$, the excess fourth derivative $q$, and the least real part $m_F$ of a zero of $F$. They are given by
\[
 g(u)=\Big(\Dc^{-1}\min_{F(T)=0}|T+Eu|\Big)^{1/2},\qquad
 q(u)=12\Dc^2(\log F)''(-Eu),\qquad
 m_F=\min_{F(T)=0}\operatorname{Re}T .
\]
All zeros of $F$ are simple and satisfy $\operatorname{Re}T>2$, and only finitely many
have bounded real part (Lemma~\ref{lem:F-zeros}); hence $g$ and $m_F$ are
well defined and $m_F>2$. Zeros are always counted with multiplicity. The bipartization
cost of a graph $H$ is
\[
 b(H)=\min_{\chi:V(H)\to\{\pm1\}}\#\{ij\in E(H):\chi_i=\chi_j\},
\]
the minimal number of edge deletions making $H$ bipartite.

\begin{definition}[switched lifts]\label{def:switch}
Fix a base edge $e=uv$ such that $G-e$ is connected and non-bipartite (such an edge
exists: take a connected spanning unicyclic subgraph with an odd cycle and any edge
outside it). Let $H_0$ be a uniform labelled $M$-lift of $\Gh$, viewed as a
$2M$-lift of $G$ with its two colour classes $\pm$. Over $e$ there are two perfect
matchings, $u_+v_-$ and $u_-v_+$; order each independently and uniformly and pair
edges with equal index. For an integer $0\le r=r_M\le M$, the lift $H_r$ is obtained by
replacing, for the first $r$ pairs, the edges $u_+v_-,u_-v_+$ by $u_+v_+,u_-v_-$.
Its law is denoted $\Psw$, and we put $\rho=r/N$. More generally, for an
allocation $(r_f)_{f\in E(G)}$ with $r=\sum_fr_f$ we perform the same operation
independently over every base edge $f$, and write $\rho_f=r_f/N$,
$\boldsymbol\rho=(\rho_f)$, $w_f=r_f/r$.
\end{definition}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
  \draw[wire] (0,.67)--(2.7,-.67);
  \draw[wire,preaction={draw=white,line width=3.7pt}] (0,-.67)--(2.7,.67);
  \draw[marked] (6,.67)--(8.7,.67) (6,-.67)--(8.7,-.67);
  \foreach \x/\name in {0/u,2.7/v,6/u,8.7/v}{
    \node[plus] at (\x,.67) {$\name_+$};
    \node[minus] at (\x,-.67) {$\name_-$};
  }
  \draw[->,semithick] (3.35,0)--node[above,font=\small]{switch} (5.35,0);
\end{tikzpicture}
\caption{One switch over $uv$. Each endpoint stays in its fibre.
The two edges on the right are monochromatic for the original colouring.
Minimizing over all colourings gives the cost $b(H_r)$.}
\label{fig:switch}
\end{figure}

The operation preserves degrees and the covering map; $H_r$ has exactly $2r$ edges
that are monochromatic for the original colouring. We stress that $\Psw$ is the law
produced by this procedure; it is \emph{not} the uniform law on lifts with a given
bipartization cost.

\begin{definition}[conditioned lifts]\label{def:cut}
For an integer $k\ge0$ with $\lawA(b(H)=k)>0$ let $\Pcut=\lawA(\,\cdot\mid b(H)=k)$.
For $k=0$ this is law~B. We put $\rho=k/(2N)$ and $\ell_N=\sqrt N\rho$.
\end{definition}

For a single prescribed edge with $1\le r=o(N)$,
$b(H_r)=2r(1+o_\PP(1))$ by Proposition~\ref{prop:switch-combinatorics}.
This explains the factor of two in the definition of $\rho$.

\begin{table}[htbp]
\centering
\renewcommand{\arraystretch}{1.24}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
 & Prescribed switches & Conditioned lifts\\
\midrule
Input & $r$ pairs & $b(H)=k$\\
Scaled defect count $\ell_N$ & $r/\sqrt N$ & $k/(2\sqrt N)$\\
\midrule
$\ell_N\to0$ & $N^{1/4}R_H\to g(0)$ & $N^{1/4}R_H\to g(0)$\\
$\ell_N\to\ell_\infty>0$ finite & $N^{1/4}R_H\to g(\ell_\infty)$ & $N^{1/4}R_H\to g(\ell_\infty)$\\
$\ell_N\to\infty$, $\rho\to0$ & $R_H\sim\sqrt{E\rho/D}$ & Open\\
\bottomrule
\end{tabular*}
\caption{Distance $R_H$ from $h=0$ to the nearest zero at $t=\tst$.
Limits hold in probability. Here $g(0)=\rho_*$, and $g$ is strictly increasing.
The last row requires $r=o(N)$ or a feasible $k=o(N)$, respectively.}
\label{tab:switch-regimes}
\end{table}

The agreement in the first two regimes extends to the whole critical
window. At $t=\tst+\lambda/\sqrt N$ and $h=w/N^{1/4}$, normalizing
$Y_H(t,h)$ by $Y_H(\tst,0)$ on the same graph gives the common limit
\[
 \frac{F(a\lambda-E\ell_\infty-Dw^2)}{F(-E\ell_\infty)} .
\]
The excess fourth derivative tends to $q(\ell_\infty)$ at $t=\tst$
(Theorems~\ref{thm:switch-window} and~\ref{thm:cut-sqrt}).
The zero measures in small fixed discs and in shrinking discs with
$NR^4\to\infty$ retain the bipartite limits
(Theorems~\ref{thm:switch-measures} and~\ref{thm:cut-sqrt}).
Beyond this range, the position of the switches can affect the centre
of the window as early as $r\asymp N^{3/4}$
(Theorem~\ref{thm:switch-window}(c)).

\subsection{Combinatorics of the switched lifts}
\label{sec:switch-comb}

\begin{proposition}\label{prop:switch-combinatorics}
\begin{enumerate}
\item[(a)] Under $\Psw$ (single edge, Definition~\ref{def:switch}) with $1\le r=o(N)$,
$H_r$ is connected and non-bipartite with high probability, and
\[
 b(H_r)=2r\ \text{w.h.p. if } r=o(N^{2/3}),\qquad
 \frac{b(H_r)}{2r}\tocP1\ \text{if } r=o(N);
\]
more precisely there are events $\mathcal E$ of probability $1-o(1)$ with
$\EE[(2r-b(H_r))\bone_{\mathcal E}]=O((r/M)^2+r^3/N^2)$.
\item[(b)] For any allocation with $1\le r=o(N)$, $H_r$ is connected and non-bipartite
with high probability. With $k_v$ the number of switched
edges at the vertex $v$ of $H$ and $X=\sum_v\binom{k_v}2$,
\[
 2r-b(H)=\bone_{\{d=3\}}X+O_\PP(r^3/N^2),\qquad
 \EE X=\frac2M\sum_{i\in V(G)}\sum_{\substack{f<f'\\ f,f'\ni i}}r_fr_{f'},\qquad
 \Var X\le\EE X .
\]
In particular $b(H)=2r+o_\PP(\sqrt N)$ for $r\asymp N^{3/4}$ when $d\ge4$, or for a
single switched edge.
\item[(c)] Under law~A there is $c_2=c_2(G)>0$ with $b(H)\ge c_2N$ with high
probability.
\item[(d)] Since $H_r$ and $H_0$ differ by $2r=o(N)$ edge replacements, the local weak limit,
the normalized integer power sums of the zeros at $\tst$, and the real-field pressure
$p(h)$ are the same under $\Psw$ as under law~B (Theorem~\ref{thm:A}).
\end{enumerate}
\end{proposition}

\begin{proof}
The proof is given in Appendix~\ref{app:sc}, Section~\ref{sec:sc-comb}. Part (a) uses the
expansion of the uniform lift of $\widehat{G-e}$ (Lemma~\ref{lem:sc-expansion}) and a
decomposition of any improving recolouring into components; (c) is a union bound over the
root sets of a spanning tree.
\end{proof}

\subsection{One and two replicas with switches}
\label{sec:switch-replicas}

Let $Y_0=Y_{H_0}$ and $Y_1=Y_{H_r}$ be built from \emph{the same} wiring and the same
ordering, so that they are coupled on one sample.

\begin{proposition}[integral representation with switches]
\label{prop:switch-integral}
There are $b_1,c_3>0$ and, for $\boldsymbol\rho$ in a neighbourhood of $0$, a
holomorphic function $\tau_{\boldsymbol\rho}(t,h)$, even in $h$, real for real
arguments, with
\begin{equation}\label{eq:switch-tau}
 \tau_{\boldsymbol\rho}(t,h)=a\delta-\Dc h^2-E\rho
 +O\big((|\delta|+|h|^2+\rho)^2\big),\qquad \rho=\textstyle\sum_f\rho_f,
\end{equation}
such that for $l\in\{1,2\}$, $j_i\in\{0,1\}$ and $(t_i,h_i)$ in a fixed complex
neighbourhood of $(\tst,0)$,
\begin{equation}\label{eq:switch-moments}
\EE\prod_{i=1}^lY_{j_i}(t_i,h_i)
=N^{l/4}\int_{[-b_1,b_1]^l}
 \exp\Big(N\Big\{\sum_{i}\big(-x_i^4+\tau_{j_i\boldsymbol\rho}(t_i,h_i)x_i^2\big)
 +\mathcal R_l\Big\}\Big)U_{l,M}(\mathbf x)\dd\mathbf x+O(e^{-c_3N}),
\end{equation}
where $\mathcal R_1=0$,
$\mathcal R_2=x_1^2x_2^2\sum_{f,f'}\rho_f\rho_{f'}V_{ff'}$ with $V_{ff'}$ bounded
holomorphic, $U_{l,M}=U_l+O(N^{-1/2})$ uniformly, and $U_l(0)=u_l>0$ at the base point
$(\mathbf x,t_i,h_i,\boldsymbol\rho)=(0,\tst,0,0)$ does not depend on the $j_i$; up to a
factor $\kappa^l$ coming from the normalizations ($N$ instead of the number of sheets of $\Gh$,
and $x$ instead of $s$), $u_1,u_2$ are the constants of Lemma~\ref{lem:two-replica} for
$\Gamma=\Gh$, so that $u_2/u_1^2=\det(I-\tst^2\mathcal B_{\Gh})^{-1/2}$. Moreover
\begin{equation}\label{eq:switch-first-order}
 \partial_{\rho_f}f_{\boldsymbol\rho}(s;t,h)\big|_{\boldsymbol\rho=0}
 =-\log\Big(1-\frac{4t}{(1+t)^2}s^2\Big)\qquad\text{for every } f,
\end{equation}
where $f_{\boldsymbol\rho}(s;t,h)$ is the one-replica reduced free energy per vertex
at alternating magnetization $s$, and $f_{\boldsymbol\rho}(0;t,h)=-p(t,h)$.
\end{proposition}

The essential point is the form of $\mathcal R_2$: the two-replica exponent is
additive up to a term divisible by $\rho^2x_1^2x_2^2$, i.e.\ by
$\rho^2s_1^2s_2^2$. Additivity is \emph{not} assumed; it is proved to this order.

\begin{proof}
The proof is given in Appendix~\ref{app:sc}, Section~\ref{sec:sc-integral}. The expectation
is an exact sum over vertex types of products of coefficients
$[X^{n}]Q_0^{M-r_f}Q_1^{r_f}$ of four-endpoint block polynomials (Lemma~\ref{lem:sc-types});
these are evaluated uniformly in $0\le r_f\le\alpha_0M$ by a saddle point
(Lemma~\ref{lem:sc-block}), and the lattice sum is converted into an integral as in
Appendix~\ref{app:lattice}. The first-order formula is an envelope computation at the
transverse stationary point, which is constant on colour classes. The divisibility of
$\mathcal R_2$ follows from two exact vanishing statements: the two-replica stationary point is
the product of the one-replica ones at $\boldsymbol\rho=0$ (to first order in $\boldsymbol\rho$
for the value), and on $\{s_1=0\}$ or $\{s_2=0\}$ for every small $\boldsymbol\rho$.
\end{proof}

\begin{remark}\label{rem:switch-alloc}
The linear coefficient in \eqref{eq:switch-tau} depends only on the total density
$\rho$: by \eqref{eq:switch-first-order} every base edge contributes the same first
variation. Allocation and position enter only at order $\rho^2$
(Theorem~\ref{thm:switch-centre}).
\end{remark}

\subsection{The centre of the window and the non-backtracking matrix}
\label{sec:switch-centre}

Let $\Bnb$ be the non-backtracking matrix of $G$ on directed edges,
$(\Bnb y)_{i\to j}=\sum_{k\to i,\ k\to i\ne j\to i}y_{k\to i}$ (only the reverse of the
same edge ID is excluded), and let $W_{\boldsymbol\rho}$ be the diagonal matrix with
entry $1-4n\rho_f$ on both orientations of each base edge $f$.
The convention in Appendix~\ref{app:lattice} is the transpose of this one.
Reversing every directed edge conjugates the two matrices and preserves $W_{\boldsymbol\rho}$.

\begin{theorem}[centre of the window]\label{thm:switch-centre}
For $\boldsymbol\rho\ge0$ small, the equation $\tau_{\boldsymbol\rho}(t,0)=0$ has a
unique real-analytic solution $t=t_c(\boldsymbol\rho)$ near $\tst$, and
\begin{equation}\label{eq:switch-tc}
 t_c(\boldsymbol\rho)=\frac1{\spr(\Bnb W_{\boldsymbol\rho})}.
\end{equation}
Moreover, for $|h|$ small, $\tau_{\boldsymbol\rho}(t,h)=0$ if and only if
$\beta(t,h)=t_c(\boldsymbol\rho)$, where
$\beta(t,h)=t(1-x^2)/(1-t^2x^2)$ and $x$ is the cavity magnetization of the uniform
branch, $\atanh x=h-(d-1)\atanh(tx)$. Expansions:
\begin{enumerate}
\item[(a)] single switched edge $e$:
$t_c(\rho)=\tst+\frac{8}{d(d-1)}\rho+c_e\rho^2+O(\rho^3)$, where $c_e$ is determined by
\begin{equation}\label{eq:switch-tc2}
\begin{gathered}
 0=\frac{1-(d-1)t}{1+t}+\frac2n\big(\Delta-\Delta^2R_e\big)+O(\rho^3),\\
 \Delta=\frac1{1+t(1-4n\rho)}-\frac1{1+t},\quad
 R_e=\frac{1-\tst^2}{\tst}z_e^{\mathsf T}(dI-A_G)^+z_e,
\end{gathered}
\end{equation}
$z_e=(\mathbf e_u+\mathbf e_v)/\sqrt2$, $A_G$ the adjacency matrix with multiplicity
and ${}^+$ the pseudo-inverse vanishing on constants;
\item[(b)] allocation $w=(w_f)$, $\rho=\sum\rho_f$, $u=w-\bone/m$: with $S$ the
unsigned $n\times m$ incidence matrix and $L=dI-A_G$,
\begin{equation}\label{eq:switch-Q}
 t_c(\boldsymbol\rho)=\frac{\tst}{1-8\rho/d}+\frac{32n}{d^2(d-1)}\rho^2\,
 \mathcal Q(u)+O(\rho^3),\qquad
 \mathcal Q(u)=\|u\|^2-\frac{d-2}2(Su)^{\mathsf T}L^+(Su),
\end{equation}
uniformly on the simplex; the first term is exact for the uniform allocation. On
$\bone^\perp$, $\mathcal Q$ has eigenvalue $1$ on $\ker S$ and
$\frac d2(1-\frac{2(d-2)}\lambda)$ on $S^{\mathsf T}\ker(L-\lambda)$, $\lambda>0$.
\end{enumerate}
For $\rho>0$ at $t=\tst$ the zero $h=\ii y_{\boldsymbol\rho}$, $y_{\boldsymbol\rho}>0$, of
$\tau_{\boldsymbol\rho}(\tst,\cdot)$ is given by $x=\ii v$ with
\begin{equation}\label{eq:switch-y}
 v^2=\frac{t_c-\tst}{\tst(1-\tst t_c)},\qquad
 y_{\boldsymbol\rho}=\arctan v+(d-1)\arctan(\tst v),
\end{equation}
with $y_{\mathbf0}=0$ by continuity. Thus $y_{\boldsymbol\rho}^2$ is a real-analytic function of $t_c$ with derivative $a/\Dc$
at $\tst$; in particular $y_{\boldsymbol\rho}^2=(E/\Dc)\rho+O(\rho^2)$.
\end{theorem}

\begin{proof}
At $h=0$ use magnetizations as vertex coordinates. The Hessian of $-\mathcal L$ for a
block is the inverse of the endpoint spin covariance (for a switched block, of the
$(1-\alpha_f,\alpha_f)$-average of the two covariances), and the vertex entropies add
$-(d-1)I$. On the subspace odd under exchanging the colours, $m_{i,\pm}=\pm m_i$, an
ordinary edge has off-diagonal covariance $t$, and the averaged switched block has
$q_f=t(1-2\alpha_f)=t(1-4n\rho_f)$. Up to a positive factor the reduced Hessian on the
base is
\[
 H(t,\boldsymbol\rho)=\sum_{ij\in E(G)}\frac1{1-q_{ij}^2}
 \begin{pmatrix}1&-q_{ij}\\-q_{ij}&1\end{pmatrix}_{ij}-(d-1)I,
\]
and since all other directions are non-degenerate at the base point, $\tau=0$ is
equivalent to $\det H=0$ for the branch through $(\tst,0)$. Let $m$ be the kernel
vector, continued from $\bone$, and $y_{i\to j}=(m_i-q_{ij}m_j)/(1-q_{ij}^2)>0$. The
kernel equation is $m_i=\sum_{k\to i}q_{ki}y_{k\to i}$, and
$y_{i\to j}=m_i-q_{ij}y_{j\to i}$; hence $y=t\Bnb W_{\boldsymbol\rho}y$. A
non-negative matrix with a positive eigenvector has that eigenvalue equal to its
spectral radius, which is \eqref{eq:switch-tc}. With a field, an edge whose endpoint
cavity averages are $x$ has normalized spin correlation $-\beta(t,h)$; the same
computation with $t$ replaced by $\beta$ (and an overall factor $1/(1-m^2)$) gives the
characterization by $\beta=t_c$; the zero eigenvalue is simple with $t$-derivative
$-d/(1+\tst)^2\ne0$, so no other singular branch exists nearby. Putting $x=\ii v$,
$h=\ii y$ gives \eqref{eq:switch-y}, and $d(y^2)/dt_c=4/(\tst(1-\tst^2))=a/\Dc$.

For (a), the constant unit vector is an eigenvector of the unperturbed matrix with
eigenvalue $(1-(d-1)t)/(1+t)$. The switched edge adds $\Delta$ in the direction $z_e$ and
a perturbation in the direction $\mathbf e_u-\mathbf e_v$, which is orthogonal to
constants. The Schur complement on the constant direction has first-order term
$2\Delta/n$, and the second-order term uses the inverse on
$\bone^\perp$ of $\tst L/(1-\tst^2)$, namely $(1-\tst^2)L^+/\tst$; this is
\eqref{eq:switch-tc2}. For (b) the same Schur complement gives
$\frac{1-(d-1)t}{1+t}+\frac2n\{\sum_f\Delta_f-\frac{1-\tst^2}{\tst}\sum_{f,f'}\Delta_f
\Delta_{f'}z_f^{\mathsf T}L^+z_{f'}\}=O(\rho^3)$ with
$\Delta_f=\frac{4nt}{(1+t)^2}\rho_f+\frac{16n^2t^2}{(1+t)^3}\rho_f^2+O(\rho_f^3)$;
the linear part depends only on $\rho$, $S\bone=d\bone$ kills the cross terms with the
uniform allocation, and the ratio of the two quadratic coefficients is
$(1-\tst)/(2\tst)=(d-2)/2$. For the uniform allocation
$W_{\boldsymbol\rho}=(1-8\rho/d)I$ and $\spr(\Bnb)=d-1$, which gives the exact first
term. The spectral statement follows from $SS^{\mathsf T}=2dI-L$, which is positive
definite because $G$ is connected and non-bipartite, and from
$S^{\mathsf T}L^+S=(2d-\lambda)/\lambda$ on the image of the $\lambda$-eigenspace.
\end{proof}

\begin{example}[the triangular prism]\label{ex:switch-prism}
Let $G=C_3\square K_2$ ($n=6$, $d=3$, $\tst=1/2$). Both a vertical edge (joining the
two triangles) and a horizontal edge (in a triangle) satisfy the hypothesis of
Definition~\ref{def:switch}. The Laplacian has eigenvalues $0,2,3,5$, and the squared
projections of $z_e$ onto the eigenspaces are $(1/3,0,2/3,0)$ for a vertical edge and
$(1/3,1/3,1/6,1/6)$ for a horizontal edge, so
\[
 R_{\mathrm{vert}}=\tfrac13,\qquad R_{\mathrm{hor}}=\tfrac{23}{60}.
\]
With $t=\frac12+\frac43\rho+c_e\rho^2$ one has
$\Delta=\frac{16}3\rho+O(\rho^2)$ and \eqref{eq:switch-tc2} gives
\[
 c_{\mathrm{vert}}=\frac{32}3,\qquad c_{\mathrm{hor}}=\frac{464}{45},\qquad
 c_{\mathrm{vert}}-c_{\mathrm{hor}}=\frac34\cdot\frac13\cdot\Big(\frac{16}3\Big)^2
 \cdot\frac1{20}=\frac{16}{45}.
\]
These values agree with a direct numerical evaluation of $1/\spr(\Bnb W_\rho)$ on the
$18\times18$ non-backtracking matrix of the prism. For $G=K_7$ ($d=6$,
$\lambda_2=7<2(d-2)$) the unit allocation directions
$u_+=\frac12(\mathbf e_{12}-\mathbf e_{23}+\mathbf e_{34}-\mathbf e_{41})\in\ker S$ and
$u_-=S^{\mathsf T}(\mathbf e_1-\mathbf e_2)/\sqrt{10}$ give $\mathcal Q=1$ and
$\mathcal Q=-3/7$: the uniform allocation is a saddle of the second-order
coefficient. In general it is the unique minimizer if $\lambda_2(L)>2(d-2)$.
\end{example}

\subsection{The critical window of switched lifts}
\label{sec:switch-window}

Let $R_H$ be the least modulus of a zero of $Z_H(\tst,\cdot)$ and
$K_{4,H}=N^{-1}\partial_h^4\log Z_H(\tst,h)|_{h=0}$. Let
$W_N=Y_{H_0}(\tst,0)/F(0)$; by Theorem~\ref{thm:degenerate} and
Lemma~\ref{lem:two-replica}, $W_N$ converges in law to a positive random variable and
$1/W_N$ is tight.

\begin{theorem}[switched lifts: window, gap and fine structure]
\label{thm:switch-window}
Let $H_r\sim\Psw$, single edge or any allocation, $r=o(N)$, $\rho=r/N$.
\begin{enumerate}
\item[(a)] \emph{(Bounded argument.)} If $(t,h)\to(\tst,0)$ with
$T=\sqrt N\tau_{\boldsymbol\rho}(t,h)$ bounded, then
$Y_{H_r}(t,h)-W_NF(T)\to0$ in mean square, locally uniformly in the complex
parameters.
\item[(b)] \emph{(Square-root regime.)} If $r/\sqrt N\to\ell_\infty\in[0,\infty)$,
$t=\tst+\lambda/\sqrt N$ and $h=w/N^{1/4}$, then
\[
 e^{-N(p(t,h)-p(\tst,0))}\frac{Z_{H_r}(t,h)}{Z_{H_0}(\tst,0)}\tocP
 \frac{F(a\lambda-E\ell_\infty-\Dc w^2)}{F(0)},
\]
uniformly on compact sets of $(\lambda,w)\in\C^2$. If the same sample is used in the
denominator, $Z_{H_r}(t,0)$ with real $\lambda$, the right side is
$F(a\lambda-E\ell_\infty-\Dc w^2)/F(a\lambda-E\ell_\infty)$ and the exponent is centred at $p(t,0)$.
At $t=\tst$: $N^{1/4}R_{H_r}\tocP g(\ell_\infty)$ and
$K_{4,H_r}-\partial_h^4p(\tst,0)\tocP q(\ell_\infty)$; $g$ is continuous and strictly
increasing, $q$ is positive and strictly decreasing, $g(u)\sim\sqrt{Eu/\Dc}$ and
$q(u)\sim6\Dc^2/(E^2u^2)$ as $u\to\infty$.
\item[(c)] \emph{(Recentred window, all $r=o(N)$.)} With
$t=t_c(\boldsymbol\rho)+\lambda/\sqrt N$ and $h=w/N^{1/4}$,
\[
 e^{-N(p(t,h)-p(\tst,0))}\frac{Z_{H_r}(t,h)}{Z_{H_0}(\tst,0)}\tocP
 \frac{F(a\lambda-\Dc w^2)}{F(0)} .
\]
Replacing $t_c(\boldsymbol\rho)$ by $\tst+(E/a)\rho$ changes $T$ by
$O(\sqrt N\rho^2)$. This change is $o(1)$ uniformly over all allocations if
and only if $r=o(N^{3/4})$. The same criterion holds along any allocation
sequence for which the coefficient of $\rho^2$ in \eqref{eq:switch-Q}, including
the contribution from the first term, stays bounded away from zero.
\item[(d)] \emph{(Beyond the square root.)} If $\sqrt N\ll r\ll N$ and $t=\tst$, then
\[
 R_{H_r}\sim\sqrt{(E/\Dc)\rho},\qquad
 K_{4,H_r}-\partial_h^4p(\tst,0)\sim\frac{6\Dc^2}{E^2N\rho^2},\qquad
 \sqrt N\big(R_{H_r}^2-y_{\boldsymbol\rho}^2\big)\tocP\frac{m_F}{\Dc},
\]
where $\sim$ means that the ratio tends to $1$ in probability. Put $\ell=\sqrt N\rho$.
Then $\sqrt{\ell}\,Y_{H_r}(\tst,\sqrt\rho\,w)-W_N\sqrt\pi(E+\Dc w^2)^{-1/2}\to0$ in mean
square uniformly on compact subsets of $|w|<\sqrt{E/\Dc}$.

For the locations near the two edges, let $y_{\boldsymbol\rho}>0$
be the small solution of $\tau_{\boldsymbol\rho}(\tst,\ii y)=0$
in \eqref{eq:switch-y}. Fix any zero $T_j$ of the quartic integral $F$.
With high probability there is one simple zero for each choice of sign,
at
\[
 h=\pm\ii\left(y_{\boldsymbol\rho}
      +\frac{T_j}{2\Dc y_{\boldsymbol\rho}\sqrt N}\right)
      +o_\PP(r^{-1/2}).
\]
The correspondence holds on bounded windows in $T$ with zero-free boundary.
\item[(e)] \emph{(Position of the switched edges.)} Let $r/N^{3/4}\to v>0$ and
compare two sequences with the same total $r$ and allocations converging to $w,w'$
(e.g.\ two different single edges). Then, at the common fixed coupling $\tst$,
\[
 \sqrt N\big(R_{H}^2-R_{H'}^2\big)\tocP
 \frac a\Dc\,\frac{32n}{d^2(d-1)}\,v^2\big(\mathcal Q(w-\tfrac{\bone}{m})-
 \mathcal Q(w'-\tfrac{\bone}{m})\big),
\]
under any coupling of the two sequences. For the triangular prism with one vertical
and one horizontal switched edge the limit is
$\frac{32}3\cdot\frac{16}{45}v^2=\frac{512}{135}v^2$, while
$b(H)=2r+o_\PP(\sqrt N)$ for both.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Put $x_i=N^{-1/4}y_i$ in \eqref{eq:switch-moments}. The exponent becomes
$\sum_i(-y_i^4+T_iy_i^2)+\rho^2y_1^2y_2^2V$, and the last term tends to zero on bounded
sets and is absorbed by the quartic decay elsewhere by the divisibility in Proposition~\ref{prop:switch-integral} and $\rho\to0$. Hence $\EE Y_{j_1}Y_{j_2}=u_2F(T_1)F(T_2)+o(1)$ for every combination of a
switched point, its conjugate and the unswitched base point $(\tst,0)$, while
$\EE Y_{H_0}(\tst,0)\to u_1F(0)$. Expanding
$\EE|Y_{H_r}(t,h)-W_NF(T)|^2$, the leading terms cancel because the constant $u_2$ is
common to all three products. Uniformity on compacts follows by the sub-mean-value
inequality on slightly larger polydiscs.

(b) Expand \eqref{eq:switch-tau}: $T\to a\lambda-E\ell_\infty-\Dc w^2$; divide by $W_N$, whose
inverse is tight. Rouch\'e's theorem on circles around the zeros of
$T\mapsto F(T-E\ell_\infty)$, pulled back by $w\mapsto -\Dc w^2$, gives $g(\ell_\infty)$; for any
bounded interval of $\ell_\infty$ the minimum is attained among finitely many zeros, and each
$|T+E\ell_\infty|$ is strictly increasing in $\ell_\infty$ since $\operatorname{Re}T>2$. The quartic
response is the fourth Cauchy derivative at $w=0$ of
$\log F(-E\ell_\infty-\Dc w^2)$, whose $w^4$ coefficient is $\Dc^2(\log F)''(-E\ell_\infty)/2$. For
monotonicity, $(\log F)''(s)$ is the variance of $Y'$ with density
$f_s(y)\propto y^{-1/2}e^{-y^2+sy}$ on $(0,\infty)$; for $s\le0$ this density is
decreasing, so $f_s$ is the law of $UV$ with $U$ uniform on $(0,1)$ independent of $V$
with density $-vf_s'(v)$, and
$(\log F)'''(s)=\tfrac14\EE[V(V-\EE V)^2]>0$. The asymptotics follow by rescaling
$y$ by $|s|^{-1}$: $(\log F)''(s)\sim1/(2s^2)$ as $s\to-\infty$.

(c) Since $\tau_{\boldsymbol\rho}(t_c,0)=0$ and the $t$- and $h^2$-derivatives at
$(t_c,0)$ are $a+O(\rho)$ and $-\Dc+O(\rho)$, $\sqrt N\tau\to a\lambda-\Dc w^2$; apply
(a). By \eqref{eq:switch-Q}, writing $w$ for the current allocation,
\[
 t_c-\tst-(E/a)\rho=\rho^2\big(C_2(w)+O(\rho)\big),\qquad
 C_2(w)=\frac{32n}{d^2(d-1)}
 \left(\frac2n+\mathcal Q(w-\bone/m)\right).
\]
The change in $T$ has magnitude $(a+o(1))\sqrt N$ times the absolute
centring error, uniformly on compact sets of $(\lambda,w_{\rm field})$,
where $w_{\rm field}=N^{1/4}h$. This proves sufficiency, and necessity
whenever $|C_2|$ stays bounded below. For uniform necessity, round the
uniform allocation to integer counts of sum $r$. Along any subsequence
where $r/N^{3/4}$ stays bounded below by a positive constant these proportions
tend to $\bone/m$, with $C_2(\bone/m)>0$.

(d) Put $h=\sqrt\rho\,w$; then $\sqrt N\tau/\ell\to-E-\Dc w^2$ and in
\eqref{eq:switch-moments} the substitution $x=N^{-1/4}\ell^{-1/2}y$ makes the
quadratic part dominant with real part $\le -c|y|^2$, while the quartic and
$\mathcal R_2$ parts have non-positive real part; the Gaussian integral gives the
mean-square approximation, hence the lower bound $\liminf R/\sqrt\rho\ge\sqrt{E/\Dc}$
and, after dividing by the value at $w=0$ and differentiating four times, the quartic
response $\partial_w^4[-\frac12\log(1+\Dc w^2/E)]_0=6\Dc^2/E^2$. For the upper bound
and the edges, regard $\tau_{\boldsymbol\rho}(\tst,h)=\phi(h^2)$ with
$\phi'=-\Dc+O(\rho+|h|^2)$ and $\phi(-y^2_{\boldsymbol\rho})=0$; then
$T=\sqrt N\phi(h^2)$ is a holomorphic coordinate near each edge, (a) applies on bounded
$T$, and the zeros of $F$ produce zeros at the stated places. To identify the
\emph{nearest} zero one must exclude zeros with large $T$ inside the disc
$|h|^2\le y^2_{\boldsymbol\rho}+c_4/\sqrt N$: there $|T|\le C\ell$ and
$\operatorname{Re}T\le\Dc c_4+o(1)$. Indeed, put $y=y_{\boldsymbol\rho}$
and $z=h^2+y^2$. Squaring $|z-y^2|\le y^2+c_4/\sqrt N$ gives
\[
 \operatorname{Re}z\ge |z|^2/(2y^2)-c_4/\sqrt N-c_4^2/(2Ny^2).
\]
In $\phi(-y^2+z)=(-\Dc+O(\rho))z+O(|z|^2)$ the linear coefficient
is real. The negative contribution from $|z|^2/y^2$ absorbs the
quadratic error, and $\sqrt N y^2\to\infty$.

The quotient $G_N(T)=Y_{H_r}(\tst,h(T))/F(T)$ is independent of the
choice of square root of $\phi^{-1}(T/\sqrt N)$ by spin reversal.
For $s/2\le |T|,|T'|\le4s$, $|\arg T|,|\arg T'|\ge5\pi/16$ and
$L\le s\le C\ell$, we claim
\[
 \EE|G_N(T)-G_N(T')|^2\le C'(N^{-1/4}\sqrt s+\rho^2/s^2).
\]
Choose the root closer to $\ii y$, so
$|h(T)-\ii y|\le |h(T)^2+y^2|^{1/2}=O(N^{-1/4}\sqrt s)$.
In each conjugate product in \eqref{eq:switch-moments}, rotate each
$v=N^{1/4}x$ by $7\pi/64$ with the sign of the corresponding argument.
The real part of each exponent is bounded by $-c(s|v|^2+|v|^4)$.
The end arcs are exponentially small since $\ell=o(\sqrt N)$.
After division by $|F(T)|\asymp s^{-1/2}$ an insertion of $|v|^j$
costs $O(s^{-j/2})$. Thus replacing the amplitude by $U_2$ at
$\mathbf x=0$, $(h_1,h_2)=(\ii y,-\ii y)$ with the current allocation
costs $O(N^{-1/4}\sqrt s)$. Removing $e^{N\mathcal R_2}$ costs
$O(\rho^2/s^2)$ by $|e^u-1|\le |u|e^{|u|}$, absorbing
$C\rho^2|v_1v_2|^2$ in the quartic decay. The resulting constant is
common to all the products and cancels.

For $|T|\ge2L$ in the target disc we have $|\arg T|\ge\pi/3$ for $L$
large. The sub-mean inequality on discs of radius proportional to $s$
in the enlarged sector bounds the expected squared supremum of
$|G_N(T)-G_N(-s)|$ on $s\le|T|\le2s$, $|\arg T|\ge\pi/3$, by the same
bound up to a constant. Chaining through $-s,-2s$ and summing the
$L^2$ norms for dyadic $s$ from $L$ to $C\ell$ gives
$O(\rho^{1/4}+\rho)=o(1)$, and $G_N(-L)-W_N\to0$ by (a). Hence no zero with large $T$ is present, and the nearest zero comes from the
zero of $F$ with minimal real part; since
$\sqrt N(|h|^2-y_{\boldsymbol\rho}^2)=\operatorname{Re}T/\Dc+o(1)$ on bounded $T$, the
last limit in (d) follows. Combining with Proposition~\ref{prop:switch-combinatorics}
gives $R\sim\sqrt{(E/\Dc)\,b/(2N)}$ in terms of the bipartization cost.

(e) By (d), $\sqrt N(R_H^2-R_{H'}^2)=\sqrt N(y_{\boldsymbol\rho}^2-y_{\boldsymbol\rho'}^2)
+o_\PP(1)$ since $m_F/\Dc$ cancels. By \eqref{eq:switch-y} and
\eqref{eq:switch-Q}, $y^2_{\boldsymbol\rho}=(E/\Dc)\rho+(C_G+(a/\Dc)c(w))\rho^2+
O(\rho^3)$ with $C_G$ independent of the allocation, and
$\sqrt N\rho^2\to v^2$, $\sqrt N\rho^3\to0$. For the prism, $a/\Dc=32/3$ and
$c_{\mathrm{vert}}-c_{\mathrm{hor}}=16/45$ (Example~\ref{ex:switch-prism}); the
statement on $b$ is Proposition~\ref{prop:switch-combinatorics}(a).
\end{proof}

\begin{example}[Cancellation of the quadratic shift]\label{ex:switch-cancellation}
For a particular sequence of allocations the linear centre can remain accurate
beyond $N^{3/4}$. Take $G=K_6\square K_2$ and distribute the switches with
proportions $(1+z)/36$ and $(1-z)/36$ per internal edge of the two cliques,
respectively, and $1/36$ per matching edge, where $z=2/\sqrt5$.
Round to integer counts of total $r$, with bounded error on each edge.

To see the cancellation directly, first use the exact proportions and put
$\xi=4\rho/3$, $A_\pm=1-(1\pm z)\xi$, $B=1-\xi$.
Classify directed edges as internal to either clique or entering either
clique through the matching. A non-backtracking walk arriving on an
internal edge has four internal continuations and one matching continuation.
One arriving through the matching has five internal continuations. Thus
the equation for $t_c$ on these four classes is
\[
 (1-4A_+t)(1-4A_-t)-25A_+A_-B^2t^4=0.
\]
Indeed the eigenvector constant on each class continues from the positive
constant vector at $\xi=0$, where the displayed root $1/5$ is simple.
At $t=(1+\xi+c\xi^3)/5$ the left side is
$3(4-5z^2)\xi^2/25-6(2c+5z^2)\xi^3/25+O(\xi^4)$.
Consequently
\[
 t_c=\frac{1+\xi-2\xi^3}{5}+O(\xi^4+N^{-1}),
\]
where rounding costs $O(N^{-1})$ by analyticity in the edge densities.
The linear centre works for this sequence exactly when $r=o(N^{5/6})$.

One can even vary the proportions with $\rho$. At $t=(1+\xi)/5$ divide the
left side by $\xi^2$. The quotient extends analytically and has a simple
zero in $z$ at $(\xi,z)=(0,2/\sqrt5)$. The implicit function theorem gives
$z(\xi)$ in $(0,1)$ making the linear centre exact before rounding.
After rounding, its error in $T$ is $O(N^{-1/2})$ for every $1\le r=o(N)$.
\end{example}

\begin{theorem}[switched lifts: zero measures]\label{thm:switch-measures}
Let $H_r\sim\Psw$ and let $n_H$ be the zero counting measure of $Z_H(t,\cdot)$ in the
$h$-plane.
\begin{enumerate}
\item[(a)] If $1\le r=O(\sqrt N)$ and $t\to\tst$ is real, then on a fixed small disc
around $0$,
$N^{-1}\log|Z_{H_r}(t,h)|\to\operatorname{Re}p(\tst,h)+\Ucal(\tau_0(\tst,h))$ in
$L^1_{\mathrm{loc}}$ and $N^{-1}n_{H_r}\to(2\pi)^{-1}\Delta_h\Ucal(\tau_0(\tst,h))$,
in probability; this is the bipartite limit of Theorem~\ref{thm:C}.
\item[(b)] If $R\to0$, $K=NR^4\to\infty$, $t\to\tst$ real,
$\tau_{\boldsymbol\rho}(t,0)/R^2\to b_*\in\R$ and $K\rho^2=r^2R^4/N\to0$, then
$K^{-1}\sum_{Z_{H_r}(t,h)=0}\delta_{h/R}\to(2\pi)^{-1}\Delta_w\Ucal(b_*-\Dc w^2)$ in
probability. The mass of $\{|w|<s\}$ tends to
$\big((b_*/\sqrt2+L_s)_+^2-(b_*/\sqrt2-L_s)_+^2\big)/(2\pi)$,
$L_s=\sqrt{(\Dc^2s^4-b_*^2/2)_+}$, and $R_H/R\to\sqrt{|b_*|/\Dc}$, $0$,
$\sqrt{b_*/(\sqrt2\Dc)}$ for $b_*<0$, $=0$, $>0$ respectively.
\end{enumerate}
\end{theorem}

For example, $t=\tst$, $R=\sqrt{r/N}$ and $\sqrt N\ll r\ll N^{3/4}$ give $b_*=-E$:
the support starts at $|w|=\sqrt{E/\Dc}$ on the imaginary axis. At this radius the hypothesis $K\rho^2\to0$ reads
$r\ll N^{3/4}$. Theorem~\ref{thm:switch-window}(d) gives the nearest-zero
asymptotics throughout $\sqrt N\ll r\ll N$. For $t=\tst$, $r=O(\sqrt N)$ and any
admissible $R$, $b_*=0$, so all shrinking-disc limits coincide with the bipartite ones.

\begin{proof}
The proof is given in Appendix~\ref{app:sc}, Section~\ref{sec:sc-measures}. Since
$N\rho^2=O(1)$ in (a) and $K\rho^2\to0$ in (b), the factor $e^{N\mathcal R_2}$ in
\eqref{eq:switch-moments} can be absorbed into the amplitude, and the proof of
Theorem~\ref{thm:zeros-even} applies with $T=\sqrt N\tau_{\boldsymbol\rho}(t,h)$
(Lemma~\ref{lem:sc-twopoint}).
\end{proof}

\begin{corollary}[non-bipartite lifts with the bipartite critical function]
\label{cor:switch-nonbip}
Let $1\le r=o(\sqrt N)$. Under $\Psw$ the lifts are connected and non-bipartite with
high probability; they have the same local weak limit, the same real pressure $p(h)$,
the same normalized integer power sums as both laws A and B, and the same critical
function $F(-\Dc w^2)/F(0)$, nearest-zero limit and fixed-disc zero measure as law~B.
Under law~A the lifts are also connected and non-bipartite with high probability, but
have a fixed zero-free disc around $h=0$ (Theorem~\ref{thm:C}). Hence the real pressure,
the power sums and the information ``non-bipartite and connected'' together do not
determine the zero distribution near $h=0$.
\end{corollary}

\begin{remark}\label{rem:switch-not-A}
Corollary~\ref{cor:switch-nonbip} does \emph{not} say that $\Psw$ approaches law~A, nor
that some intermediate law interpolates between B and A. Even for $\sqrt N\ll r=o(N)$,
the switched lifts keep a window of width $N^{-1/2}$ in the coupling (recentred at
$t_c(\boldsymbol\rho)$) and their nearest zero at $\tst$ is at distance
$\asymp\sqrt{r/N}\to0$, whereas under law~A the zero-free disc has fixed radius and
$b(H)\ge c_2N$. Nothing is claimed here for $r\asymp N$. Likewise, the
zero-measure statement of Theorem~\ref{thm:switch-measures}(a) on a fixed disc is
proved only for $r=O(\sqrt N)$. Finally, Theorem~\ref{thm:switch-window}(e) shows that
the cost at precision $o_\PP(\sqrt N)$ does not determine the
$N^{-1/2}$ correction to the squared gap. At $r\asymp N^{3/4}$ two
families with the same $r$ and $b=2r+o_\PP(\sqrt N)$ have different
corrections. This comparison need not match the two integer costs exactly.
\end{remark}

\subsection{Conditioning on the bipartization cost: the square-root regime}
\label{sec:switch-cut-sqrt}

We now turn to column (b). Here no edge is prescribed, the optimal colouring may be
non-unique, and the colour classes may have unequal sizes; each of these features
requires a separate argument.

\begin{theorem}[conditioned lifts, $k=O(\sqrt N)$]\label{thm:cut-sqrt}
Let $0\le k=k_M\le C\sqrt N$ be realizable (e.g.\ every even $k$ in this range is
realizable for large $M$) and $H\sim\Pcut$.
\begin{enumerate}
\item[(a)] With high probability $H$ is connected; for $k\ge1$ it is non-bipartite.
The local weak limit, the normalized integer power sums at $\tst$ and the real pressure
at $\tst$ are those of Theorem~\ref{thm:A}.
\item[(b)] If $k/(2\sqrt N)\to\ell_\infty\in[0,\infty)$, $t=\tst+\lambda/\sqrt N$,
$h=w/N^{1/4}$, then uniformly on compact sets of $(\lambda,w)\in\C^2$,
\[
 e^{-N(p(t,h)-p(\tst,0))}\frac{Z_H(t,h)}{Z_H(\tst,0)}\tocP
 \frac{F(a\lambda-E\ell_\infty-\Dc w^2)}{F(-E\ell_\infty)},
\]
and $N^{1/4}R_H\tocP g(\ell_\infty)$, $K_{4,H}-\partial_h^4p(\tst,0)\tocP q(\ell_\infty)$.
\item[(c)] At $t=\tst$, without assuming convergence of $k/\sqrt N$: on a fixed small
disc, $N^{-1}n_H\to(2\pi)^{-1}\Delta_h\Ucal(\tau_0(\tst,h))$, and for every $R\to0$
with $NR^4\to\infty$,
$(NR^4)^{-1}\sum_{Z_H(\tst,h)=0}\delta_{h/R}\to(2\pi)^{-1}\Delta_w\Ucal(-\Dc w^2)$,
in probability (vague convergence tested against continuous compactly supported
functions). In particular the number of zeros in $|h|<R$ is
$\sim\Dc^2NR^4/(2\pi)$ and the rescaled zeros concentrate on the four directions
$(3,5,11,13)\pi/8$, as for law~B.
\end{enumerate}
\end{theorem}

Thus, for $1\le k=O(\sqrt N)$ (even $k\to\infty$), the conditioned law and the
unconditioned law~A are both concentrated on connected non-bipartite lifts with the
same real pressure, but the former has the bipartite zero measure and the latter a
fixed gap; the mixed-moment separation of Corollary~\ref{cor:mixed} therefore holds with
law~B replaced by $\Pcut$. Conversely, two conditioned laws with different limits of
$k/\sqrt N$ have the same fixed-disc measure but different nearest zeros and quartic
responses.

\subsubsection*{Step 1: a coloured law}
Let $W_k(H)$ be the number of colourings with exactly $k$ monochromatic edges and let
$\mathbb Q_k$ be the uniform law on pairs $(H,\chi)$ with this property. Fix a colour
allocation: class sizes $M\pm z_i$ at the base vertex $i$, and $f_f^\pm$ monochromatic
edges of colour $\pm\pm$ over the base edge $f=ij$, subject to
\begin{equation}\label{eq:cut-alloc}
 z_i+z_j=f_f^+-f_f^-,\qquad\textstyle\sum_f(f_f^++f_f^-)=k .
\end{equation}
Because $G$ is connected and non-bipartite, $z\mapsto(z_i+z_j)_{ij}$ is injective, so
$\max|z_i|=O_G(k)$. Given the allocation we can fix the colour classes within each fibre by
relabelling. The wirings over distinct base edges are then independent
and uniform given their colour tables. There is $c=c(G,C)>0$ with
\begin{equation}\label{eq:cut-compare}
 c\,\EE W_k\le\lawA(b=k)\le\tfrac12\EE W_k,\qquad
 \Pcut(\mathcal A)\le(2c)^{-1}\mathbb Q_k(H\in\mathcal A)
\end{equation}
for every event $\mathcal A$. The upper bound uses $W_k\ge2$ on $\{b=k\}$ (global colour
flip). For the lower bound it suffices to show that, uniformly given
the allocation, the proposed colouring is uniquely optimal up to global flip
with probability bounded below. Then each such lift contributes exactly
two pairs. Call monochromatic edges marked.

First couple the allocation to a uniform lift of $\Gh$ by editing $O_G(k)$
edges. At each vertex recolour $|z_i|$ labels starting from equal classes.
Over each edge this alters only $O_G(k)$ entries of the original two
opposite-colour matchings. Remove a uniformly chosen surplus from each
cell exceeding its required count. Pair the freed endpoints uniformly
subject to the deficits of the cells. For exact uniformity, independently at each end of each
base edge, draw a uniform permutation preserving the final classes and
apply it to the edited matching. This action is transitive on matchings
with the prescribed table. Apply to the original matching a permutation
preserving the original classes that differs from the drawn one on at
most $2|z_i|$ labels at vertex $i$. Such a permutation is obtained by
repairing just the arrows crossing the original partition, pairing
their images again within classes. This repair depends only on the
drawn permutation and the partitions, so it preserves the uniform
original law and costs only $O_G(k)$ further edits.

By Lemma~\ref{lem:sc-expansion}, every flip set $U$ of size at most
$N/2$ with $|\partial U|\le2k$ therefore has size at most $C_1 k$
with high probability. Also, with high probability every set of size
$a\le C_1 k$ spans at most $1.1a$ edges. Indeed, with the colours fixed
the probability of any prescribed $j=O(k)$ distinct edges is at most
$(C_2/M)^j$. Expose them one by one, since each available target class
has $M-O_G(k)$ labels and the remaining matching is invariant under
permutations within those classes. With $j=\lfloor1.1a\rfloor+1$ a union
bound costs at most
\[
 \binom Na\binom{da}j a^j(C_2/M)^j\le C_3^a(a/N)^{a/10}.
\]
Its sum is $o(1)$ since $a=O(\sqrt N)$. Thus $|\partial U|\ge(d-2.2)|U|$.

Finally, expose the marked endpoints first, choosing uniform subsets
in each class. Require all endpoints to be distinct, then expose the
unmarked neighbourhoods to depth eight simultaneously, requiring
each new pairing to reach a fresh vertex. Each of $O_G(k)$ choices
avoids at most $O_G(k)$ labels among at least $M-O_G(k)$, so success has
probability at least $\exp(-C_4 k^2/M)$, bounded below. Distinct marked
edges then have distance at least eight. For a connected component $C$
of a non-increasing flip of size at most $N/2$, write $j$ for its
marked boundary count. If $j\ge2$, the radius-three balls in $C$ at
the corresponding endpoints are disjoint and have at least four vertices
each. Hence $|\partial C|\ge0.8|C|>2j$. For $j=1$ the same conclusion
holds for $|C|\ge3$, and for smaller sets the fresh-neighbour event ensures
that the marked endpoint in $C$ has distinct neighbours even when the base
has parallel edges. Thus $|\partial C|\ge d>2$ for a singleton and
$|\partial C|=2d-2>2$ for a pair. For $j=0$ use the positive boundary bound. Summing these
strict inequalities contradicts non-increase. For connectivity, a component of size at most $N/2$ would violate the
two boundary bounds above. Local convergence, power sums and pressure
in (a) follow by the $O_G(k)$ edits as in Proposition~\ref{prop:switch-combinatorics}(d).
Even $k$ are feasible by allocating $k/2$ marks of each colour to one edge. Only
events of probability tending to $0$ are transferred by \eqref{eq:cut-compare};
convergence in probability is such a statement, provided it holds uniformly over
allocations, which is how it is proved below.

\subsubsection*{Step 2: unequal colour classes}
Fix the allocation and write $\EE_*$; let $\theta=(z_i/N,f_f^\pm/N)$, so
$\|\theta\|=O(k/N)$, and let $s$ be the \emph{unweighted} average over the $2n$ colour
groups of the signed group magnetizations (so the uniform magnetization has $s=0$).
Write $M_{i,a}=M+az_i$ for the size of colour group $(i,a)$, $a=\pm1$.
For $f=ij$ let $m_{f,ab}$ count the pairs between groups $(i,a)$ and
$(j,b)$, and let $Q_{f,ab}$ be the two-endpoint polynomial with the
$l$-replica edge weight of \eqref{eq:sc-L0} and a variable at each
endpoint for each state. The type sum \eqref{eq:sc-types} now uses
multinomials with totals $M_{i,a}$ and the block polynomial
$\prod_{a,b}Q_{f,ab}^{m_{f,ab}}$. Indeed, order the labels of each
endpoint group uniformly, partition each ordering into the prescribed
cell sizes and match in order within cells. This samples the required
uniform matching, and the word count in Lemma~\ref{lem:sc-types} applies.

Use the free counts divided by $M$ as lattice coordinates, with grid
$M^{-1}\Z$ and group totals $M_{i,a}/M$. The logarithmic polynomial per
$M$ is $\sum_{a,b}(m_{f,ab}/M)\log Q_{f,ab}$. Both opposite-colour cells
have size $M-O(k)$ and together give full support in the four groups.
Thus their curvature and strict decay off the origin on the Fourier
torus in Lemma~\ref{lem:sc-block} remain uniform, even if some marked
cells are empty. The vertex Stirling factors are smooth in $M_{i,a}/M$
near $1$. For localization, take any convergent sequence of normalized
types as $\theta\to0$. The limiting upper bound on each block is at
most its unperturbed dual value: apply the coefficient bound at any
fixed real tilt, pass to the limit, then take the infimum over tilts.
The strict gap outside the box follows by compactness. This proves
the uniform reduction of Proposition~\ref{prop:switch-integral} with
the same amplitudes at $\theta=0$.

At the uniform BP point each edge has identical endpoint tilts.
The row and column sums of the colour cells are exactly the group
sizes, so every group has $d$ incident edge contributions per vertex.
Thus this point is stationary for every allocation with unchanged value.
The reduced one-replica free energy $f_\theta$ satisfies
\[
 f_\theta(0)=-p,\quad\partial_sf_\theta(0)=0,\quad
 f_\theta(s)-f_0(s)=\frac{\gamma k}{2N}s^2+O\Big(\frac kN\big(|\delta|+|h|^2+|hs|+|s|^2
 +\frac kN\big)|s|^2\Big),
\]
the coefficient $\gamma k/(2N)=\gamma\rho$ coming from the colour-symmetrized direction
$z=0$, $f^+=f^-$ and \eqref{eq:switch-first-order}. The odd part in $s$ need not vanish:
it carries a factor $h$ by spin-flip symmetry and starts at $s^3$ by
stationarity. For the two-replica remainder, at zero allocation the
product tilt is exact and the first variation in every feasible
direction is additive. Indeed each $\log Q_{f,ab}$ at a product tilt
splits into the two one-replica values, and the vertex entropies at
product marginals also add. For arbitrary small allocations with $s_1=0$,
the first replica has the same tilted marginal in every incident cell.
Averaging the product marginals over these cells therefore gives
the product of the averaged marginals. As in Step~4 of the proof of
Proposition~\ref{prop:switch-integral}, the product tilt is again exact
and the remainder and its first $s_1$-derivative vanish. Interchanging
the replicas gives the same assertion at $s_2=0$. Analyticity thus
bounds the remainder by $O((k/N)^2|s_1s_2|^2)$, equivalently
$O((k/N)^2|x_1x_2|^2)$ after the odd changes of coordinates below.

\subsubsection*{Step 3: positive amplitude}
For every allocation sequence with $k/(2\sqrt N)\to\ell_\infty$, Step~2 gives
$\EE_*\prod_iY(\tst+\lambda_i/\sqrt N,w_i/N^{1/4})\to u_l\prod_iF(a\lambda_i-E\ell_\infty-\Dc
w_i^2)$, $l=1,2$, and
$\EE_*Y_*^2/(\EE_*Y_*)^2\to u_2/u_1^2=\det(I-\tst^2\Bnb_{\Gh})^{-1/2}$, with
$Y_*=Y(\tst,0)$. This second moment is recovered by short cycles using only
bichromatic edges: for each cyclic non-backtracking word $c'$ of $\Gh$ (up to rotation
and reversal), the counts are asymptotically independent Poisson with means
$\lambda_{c'}$ under $\EE_*$ and $\lambda_{c'}(1+(-\tst)^{|c'|})$ under the size-biased
law $Y_*\dd\PP_*/\EE_*Y_*$. To see this, condition on the colour-and-spin
tables. The tables on opposite-colour edges, divided by $M$, concentrate
at $(1-\tst\sigma\sigma')/4$ with exponentially small tails outside any
fixed neighbourhood. Indeed the full table count uses the same factorials
as Lemma~\ref{lem:lat-types} with prescribed colour totals. After division
by $M$ in the logarithm, the entropy is continuous up to zero cells,
and the limiting functional on feasible tables is the unperturbed one
up to a constant. Its maximum is attained to $o(1)$ by taking nearly
equal spin counts in each group, filling the $O(k)$ marked slots first
and rounding the remaining positive two-by-two tables with their
prescribed margins. Uniqueness gives the gap. The factorial ratios of
Lemma~\ref{lem:lat-planted} now apply to the inserted edges, since only
opposite-colour cells are used and all their spin counts are of order
$M$ on the concentration event. The unweighted computation just uses
group sizes $M+O(k)$ and the prescribed colour totals.
As in the proof of Lemma~\ref{lem:amplitude}, $Y_*/\EE_*Y_*\Rightarrow W>0$ with the
law of the bipartite side, uniformly over allocations; in particular $Y_*$ and $1/Y_*$
are tight.

\subsubsection*{Step 4: the window (proof of (b))}
Applying Step~3 to a moving point, its conjugate and the base point,
\[
 \EE_*|Y(t,h)-Y_*F(T)/F(-E\ell_\infty)|^2\to0,\qquad T=a\lambda-E\ell_\infty-\Dc w^2.
\]
The sub-mean-value
inequality gives uniformity on compacts and Step~3 allows division by $Y_*$. This holds
for every allocation sequence, hence for $\mathbb Q_k$, hence for $\Pcut$ by
\eqref{eq:cut-compare}. Rouch\'e's theorem and the Cauchy derivative give $g(\ell_\infty)$ and
$q(\ell_\infty)$ as in Theorem~\ref{thm:switch-window}(b).

\subsubsection*{Step 5: zero measures and the avoidance of cancellations (proof of (c))}
Fix the allocation, $t=\tst$. Re-apply the quartic normal form to the even part of
$f_\theta(s)-f_\theta(0)$ only; the exponent per replica becomes
$N[-x^4+\tau_\theta(h)x^2+G_\theta(x,h)]$ with
\[
 \tau_\theta(h)=\tau_0(h)-Ek/(2N)+O\big((k/N)(|h|^2+k/N)\big),\qquad
 G_\theta(-x,h)=-G_\theta(x,h)=O\big((k/N)|h||x|^3\big).
\]
\begin{lemma}\label{lem:cut-odd}
$NG_\theta(x,h)=\iota\,\mathcal H(x,h)+O\big((k^2/N)|h||x|^3\big)$, where
$\iota=\sum_i z_i\in\Z$ is half the difference of the two colour-class sizes and $\mathcal H=O(hx^3)$ is a holomorphic function that
depends neither on the allocation nor on $N$. Consequently, with
$x_0(h)^2=\tau_0(h)/2$ and $\mathsf L(h)=\mathcal H(x_0(h),h)=O(h^4)$, for $|h|^2\ge C_5 k/N$ with $C_5$ sufficiently large, the odd exponent at
the two saddle points $\pm x_b$, $x_b^2=\tau_\theta(h)/2$ (choose $x_b$ near $x_0$), equals
$\pm\iota\mathsf L(h)+O(|h|^2)$.
\end{lemma}
\begin{proof}
At zero allocation and fixed $s$, the transverse stationary table is constant on each
colour class (by regularity of $G$ the vertex gradients coincide within a class), and
so are the edge tilts. Differentiating the counting formula at this table, the
coefficient of $z_i/N$ is independent of $i$ and that of $f_f^\pm/N$ is independent of
$f$. The colour swap changes the sign of $s$ and of $z$ and exchanges $f^+,f^-$, so the
part odd in $s$ involves only the swap-odd combinations $\sum_iz_i$ and
$\sum_f(f_f^+-f_f^-)=d\sum_iz_i$ (sum \eqref{eq:cut-alloc} over $f$). Since the odd
part vanishes identically at zero allocation, the change of the even coordinate does
not contribute at first order. In the stated range $|x_b|=O(|h|)$ and
$x_b-x_0=O(k/(N|h|))$ for $h\ne0$. Use $\mathcal H_x=O(hx^2)$,
$|\iota|=O(k)$ and $k^2/N=O(1)$. This covers all sufficiently large
$|T|$ below, since $\sqrt N|\tau_\theta(h)|\le C(\sqrt N|h|^2+k/\sqrt N)$.
\end{proof}

Let $T=\sqrt N\tau_\theta(h)$, $V_N=Y_*/F(T(0))$ (tight with tight inverse), and
$A_N(h)=\iota\mathsf L(h)$ for $|\arg T|<\pi/4$, $A_N=0$ otherwise. On the rotated
contour $x=e^{\ii\arg(T)/2}q$ inside the sector, the even part has the two saddles
$\pm x_b$, each contributing $F(T)/2$, and the odd part may be frozen at its saddle
values. In fact, for $q,q_b\ge0$ the radial distances on one half-contour and
$B=\sqrt N|q^2-q_b^2|$, the even part drops by at least $c_\delta B^2$,
while the odd exponent varies by at most $C|h|(q+q_b)B$ since
$N\partial_xG_\theta=O(k|h||x|^2)$ and $k=O(\sqrt N)$.
For clarity, $q_b^2=|T|/(2\sqrt N)$. For every fixed $m\ge0$ and $c>0$,
\[
 N^{1/4}\int_0^\infty (1+B)^m e^{-cB^2}\dd q
 \le C_{m,c}(1+|T|)^{-1/2}.
\]
Indeed, with $v=N^{1/4}q$ and $b=\sqrt{|T|/2}$ one has
$B=|v^2-b^2|\ge b|v-b|$ for $b\ge1$, and quartic decay for $v\ge2$ when $b<1$.
By \eqref{eq:zeros-F-asym}, after restoring $e^{\operatorname{Re}(T^2)/4}$
this bound is $O_\delta(|F(T)|)$. Since $q\le q_b+N^{-1/4}\sqrt B$
and $q_b=O(|h|)$, the exponential of the odd variation is absorbed by
half the Gaussian decay, up to a constant. Using $|e^v-1|\le|v|e^{|v|}$
therefore costs $O_\delta(|h|+N^{-1/4})$ after division by $F(T)$
and the individual phase. The same estimate holds for an insertion of $|x|$.
Outside the sector choose a rotation with real exponent at most
$-c_\delta N(q^4+|\tau_\theta|q^2)$. The odd term is absorbed here as well:
with $v=N^{1/4}q$ it is $O(N^{-1/4}|h|v^3)$, and the absolute integral in
$v$ is $O_\delta((1+|T|)^{-1/2})$ even with a fixed polynomial weight.
At the reference field $0$, $T(0)$ stays in a compact real interval,
$F(T(0))$ is bounded below and the odd term vanishes.

Apply these estimates in each variable of the second moment, including
the mixed moment with $V_N$. The smooth amplitude can be replaced by
$u_2$ at the stated cost. Since $k^2/N=O(1)$, the extra factor
$e^{N\mathcal R_2}-1$ is $O(|x_1x_2|^2)$ on the local box.
The constant terms cancel in the squared difference, giving, at angular
distance $\ge\delta$ from $\arg T=\pm\pi/4$ and for $|T|$ large,
\begin{equation}\label{eq:cut-cosh}
 \EE_*\Big|\frac{Y(\tst,h)}{F(T)}-V_N\cosh A_N(h)\Big|^2\le
 C_\delta(|h|+N^{-1/4})e^{2|\operatorname{Re}A_N(h)|}.
\end{equation}
The hyperbolic cosine records a possible cancellation between the two saddle
contributions; it vanishes when $A_N\in\ii(\pi/2+\pi\Z)$, and indeed such cancellations
produce zeros on the imaginary axis (Section~\ref{sec:cuts}). The argument below
obtains the limit of the logarithmic potential without excluding them individually.

Let $R=1$ (fixed disc) or $R\to0$ with $K=NR^4\to\infty$, $h=Rw$,
$S_N(w)=\tau_\theta(Rw)/R^2\to S$ ($S=\tau_0(w)$, resp.\ $-\Dc w^2$), and
$u_N=K^{-1}\log|Y(\tst,Rw)|$, $u=\Ucal(S)$.

\emph{Upper bound.} On compact sets, $\sup(u_N-u)_+\to0$ in probability: on the rotated
contours of Theorem~\ref{thm:zeros-even} (including the boundary directions),
put $x=Rv$ after rotation. The odd part is
$O(K(k/N)|w||v|^3)=o(K)$ for bounded $v$ and is absorbed by the quartic decay for large
$v$; $e^{N\mathcal R_2}$ is bounded; so
$\EE_*|Y|^2\le K^{O(1)}\exp(2K(\Ucal(S_N)+\epsilon|S_N|^2+o(1)))$, and the sub-mean-value
inequality, a finite covering, Markov's inequality and $\epsilon\downarrow0$ conclude.
Note also $|A_N|=O(kR^4)=o(K)$.

\emph{Lower bound at one point per component.} Outside the origin and the four boundary
arcs, $u$ is harmonic on each of four components, each containing a short open segment
from the origin in a fixed direction (shrink the fixed disc if necessary). Choose in
each component a direction at positive angle from the boundary and, if $\mathsf L\not
\equiv0$ and the component is one where $A_N\ne0$, such that the leading term
$c_{\mathsf L}h^{m}$ of $\mathsf L$ is not purely imaginary along it. This choice is
made once, since $\mathsf L$ is independent of the allocation and of $N$. Because
$\iota$ is real, along the segment either $A_N=0$ or
$|\operatorname{Re}A_N|\ge c_5|A_N|$ for all small fixed $w\ne0$ and large $N$. On the
closed double sector $\{|\operatorname{Re}z|\ge c_5|z|\}$ the function $\cosh$ has no
zero and $|\cosh z|e^{-|\operatorname{Re}z|}\to\frac12$ at infinity, so
\begin{equation}\label{eq:cut-cosh-lower}
 |\cosh A_N(Rw)|\ge c_4e^{|\operatorname{Re}A_N(Rw)|}\qquad\text{on the segment.}
\end{equation}
Given $\alpha>0$ choose $v_\alpha>0$ with $\PP_*(V_N\ge v_\alpha)\ge1-\alpha$, then a
fixed point $w_0\ne0$ on the segment, so close to $0$ that (by
\eqref{eq:cut-cosh}, \eqref{eq:cut-cosh-lower} and Markov's inequality, the constant
$C_\delta$ being fixed once the direction is fixed)
$|Y(\tst,Rw_0)|\ge\frac12c_4v_\alpha|F(T)|e^{|\operatorname{Re}A_N|}
\ge\frac12c_4v_\alpha|F(T)|$ with probability $\ge1-2\alpha$ for all large $N$. Since
$K^{-1}\log|F(T)|\to u(w_0)$ by the asymptotics of $F$, for every $\varepsilon>0$ we
get $u_N(w_0)\ge u(w_0)-\varepsilon$ with probability $\ge1-2\alpha-o(1)$.

\emph{Propagation within the component.} On the event of the upper bound,
$v=u+\varepsilon-u_N\ge0$ is superharmonic on a neighbourhood of a chain of discs of
radius $r_0$ joining $w_0$ to a given compact subset of the component, with consecutive
centres at distance $\le r_0/2$. For $y$ in one disc, the disc of radius $3r_0$ around
$y$ contains the next disc, so $v(y)\ge\frac19\,\mathrm{avg}_{\mathrm{next}}v$;
averaging over $y$ and iterating, $\int_{\mathrm{compact}}v\le C_{\mathrm{chain}}
v(w_0)\le2C_{\mathrm{chain}}\varepsilon$. Choosing $\alpha$, then $w_0$ and the chain,
then $\varepsilon$, gives $u_N\to u$ in $L^1$ on compact subsets of each component, in
probability.

\emph{Conclusion.} Passing to a subsequence along which
$\sum\EE_*\int_{K_j}\min(1,|u_N-u|)<\infty$ for an exhausting sequence of compacts, we
obtain convergence in probability at almost every fixed point; the boundary arcs and the
origin have measure zero. Together with the uniform upper bound, the logarithmic
convergence lemma (Lemma~\ref{lem:zeros-logconv}) gives $u_N\to u$ in $L^1_{\mathrm{loc}}$
on the whole disc, along the original sequence by the subsequence principle. The
distributional Laplacian gives (c); pulling back the density $y\dd y/(4\pi)$ on the
half-lines $\arg T=\pm\pi/4$ by $-\Dc w^2$ gives the count and the directions. Since the
allocation sequence was arbitrary, the convergence is uniform over allocations and
transfers to $\Pcut$ by \eqref{eq:cut-compare}. \qed

\section{Cuts and the imaginary axis}\label{sec:cuts}

We continue with the conditioned law $\Pcut$ of
Definition~\ref{def:cut}, abbreviated to $\PP_k$. The cost $k=b(H)$ is
the number of edges left uncut by a maximum cut. Throughout this section
$k=O(\sqrt N)$ is feasible, meaning that the conditioning event has
positive probability. Theorem~\ref{thm:cut-sqrt} gives the critical
window when $k/(2\sqrt N)\to\ell_\infty$.

What can the zeros tell us about the sizes of the two sides of the cut?
Their imbalance has no effect on the limiting critical function.
Yet when $k\to\infty$ it produces a family of zeros \emph{exactly} on
the imaginary $h$-axis, or equivalently on the unit circle in the
activity $\zeta=e^{2h}$. In a fixed small disc they number
$O_\PP(\sqrt k)=o_\PP(N)$ and hence contribute no mass in the limit
of the normalized measure. Their positions reveal the imbalance,
which in turn controls the gap between the maximum cut and the
maximum bisection.

Unless otherwise specified we take $M\to\infty$ under $\PP_k$ and
count zeros with multiplicity.

\subsection{Setting and the odd phase}\label{sec:cuts-setting}

Fix $G$ as in Section~\ref{sec:laws}: finite, connected, non-bipartite,
$d$-regular and loopless, $d\ge3$, $n=|V(G)|$, $m=|E(G)|=dn/2$, parallel
edges distinct.  Let $H$ be a lift under $\lawA$ (so $N=2nM$).  For
$\chi\colon V(H)\to\{\pm1\}$ call an edge \emph{marked} (monochromatic)
if $\chi$ is constant on it, and put
\[
 b(H)=\min_\chi\#\{\text{marked edges}\}=|E(H)|-\operatorname{MaxCut}(H),
 \qquad
 \iota(\chi)=\tfrac12\sum_{v\in V(H)}\chi_v .
\]
A colouring is \emph{optimal} if it attains $b(H)$. The two classes have
sizes $N/2+\iota(\chi)$ and $N/2-\iota(\chi)$. Even for a connected lift,
different optimal colourings can give different values of $|\iota|$
(Figure~\ref{fig:imbalance}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
  \foreach \offset/\flip in {0/0,7.2/1}{
    \begin{scope}[xshift=\offset cm]
      \foreach \sign/\pair/\rest in {-1/plus/minus,1/minus/plus}{
        \begin{scope}[xscale=\sign]
          \coordinate (a) at (0.52,.72);
          \coordinate (b) at (0.52,-.72);
          \coordinate (c) at (1.93,1.12);
          \coordinate (d) at (1.93,-1.12);
          \coordinate (e) at (2.76,0);
          \draw[wire] (a)--(c)--(b)--(d)--(a);
          \draw[marked] (c)--(d);
          \ifnum\numexpr\sign-\flip\relax=-2
            \draw[wire] (c)--(e)--(d);
            \draw[marked] (a)--(e)--(b);
            \node[plus] at (e) {};
          \else
            \draw[wire] (a)--(e)--(b);
            \draw[marked] (c)--(e)--(d);
            \node[\rest] at (e) {};
          \fi
          \foreach \p in {a,b}{\node[\pair] at (\p) {};}
          \foreach \p in {c,d}{\node[\rest] at (\p) {};}
        \end{scope}
      }
      \foreach \y in {-.72,.72}{\draw[wire] (-.27,\y)--(.27,\y);}
      \node at (0,-1.82) {\ifnum\flip=0 $5+5$, $\iota=0$\else $6+4$, $\iota=1$\fi};
    \end{scope}
  }
\end{tikzpicture}
\caption{Two maximum cuts of the same two-sheeted lift of $K_5$. In each panel
two copies of $K_5$ are joined by switching the lifts of a single
edge. Filled and open vertices indicate the $+$ and $-$ classes.
Each copy of $K_5$ with that edge removed contributes at most six cut
edges. Both colourings cut six on each side and both joining edges,
leaving six marked edges (dashed). Flipping the leftmost vertex changes
the imbalance while preserving this optimum.}
\label{fig:imbalance}
\end{figure}

We write
\[
 \PP_k=\Pcut=\lawA(\,\cdot\mid b(H)=k),\qquad
 W_k(H)=\#\{\chi:\ \text{exactly $k$ marked edges}\},
\]
and $\mathbb Q_k$ for the uniform law on pairs $(H,\chi)$ with exactly $k$
marked edges, where $H$ is weighted by $\lawA$.  As in
Section~\ref{sec:switch}, an \emph{allocation} records $n_{i,\pm}=M\pm z_i$
vertices of colour $\pm$ in the fibre of $i\in V(G)$ and $f_e^\pm$ marked
edges of colour $\pm$ over $e\in E(G)$; then
$z_i+z_j=f_e^+-f_e^-$ for $e=ij$, $\sum_e(f_e^++f_e^-)=k$, $\iota=\sum_i
z_i$, and the vector $(z_i)$ is determined by $f$ because $G$ is
connected and non-bipartite.  Given an allocation and the colouring of each fibre, the
edges are independent uniform bijections with the prescribed colour table;
we write $\PP_*$ for this law.

\paragraph{Inputs from the conditioned law.}
The Ising model has all couplings $J<0$ with $\tanh J=-\tst$, $\tst=1/(d-1)$,
and common complex field $h$. We use three facts from
Section~\ref{sec:switch}. The first transfers estimates from coloured
pairs to conditioned graphs. The second identifies the even parameter
$\tau_\theta$ that sets the critical scale for an allocation $\theta$.
The third separates the random amplitude $V_N$ from the interference of
the two stationary points. On the imaginary axis this interference
turns $\cosh(\iota\mathsf L(h))$ into a cosine, whose zeros we will count.
The estimates for fixed allocations are uniform for $k\le C\sqrt N$.
\begin{enumerate}
\item[(S1)] (Comparison, \eqref{eq:cut-compare}.)  $c\,\EE W_k\le\lawA(b=k)\le\frac12\EE W_k$ for a
  constant $c=c(G,C)>0$. Hence graph events of $\mathbb Q_k$-probability
  $o(1)$ have $\PP_k$-probability $o(1)$.
\item[(S2)] (Even and odd parts, Lemma~\ref{lem:cut-odd}.)  After the even change of coordinates of
  Section~\ref{sec:switch}, the one-replica exponent is
  $N[-x^4+\tau_\theta(h)x^2+G_\theta(x,h)]$ with
  $\tau_\theta(h)=\tau_0(h)-Ek/(2N)+O((k/N)(|h|^2+k/N))$, $\tau_0(h)=-Dh^2+O(h^4)$,
  and, for $|T|=\sqrt N|\tau_\theta(h)|$ sufficiently large,
  the odd exponent evaluated at the two non-zero stationary points
  $\pm x_b$ of the even part equals $\pm\iota \mathsf L(h)+O(|h|^2)$, where $\mathsf L$ is
  a holomorphic function independent of the allocation.
\item[(S3)] (Sector approximation, \eqref{eq:cut-cosh}.)  With $Y(h)=N^{-1/4}e^{-Np(h)}Z_H(h)$,
  $T=\sqrt N\tau_\theta(h)$ and $V_N=Y(0)/F(T(0))$ (so $V_N,1/V_N$ are tight),
  in the sector $|\arg T|<\pi/4-\delta$, $|T|$ large,
  $Y(h)/F(T)-V_N\cosh(\iota \mathsf L(h))$ is small in mean square, with a mean-square error
  $O(|h|+N^{-1/4})\,e^{2|\operatorname{Re}\iota \mathsf L(h)|}$. This is an absolute error bound after removing the exponential
  envelope. It remains valid where the two terms in the hyperbolic cosine cancel.
\end{enumerate}

\begin{lemma}[odd phase]\label{lem:cuts-phase}
On the branch with $a_+'(0)=e^{\ii\pi/3}$ (notation below),
\begin{equation}\label{eq:cuts-L}
 \mathsf L(h)=-\ii\alpha h^4+\ii\alpha b_6h^6+O(h^8),\qquad
 \alpha=\tfrac{\sqrt3}{4}(1-\tst)^2(1+\tst),\quad
 b_6=\tfrac{4}{15}(1+\tst^2).
\end{equation}
The function $\varphi(y)=\ii \mathsf L(\ii y)=\alpha y^4(1+b_6y^2+O(y^4))$ is real
and even on the real axis, strictly increasing on a small interval
$(0,r_*]$, and injective on a thin sector around $(0,r_*]$.  The other
branch gives $-\mathsf L$.
\end{lemma}

\begin{proof}
At zero allocation the stationary table of the coloured one-replica
problem is uniform within each colour class; write the normalized end
weight of colour $\pm$ as $(1+a_\pm\sigma)/2$.  The two belief-propagation
equations read
\[
 \atanh a_\pm=h-(d-1)\atanh(\tst a_\mp).
\]
Differentiating the stationary exponent in the allocation, the coefficient
of one extra vertex of colour $\pm$ is $\log B_\pm-d\log(1-\tst a_+a_-)$,
with $B_\pm=\sum_\sigma e^{h\sigma}(1-\tst a_\mp\sigma)^d$, and the coefficient
of an edge with colours $(u,v)$ is $\log(1-\tst a_ua_v)$.  Since the
displacements of the two colour classes are $\pm\iota$ and
$\sum_e(f_e^+-f_e^-)=d\iota$, the part odd under colour exchange is
$\iota$ times
\begin{gather*}
 \mathsf L(h)=\log\frac{B_+}{B_-}+\frac d2\log\frac{1-\tst a_+^2}{1-\tst a_-^2}
     =\ell(a_+)-\ell(a_-),\\
 \ell(u)=\tfrac12\bigl[-(d-1)\log(1-\tst^2u^2)-\log(1-u^2)+d\log(1-\tst u^2)\bigr],
\end{gather*}
using $B_\pm=2(1-\tst^2a_\mp^2)^{(d-1)/2}(1-\tst a_+a_-)(1-a_\pm^2)^{-1/2}$.
The $u^2$-coefficient of $\ell$ is
$\frac12((d-1)\tst-1)(\tst-1)=0$ and the $u^4$-coefficient is
$\frac14(1-\tst)^2(1+\tst)=\alpha/\sqrt3$.  The linearized BP system is
degenerate: both equations give $a_++a_-=h+O(h^3)$.  The branch is fixed
by the staggered magnetization of Section~\ref{sec:switch},
$2s=(1+\tst)(a_+-a_-)/(1-\tst a_+a_-)$ with
$s=\ii\sqrt{B_0/(2c_0)}\,h+O(h^3)=\ii\frac{\sqrt3}{2}(1+\tst)h+O(h^3)$;
hence $a_+-a_-=\ii\sqrt3\,h+O(h^3)$ and $a_\pm=e^{\pm\ii\pi/3}h+O(h^3)$.
Then $\mathsf L=\frac{\alpha}{\sqrt3}(e^{4\ii\pi/3}-e^{-4\ii\pi/3})h^4+O(h^6)=-\ii\alpha
h^4+O(h^6)$.  For the sixth order write $a_\pm=c_\pm h+u_\pm h^3+O(h^5)$,
$c_\pm=e^{\pm\ii\pi/3}$.  The cubic term of the sum of the BP equations and
the quintic term of their difference give
$u_++u_-=(1+\tst^2)/3$ and $u_+-u_-=-\ii\sqrt3(1+\tst^2)/15$.  Since the
$u^2$-coefficient of $\ell$ vanishes and $c_+^6=c_-^6$, the $h^6$-term of
$\mathsf L$ comes from the quartic term of $\ell$ only, which with $c_\pm^3=-1$
gives $\ii\alpha b_6h^6$.  Spin flip makes $a_\pm$ odd in $h$, and the two
branches are exchanged by complex conjugation; hence $\varphi$ is real and
even.  Injectivity follows from the holomorphic coordinate
$(\varphi/\alpha)^{1/4}=y(1+O(y^2))$.
\end{proof}

The tree threshold $(d-1)\tst=1$ makes the coefficient of $u^2$
in $\ell$ vanish. This explains the fourth power in the phase. Indeed, on
the imaginary axis the factor in (S3) is
\[
 \cosh(\iota\mathsf L(\ii y))=\cos(\iota\varphi(y)),
 \qquad \varphi(y)\sim\alpha y^4 .
\]
Its first cancellation occurs when $|\iota|\varphi(y)=\pi/2$.
We will see that $|\iota|$ is typically of order $\sqrt k$ as $k\to\infty$.
This gives the scale $y\asymp k^{-1/8}$ for the first imaginary zero.
Theorem~\ref{thm:cuts-nearest} makes this argument precise for the
partition function itself.

\subsection{Imbalance and multiplicity of optimal colourings}
\label{sec:cuts-colourings}

The conditioning $b(H)=k$ interacts with two different features of the
optimal colourings: their \emph{number} (multiplicity) and their
\emph{imbalance} $\iota$.  We estimate the two contributions separately.

\begin{proposition}[lattice count and imbalance]\label{prop:cuts-lattice}
Let $k\to\infty$, $k=O(\sqrt N)$, and let $U\subset\R^{2m}$ be the space of
$x=(x^+,x^-)$ with $\bone^{\mathsf T}x=0$ and $x^+-x^-\in S^{\mathsf
T}\R^n$, where $S$ is the unsigned $n\times m$ incidence matrix of $G$;
let $\Lambda\subset U$ be the lattice of integral displacements of
feasible allocations.  Then, under $\mathbb Q_k$,
\begin{equation}\label{eq:cuts-clt}
 \frac{f-\frac{k}{2m}\bone}{\sqrt k}\Rightarrow
   \mathcal N_U\bigl(0,(2m)^{-1}I_U\bigr),\qquad
 \frac{d\,\iota}{\sqrt k}\Rightarrow\mathcal N(0,1),
\end{equation}
and
\begin{equation}\label{eq:cuts-EW}
 \EE_{\lawA}W_k\sim\binom{2M}{M}^{n-m}\frac{(2mM)^k}{k!}\,
   \kappa_G\Bigl(\frac{m}{\pi k}\Bigr)^{(m-n)/2}
   \exp\Bigl(-\frac{k^2}{dN}\Bigr),
\end{equation}
where $A_G$ is the adjacency matrix of $G$ and
\begin{equation}\label{eq:cuts-kappa}
 \kappa_G=\frac{\sqrt{2m}}{\operatorname{vol}_U(\Lambda)}
   =\frac{\gcd(2,d)}{2^{(m-n)/2}\sqrt{\det(dI+A_G)}} .
\end{equation}
\end{proposition}

\begin{proof}
See Appendix~\ref{app:sc}, Section~\ref{sec:sc-lattice}. The weight of one allocation is computed
exactly (Lemma~\ref{lem:sc-alloc}); the remaining sum is $(2mM)^k/k!$ times the probability that a
multinomial with $2m$ equally likely cells lands on one coset of $\Lambda$, which is evaluated by a
local limit theorem and a Riemann sum.
\end{proof}

The covolume in \eqref{eq:cuts-EW} was checked independently for $K_4$,
$K_5$, the Petersen graph and the triangle with doubled edges.  It should
be compared with Greenhill, Janson and Ruci\'nski
\cite[arXiv v3, Lemma~3.3(i)]{greenhillEtAl2009lifts}, where the
perfect-matching difference lattice of a connected non-bipartite loopless
multigraph (the integer kernel of $S$, of rank $m-n$) has covolume
$\sqrt{\det(D_G+A_G)}/2$; here the lattice is different (the colour
difference is restricted to $S^{\mathsf T}\Z^n$ and the total is fixed),
but the same determinant appears.  Their Theorem~2.3 is a general Laplace
formula for such lattice sums; we used the direct Stirling estimate above.

\begin{proposition}[multiplicity of optimal colourings]
\label{prop:cuts-multiplicity}
Let $k\to\infty$, $k=O(\sqrt N)$, and along a subsequence $k^2/N\to\lambda$.
Under $\mathbb Q_k$ let $A$ be the number of pairs of distinct marked edges
sharing a vertex and $B'$ the number of simple paths
marked--unmarked--marked.  Then, independently of the Gaussian limit in
\eqref{eq:cuts-clt},
\begin{equation}\label{eq:cuts-poisson}
 (A,B')\Rightarrow
 \operatorname{Pois}\Bigl(\frac{2(d-1)}{d}\lambda\Bigr)\otimes
 \operatorname{Pois}\Bigl(\frac{2(d-1)^2}{d}\lambda\Bigr),
\end{equation}
and with $\mathbb Q_k$-probability $1-o(1)$
\begin{equation}\label{eq:cuts-weight}
 \frac{\bone_{\{b=k\}}}{W_k}=\frac12\times
 \begin{cases}\bone_{\{A=0\}}\,2^{-B'},& d=3,\\
              2^{-A},& d=4,\\
              1,& d\ge5.\end{cases}
\end{equation}
Consequently
\begin{equation}\label{eq:cuts-Pbk}
 \lawA(b=k)\sim\frac12\binom{2M}{M}^{n-m}\frac{(2mM)^k}{k!}\,\kappa_G
 \Bigl(\frac{m}{\pi k}\Bigr)^{(m-n)/2}\exp\Bigl(-\beta_d\frac{k^2}{N}\Bigr)
\end{equation}
with $\beta_3=3$, $\beta_4=1$ and $\beta_d=1/d$ for $d\ge5$.
\end{proposition}

\begin{proof}
See Appendix~\ref{app:sc}, Section~\ref{sec:sc-lattice}: factorial moments for the Poisson limits
(overlapping copies are unions with a cycle or with three marked edges), and a classification of the
components of non-increasing flips using the expansion events of Step~1 of the proof of
Theorem~\ref{thm:cut-sqrt}.
\end{proof}

\begin{remark}[the two contributions]\label{rem:cuts-two-contributions}
In \eqref{eq:cuts-Pbk} the Gaussian factor $\exp(-k^2/(dN))$ comes from the
\emph{lattice of allocations}, i.e.\ from the imbalance $\iota$ and the
fluctuation of the colour table, while the additional factor
$\exp(-(\beta_d-1/d)k^2/N)$ is the \emph{multiplicity} correction of
\eqref{eq:cuts-weight}; for $d\ge5$ there is none.  Neither factor affects
the imbalance itself: by \eqref{eq:cuts-weight} the weight is a bounded
function of $(A,B')$, which is asymptotically independent of $\iota$, so
\eqref{eq:cuts-clt} persists under $\PP_k$ with a uniformly chosen optimal
colouring.  Figure~\ref{fig:imbalance} illustrates why one must specify a choice
of colouring at finite $N$. Here any two optimal colourings differ
(up to global exchange) in $O_\PP(1)$ vertices. This ambiguity disappears
on the scale $\sqrt k$ as $k\to\infty$, giving
\begin{equation}\label{eq:cuts-zeta-law}
 \frac{d\,s_H}{\sqrt k}\Rightarrow|Z|,\qquad Z\sim\mathcal N(0,1),
 \qquad s_H=|\iota(\chi)|\ \text{for any optimal }\chi,
\end{equation}
under $\PP_k$.  We do not claim a centred normal law for a signed choice.
Note also that \eqref{eq:cuts-Pbk} is exponentially small in $N$ (the factor
$\binom{2M}{M}^{n-m}$ with $m>n$): the conditioning is on a rare event.
\end{remark}

\subsection{Zeros on the imaginary axis}\label{sec:cuts-imaginary}

For $y>0$ let $y_{j,H}$ be the $(j+1)$-st smallest $y$ with $Z_H(\ii y)=0$
($+\infty$ if there is none), and $n_I(r)=\#\{j:y_{j,H}\le r\}$, both with
multiplicity.  In the activity, $h=\ii y$ is the unit circle $|\zeta|=1$.
Recall the scale of the planar zeros: the nearest zero of $Z_H$ in the
whole plane is at distance of order $N^{-1/4}$ (Theorem~\ref{thm:C}, and
its conditioned analogue in Section~\ref{sec:switch}).

\begin{theorem}[nearest imaginary zeros]\label{thm:cuts-nearest}
Let $k\to\infty$ with $k=O(\sqrt N)$, and let $Z\sim\mathcal N(0,1)$.
Under $\PP_k$, for every fixed $J$, jointly with the same $Z$,
\begin{equation}\label{eq:cuts-nearest}
 \Bigl(\frac{d\,s_H}{\sqrt k},\ \bigl(k^{1/8}y_{j,H}\bigr)_{0\le j\le J}\Bigr)
 \Rightarrow
 \Bigl(|Z|,\ \Bigl(\Bigl[\frac{(j+\frac12)\pi d}{\alpha|Z|}\Bigr]^{1/4}\Bigr)_{0\le j\le J}\Bigr).
\end{equation}
With high probability these zeros are simple, and $s_H^{1/4}y_{j,H}\to
((j+\frac12)\pi/\alpha)^{1/4}$ in probability.  If $k/(2\sqrt N)\to\ell_\infty$,
then jointly with \eqref{eq:cuts-nearest} the function
$Y_H(\tst+\lambda/\sqrt N,w/N^{1/4})$ of Section~\ref{sec:switch}
converges in distribution locally uniformly to $u_1WF(a\lambda-E\ell_\infty-Dw^2)$ with the
positive cycle product $W$ independent of $Z$. Here $u_1$ is the
one-replica constant of Proposition~\ref{prop:switch-integral} and
$W$ is the product in Lemma~\ref{lem:amplitude}, both for $\Gamma=\Gh$.

In the separate case where $k$ stays bounded,
for every $r_N\to0$ there is with high probability no zero on
$\{\ii y:0<y\le r_N\}$.
\end{theorem}

For $k\asymp\sqrt N$ the first imaginary zero is at distance of order
$N^{-1/16}\gg N^{-1/4}$: it is far outside the critical window.

\begin{proof}
\emph{Fixed allocation.}  Put $r=|\iota|^{-1/4}$ with $|\iota|\to\infty$, so
$r\to0$ and $Nr^4\to\infty$.  For $w$ in the two open sectors
$|\arg(-w^2)|<\pi/4$, $\sqrt N\tau_\theta(rw)\sim-D\sqrt Nr^2w^2$ tends to
infinity inside the sector of (S3), so $F(T)\ne0$ eventually, while
$\iota \mathsf L(rw)=-\ii\alpha\operatorname{sgn}(\iota)w^4+O(r^2)$ by
\eqref{eq:cuts-L}.  Since $\cosh$ is even, (S3), the sub-mean-value
inequality and tightness of $1/V_N$ give
$Y(rw)/(V_NF(T(rw)))\to\cos(\alpha w^4)$ uniformly on compacts, in
probability.  On the positive imaginary axis the limit zeros are $\ii c_j$,
$c_j=((j+\frac12)\pi/\alpha)^{1/4}$, all simple.  By Rouch\'e's theorem
each small disc around $\ii c_j$ contains exactly one zero with high
probability; choosing the disc symmetric under $h\mapsto-\bar h$ and using
$Z_H(-\bar h)=\overline{Z_H(h)}$, this zero lies exactly on the imaginary
axis.

\emph{No smaller zeros.}  Along a subsequence $k/(2\sqrt N)\to\ell_\infty$.  The
critical-window limit $F(-E\ell_\infty+Dv^2)$ is positive for real $v$, so for a
slowly growing $L_N$ there is no zero with $0\le y\le L_NN^{-1/4}$, and
$L_NN^{-1/4}=o(r)$.  The range $L_NN^{-1/4}\le y\le\eps r$ is covered by
dyadic intervals $[u,2u]$, each by a fixed number of discs of radius
proportional to $u$ inside the sector.  There $|\iota \mathsf L|\le C\eps^4$, so
$|\cosh(\iota \mathsf L)|\ge\frac12$, while the mean-square error of (S3) on such a
disc is $O(u+N^{-1/4})$; summing over the dyadic scales gives
$O(r+N^{-1/4}\log N)=o(1)$.  Hence $|\iota|^{1/4}y_{j,H}\to c_j$ for every
fixed $j$.  If $|\iota|$ stays bounded the same argument with $\eps r$
replaced by $r_N$ excludes all zeros in $(0,r_N]$.

\emph{Transfer.}  Under $\mathbb Q_k$, \eqref{eq:cuts-clt} gives
$|\iota|\to\infty$ in probability, and the fixed-allocation statement holds
uniformly over allocations with $|\iota|$ above a slowly growing threshold.
By Proposition~\ref{prop:cuts-multiplicity} the reweighting to $\PP_k$ with
a uniform optimal colouring has bounded density; zeros depend on $H$ only,
and changing the optimal colouring changes $|\iota|$ by $O_\PP(1)$.  With
\eqref{eq:cuts-zeta-law} this gives \eqref{eq:cuts-nearest}.  For the joint
statement with $W$, add finitely many short bichromatic cycles to the
factorial moments of Proposition~\ref{prop:cuts-multiplicity}: disjoint
terms factorize. An overlap component containing a cycle and a mark has
$e'\ge v$ and $j\ge1$, and two distinct intersecting cycles give
$e'>v$, so these terms vanish. Thus in any joint subsequential limit
the cycle counts are independent of the Gaussian imbalance and the
Poisson counts used for reweighting. By the conditional-expectation
argument in the proof of Lemma~\ref{lem:amplitude}, the limiting normalized amplitude is
almost surely the product $W$ of these cycle counts. Weighting by
\eqref{eq:cuts-weight} preserves its law and independence from the
imbalance. The window approximation of Section~\ref{sec:switch}
holds in probability under the same bounded change of law.
\end{proof}

Thus the imbalance can be read off from the spectrum on the unit circle:
$\alpha s_Hy_{0,H}^4\to\pi/2$ in probability.  The next theorem counts the
imaginary zeros up to a fixed radius, uniformly, and identifies them up to
index $o(\sqrt k)$.

\begin{theorem}[counting imaginary zeros]\label{thm:cuts-counting}
Let $k\to\infty$, $k\le C\sqrt N$.  Under $\PP_k$ there is $r_*>0$ such that
\begin{equation}\label{eq:cuts-count}
 \sup_{0\le r\le r_*}\Bigl|n_I(r)-\frac{s_H\varphi(r)}{\pi}\Bigr|=O_\PP(1),
\end{equation}
and for every integer sequence $0\le J_N=o(\sqrt k)$
\begin{equation}\label{eq:cuts-index}
 \max_{0\le j\le J_N}\bigl|s_H\varphi(y_{j,H})-\pi(j+\tfrac12)\bigr|\tocP0 ,
\end{equation}
all these zeros being simple with high probability (on the exceptional
event that some of them do not exist the error is $+\infty$).  In
particular:
\begin{enumerate}
\item[(i)] if $R_N\to0$ and $\sqrt kR_N^4\to\infty$, then
  $n_I(R_N)/(\sqrt kR_N^4)\Rightarrow\alpha|Z|/(\pi d)$; the planar count
  in the same disc is $\sim D^2NR_N^4/(2\pi)$, so the imaginary axis carries
  a fraction of order $\sqrt k/N$;
\item[(ii)] if $j=j_N\to\infty$, $j=o(\sqrt k)$, then
  $\frac{4\alpha s_Hy_{j,H}^3}{\pi}(y_{j+1,H}-y_{j,H})\tocP1$ and
  $y_{j,H}/(y_{j+1,H}-y_{j,H})\sim4j$ in probability;
\item[(iii)] with $p_j=\pi(j+\frac12)$, in the range \eqref{eq:cuts-index},
  \begin{equation}\label{eq:cuts-sixth}
   \alpha s_Hy_{j,H}^4-p_j=-\frac{b_6\,p_j^{3/2}}{\sqrt{\alpha s_H}}
   (1+o_\PP(1))+o_\PP(1);
  \end{equation}
  so the quartic approximation identifies the index for $j=o(k^{1/6})$, the
  error converges in law to $-b_6(\pi v)^{3/2}\sqrt{d/(\alpha|Z|)}$ if
  $j/k^{1/6}\to v\in(0,\infty)$, and it tends to $-\infty$ in probability
  if $k^{1/6}\ll j\ll\sqrt k$.
\end{enumerate}
\end{theorem}

The leading term of \eqref{eq:cuts-count} is proportional to the colour
imbalance, not to the number of vertices.  Relative distances are
correctly predicted by the quartic phase over the whole range
$j=o(\sqrt k)$, but the index itself requires the sixth-order term once
$j\gtrsim k^{1/6}$.

\begin{proof}
See Appendix~\ref{app:sc}, Section~\ref{sec:sc-imaginary}. The proof uses a holomorphic two-term
decomposition (Lemma~\ref{lem:sc-twoterm}), a
Rouch\'e argument in the phase coordinate $u=s\varphi(y)$ on shrinking intervals, and a deterministic
counting lemma for $e^{\ii lu}B(u)+e^{-\ii lu}B^\#(u)$ (Lemma~\ref{lem:sc-oscillation}) on the fixed interval.
\end{proof}

\begin{theorem}[local and joint phases]\label{thm:cuts-joint}
Let $k\to\infty$, $k=O(\sqrt N)$, fix $m'\ge1$ and deterministic radii
$r_{i,N}\to0$ with $\sqrt k\,r_{i,N}^4\to\infty$ ($1\le i\le m'$).  Put
$H_N=ds_H/\sqrt k$, $v_{i,N}=\sqrt k\varphi(r_{i,N})/(\pi d)$,
$\xi_{i,N}=H_Nv_{i,N}\bmod1$, $E_{i,N}=n_I(r_{i,N})-H_Nv_{i,N}$ and
$X_{i,N}=\sum_{j:y_{j,H}<\infty}\delta_{s_H\varphi'(r_{i,N})(y_{j,H}-r_{i,N})/\pi}$
when $s_H>0$. Put $X_{i,N}=0$ when $s_H=0$, an event of probability
$o(1)$ by \eqref{eq:cuts-zeta-law}. Pass to a
subsequence along which, for every $q\in\Z^{m'}$, $q\cdot v_N$ converges to
some $\eta_q\in\R$ or diverges in absolute value; let $\mathcal R$ be the
subgroup of convergent $q$, $T_{\mathcal R}=\{x\in(\R/\Z)^{m'}:q\cdot x=0\
(q\in\mathcal R)\}$, and $\beta\in\R^{m'}$ with $q\cdot\beta=\eta_q$ on
$\mathcal R$.  Let $H_\infty=|Z|$ and $U$ be Haar-distributed on $T_{\mathcal
R}$, independent.  Then, with $g(x)=\lfloor x+\frac12\rfloor-x$ and the vague
topology on point measures,
\begin{equation}\label{eq:cuts-joint}
 \bigl(H_N,\xi_N,(X_{i,N},E_{i,N})_{i\le m'}\bigr)\Rightarrow
 \Bigl(H_\infty,\ \xi,\ \Bigl(\sum_{\ell\in\Z}\delta_{\ell+\frac12-\xi_i},\
 g(\xi_i)\Bigr)_{i\le m'}\Bigr),
\end{equation}
where $\xi=U+\beta H_\infty\bmod1$.
In particular, for one radius $R$ the zeros near $R$, in units of the local
spacing, form the integer lattice shifted by an independent uniform
variable.  For two radii $R$ and $cR$ ($c>0$, $c\ne1$ fixed):
\begin{enumerate}
\item[(i)] if $c^4\notin\mathbb Q$, or $c^4=a/b$ in lowest terms and
  $\sqrt kR^6\to\infty$, the two shifts are independent uniform and
  independent of $H_\infty$;
\item[(ii)] if $c^4=a/b$ and $\sqrt kR^6\to\lambda<\infty$, then given
  $H_\infty$ the pair is uniform on the circle
  $b\xi_2-a\xi_1=\eta H_\infty\bmod1$ with
  $\eta=\frac{\alpha b_6}{\pi d}(bc^6-a)\lambda$, and
  \begin{equation}\label{eq:cuts-cov}
   \Cov\bigl(g(\xi_1),g(\xi_2)\bigr)=\frac{1}{2\pi^2ab}\sum_{j\ge1}
   \frac{(-1)^{(a+b)j}}{j^2}e^{-2\pi^2j^2\eta^2},
  \end{equation}
  which equals $1/(12ab)$ if $\eta=0$ and $a,b$ are odd, and $-1/(24ab)$ if
  $\eta=0$ and $a+b$ is odd.
\end{enumerate}
\end{theorem}

\begin{proof}
See Appendix~\ref{app:sc}, Section~\ref{sec:sc-imaginary}: characters of the fractional parts are
evaluated on the lattice of allocations by the uniform local estimate \eqref{eq:sc-local} and the
Riemann--Lebesgue lemma, and the point measures follow from \eqref{eq:cuts-index}.
\end{proof}

The change in Theorem~\ref{thm:cuts-joint}(ii) happens at $R\asymp
k^{-1/12}$, i.e.\ at index of order $k^{1/6}$, consistently with
\eqref{eq:cuts-sixth}.  For instance with $c=2$ ($a=16$, $b=1$), the shifts
satisfy $\xi_2=16\xi_1$ when $\sqrt kR^6\to0$ but are independent when
$\sqrt kR^6\to\infty$; choosing instead $r_2=\varphi^{-1}((a/b)\varphi(R))$
gives the $\eta=0$ law in all regimes.  \eqref{eq:cuts-cov} is the covariance
of the limit law; convergence of the covariances of the untruncated finite-$N$
errors $E_{i,N}$ would require uniform integrability, which we do not prove.
The values in \eqref{eq:cuts-cov} were checked by direct numerical
integration for several $(a,b)$.

\subsection{Maximum cut versus maximum bisection}\label{sec:cuts-bisection}

Let $\operatorname{MaxBis}(H)$ be the largest cut with exactly $N/2$
vertices on each side, $b_0=|E(H)|-\operatorname{MaxBis}(H)$ and
$\Delta=b_0-b\ge0$.  For an optimal colouring let $A_{\rm maj}$ be the
number of vertices of the majority colour (either colour if $\iota=0$)
incident to two marked edges.  Put $g_d=2/\gcd(2,d)$.

\begin{theorem}[bisection gap]\label{thm:cuts-bisection}
Let $k\to\infty$, $k=O(\sqrt N)$.
\begin{enumerate}
\item[(i)] With $\PP_k$-probability $1-o(1)$, simultaneously for all optimal
  colourings,
  \begin{equation}\label{eq:cuts-Delta}
   \Delta=(d-2)s_H-2A_{\rm maj},
  \end{equation}
  where $s_H$ and $A_{\rm maj}$ refer to the same colouring, and
  $A_{\rm maj}=0$ for $d=3$. For the distributional assertion choose a
  colouring uniformly among all optimal colourings of the sampled lift.
  If $k^2/N\to\lambda$, then $A_{\rm maj}$
  converges jointly with $d s_H/\sqrt k$ to a Poisson variable independent
  of the latter's limit $|Z|$. Its mean is $0$ ($d=3$),
  $(d-1)\lambda/(2d)$ ($d=4$), $(d-1)\lambda/d$ ($d\ge5$).
\item[(ii)] Consequently
  \begin{equation}\label{eq:cuts-Delta-zeros}
   \Bigl(\frac{\Delta}{\sqrt k},k^{1/8}y_{0,H}\Bigr)\Rightarrow
   \Bigl(\frac{d-2}{d}|Z|,\Bigl(\frac{\pi d}{2\alpha|Z|}\Bigr)^{1/4}\Bigr),
   \qquad
   y_{0,H}^4\Delta\tocP\frac{(d-2)\pi}{2\alpha},
  \end{equation}
  and $\Delta-(d-2)\pi n_I(r)/\varphi(r)=O_\PP(1)$ for each fixed
  $0<r\le r_*$.
\item[(iii)] For even $k$, with $a_N=(d-1)k^2/(dN)$,
  \begin{equation}\label{eq:cuts-Pbis}
   \PP_k(\Delta=0)\sim\frac{\lawA(b_0=k)}{\lawA(b=k)}\sim
   \frac{d\,g_d}{\sqrt{2\pi k}}\bigl(1+\bone_{\{d=4\}}a_N\bigr);
  \end{equation}
  for odd $k$, $\PP_k(\Delta=0)=0$.
\end{enumerate}
\end{theorem}

Formula \eqref{eq:cuts-Delta} again separates the two effects: $(d-2)s_H$ is
the imbalance cost of moving $s_H$ majority vertices with one marked edge
each, and $-2A_{\rm maj}$ is the finite multiplicity correction coming from
vertices with two marked edges.  The imaginary-axis zeros measure the first
term with relative error $o_\PP(1)$ and, through a fixed interval, with
absolute error $O_\PP(1)$; we do not claim exact recovery of the integer
$\Delta$.

\begin{proof}
See Appendix~\ref{app:sc}, Section~\ref{sec:sc-bisection}. The per-component identity
$|\partial C|-2j-(d-2)(a-2q)=2(1+(d-2)q-j-\ell)$ reduces (i) to excluding components with many
marked edges or cycles; (iii) compares the balanced and the unrestricted coloured laws on the layer
$\iota=0$ of the lattice of allocations.
\end{proof}

\begin{corollary}[same cut, different circle]\label{cor:cuts-distinguish}
Let $k\to\infty$ be even, $k=O(\sqrt N)$, and put
$\PP^{=}_k=\lawA(\,\cdot\mid b_0=k)$ and $\PP^{\circ}_k=\lawA(\,\cdot\mid
b=b_0=k)$.  Then $\dTV(\PP^{=}_k,\PP^{\circ}_k)\to0$, and:
\begin{enumerate}
\item[(i)] under both laws the lift is connected and non-bipartite with high
  probability, and the real pressure, all fixed holomorphic power sums and
  the local weak limit are those of $\PP_k$, and so are the normalized
  planar zero measures in a fixed small disc and at every shrinking scale
  $R\to0$, $NR^4\to\infty$; if $k/(2\sqrt N)\to\ell_\infty$, the critical-window
  limit is also that of $\PP_k$;
\item[(ii)] for every $R_N\to0$, under both laws the probability of a zero
  on $\{\ii y:0<y\le R_N\}$ tends to zero, while under $\PP_k$ the number of
  such zeros diverges when $\sqrt kR_N^4\to\infty$.
\end{enumerate}
In particular $\PP_k$ and $\PP^\circ_k$ (same base, same number of sheets,
same $b=k$) are distinguished with vanishing error by the presence of a zero
on $\{\ii y:0<y\le k^{-1/10}\}$.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:cuts-bisection}(iii), $\lawA(b_0=k)\sim\lawA(b=b_0=k)$;
both laws have bounded density with respect to the balanced coloured law,
under which the allocation has $\iota=0$.  Part~(i) follows from the
fixed-allocation convergence statements of Section~\ref{sec:switch}, which
are uniform over allocations; (ii) follows from the bounded-imbalance argument in the
proof of Theorem~\ref{thm:cuts-nearest} for the balanced law. Under
$\PP_k$, the same theorem gives tightness of $k^{1/8}y_{J,H}$ for every
fixed $J$. Since $k^{1/8}R_N\to\infty$, the count exceeds any fixed $J$
with probability tending to one.
\end{proof}

This is a statement about samples drawn from one of two laws, not an
algorithm for maximum bisection.  We do not extrapolate it to unconditioned
random regular graphs or to $k\gg\sqrt N$: a high-probability event under
$\PP_k$ says nothing directly about an additional condition of vanishing
probability, which is why (iii) was computed from the balanced coloured law.

\subsection{Comparison and limits of the statements}\label{sec:cuts-comparison}

\paragraph{Two-phase counting.}  Theorems~\ref{thm:cuts-nearest}
and~\ref{thm:cuts-counting} have the shape of the two-phase analysis of
Biskup, Borgs, Chayes, Kleinwaks and Koteck\'y
\cite[arXiv math-ph/0304007v2]{biskupEtAl2004zeros}: under their
Assumptions~A and~B, Theorem~2.3 matches the zeros of a periodic partition
function near a coexistence curve with the solutions of the conditions
(2.17)--(2.18) (equal moduli, phase difference an odd multiple of $\pi$),
and Proposition~2.4 gives the line density as $1/(2\pi)$ times the
modulus of the difference of the two log-derivatives.  Here the two
``phases'' are the two stationary points $\pm x_b$ of (S2) and the phase
difference is $2s_H\varphi(y)$.  Their result does not apply directly at the
origin: Assumption~A(3), inequality (2.3), requires a positive lower bound
on the difference of the log-derivatives, whereas $\varphi'(y)\sim4\alpha
y^3$ vanishes to third order at $y=0$.  This degeneracy is why the
counting function is $s_H\varphi(r)/\pi$ rather than linear in $r$, and why
we proved \eqref{eq:cuts-count} directly.

\paragraph{Antiferromagnets in imaginary fields.}  For a periodic chain,
Kr\v{c}m\'ar, Gendiar and \v{S}amaj
\cite[arXiv v3, \S II.A]{krcmarEtAl2022imaginary} find that with
antiferromagnetic coupling and field $\ii\theta/2$ the two transfer-matrix
eigenvalues are real of opposite signs; for $0\le\theta<\pi$ the partition
function is positive, and at $\theta=\pi$ the eigenvalues have equal moduli,
so the partition function is positive for even length and vanishes for odd
length.  This is the simplest instance of an imaginary-axis zero created by
an obstruction to a balanced two-colouring.  Azcoiti, Di~Carlo, Follana and
Royo-Amondarain \cite[arXiv v2]{azcoitiEtAl2017imaginary} study the
two-dimensional antiferromagnet in an imaginary field by fixing the
staggered magnetization and computing cumulants up to eighth order; their
critical lines (Fig.~11) are within that truncation and are not theorems
about individual zeros.  Neither work concerns random lifts.

\paragraph{Cuts and bisections.}  For the uniform random $d$-regular graph,
Coja-Oghlan, Loick, Mezei and Sorkin \cite[arXiv v2]{cojaEtAl2020maxcut}
prove in Theorem~1.1 that the free energy of the zero-field antiferromagnet
equals the first-moment (annealed) value when $(d-1)\tanh^2(\beta/2)<1$ and
is strictly smaller when $(d-1)\tanh^2(\beta/2)>1$. Their Corollary~1.3
gives the following bound with high probability, with $F_d$ as defined there:
\[
 \operatorname{MaxCut}\le\frac{dn}{2}
 \inf_{\substack{0<\alpha<1/2\\0<z<1}}
 \left(1+\frac2dF_d(\alpha,z)\right)+o(n).
\]
This concerns typical graphs of a different
model.  In our setting the event $b(H)=k$ with $k=O(\sqrt N)$ has
exponentially small probability by Proposition~\ref{prop:cuts-multiplicity} for $k\to\infty$
and the same upper bound on the exponential scale by
Proposition~\ref{prop:switch-combinatorics}(c) and its proof for bounded $k$.
Our results above are statements about this rare but explicitly computed
conditioning.  Aronow and Lopatto
\cite[arXiv v1, Theorem~1.1]{aronowLopatto2026bisection} show that for the
uniform labelled simple $d$-regular graph (any fixed $d\ge1$, even $n>d$)
the expected maximum cut and maximum bisection differ by $o(n)$ and have
the same limit after division by $n$.  Theorem~\ref{thm:cuts-bisection}
works in a different probability space (fixed base, prescribed minimum
number of monochromatic edges) and identifies the gap $\Delta$ at the scale
$\sqrt k$.  Hoshen, Samotij and Zhukovskii
\cite[arXiv v1, Theorem~1.1(i)]{hoshenEtAl2024cuts} prove, in $G(n,p)$ with
$np\to\infty$ and $1-p=\Omega(1)$, that near-optimal $r$-partitions (within
$o(\sqrt{np})$ of the optimum) share large common parts; Bollob\'as and Scott
\cite[Corollary~2]{bollobasScott2004planted} distinguish the uniform model
with prescribed maximum cut from the planted independent-edge model and
recover the planted bipartition in the latter.  Our classification of optimal
colourings (Proposition~\ref{prop:cuts-multiplicity}) is the analogue of
such stability statements for conditioned lifts of fixed degree, with an
explicit finite multiplicity.

\paragraph{Moments do not determine the planar distribution.}  Under
$\PP_k$, $\PP^{\circ}_k$ and the bipartite law of
Section~\ref{sec:laws}, the real pressure, the holomorphic power sums and
the local weak limit coincide (Corollary~\ref{cor:cuts-distinguish} and
Section~\ref{sec:switch}), yet the imaginary-axis zeros differ.  The
difference is of order $\sqrt k=o(N)$ zeros and so does not contradict
equality of the limiting normalized zero measures near the origin in
the field plane. For chromatic polynomials, Ab\'ert and Hubai
\cite[arXiv v3, Theorem~1.1]{abertHubai2013chromatic} prove convergence
against holomorphic tests on a common disc under Benjamini--Schramm
convergence. Csikv\'ari and Frenkel
\cite[arXiv v2, Theorem~1.10(a)]{csikvariFrenkel2015moments} treat a class
of monic multiplicative graph polynomials of bounded exponential type.
Their tests are continuous on a common compact set containing the roots
and harmonic on its interior, with the complement of the set connected.
Paths and cycles illustrate the distinction between these tests and weak
convergence of the planar root measures. We use the direct coefficient
argument of Section~\ref{sec:laws} for the Ising polynomial.

\begin{remark}[area components]\label{rem:cuts-area}
For $J$ beyond the square threshold, e.g.\ on $K_4$ with
$2\tanh^2J>1$ and random wiring only, whether the limiting zero measure in a
fixed disc around $h=0$ has an absolutely continuous part whose support
contains $0$ is an open question, stated as a conjecture in
Section~\ref{sec:open}.  The results of this section do not bear on it: the
imaginary-axis zeros are one-dimensional and of vanishing normalized mass,
and the four families are curves.  Matsuda, M\"uller, Nishimori, Obuchi and
Scardicchio \cite[arXiv v2, \S4.3.1 and Fig.~6]{matsuda2010distribution}
numerically separate one-dimensional (imaginary-axis) and two-dimensional
components of zeros for the $\pm J$ model on the Bethe lattice and relate the
contact of the two-dimensional part with the real axis to
the zero-field spin-glass threshold $\tanh^2(1/T)=1/2$ for coordination
three in the symmetric sign model. This numerical comparison does not
settle the conjecture for random lifts.
\end{remark}

\section{Open problems}\label{sec:open}

\paragraph{Area components for the strong antiferromagnet.}
At the threshold $(d-1)t=1$ the zeros of law~B near $h=0$ lie, at the macroscopic scale,
on four curves (Theorem~\ref{thm:zeros-even}(a) and the proof of
Theorem~\ref{thm:C}(c)). Their limit measure is singular with respect to area. Beyond the square threshold $(d-1)t^2>1$ the second-moment structure used in
Lemma~\ref{lem:two-replica} breaks down: the two-replica overlap directions are no
longer stable. We conjecture that a two-dimensional component then appears, already for
the simplest base.

\begin{conjecture}\label{conj:area}
Let $H$ be a uniform labelled $M$-lift of $K_4$ (independent uniform permutations on the
six edges), with all couplings equal to $J<0$ and $2\tanh^2J>1$.
Here $M$ counts the sheets directly, so $N=4M$.
There is a neighbourhood
$\mathcal U$ of $h=0$ such that the zero measure of $Z_H$ in $h$, divided by $N$,
converges vaguely on $\mathcal U$, in probability, to a deterministic measure whose
absolutely continuous part (with respect to area) has $0$ in its support.
\end{conjecture}

Several distinctions matter here. The averaged measure $\EE\nu_H$, the zero measure of the
mean polynomial $\EE P_H$, and the zero measure of a typical sample may differ; the
conjecture concerns the last. A second moment of overlaps (the two-replica functional)
controls $\EE|Z_H|^2$, but an instability of this functional does not by itself produce
an area component in the zero measure of a typical sample. The pure integer moments in the activity still depend only on the
local limit. Indeed, the connected-support argument in the proof of
Theorem~\ref{thm:A}(c) works at every fixed finite $J$. These moments alone
do not in general determine a planar measure. The conjecture is motivated by numerical
computations of Matsuda, M\"uller, Nishimori, Obuchi and Scardicchio \cite[\S4.3.1, Fig.~6]{matsuda2010distribution}
for the $\pm J$ model on the Bethe lattice, where a two-dimensional component of the
zeros is observed to reach the real axis at $\tanh^2(1/T)=1/2$ for coordination
number $3$; that model has random signs and is not the uniform antiferromagnet on lifts
of a fixed base, so it is only an analogy.

\paragraph{Global zero distribution of one law.}
Theorem~\ref{thm:C} describes the zeros of law~B near $\zeta=1$ and
Corollary~\ref{cor:mixed} separates laws~A and~B by a mixed moment. Whether the full
zero measure $\nu_H$ converges weakly in probability under law~A (or law~B), on the whole
annulus, is open. Our results are compatible with convergence of each law to its own
limit.

\paragraph{Which mixed moment?}
Corollary~\ref{cor:mixed}(c) gives some $i,j\ge1$ for which the limits of
$\int\zeta^i\bar\zeta^j\dd\nu_H$ differ, but does not identify it. Is $i=j=1$ enough?

\paragraph{Two variables.}
Theorems~\ref{thm:A}--\ref{thm:D} fix the coupling at $\tst$ and vary the common field. The joint behaviour in
$(t,h)$, and the response to an alternating field (which is parallel to the critical
mode, cf.\ the Curie--Weiss picture of Section~\ref{sec:zeros-compare}), are only
partially covered by the windows of Section~\ref{sec:switch}.

\paragraph{Breaking bipartiteness at large scales.}
The results of Sections~\ref{sec:switch} and~\ref{sec:cuts} hold in the ranges stated
there. For the conditioned laws, extending the analysis from $k=O(\sqrt N)$ to $k$ of order $N/\log N$, and the passage from the
conditioned laws to the unconditioned law~A, are open. Nothing in this paper predicts
the zeros of an arbitrary graph from its bipartization cost alone.

\paragraph{Large deviations.}
The existence of a large deviation principle for $\nu_H$ in the plane, and the
corresponding rate function at speed $N$, are open.

\appendix
\section{Coefficient computations}\label{app:comp}

\subsection{The restricted Bethe functional}

Let $\Gamma$ be $d$-regular bipartite with classes of equal size, coupling $J$ with
$\tanh J=-t$, and class magnetizations $m_+=v+s$, $m_-=v-s$ (original variables). For an
edge with endpoint magnetizations $m_1,m_2$ and correlation $c$, the edge belief is
$p(\sigma_1,\sigma_2)=\frac14(1+\sigma_1m_1+\sigma_2m_2+\sigma_1\sigma_2c)$; let
$S_2(m_1,m_2,c)$ be its entropy and $S_1(m)$ the entropy of a single spin with
magnetization $m$. The optimal correlation solves
\begin{equation}\label{eq:comp-c}
 (1+m_1+m_2+c)(1-m_1-m_2+c)=e^{4J}(1+m_1-m_2-c)(1-m_1+m_2-c),
\end{equation}
the root with $c=-t$ at $m_1=m_2=0$. Put $g(m_1,m_2)=-Jc-S_2(m_1,m_2,c)$ at this root. The
Bethe free energy per vertex, at zero field and class-constant magnetizations, is
\[
 \Phi(s,v)=\frac d2\,g(v+s,v-s)+\frac{d-1}2\big(S_1(v+s)+S_1(v-s)\big).
\]

\begin{lemma}\label{lem:comp-quartic}
At $t=\tst=1/(d-1)$,
\[
 \Phi(s,v)-\Phi(0,0)=\frac{v^2}{1-\tst}+\cz s^4+\frac{s^2v^2}{2(1-\tst)}
 +O(v^4+|s|^5+|v|^5),
\]
with no $s^2$ term and no terms $sv$, $s^3v$, $sv^3$; here $\cz=\frac{(d-1)(d-2)}{12d^2}$.
For general $t$ the $s^2$ and $v^2$ coefficients are $k_s/2$ and $k_v/2$ of
Proposition~\ref{prop:quartic-coeffs}.
\end{lemma}

\begin{proof}
\emph{Legendre form.} For an edge with endpoint spins $\sigma_1,\sigma_2$ let
$A(\vartheta)=\log\sum_{\sigma_1,\sigma_2}\exp(J\sigma_1\sigma_2+\vartheta_1\sigma_1+\vartheta_2\sigma_2)$.
For every distribution $p$ on $\{\pm1\}^2$ with means $(m_1,m_2)$ and every $\vartheta$,
$S_2(p)+J\EE_p\sigma_1\sigma_2=A(\vartheta)-\vartheta\cdot m-\operatorname{KL}(p\,\|\,p_\vartheta)$,
where $p_\vartheta$ is the tilted distribution; for $|m_i|<1$ the mean map is onto, so
$\max_c[Jc+S_2(m_1,m_2,c)]=\min_\vartheta[A(\vartheta)-\vartheta\cdot m]$, i.e.
$g(m)=A^*(m):=\sup_\vartheta[\vartheta\cdot m-A(\vartheta)]$. In the same way
$-S_1(m)=A_1^*(m)$ with $A_1(\vartheta)=\log(2\cosh\vartheta)$. Hence
\[
 \Phi(s,v)=\frac d2A^*(v+s,v-s)-\frac{d-1}2\big(A_1^*(v+s)+A_1^*(v-s)\big).
\]
\emph{Legendre transform of an even function.} Let $A(\vartheta)=A(0)+\frac12\vartheta^{\mathsf T}\Sigma\vartheta
+\frac1{24}\mathcal K(\vartheta)+O(|\vartheta|^6)$ be even and analytic, with $\Sigma$ positive
definite and $\mathcal K$ the quartic form of fourth joint cumulants. The maximizer in
$A^*(m)$ is $\vartheta=\Sigma^{-1}m+\varsigma$ with $\varsigma=O(|m|^3)$, and
$\vartheta\cdot m-\frac12\vartheta^{\mathsf T}\Sigma\vartheta=\frac12m^{\mathsf T}\Sigma^{-1}m-\frac12\varsigma^{\mathsf T}\Sigma\varsigma$
exactly, so
\[
 A^*(m)=-A(0)+\tfrac12m^{\mathsf T}\Sigma^{-1}m-\tfrac1{24}\mathcal K(\Sigma^{-1}m)+O(|m|^6).
\]
\emph{Cumulants.} Under $p_0\propto e^{J\sigma_1\sigma_2}$ the spins are centred,
$\EE\sigma_i^2=1$, $\EE\sigma_1\sigma_2=\tanh J=-t$, $\EE\sigma_1^4=\EE\sigma_1^2\sigma_2^2=1$ and
$\EE\sigma_1^3\sigma_2=\EE\sigma_1\sigma_2^3=-t$. Hence $\Sigma=\begin{psmallmatrix}1&-t\\-t&1\end{psmallmatrix}$
and the fourth cumulants are $\kappa_{1111}=\kappa_{2222}=1-3=-2$,
$\kappa_{1112}=\kappa_{1222}=-t+3t=2t$, $\kappa_{1122}=1-1-2t^2=-2t^2$, so
\[
 \mathcal K(\vartheta)=-2\vartheta_1^4+8t\vartheta_1^3\vartheta_2-12t^2\vartheta_1^2\vartheta_2^2+8t\vartheta_1\vartheta_2^3-2\vartheta_2^4 .
\]
For one spin, $\mathcal K_1(\vartheta)=-2\vartheta^4$ and $A_1^*(m)=-\log2+\frac12m^2+\frac1{12}m^4+O(m^6)$.

\emph{Substitution.} With $m=(v+s,v-s)$,
$\Sigma^{-1}m=\frac1{1-t^2}(m_1+tm_2,\,m_2+tm_1)=(Y+X,\,Y-X)$, where $X=s/(1+t)$ and
$Y=v/(1-t)$. Then $\frac12m^{\mathsf T}\Sigma^{-1}m=sX+vY=\frac{s^2}{1+t}+\frac{v^2}{1-t}$, and with the vertex term
$-\frac{d-1}2(s^2+v^2)$ this gives the coefficients
$\frac d{2(1+t)}-\frac{d-1}2=\frac{1-(d-1)t}{2(1+t)}=\frac{k_s}2$ and
$\frac d{2(1-t)}-\frac{d-1}2=\frac{1+(d-1)t}{2(1-t)}=\frac{k_v}2$. Expanding,
$-\mathcal K(Y+X,Y-X)=2\{2(1+4t+3t^2)X^4+12(1-t^2)X^2Y^2+2(1-4t+3t^2)Y^4\}$, which
contains only even powers of $X$ and of $Y$; so the quartic part of $\frac d2A^*$ is the
first term of the display, and the quartic part of
$-\frac{d-1}2(A_1^*(v+s)+A_1^*(v-s))$ is $-\frac{d-1}{12}(s^4+6s^2v^2+v^4)$. All terms are
even in $s$ and in $v$, which also re-proves the parity statements. The coefficient of
$s^4$ is $\frac d{12}\frac{1+3\tst}{(1+\tst)^3}-\frac{d-1}{12}$; with
$1+3\tst=\frac{d+2}{d-1}$ and $1+\tst=\frac d{d-1}$ this equals
$\frac{(d-1)[(d+2)(d-1)-d^2]}{12d^2}=\frac{(d-1)(d-2)}{12d^2}$. The coefficient of $s^2v^2$
is $\frac d{2(1-\tst^2)}-\frac{d-1}2=\frac{d-1}{2(d-2)}=\frac1{2(1-\tst)}$.
We also checked all these coefficients by direct series expansion of $\Phi$, solving
\eqref{eq:comp-c} for $c$, for $d=3,4,5,7$ in exact arithmetic.
\end{proof}

\subsection{Constants for degree three}

For $d=3$: $\tst=\frac12$, $J=-\frac12\log3$, $\cz=\frac1{54}$, $\Bz=\frac1{16}$,
$\Dc=\frac{3\sqrt6}{16}$, $\Dc^2=\frac{27}{128}$, $12\Dc^2=\frac{81}{32}$,
$C_3=\frac{\Dc^2}{32\pi}=\frac{27}{4096\pi}$.
Using $40$-digit arithmetic gives $\mu\approx0.337989$,
$12\Dc^2\Var(Y)\approx0.34365$, $-2\Dc\mu\approx-0.31046$ and
$-240\Dc^3\mu^3\approx-0.89774$.

To estimate $\rho_*$ in Table~\ref{tab:intro}, we applied Newton's method
to $F$, starting at the asymptotic approximations in
Lemma~\ref{lem:F-zeros}. The smallest modulus we found was
$|T_1|\approx4.38069$, with $T_1\approx2.98519-3.20609\,\ii$ and its
conjugate. These give
\[
 (|T_1|/\Dc)^{1/2}\approx3.0884,\qquad
 w\approx\pm(1.23257+2.83178\,\ii)
 \quad\text{and their conjugates}.
\]
We observed increasing moduli for the first five computed pairs. The
estimate for $\rho_*$ assumes that no other zero has smaller modulus.
Theorem~\ref{thm:C} uses the minimum over all zeros and requires no
such numerical assumption.

For the base with two vertices and three parallel edges ($d=3$, $n_\Gamma=2$),
the scale is $\Dc_\Gamma=\sqrt2\Dc=3\sqrt3/8$. The same pair of $T$-values
gives $\pm(1.03646+2.38123\,\ii)$ and their conjugates in the variable
$M^{1/4}h$.

\subsection{The boundary case of the Montanari--Ren expansion}

In the notation of \cite[(93)--(95)]{montanariRen2026spectral}, with $\theta=\tanh|\beta|$
and $k$ the degree, the function of the scalar cavity field $\eta$ (their $h$) is
\[
 \Psi(\eta)=\frac k2\log\cosh\beta-\frac k2\log(1+\theta\tanh^2\eta)
 +\log\big[(1+\theta\tanh\eta)^k+(1-\theta\tanh\eta)^k\big].
\]
Expanding, the coefficient of $\eta^2$ is $\frac{k\theta}2[(k-1)\theta-1]$, as in their
(95), and at $(k-1)\theta=1$ the coefficient of $\eta^4$ is $-\frac{k^2(k-2)}{12(k-1)^3}$
(a direct Taylor expansion; we checked it by computer algebra for symbolic $k$). Thus at the boundary
the supremum over $\eta$ is attained at $\eta=0$, the bipartite and non-bipartite zero
field free energies coincide, and the degeneracy is quartic, as in
Proposition~\ref{prop:quartic-coeffs}.

\section{Type sums, two replicas and small subgraph conditioning}\label{app:lattice}

This appendix gives the proofs of Lemmas~\ref{lem:two-replica} and~\ref{lem:amplitude},
of Proposition~\ref{prop:critical-nondeg}, and of the two-replica input to
Theorem~\ref{thm:A}(b). Sections~\ref{sec:lat-types}--\ref{sec:lat-product} are
combinatorial and variational, Section~\ref{sec:lat-laplace} converts lattice sums
into integrals and computes the Gaussian constants, and
Section~\ref{sec:lat-ssc} plants cycles.

\subsection{Type sums}\label{sec:lat-types}

Let $\Gamma=(V,E)$ be a finite loopless multigraph with degrees $d_v$; isolated
vertices are allowed. Each edge carries a fixed orientation $e=(u_e\to w_e)$. Let $S$ be
a finite set with $q=|S|\ge2$ elements and a distinguished element $0\in S$. Vertex and
edge weights are $a_v(x)=e^{\theta_v(x)}$ and $\psi_e(x,y)=e^{\varphi_e(x,y)}$ with
complex $\theta_v(x),\varphi_e(x,y)$. The uniform labelled $M$-lift $H$ of $\Gamma$ has
vertices $V\times[M]$ and, for each $e$ and $k\in[M]$, an edge joining $(u_e,k)$ and
$(w_e,\pi_e(k))$, where the $\pi_e$ are independent uniform permutations. For
$X:V\times[M]\to S$ put
\[
 w_H(X)=\prod_{(v,k)}a_v(X(v,k))\prod_{e,k}\psi_e\big(X(u_e,k),X(w_e,\pi_e(k))\big),
 \qquad Z_M=\sum_Xw_H(X).
\]
The two instances we need are the Ising model ($S=\{\pm1\}$, $\theta_v(x)=h_vx$,
$\varphi_e(x,y)=J_exy$) and its $l$-fold replica ($S=\{\pm1\}^l$,
$\theta_v(x)=\sum_ih_v^{(i)}x_i$, $\varphi_e(x,y)=\sum_iJ_e^{(i)}x_iy_i$), for which
$Z_M=\prod_iZ_H(J^{(i)},h^{(i)})$ on one and the same lift.

The \emph{local polytope} $\mathcal L$ is the set of families $\nu=((\nu_v)_v,(\nu_e)_e)$
of probability vectors on $S$ and on $S\times S$ such that the two marginals of $\nu_e$
are $\nu_{u_e}$ and $\nu_{w_e}$. Its affine hull over $\C$ is denoted $\operatorname{aff}\mathcal L$. The
\emph{Bethe functional} is
\[
 \Phi(\nu)=\sum_v\langle\nu_v,\theta_v\rangle+\sum_e\langle\nu_e,\varphi_e\rangle
 +\sum_eH(\nu_e)-\sum_v(d_v-1)H(\nu_v),\qquad H(p)=-\sum_xp(x)\log p(x),
\]
with the principal logarithm; it is holomorphic where all entries of $\nu$ have
positive real part. For real weights $\Phi=-\mathcal F$ is minus the Bethe free energy
used in the main text.

\emph{Lattice coordinates.} We parametrize $\operatorname{aff}\mathcal L$ by
$\xi=\big((\nu_v(x))_{v,\,x\ne0},(\nu_e(x,y))_{e,\,x\ne0,\,y\ne0}\big)\in\C^p$,
$p=(q-1)|V|+(q-1)^2|E|$; the remaining entries are recovered by
$\nu_v(0)=1-\sum_{x\ne0}\nu_v(x)$, $\nu_e(x,0)=\nu_{u_e}(x)-\sum_{y\ne0}\nu_e(x,y)$,
$\nu_e(0,y)=\nu_{w_e}(y)-\sum_{x\ne0}\nu_e(x,y)$ and normalization, all with integer
coefficients. Given $X$ and $\pi$, the \emph{type} consists of the counts
$n_v(x)=\#\{k:X(v,k)=x\}$ and $n_e(x,y)=\#\{k:X(u_e,k)=x,\,X(w_e,\pi_e(k))=y\}$; then
$n/M\in\mathcal L$, and a point $\nu\in\mathcal L$ is of the form $n/M$ iff
$M\xi\in\Z^p$. We write $\operatorname{Mult}(n)=M!/\prod_xn(x)!$ for a vector $n$ of
non-negative integers with sum $M$.

\begin{lemma}[Type expansion]\label{lem:lat-types}
$\EE Z_M=\sum_nT_M(n)$, the sum running over all types, with
\[
 T_M(n)=\prod_v\operatorname{Mult}(n_v)\prod_e
 \frac{\operatorname{Mult}(n_e)}{\operatorname{Mult}(n_{u_e})\operatorname{Mult}(n_{w_e})}
 \exp\Big(\sum_v\langle n_v,\theta_v\rangle+\sum_e\langle n_e,\varphi_e\rangle\Big).
\]
If all $\theta,\varphi$ are real, then for every type, with $c_1=(q-1)|V|+q^2|E|$,
\begin{equation}\label{eq:lat-crude}
 (M+1)^{-c_1}e^{M\Phi(n/M)}\le T_M(n)\le(M+1)^{c_1}e^{M\Phi(n/M)},
\end{equation}
and the number of types is at most $(M+1)^p$.
\end{lemma}

\begin{proof}
Fix $X$ with vertex type $(n_v)$. For one edge $e$, a permutation with edge table $n_e$
is obtained by splitting, for each $x$, the $n_{u_e}(x)$ sheets of state $x$ over $u_e$
into classes of sizes $n_e(x,y)$, $y\in S$; splitting, for each $y$, the sheets of state
$y$ over $w_e$ into classes of sizes $n_e(x,y)$, $x\in S$; and choosing bijections
between corresponding classes. This gives
$\prod_xn_{u_e}(x)!\prod_yn_{w_e}(y)!/\prod_{x,y}n_e(x,y)!$ permutations, i.e.\ the
fraction $\operatorname{Mult}(n_e)/(\operatorname{Mult}(n_{u_e})\operatorname{Mult}(n_{w_e}))$
of all $M!$. The edges are independent, all $X$ of the given vertex type are counted by
$\prod_v\operatorname{Mult}(n_v)$, and $w_H(X)$ depends only on the type. The bounds
follow from $(M+1)^{-(r-1)}e^{MH(n/M)}\le\operatorname{Mult}(n)\le e^{MH(n/M)}$ for
vectors with $r$ entries, and the entropies combine into $\sum_eH(\nu_e)-\sum_v(d_v-1)H(\nu_v)$.
\end{proof}

\subsection{Maximizers, the product property and correlations}\label{sec:lat-product}

\begin{lemma}[Maximizers are interior BP points]\label{lem:lat-interior}
Let all weights be real.
\begin{enumerate}[label=(\alph*)]
 \item Every maximizer $b$ of $\Phi$ on $\mathcal L$ has all entries positive.
 \item If $b\in\mathcal L$ has positive entries and is a stationary point of $\Phi$ on
 $\operatorname{aff}\mathcal L$, then there are positive vectors $\mu_{e\to v}$
 ($v\in\{u_e,w_e\}$) such that, with $N_{e,v}=a_v\prod_{e'\ni v,\,e'\ne e}\mu_{e'\to v}$
 (pointwise products),
 \[
\begin{gathered}
 b_v\propto a_v\prod_{e\ni v}\mu_{e\to v},\qquad
 b_e(x,y)\propto\psi_e(x,y)N_{e,u_e}(x)N_{e,w_e}(y),\\
 \mu_{e\to u_e}(x)\propto\sum_y\psi_e(x,y)N_{e,w_e}(y),
 \end{gathered}
\]
 and symmetrically for $\mu_{e\to w_e}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\mathfrak u$ be the uniform distribution on $S$ and, for $\epsilon\in(0,1)$,
\[
 b_v^\epsilon=(1-\epsilon)b_v+\epsilon\mathfrak u,\qquad
 b_e^\epsilon=(1-\epsilon)^2b_e+\epsilon(1-\epsilon)(\mathfrak u\otimes b_{w_e}+b_{u_e}\otimes\mathfrak u)
 +\epsilon^2\mathfrak u\otimes\mathfrak u
\]
(resample each vertex independently with probability $\epsilon$). The marginals of
$b_e^\epsilon$ are $b^\epsilon_{u_e},b^\epsilon_{w_e}$, so $b^\epsilon\in\mathcal L$. A cell
with $b(\cdot)>0$ changes its entropy contribution by $O(\epsilon)$; a cell with value
$0$ and value $a\epsilon+O(\epsilon^2)$ at $b^\epsilon$ contributes
$a\epsilon\log(1/\epsilon)+O(\epsilon)$; the energy changes by $O(\epsilon)$. Let $Z_v$
be the set of zero cells of $b_v$ and $z_v=\mathfrak u(Z_v)$. The first-order term of
$b^\epsilon_e(x,y)$ at a zero cell is $\mathfrak u(x)b_{w_e}(y)+b_{u_e}(x)\mathfrak u(y)$.
Summing over the zero cells with $x\in Z_{u_e}$ gives $z_{u_e}$ (all $(x,y)$ with
$x\in Z_{u_e}$ are zero cells and $b_{u_e}(x)=0$), those with $y\in Z_{w_e}$ give
$z_{w_e}$, cells in both sets have first-order term $0$, and the other zero cells give
some $r_e\ge0$. Hence
\[
 \Phi(b^\epsilon)-\Phi(b)=\Big(\sum_e(z_{u_e}+z_{w_e}+r_e)-\sum_v(d_v-1)z_v\Big)
 \epsilon\log\frac1\epsilon+O(\epsilon)
 =\Big(\sum_vz_v+\sum_er_e\Big)\epsilon\log\frac1\epsilon+O(\epsilon).
\]
At a maximizer the bracket vanishes. So $Z_v=\varnothing$ for all $v$; then a zero cell
$(x,y)$ of $b_e$ would contribute $\mathfrak u(x)b_{w_e}(y)>0$ to $r_e$.

(b) Stationarity on $\operatorname{aff}\mathcal L$ gives Lagrange multipliers with
$\varphi_e(x,y)-\log b_e(x,y)=\lambda_{e,u_e}(x)+\lambda_{e,w_e}(y)+\mathrm{const}$ and
$\theta_v(x)+(d_v-1)\log b_v(x)=-\sum_{e\ni v}\lambda_{e,v}(x)+\mathrm{const}$. Put
$\widetilde N_{e,v}=e^{-\lambda_{e,v}}$, so that
$b_e\propto\psi_e\widetilde N_{e,u_e}\widetilde N_{e,w_e}$, and
$\mu_{e\to u_e}(x)=\sum_y\psi_e(x,y)\widetilde N_{e,w_e}(y)>0$ (similarly at $w_e$).
Marginalizing gives $b_v\propto\widetilde N_{e,v}\mu_{e\to v}$ for every $e\ni v$.
Inserting $\log\widetilde N_{e,v}=\log b_v-\log\mu_{e\to v}+\mathrm{const}$ into the vertex
equation gives $(d_v-1)\log b_v=-\theta_v+d_v\log b_v-\sum_{e\ni v}\log\mu_{e\to v}+\mathrm{const}$,
i.e.\ $b_v\propto a_v\prod_{e\ni v}\mu_{e\to v}$, and then
$\widetilde N_{e,v}\propto a_v\prod_{e'\ne e}\mu_{e'\to v}=N_{e,v}$.
\end{proof}

For a positive $2\times2$ matrix $G=(G(\sigma,\tau))_{\sigma,\tau=\pm}$ let
$\operatorname{cr}(G)=\log\frac{G(+,+)G(-,-)}{G(+,-)G(-,+)}$; it vanishes iff $G$ has rank
one, it is additive under entrywise products, and $\operatorname{cr}(G^{\mathsf T})=\operatorname{cr}(G)$.

\begin{lemma}[Contraction]\label{lem:lat-contraction}
Let $J\in\R$ and $W=(e^{J\sigma\tau})_{\sigma,\tau=\pm}$. For every positive
$2\times2$ matrix $G$, $|\operatorname{cr}(WGW^{\mathsf T})|\le\tanh^2|J|\,|\operatorname{cr}(G)|$,
with strict inequality if $J\ne0$ and $\operatorname{cr}(G)\ne0$.
\end{lemma}

\begin{proof}
For a positive column $g=(g_+,g_-)$ put $x=\log(g_+/g_-)$. The column $Wg$ has
log-ratio $\phi(x)=\log\frac{e^{J+x}+e^{-J}}{e^{-J+x}+e^J}=\log\frac{\cosh(x/2+J)}{\cosh(x/2-J)}
=2\atanh(\tanh J\tanh(x/2))$, and
$|\phi'(x)|=|\tanh J|(1-T^2)/(1-T^2\tanh^2J)$ with $T=\tanh(x/2)$, which is at most
$|\tanh J|$, with equality only at $x=0$ when $J\ne0$. Since $\operatorname{cr}(G)$ is the
difference of the log-ratios of the two columns,
$|\operatorname{cr}(WG)|\le|\tanh J|\,|\operatorname{cr}(G)|$, strictly if $J\ne0$ and
$\operatorname{cr}(G)\ne0$. Apply this to $(WG)^{\mathsf T}$ and use $W^{\mathsf T}=W$.
\end{proof}

Let $\mathcal B$ be the non-backtracking matrix of $\Gamma$ on directed edges:
$\mathcal B_{\alpha\beta}=1$ if the head of $\alpha$ is the tail of $\beta$ and $\beta$ is
not the reversal $\bar\alpha$ of $\alpha$ (parallel edges are different edges), and
$\mathcal B_{\alpha\beta}=0$ otherwise. For edge weights $u_e$ write $\mathcal Bu$ for
$\mathcal B\operatorname{diag}(u_{e(\beta)})_\beta$.

\begin{proposition}[Two replicas]\label{prop:lat-product}
Let $\Gamma$ carry an Ising model with real couplings $J_e$ and real fields $h_v$, and
let $\Phi_1,\Phi_2$ be the Bethe functionals of the model and of its two-fold replica
(the same couplings and fields in both copies). If
$\rho(\mathcal B\tanh^2|J|)\le1$, then $\max\Phi_2=2\max\Phi_1$ and the maximizers of
$\Phi_2$ are exactly the products $b^1\otimes b^2$ of maximizers of $\Phi_1$. In
particular, if $\Phi_1$ has a unique maximizer $b^*$, then $b^*\otimes b^*$ is the
unique maximizer of $\Phi_2$.
\end{proposition}

\begin{proof}
For $b^i\in\mathcal L_1$, $b^1\otimes b^2\in\mathcal L_2$ and entropies and energies add,
so $\Phi_2(b^1\otimes b^2)=\Phi_1(b^1)+\Phi_1(b^2)$; hence $\max\Phi_2\ge2\max\Phi_1$. Let $b$
maximize $\Phi_2$. By Lemma~\ref{lem:lat-interior} $b$ is positive and has messages
$\mu_{e\to v}$, which we view as positive $2\times2$ matrices indexed by the spins of the
two copies. The vertex weights $e^{h_v(\sigma+\tau)}$ have rank one and the edge weight
is $W_e\otimes W_e$, so $\mu_{e\to u_e}\propto W_eN_{e,w_e}W_e^{\mathsf T}$ and, by additivity
and Lemma~\ref{lem:lat-contraction},
$|\operatorname{cr}(\mu_{e\to u_e})|\le\tanh^2|J_e|\sum_{e'\ni w_e,\,e'\ne e}|\operatorname{cr}(\mu_{e'\to w_e})|$,
and symmetrically. Index messages by the directed edge along which they travel
($\mu_{e\to u_e}$ by $w_e\to u_e$). The vector $c_\alpha=|\operatorname{cr}(\mu_\alpha)|\ge0$
satisfies $c\le Pc$ with $P=\operatorname{diag}(\tanh^2|J_{e(\alpha)}|)\mathcal B^{\mathsf T}$,
whose spectral radius equals $\rho(\mathcal B\tanh^2|J|)\le1$; moreover $c_\alpha<(Pc)_\alpha$
whenever $c_\alpha>0$, by the strict form of Lemma~\ref{lem:lat-contraction} (if
$c_\alpha>0$ then $J_{e(\alpha)}\ne0$ and the matrix $N_{e,w_e}$ has non-zero cross ratio). If
the support $S$ of $c$ were non-empty, the principal submatrix $P_S$ would satisfy
$P_Sc_S\ge\lambda c_S$ for some $\lambda>1$ with $c_S>0$, hence
$\rho(P)\ge\rho(P_S)\ge\lambda>1$, a contradiction. So $c=0$, all messages have rank one,
and so do the $N_{e,v}$. Then $b_v$ and $b_e$ are products:
$b_v=b_v^1\otimes b_v^2$, $b_e=b_e^1\otimes b_e^2$ with $b^i\in\mathcal L_1$, and
$\Phi_2(b)=\Phi_1(b^1)+\Phi_1(b^2)\le2\max\Phi_1$, with equality iff both $b^i$ are maximizers.
\end{proof}

\begin{lemma}[Correlation bound]\label{lem:lat-corr}
Let $b(\sigma,\tau)\propto e^{J\sigma\tau}f(\sigma)g(\tau)$ with $J\in\R$ and $f,g>0$, and let
$\beta$ be the correlation coefficient of the two spins under $b$. Then
$|\beta|\le\tanh|J|<1$.
\end{lemma}

\begin{proof}
Write $b_{11}=b(+,+)$ and so on; $b_{11}b_{22}=e^{4J}b_{12}b_{21}$. By the AM--GM inequality,
$(b_{11}+b_{12})(b_{12}+b_{22})\ge(\sqrt{b_{11}b_{22}}+b_{12})^2$ and
$(b_{21}+b_{22})(b_{11}+b_{21})\ge(\sqrt{b_{11}b_{22}}+b_{21})^2$. With
$g=\sqrt{b_{11}b_{22}}=e^{2J}\sqrt{b_{12}b_{21}}$, the product of the four marginal
probabilities is at least $((g+b_{12})(g+b_{21}))^2\ge b_{12}^2b_{21}^2(e^{2J}+1)^4$, while
$b_{11}b_{22}-b_{12}b_{21}=b_{12}b_{21}(e^{4J}-1)$. Since
$\beta=4(b_{11}b_{22}-b_{12}b_{21})/\sqrt{\prod\text{marginals}\cdot 16}$, we get
$|\beta|\le|e^{4J}-1|/(e^{2J}+1)^2=\tanh|J|$.
\end{proof}

Consequently, in the framework of Section~\ref{sec:critical-framework}, if (H1) holds and
$\rho(\mathcal B\tanh^2J(0))<1$, then (H2) holds by Proposition~\ref{prop:lat-product},
and (H3) holds because the edge beliefs of $b^*$ have the form of
Lemma~\ref{lem:lat-interior}(b), so $\beta_e^2\le\tanh^2J_e(0)$ and the spectral radius is
monotone on non-negative matrices.

\subsection{Laplace expansion of lattice sums}\label{sec:lat-laplace}

\paragraph{Stirling.} Interpolate $\operatorname{Mult}(Mx)=\Gamma(M+1)/\prod_x\Gamma(Mx(x)+1)$
for complex $x$ with positive real parts. Binet's formula
$\log\Gamma(w+1)=(w+\frac12)\log w-w+\frac12\log2\pi+\mu(w)$ with
$\mu(w)=\int_0^\infty(\frac12-\frac1t+\frac1{e^t-1})\frac{e^{-wt}}t\dd t$ and
$0\le(\frac12-\frac1t+\frac1{e^t-1})/t\le\frac1{12}$ gives $|\mu(w)|\le1/(12\operatorname{Re}w)$
for $\operatorname{Re}w>0$. Applied to every multinomial in Lemma~\ref{lem:lat-types} this
gives, uniformly for $\xi$ in a complex neighbourhood of a compact set of positive
points of $\mathcal L$,
\begin{equation}\label{eq:lat-stirling}
 T_M(\xi)=M^{-p/2}B(\xi)e^{M\Phi(\xi)}\big(1+\epsilon_M(\xi)\big),\qquad
 B(\xi)=(2\pi)^{-p/2}\frac{\prod_v\big(\prod_x\nu_v(x)\big)^{(d_v-1)/2}}
 {\prod_e\big(\prod_{x,y}\nu_e(x,y)\big)^{1/2}},
\end{equation}
where $T_M(\xi)$ denotes the interpolated term, $\epsilon_M$ is holomorphic and
$|\epsilon_M|\le C/M$. (The exponent of $2\pi M$ is
$-\frac12[\sum_e(q^2-1)-\sum_v(d_v-1)(q-1)]=-\frac p2$, using $\sum_vd_v=2|E|$.)

\begin{lemma}[From lattice sums to integrals]\label{lem:lat-cot}
Let $Q=\prod_{j=1}^p[a_j,b_j]$ with $Ma_j,Mb_j\in\Z+\frac12$, let $0<\eta\le1$ and let
$g$ be holomorphic on a neighbourhood of
$Q_\eta=\{\xi\in\C^p:\operatorname{Re}\xi\in Q,\ |\operatorname{Im}\xi_j|\le\eta\}$. Then
\[
 \Big|\sum_{\xi\in Q\cap M^{-1}\Z^p}g(\xi)-M^p\int_Qg(\xi)\dd\xi\Big|
 \le C_Q\,p\,M^{p}\Big(\frac{e^{-2\pi M\eta}}{1-e^{-2\pi M\eta}}\sup_{Q_\eta}|g|
 +\eta\sup_{\partial_\eta Q}|g|\Big),
\]
where $\partial_\eta Q$ is the set of points of $Q_\eta$ with $\operatorname{Re}\xi_j\in\{a_j,b_j\}$
for some $j$, and $C_Q$ depends only on the side lengths.
\end{lemma}

\begin{proof}
First let $p=1$, $Q=[a,b]$, and let $R$ be the rectangle $[a,b]\times[-\eta,\eta]$. The
function $\pi M\cot(\pi M\zeta)$ has simple poles with residue $1$ at $M^{-1}\Z$ and no
pole on $\partial R$, so $\sum_{\xi\in M^{-1}\Z\cap(a,b)}g(\xi)=\frac1{2\pi\ii}\oint_{\partial R}g(\zeta)\pi M\cot(\pi M\zeta)\dd\zeta$.
On the part of $\partial R$ in the upper half plane write $\cot=-\ii+r_+$, on the lower part
$\cot=\ii+r_-$. By Cauchy's theorem the upper part of $\partial R$ (from $b$ to $a$) may be
replaced by the segment from $b$ to $a$, and the lower part by the segment from $a$ to
$b$, which turns the contributions of $\mp\ii$ into $\frac M2\int_a^bg+\frac M2\int_a^bg$.
The remainder is $\frac M{2\ii}\oint g r_\pm$. On the horizontal sides
$|r_\pm|\le2e^{-2\pi M\eta}/(1-e^{-2\pi M\eta})$; on the vertical sides
$\operatorname{Re}\zeta\in M^{-1}(\Z+\frac12)$, so $|\cot(\pi M\zeta)|=|\tanh(\pi M\operatorname{Im}\zeta)|\le1$
and $|r_\pm|\le2$. Thus, writing $L_j=b_j-a_j$, the error in coordinate $j$ is bounded by
\[
 M\left(2L_j\frac{e^{-2\pi M\eta}}{1-e^{-2\pi M\eta}}\sup_{Q_\eta}|g|
       +4\eta\sup_{\partial_\eta Q}|g|\right).
\]
Telescope the product of the lattice sums against the product of the operators
$M\int_{a_i}^{b_i}$. In each of the other coordinates $i\ne j$ both operators
have sup norm $ML_i$, since the endpoints are half a mesh from the lattice.
Multiplying the last bound by $\prod_{i\ne j}ML_i$ and summing over $j$ proves the
claim with $C_Q=4\prod_i\max(1,L_i)$.
\end{proof}

\paragraph{Gaussian constants.} Let $b$ be a positive point of $\mathcal L$. In lattice
coordinates the Hessian of $-H(p)$ at a positive probability vector $p$ on $r$ points
(with $r-1$ free coordinates) is the Fisher matrix
$F_p=\operatorname{diag}(1/p(x))_{x\ne0}+\mathbf 1\mathbf 1^{\mathsf T}/p(0)$, the inverse of the
covariance matrix $\Sigma_p$ of the indicators $(\mathbf 1_{\{X=x\}})_{x\ne0}$ under $p$,
and $\det F_p=1/\prod_xp(x)$. Hence $\mathsf Q=-\operatorname{Hess}\Phi(b)$ (the energy is
linear) is
\begin{equation}\label{eq:lat-Q}
 \mathsf Q=\sum_e\iota_e^*F_{b_e}-\sum_v(d_v-1)\iota_v^*F_{b_v},
\end{equation}
where $\iota_e,\iota_v$ are the linear maps from lattice coordinates to the free
coordinates of $\nu_e$ and $\nu_v$, and
\begin{equation}\label{eq:lat-gaussian-product}
 B(b)\,e^{-\frac12\xi^{\mathsf T}\mathsf Q\xi}=\frac{\prod_e\phi_{e}(\iota_e\xi)}
 {\prod_v\phi_{v}(\iota_v\xi)^{d_v-1}},
\end{equation}
where $\phi_e,\phi_v$ are the centred Gaussian densities with covariance matrices
$F_{b_e}^{-1}$ and $F_{b_v}^{-1}$. For each vertex let $U_v=(U_v^1,\dots,U_v^{q-1})$ be
functions on $S$ such that $\{1,U^1_v,\dots,U^{q-1}_v\}$ spans all functions on $S$ and
$U_v$ is centred with identity covariance under $b_v$ (a whitening of the indicators). For
an edge $e$, let $R_e$ be the covariance matrix of $(U_{u_e},U_{w_e})$ under $b_e$, which
has identity diagonal blocks and off-diagonal block $C_e=\EE_{b_e}U_{u_e}U_{w_e}^{\mathsf T}$,
and let
\begin{equation}\label{eq:lat-K}
 \mathsf K=\sum_e\iota_{e}^{\star}R_e^{-1}-\operatorname{diag}_{v}\big((d_v-1)I_{q-1}\big),
\end{equation}
a symmetric matrix indexed by pairs $(v,j)$, $j\le q-1$, where $\iota_e^\star$ places the
$2(q-1)$-block at the coordinates of $u_e$ and $w_e$. The coordinates
$y_v=\delta\EE[U_v]=\sum_x\delta\nu_v(x)U_v(x)$ of vertex perturbations are called
\emph{whitened coordinates}.

\begin{lemma}[Gaussian constant]\label{lem:lat-gauss}
Let $\ell$ be a surjective linear map from the vertex coordinates to $\R^r$ ($r\ge0$), and assume
$\mathsf Q$ is positive definite on $\ker\ell$. Write $\dd\xi=\dd s\,\dd\sigma$ on the fibres
of $s=\ell(\xi)$. In whitened coordinates use the same $s$, writing
$\ell(y)$ for the composition with the inverse coordinate change, and disintegrate
$\dd y=\dd s\,\dd\sigma(y)$ accordingly. Then
\[
 \int_{\ker\ell}B(b)e^{-\frac12\xi^{\mathsf T}\mathsf Q\xi}\dd\sigma(\xi)
 =(2\pi)^{-(q-1)|V|/2}\prod_e(\det R_e)^{-1/2}\int_{\{\ell(y)=0\}}e^{-\frac12y^{\mathsf T}\mathsf Ky}\dd\sigma(y).
\]
In particular, for $r=0$ the left side equals $\big(\prod_e\det R_e\cdot\det\mathsf K\big)^{-1/2}$.
Moreover, the Schur complement of $\mathsf Q$ on the vertex coordinates (the minimum of
$\xi^{\mathsf T}\mathsf Q\xi$ over the edge interior coordinates) equals
$y^{\mathsf T}\mathsf Ky$ in whitened coordinates; the block of $\mathsf Q$ on the edge interior
coordinates is positive definite.
\end{lemma}

\begin{proof}
The map from the free coordinates of $\nu_e$ to (free coordinates of the two marginals,
interior coordinates $\nu_e(x,y)$, $x,y\ne0$) is unimodular, and $\ell$ involves only vertex
coordinates. Integrating \eqref{eq:lat-gaussian-product} over the interior coordinates
replaces $\phi_e$ by the density of the image Gaussian, the centred normal density
$g_{\Sigma_e}$ with covariance $\Sigma_e$ of the indicator vectors of the two endpoints under
$b_e$. Now change variables $\xi_v=A_vy_v$ at each vertex, where $A_v$ maps whitened to
indicator coordinates; $A_vA_v^{\mathsf T}=\Sigma_{b_v}$, $|\det A_v|=\det\Sigma_{b_v}^{1/2}$,
$\det\Sigma_e=\det\Sigma_{b_{u_e}}\det\Sigma_{b_{w_e}}\det R_e$, and the fibre measures
transform by the same factor $\prod_v|\det A_v|$ as Lebesgue measure. Collecting the
determinants of $\Sigma_{b_v}$, the exponent of each is $\frac12-\frac{d_v}2+\frac{d_v-1}2=0$;
the powers of $2\pi$ collect to $-\frac{q-1}2\sum_v(d_v-(d_v-1))$; and the quadratic forms
in the exponent sum to $y^{\mathsf T}\mathsf Ky$. The last statement is the same computation
without the integral: minimizing a positive definite form $x^{\mathsf T}F_{b_e}x$ over the
interior coordinates at fixed marginals gives the form of the inverse covariance of the
marginal statistics, $\Sigma_e^{-1}$ (Gaussian marginalization), and the interior block of
$\mathsf Q$ is the sum over edges of the interior blocks of the $F_{b_e}$.
\end{proof}

For the Ising model ($q=2$) we take $U_v=(\sigma-m_v)/\sqrt{1-m_v^2}$; then
$R_e=\begin{psmallmatrix}1&\beta_e\\\beta_e&1\end{psmallmatrix}$ with $\beta_e$ the
standardized edge correlation, and
\begin{equation}\label{eq:lat-Ku}
 \mathsf K=\mathsf K_\beta,\qquad (\mathsf K_u)_{vv}=1+\sum_{e\ni v}\frac{u_e^2}{1-u_e^2},\quad
 (\mathsf K_u)_{vw}=-\sum_{e=vw}\frac{u_e}{1-u_e^2}\ (v\ne w).
\end{equation}
At $h=0$ and $\beta_e=-t$ this is the matrix of Lemma~\ref{lem:laws-hessian} in the
coordinates $y_v=m_v$.

\begin{lemma}[Weighted Ihara--Bass identity]\label{lem:lat-bass}
For complex edge weights $u_e\ne\pm1$,
$\det(I-\mathcal Bu)=\prod_e(1-u_e^2)\det\mathsf K_u$. If all $u_e$ are real with $|u_e|<1$ and
$\rho(\mathcal B|u|)<1$, then $\mathsf K_u$ is positive definite.
\end{lemma}

For the directed-weight identity and the Bethe Hessian formula see
Watanabe and Fukumizu \cite[Theorems~2 and~3]{watanabe2009zeta}.
We give the proof for equal weights on the two orientations of each edge.

\begin{proof}
Let $\mathsf S$ and $\mathsf T$ be the $V\times\vec E$ matrices with $\mathsf S_{v\alpha}=1$ iff
$\alpha$ starts at $v$ and $\mathsf T_{v\alpha}=1$ iff $\alpha$ ends at $v$, let $\mathsf J$ be
the reversal permutation matrix and $\mathsf U=\operatorname{diag}(u_{e(\alpha)})$. Then
$\mathcal B=\mathsf T^{\mathsf T}\mathsf S-\mathsf J$, and $I+\mathsf J\mathsf U$ is block
diagonal with blocks $\begin{psmallmatrix}1&u_e\\u_e&1\end{psmallmatrix}$, so by Sylvester's
determinant identity
\[
 \det(I-\mathcal B\mathsf U)=\det(I+\mathsf J\mathsf U)\det\big(I-\mathsf S\mathsf U(I+\mathsf J\mathsf U)^{-1}\mathsf T^{\mathsf T}\big).
\]
The block of $\mathsf U(I+\mathsf J\mathsf U)^{-1}$ is
$\frac{u_e}{1-u_e^2}\begin{psmallmatrix}1&-u_e\\-u_e&1\end{psmallmatrix}$, and
$(\mathsf SX\mathsf T^{\mathsf T})_{vw}=\sum_{\alpha,\beta}\mathsf S_{v\alpha}X_{\alpha\beta}\mathsf T_{w\beta}$
collects $\frac{u_e}{1-u_e^2}$ for each edge from $v$ to $w$ ($\beta=\alpha$) and
$-\frac{u_e^2}{1-u_e^2}$ for each directed edge out of $v$ when $w=v$ ($\beta=\bar\alpha$).
Thus the last matrix is $\mathsf K_u$. For the second statement, $t\mapsto\mathsf K_{tu}$,
$t\in[0,1]$, is a continuous path of real symmetric matrices from $I$ with
$\det\mathsf K_{tu}\ne0$, because $\rho(t\mathcal Bu)\le t\rho(\mathcal B|u|)<1$ and
$|tu_e|<1$; so no eigenvalue crosses $0$.
\end{proof}

\paragraph{Two replicas at a product point.} Let $b=b^1\otimes b^2$ with Ising points
$b^1,b^2$ (magnetizations $m^i_v$, standardized edge correlations $\beta^i_e$). Use
$U_v=(U^1_v,U^2_v,U^1_vU^2_v)$ with $U^i_v=(\sigma_i-m^i_v)/\sqrt{1-(m^i_v)^2}$. Under
$b_v$ these are centred with identity covariance ($\EE[U^1U^2]=\EE U^1\EE U^2=0$,
$\EE[U^1\cdot U^1U^2]=\EE(U^1)^2\EE U^2=0$, $\EE(U^1U^2)^2=1$), and under $b_e$ the only
non-zero cross-covariances between the endpoints are
$\EE U^1_uU^1_w=\beta^1_e$, $\EE U^2_uU^2_w=\beta^2_e$ and
$\EE U^1_uU^2_uU^1_wU^2_w=\beta^1_e\beta^2_e$. Hence, ordering the coordinates by
\emph{channel},
\begin{equation}\label{eq:lat-channels}
 \mathsf K(b^1\otimes b^2)=\mathsf K_{\beta^1}\oplus\mathsf K_{\beta^2}\oplus\mathsf K_{\beta^1\beta^2},
 \qquad
 \det R_e=(1-(\beta^1_e)^2)(1-(\beta^2_e)^2)(1-(\beta^1_e\beta^2_e)^2),
\end{equation}
and the whitened coordinates of a perturbation of the copy-$i$ magnetizations lie in
channel $i$: $\delta m^i_v=\sqrt{1-(m^i_v)^2}\,y^i_v$.

\subsection{Proof of Lemma~\ref{lem:two-replica}}\label{sec:lat-proof-two}

We prove the lemma together with its non-degenerate version, which is used for law~A.
Write $r\in\{0,1\}$ for the dimension of the kernel in (H1) ($r=0$ denotes the non-degenerate
case with no kernel coordinate, $\kappa=0$, $\mathsf D=\infty$ and $M^{l/\mathsf D}=1$
in \eqref{eq:two-replica}). For $r=1$ use a linear functional of the vertex
magnetization increments from $b^*$ that does not vanish on the kernel vector
(in the application, the staggered magnetization). Write $\hat s_i$ for this
coordinate in copy $i$ and $s_i=\hat s_i-\chi(z_i)$ for the translated coordinate
of Section~\ref{sec:critical-framework}, where $\chi(0)=0$. Their
differentials in the type variables agree. In particular, changing the origin
of this coordinate leaves the transverse spaces unchanged. Let $\Phi_l(\cdot;\bz)$ be the Bethe functional of the $l$-fold
replica with parameters $z_1,\dots,z_l$ in the copies, and $\xi^*=\xi(b^{*\otimes l})$.

\emph{Step 1: the transverse Hessian.} By (H1), $\mathsf Q_1=-\operatorname{Hess}\Phi_1(b^*)$
is positive semidefinite (as $b^*$ is a maximizer), its block on the edge interior
coordinates is positive definite, and its Schur complement on the vertex coordinates is
the reduced Hessian, which by Lemma~\ref{lem:lat-gauss} is congruent to $\mathsf K_\beta$;
so $\ker\mathsf Q_1$ has dimension $r$ and does not meet $\{s=0\}$, and $\mathsf Q_1$ is
positive definite on $\{s=0\}$. For $l=2$, the same lemma and \eqref{eq:lat-channels} show
that the Schur complement of $\mathsf Q_2$ is congruent to
$\mathsf K_\beta\oplus\mathsf K_\beta\oplus\mathsf K_{\beta^2}$, so the kernel of $\mathsf Q_2$ is
$\ker\mathsf Q_1$ in channel $1$ plus $\ker\mathsf Q_1$ in channel $2$, provided
$\mathsf K_{\beta^2}$ is positive definite; and this holds by (H3) and
Lemma~\ref{lem:lat-bass} with $u=\beta^2$, $\beta=\beta(0)$. Hence $\mathsf Q_l$ is
positive definite on $\{s_1=\dots=s_l=0\}$.

\emph{Step 2: transverse stationary points.} Choose affine coordinates $(\bs,y)$ on the
lattice coordinates, $\bs=(s_1,\dots,s_l)$ ($\bs$ absent if $r=0$), with $\dd\xi=J_0\dd\bs\dd y$.
By Step~1 and the implicit function theorem there is a holomorphic
$y_*(\bs,\bz)$, defined for $\bs,\bz$ in a complex neighbourhood of $0$, at which
$\partial_y\Phi_l=0$, with $y_*(0,0)=y(\xi^*)$; it is the unique such point near
$y(\xi^*)$. For $l=1$ the paper defines $f(s,z)=-\Phi_1(s,y_*(s,z);z)$ and $f_0(z)=f(0,z)$.
For $l=2$ we claim
\begin{equation}\label{eq:lat-additive}
 \Phi_2(\bs,y_*(\bs,\bz);\bz)=-f(s_1,z_1)-f(s_2,z_2).
\end{equation}
Let $\nu^i$ be the one-replica point with coordinates $(s_i,y_*(s_i,z_i))$ and
$\nu=\nu^1\otimes\nu^2$. Entropies of products are sums (the arguments of the entries
are small, so the principal logarithms add), so $\Phi_2(\nu)=\Phi_1(\nu^1;z_1)+\Phi_1(\nu^2;z_2)$.
The gradient of $\Phi_2$ at $\nu$ is separable: $\partial\Phi_2/\partial\nu_e(x,y)$ equals
$\sum_i[\varphi_e(z_i)(x_i,y_i)-\log\nu^i_e(x_i,y_i)]-1$, and similarly at vertices. For a
tangent vector $\delta$ of $\operatorname{aff}\mathcal L_2$ the pairing with a separable function
only sees the copy marginals $\delta^i$ of $\delta$ (and $\sum\delta_e=0$), so
$\dd\Phi_2(\nu)[\delta]=\sum_i\dd\Phi_1(\nu^i;z_i)[\delta^i]$. If $\delta$ is transverse
($\delta s_1=\delta s_2=0$), each $\delta^i$ is transverse for one replica, so the
right side vanishes. Hence $\nu$ is a transverse stationary point and, by uniqueness,
\eqref{eq:lat-additive} holds. (No assumption on $z_1,z_2$ is needed beyond smallness.)

\emph{Step 3: localization.} Put
$\Psi(\xi,\bz)=\Phi_l(\xi;\bz)+\sum_if_0(z_i)$. At $\bz=0$, $\Psi\le0$ on $\mathcal L_l$ with
equality only at $\xi^*$, by (H1) for $l=1$ and (H2) for $l=2$. Let $Q$ be a small closed
box of positive points around $\xi^*$, rounding the faces of a fixed
box to the nearest points of $M^{-1}(\Z+\frac12)$ so that
$\Psi(\cdot,0)$ is real-analytic near $Q$. By compactness and continuity of $\Phi_l$ on the
closed polytope there is $\gamma>0$ independent of large $M$ with $\Psi(\cdot,0)\le-2\gamma$ on $\mathcal L_l\setminus Q^\circ$
and on $\partial Q$. For real lattice points $|T_M(n;\bz)|=T_M(n;\operatorname{Re}\theta,\operatorname{Re}\varphi)$,
and the energy is linear in the parameters, so by \eqref{eq:lat-crude}
\[
 \sum_{n/M\notin Q}\big|T_M(n;\bz)\big|\,\Big|e^{M\sum_if_0(z_i)}\Big|
 \le(M+1)^{c_1+p}e^{M(-2\gamma+C|\bz|)} .
\]
\emph{Step 4: lattice sum to integral.} On a complex neighbourhood of $Q$ write
$T_M(\xi;\bz)e^{M\sum f_0(z_i)}=M^{-p/2}B(\xi)(1+\epsilon_M)e^{M\Psi(\xi,\bz)}$ by
\eqref{eq:lat-stirling}. For real $\xi\in Q$ and real $\zeta$ with $|\zeta|\le\eta$,
\[
 \operatorname{Re}\Psi(\xi+\ii\zeta,\bz)\le\Psi(\xi,0)+C(|\bz|+|\zeta||\bz|+|\zeta|^2),
\]
because $\Psi(\cdot,0)$ is real on real points, so
$\operatorname{Re}(\ii\nabla_\xi\Psi(\xi,\bz)\cdot\zeta)=-\operatorname{Im}\nabla_\xi\Psi(\xi,\bz)\cdot\zeta=O(|\bz||\zeta|)$.
Apply Lemma~\ref{lem:lat-cot}: the first error is at most
$M^{p}e^{M(C|\bz|+C\eta|\bz|+C\eta^2-2\pi\eta)}$ and the second at most
$M^{p}e^{M(-2\gamma+C|\bz|+C\eta|\bz|+C\eta^2)}$. Choose first $\eta$ with $C\eta<\pi$ and
$C\eta^2<\gamma$, then $|\bz|$ so small that all exponents are at most $-2\delta<0$.
Together with Step~3,
\[
 \EE\prod_iZ_M(z_i)e^{Mf_0(z_i)}=M^{p/2}\int_QB(\xi)(1+\epsilon_M)e^{M\Psi(\xi,\bz)}\dd\xi+O(e^{-\delta M}).
\]
\emph{Step 5: integration over the transverse coordinates.} Choose $a>0$ and a closed
box $Y$ of radius $\varrho$ around $y(\xi^*)$ with $[-a,a]^{lr}\times Y\subset Q$ in the
coordinates of Step~2, such that $|y_*(\bs,\bz)-y(\xi^*)|\le\varrho/4$ for
$|\operatorname{Re}\bs|\le a$, $|\operatorname{Im}\bs|\le a$ and $\bz$ small, and such
that $\operatorname{Hess}_y(-\Psi)$ has real part at least $\lambda I$ on the complex
$2\varrho$-neighbourhood of $\{0\}\times Y$ for small $\bz$ ($\lambda>0$; this holds at
the base point by Step~1 and nearby by continuity). The order of choices is: $Q$, then $\varrho$, then $a$
(small enough for the continuity requirements below), then the range of $\bz$. Here the inclusion of the real box in $Q$ is taken at $\bz=0$.
First truncate the integral to $[-a,a]^{lr}\times Y$ in the real coordinates
$(\hat{\bs},y)$. The omitted part is uniformly separated from $\xi^*$,
so $\Psi(\cdot,0)\le-\gamma'<0$ there. Its contribution stays exponentially
small for small $\bz$. When $r=1$ move each $\hat s_i$-segment to
$\chi(z_i)+[-a,a]$. On the connecting faces at $\bz=0$ at least one
$\hat s_i$ equals $\pm a$, so the maximum of $\Psi$ is strictly negative.
By compactness this holds for the real part on the entire swept boundary
for all small complex $\bz$. Cauchy's theorem therefore gives an
exponentially small error, leaving the fixed real segments in $s_i$.
On $[-a,a]^{lr}\times Y$ write, by Fubini,
\[
 M^{p/2}J_0\int_{[-a,a]^{lr}}e^{-M\sum_i(f(s_i,z_i)-f_0(z_i))}\,
 \Big[\int_Ye^{M(\Psi-\Psi_*)}B(1+\epsilon_M)\dd y\Big]\dd\bs,
 \qquad \Psi_*=\Psi(\bs,y_*,\bz),
\]
using \eqref{eq:lat-additive}. Define
$A_{l,M}(\bs,\bz)=J_0M^{(p-lr)/2}\int_Ye^{M(\Psi-\Psi_*)}B(1+\epsilon_M)\dd y$; it is
holomorphic in $(\bs,\bz)$ in a fixed complex neighbourhood because the domain is fixed.
To evaluate it, move the contour from $Y$ to $y_*+(Y-y(\xi^*))$ along the homotopy
$Y\times[0,1]\ni(y,\tau)\mapsto y+\tau(y_*-y(\xi^*))$; the holomorphic top form is closed, so
by Stokes' theorem the change equals an integral over the image of $\partial Y\times[0,1]$.
At $\bs=0$, $\bz=0$ the homotopy is constant and $\Psi-\Psi_*\le-\lambda\varrho^2/2$ on
$\partial Y$; by uniform continuity, after shrinking $a$ and the range of $\bz$,
$\operatorname{Re}(\Psi-\Psi_*)\le-\lambda\varrho^2/4$ on the image, which is therefore
$O(e^{-\delta M})$. On the moved contour put $y=y_*+w$, $w$ real. Since $\partial_y\Psi=0$ at
$y_*$, the integral form of Taylor's remainder gives
$\Psi-\Psi_*=-\int_0^1(1-\tau)\,w^{\mathsf T}\operatorname{Hess}_y(-\Psi)(y_*+\tau w)\,w\dd\tau$,
so $\operatorname{Re}(\Psi-\Psi_*)\le-\lambda|w|^2/2$, and
$\Psi-\Psi_*=-\frac12w^{\mathsf T}\mathsf H w+O(|w|^3)$ with
$\mathsf H=\mathsf H(\bs,\bz)=\operatorname{Hess}_y(-\Psi)$ at $y_*$, holomorphic, with
$\operatorname{Re}\mathsf H\ge\lambda I$. Substituting $w=v/\sqrt M$
and using $|e^{x}-1|\le|x|e^{|x|}$ for the cubic remainder and the Lipschitz bound for
$B$,
\[
 A_{l,M}=A_l+O(M^{-1/2}),\qquad
 A_l(\bs,\bz)=J_0(2\pi)^{(p-lr)/2}\det\mathsf H(\bs,\bz)^{-1/2}B(\bs,y_*(\bs,\bz)),
\]
uniformly. Here $\varrho$ is chosen small enough that the exponent
error $CM|w|^3$ is bounded by $\lambda M|w|^2/4$ on the moved box.
We use $\int_{\R^k}e^{-\frac12v^{\mathsf T}\mathsf Hv}\dd v=(2\pi)^{k/2}\det\mathsf H^{-1/2}$
for $\operatorname{Re}\mathsf H$ positive definite, with the branch that is positive on real
matrices (both sides are holomorphic on this convex set and agree on real positive
definite $\mathsf H$). Finally $M^{-l\kappa}M^{p/2}M^{-(p-lr)/2}=M^{l/\mathsf D}$ for $r=1$,
which is \eqref{eq:two-replica}; and $A_l(0,0)>0$.

\emph{Step 6: the constants at the base point.} By construction
$A_l(0,0)=\int_{\{\bs=0\}}B(\xi^*)e^{-\frac12\xi^{\mathsf T}\mathsf Q_l\xi}\dd\sigma$. By
Lemma~\ref{lem:lat-gauss}, \eqref{eq:lat-channels}, and the fact that the constraint
$\bs=0$ involves only channels $1$ and $2$,
\[
\begin{gathered}
 \frac{A_2(0,0)}{A_1(0,0)^2}
 =(2\pi)^{-|V|/2}\prod_e(1-\beta_e^4)^{-1/2}\int_{\R^V}e^{-\frac12y^{\mathsf T}\mathsf K_{\beta^2}y}\dd y\\
 =\Big(\prod_e(1-\beta_e^4)\det\mathsf K_{\beta^2}\Big)^{-1/2}
 =\det(I-\mathcal B\beta^2)^{-1/2}
\end{gathered}
\]
by Lemma~\ref{lem:lat-bass}, with $\beta=\beta(0)$. For $r=0$ the same computation gives,
first at real $\bz$ near $0$ and then by holomorphy on a neighbourhood,
\begin{equation}\label{eq:lat-constants-nondeg}
 A_1(z)=\det(I-\mathcal B\beta(z))^{-1/2},\qquad
 A_2(z_1,z_2)=A_1(z_1)A_1(z_2)\det\big(I-\mathcal B\beta(z_1)\beta(z_2)\big)^{-1/2},
\end{equation}
where $\beta_e(z)$ is the holomorphic continuation of the standardized edge correlation
of the BP point and the square roots are positive at $z=0$. \qed

\subsection{Planted cycles and small subgraph conditioning}\label{sec:lat-ssc}

A \emph{cyclic word} of length $\ell\ge1$ is a sequence $\alpha_1,\dots,\alpha_\ell$ of
directed edges of $\Gamma$ such that $\mathcal B_{\alpha_j\alpha_{j+1}}=1$ for all $j$
(indices mod $\ell$); words of length $2$ use two parallel edges. A \emph{cycle class}
$c$ is an orbit $O(c)$ of cyclic words under rotation and reversal; its length is
$\ell(c)$. For edge weights $u$ put $u_c=\prod_ju_{e(\alpha_j)}$ and
$\gamma_c=|O(c)|/(2\ell(c))$. Every closed walk counted by $\operatorname{tr}(\mathcal Bu)^\ell$
is a cyclic word, so
\begin{equation}\label{eq:lat-trace}
 \sum_c\gamma_cu_c^2=\frac12\sum_{\ell\ge1}\frac{\operatorname{tr}(\mathcal Bu^2)^\ell}\ell
 =-\frac12\log\det(I-\mathcal Bu^2)\qquad\text{if }\rho(\mathcal Bu^2)<1 .
\end{equation}
For a cycle class $c$ let $X_{c,M}$ be the number of cycles (simple closed paths) of the
lift whose projection, read from any vertex in any direction, is a word of $O(c)$.

\begin{lemma}[Planted cycles]\label{lem:lat-planted}
Let $\Gamma$ carry an Ising model with real parameters, and assume that $\Phi_1$ has a
unique maximizer $b^*$ (degenerate or not); let $\beta_e$ be its standardized edge
correlations and $\delta_c=\beta_c$. For distinct classes $c_1,\dots,c_k$ and integers
$j_1,\dots,j_k\ge0$,
\[
 \EE\prod_i(X_{c_i,M})_{j_i}\to\prod_i\gamma_{c_i}^{j_i},\qquad
 \frac{\EE\big[Z_M\prod_i(X_{c_i,M})_{j_i}\big]}{\EE Z_M}\to\prod_i\big(\gamma_{c_i}(1+\delta_{c_i})\big)^{j_i},
\]
where $(x)_j$ is the falling factorial. In particular the $X_{c,M}$ converge jointly to
independent Poisson variables with means $\gamma_c$.
\end{lemma}

\begin{proof}
A \emph{rooted lift} of a word $\alpha_1\dots\alpha_\ell\in O(c)$ is a sequence of sheets
$k_1,\dots,k_\ell$ such that the lifted vertices $(\mathrm{tail}(\alpha_j),k_j)$ are distinct;
it is present in $H$ if for each $j$ the edge permutation of $e(\alpha_j)$ maps $k_j$ to
$k_{j+1}$ (or $k_{j+1}$ to $k_j$ if $\alpha_j$ is reversed). Each cycle of the lift in class
$c$ corresponds to exactly $2\ell$ present rooted lifts. Thus $\prod_i(X_{c_i})_{j_i}$ is
$\prod_i(2\ell(c_i))^{-j_i}$ times the number of present tuples of rooted lifts with pairwise
distinct underlying cycles. The expectation is the correspondingly weighted sum
of probabilities of events $A$ specified by $L=\sum_i j_i\ell(c_i)$ edge traversals.
Write each traversal as $\pi_e(a)=b$ in the chosen orientation of the base edge.
Discard inconsistent tuples and count identical constraints just once, retaining
the edge identity even for parallel edges. Let $r_e$ count the resulting
constraints on $e$. Their total is the number $e(U)$ of edges of the union $U$.

\emph{Disjoint tuples.} If the cycles of the tuple are pairwise vertex-disjoint, the
constraints are distinct and consistent and $\PP(A)=\prod_e1/(M)_{r_e}=M^{-L}(1+O(M^{-1}))$,
since $\sum_e r_e=L$. The number of such tuples is
$\prod_i|O(c_i)|^{j_i}M^L(1+O(M^{-1}))$. This gives the main terms.

\emph{Overlapping tuples.} Otherwise $U$
has some component containing two distinct cycles, so $e(U)\ge v(U)+1$. For each of the
boundedly many overlap patterns the number of tuples is $O(M^{v(U)})$ and $\PP(A)\le
CM^{-e(U)}$ (or $0$ if the constraints are inconsistent). So these tuples contribute $O(M^{-1})$.
This proves the first statement.

\emph{Weighted version.} Fix a spin configuration $X$ and a compatible type
with tables $n_v,n_e$. Work first in a box $Q$ around the interior maximizer
$b^*$, with all entries of $\nu=n/M$ bounded below by $\epsilon_0>0$.
For each $e=uw$, let $t_e(x,y)$ count the distinct constraints on $e$ with
endpoint spins $(x,y)$ and write $t_{e,u},t_{e,w}$ for its marginals.
Given $X$ and the tables, the conditional probability of the constraints on $e$ is
\[
 \rho_e=\frac{\prod_{x,y}(n_e(x,y))_{t_e(x,y)}}
 {\prod_x(n_u(x))_{t_{e,u}(x)}\prod_y(n_w(y))_{t_{e,w}(y)}} .
\]
Indeed, remove the prescribed pairs before counting the remaining matchings
as in Lemma~\ref{lem:lat-types}. Averaging over $X$ with the vertex counts fixed,
a spin assignment $\xi$ on the $v(U)$ distinct touched vertices has probability
$\prod_v[\prod_x(n_v(x))_{m_v(x)}/(M)_{\sum_xm_v(x)}]$, where $m_v(x)$ counts
those vertices above $v$ assigned spin $x$. Every vertex and edge of $U$ thus
enters exactly once, including at intersections. All factorial orders are bounded
by $L$, so uniformly on $Q$ we obtain
\[
\begin{gathered}
 \frac{\EE[Z_M\mathbf 1_A;\ \text{type}=n]}{\PP(A)\,T_M(n)}
 =\tau_A(\nu)\big(1+O(M^{-1})\big),\\
 \tau_A(\nu)=\sum_\xi\prod_{\text{touched }(v,k)}\nu_v(\xi_{v,k})
 \prod_{\text{constraints}}\frac{\nu_e(x,y)}{\nu_u(x)\nu_w(y)},
\end{gathered}
\]
uniformly. For disjoint cycles $\tau_A$ factorizes into traces
$\operatorname{tr}\prod_jN_{\alpha_j}(\nu)$, where
\[
 N_\alpha(x,y)=\frac{\nu_e(x,y)}{\sqrt{\nu_{\mathrm{tail}}(x)\,\nu_{\mathrm{head}}(y)}}
\]
(transposed for reversed $\alpha$). In the orthonormal bases $\{\sqrt{b_v},\ U_v\sqrt{b_v}\}$ of $\R^S$, $N_\alpha(b^*)$ is
$\operatorname{diag}(1,\beta_e)$, so the trace at $b^*$ is $1+\delta_c$. For $\nu\in Q$ we also
have $\rho_e\le(C/M)^{r_e}$. For $\nu\notin Q$ we only use that inserting the indicator of $A$ does not
increase the expectation. By Lemma~\ref{lem:lat-types} and uniqueness of the maximizer,
$\sum_{n/M\notin Q}T_M(n)\le e^{-\gamma M}\EE Z_M$ for some $\gamma>0$ (the lower bound
$\EE Z_M\ge(M+1)^{-c_1}e^{M\Phi_1(b^*)-C}$ follows from \eqref{eq:lat-crude} at the
lattice point nearest to $b^*$), and the annealed type law $T_M(n)/\EE Z_M$ concentrates
at $b^*$ for the same reason. Since $\tau_A$ is continuous on $Q$, for disjoint tuples
$\EE[Z_M\mathbf 1_A]/\EE Z_M=\PP(A)(\prod_i(1+\delta_{c_i})^{j_i}+o(1))$, uniformly in the
tuple, while for overlapping tuples $\EE[Z_M\mathbf 1_A]/\EE Z_M\le CM^{-e(U)}+e^{-\gamma M}$.
Summing as before gives the second statement.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:amplitude}]
We give the joint convergence argument in small subgraph conditioning
\cite{janson1995contiguity,jansonLuczakRucinski2000}. Take $Y_M(0)$ as normalized in
\eqref{eq:two-replica}. Its ratio to its mean equals $Z_M(0)/\EE Z_M(0)$.
Write $Y_M=Y_M(0)$ in the following moment ratios. We use joint
convergence of the $X_{c,M}$ to independent Poisson$(\gamma_c)$ variables and the
convergence of $\EE[Y_M\prod(X_{c_i})_{j_i}]/\EE Y_M$ to $\prod(\gamma_{c_i}(1+\delta_{c_i}))^{j_i}$,
both from Lemma~\ref{lem:lat-planted}; $\sum_c\gamma_c\delta_c^2<\infty$, which is
\eqref{eq:lat-trace} with $u=\beta$ and (H3); and
$\EE Y_M^2/(\EE Y_M)^2\to\exp(\sum_c\gamma_c\delta_c^2)$. For the last one, put
$s_i=M^{-1/\mathsf D}u_i$ in \eqref{eq:two-replica} at $z_1=z_2=0$ and in its case $l=1$; since
$f(s,0)-f_0(0)=cs^{\mathsf D}+O(s^{\mathsf D+1})$ with $c>0$, dominated convergence gives
$\EE Y_M(0)^l\to A_l(0,0)\big(\int_\R e^{-cu^{\mathsf D}}\dd u\big)^l$, and Step~6 of
Section~\ref{sec:lat-proof-two} with \eqref{eq:lat-trace} gives
$A_2(0,0)/A_1(0,0)^2=\det(I-\mathcal B\beta^2)^{-1/2}=\exp(\sum_c\gamma_c\delta_c^2)$.

Here is why these facts give the joint limit. Set $R_M=Z_M(0)/\EE Z_M(0)$.
Take a subsequential limit $(R,(X_c)_c)$ of $R_M$ together with all cycle
counts in the countable product topology. Such limits exist by the second
moment bound and coordinatewise tightness. Under the probability density
$R_M$, every finite vector of counts converges to independent Poisson
variables of means $\gamma_c(1+\delta_c)$ by factorial moments (the limiting
law has an entire moment generating function). For bounded tests of those
counts, uniform integrability of $R_M$ passes this identity to the limit.
Taking the likelihood ratio on the finite count space therefore gives
\[
 \EE[R\mid (X_c)_{\ell(c)\le K}]
 =W_K:=\prod_{\ell(c)\le K}(1+\delta_c)^{X_c}e^{-\gamma_c\delta_c}.
\]
Now $\EE W_K^2=\exp(\sum_{\ell(c)\le K}\gamma_c\delta_c^2)$ increases to
$\lim_M\EE R_M^2$, while $\EE R^2\le\liminf_M\EE R_M^2$. Thus
$\EE(R-W_K)^2=\EE R^2-\EE W_K^2\to0$, so $R=W=\lim_K W_K$ almost surely
by martingale convergence. The limit is positive: $|\delta_c|$ is uniformly
less than one by Lemma~\ref{lem:lat-corr}, the centred linear terms of
$\log W_K$ have summable variances, and the remainders are absolutely
summable in expectation. This determines every subsequential joint law.
Finally $\EE Y_M(0)\to u_1L(0)>0$ by the first moment calculation.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:critical-nondeg}]
Here $\Gamma=G$ with $2M$ sheets, $r=0$, and for every real $h$ the Bethe functional of
$G$ has a unique maximizer (Section~\ref{sec:laws}); at $h=0$ it is non-degenerate
(Lemma~\ref{lem:laws-hessian}), (H2) and (H3) hold by Proposition~\ref{prop:lat-product}
and Lemma~\ref{lem:lat-corr} since $(d-1)\tst^2<1$. Let $U=\{|h|<\delta_0\}$ be so small that
Section~\ref{sec:lat-proof-two} applies with base point $h=0$ for all parameters in $U$,
that $q_e:=\sup_U|\beta_e(h)|<1$ and $\rho(\mathcal Bq^2)<1$, and that
$\det(I-\mathcal B\beta(h))\ne0$ on $U$.

\emph{Means and tightness.} At real $h$ the maximizer is the constant BP point and
$f_0(h)=-\Phi_1(b^*(h))=-np(h)$, hence $f_0=-np$ on $U$ by holomorphy, and
$R_M(h)=e^{-Np(h)}Z_H(h)=e^{2Mf_0(h)}Z_H(h)$ is the normalized partition function of
Section~\ref{sec:lat-proof-two} for the $2M$-lift of $G$. So $\EE R_M(h)\to A_1(h)=C(h)$ and, since
$Z_H(\bar h)=\overline{Z_H(h)}$ for real couplings,
$\EE|R_M(h)|^2=\EE R_M(h)R_M(\bar h)\to A_2(h,\bar h)$, uniformly on $U$. By the
sub-mean-value inequality, $\EE\sup_K|R_M|^2\le C_K\int_{U'}\EE|R_M|^2\dd A$ for compact
$K\subset U'\Subset U$, so the laws of $R_M$ are tight in the space $\mathcal H(U')$ of
holomorphic functions with the topology of locally uniform convergence.

\emph{The limit function.} With $q_e$ as above,
$\sum_c\gamma_c\sup_U|\delta_c|^2<\infty$ by \eqref{eq:lat-trace}. Hence
$\sum_cX_c|\log(1+\delta_c)-\delta_c|\le C\sum_cX_c\sup_U|\delta_c|^2$ is finite almost surely, and
the partial sums $S_K(h)=\sum_{\ell(c)\le K}(X_c-\gamma_c)\delta_c(h)$ form a martingale with
values in the Bergman space $A^2(U')$, bounded in $L^2$ because
$\EE\|S_K\|^2\le|U'|\sum_c\gamma_c\sup_U|\delta_c|^2$; by Doob's inequality it converges
almost surely in $A^2(U')$, hence locally uniformly. So
$A(h)=C(h)\exp(\sum_c\{X_c\log(1+\delta_c(h))-\gamma_c\delta_c(h)\})$ is a random element of
$\mathcal H(U')$ without zeros.

\emph{Identification.} Fix real $h_1,\dots,h_k\in U'$. At each real $h\in U'$ the proof of
Lemma~\ref{lem:amplitude} applies with $r=0$: Lemma~\ref{lem:lat-planted} holds at $h$, the
second moment ratio tends to $A_2(h,h)/A_1(h)^2=\det(I-\mathcal B\beta(h)^2)^{-1/2}
=\exp(\sum_c\gamma_c\delta_c(h)^2)$ by \eqref{eq:lat-constants-nondeg} and
\eqref{eq:lat-trace}, and $|\beta_e(h)|\le\tst$ by Lemma~\ref{lem:lat-corr}. So $R_M(h)/\EE R_M(h)\Rightarrow W(h)=\exp(\sum_c\{X_c\log(1+\delta_c(h))-\gamma_c\delta_c(h)\})$
jointly with the cycle counts. Writing $W_K(h)$ for the same product over
$\ell(c)\le K$ evaluated at the counts $X_{c,M}$ of the lift, joint convergence implies that
$R_M(h)/\EE R_M(h)-W_K(h)$ converges in law to $W(h)-W_K(h)$, which tends to $0$ in
probability as $K\to\infty$. Since $(W_K(h_j))_j$ is a continuous function of finitely many
cycle counts, $(R_M(h_j))_j\Rightarrow(C(h_j)W(h_j))_j=(A(h_j))_j$. Every subsequential limit
of $R_M$ in $\mathcal H(U')$ therefore has the same finite-dimensional distributions on a
dense countable subset $D$ of $U'\cap\R$ as $A$. Restriction to $D$ is a continuous injective
map from the Polish space $\mathcal H(U')$ to $\C^D$ (identity theorem), hence a Borel
isomorphism onto its image (Lusin--Souslin), so the subsequential limit has the law of $A$.
Thus $R_M\Rightarrow A$ in $\mathcal H(U')$.

\emph{No zeros.} For compact $K\subset U'$ the set of $f\in\mathcal H(U')$ with a zero in $K$
is closed (Hurwitz), and $A$ has no zero; by the portmanteau theorem
$\PP(R_M\text{ has a zero in }K)\to0$.
\end{proof}

\begin{remark}
The identification uses only the individual second moments and the
joint law with the same cycle counts, proved above. In particular it
requires no mixed second moment at distinct real parameters.
\end{remark}

\section{Proofs for Sections~\ref{sec:switch} and~\ref{sec:cuts}}\label{app:sc}

This appendix contains the proofs of the statements of Sections~\ref{sec:switch}
and~\ref{sec:cuts} that are not proved in the text. Sections~\ref{sec:sc-comb}--\ref{sec:sc-measures}
concern switched lifts. The remaining sections treat the conditioned law and its imaginary zeros. Notation is that of
Sections~\ref{sec:switch} and~\ref{sec:cuts}. For a vertex set $U$ of a graph $H$ we write
$\partial_HU$ for the set of edges with exactly one end in $U$ and $H[U]$ for the induced
subgraph.

\subsection{Combinatorics of switched lifts: proof of Proposition~\ref{prop:switch-combinatorics}}
\label{sec:sc-comb}

\begin{lemma}[expansion of uniform lifts]\label{lem:sc-expansion}
Let $\Gamma$ be a finite connected loopless multigraph with $v_0$ vertices and cycle rank at
least $2$, and let $L$ be its uniform labelled $M$-lift, with $N_L=v_0M$ vertices. There is
$c_1=c_1(\Gamma)>0$ such that with probability $1-o(1)$ every $U\subseteq V(L)$ with
$0<|U|\le N_L/2$ has $|\partial_LU|\ge c_1|U|$. In particular $L$ is connected with high
probability.
\end{lemma}

\begin{proof}
Fix a spanning tree $T$ of $\Gamma$ and a root $o$. Relabelling the fibres along $T$ does not
change the law of the lift, and makes the permutations of the tree edges the identity; the
permutations of the non-tree edges remain independent and uniform. Since the cycle rank is at
least $2$, there are two non-tree edges $g_1,g_2$ with independent uniform permutations
$\pi_1,\pi_2$. Identify each fibre with $[M]$, let $U_x\subseteq[M]$ be the trace of $U$ on the
fibre of $x$ and put $b_0=|\partial_LU|$, $S=U_o$. For a tree edge $xy$ the number of boundary
edges over $xy$ is $|U_x\triangle U_y|$, so $|U_x\triangle S|\le b_0$ for all $x$; for
$g_i=xy$ it is $|\pi_i(U_x)\triangle U_y|$, hence $|\pi_i(S)\triangle S|\le3b_0$. Moreover
$|U|\le v_0(|S|+b_0)$ and $N_L-|U|\le v_0(M-|S|+b_0)$; since $|U|\le N_L-|U|$,
$k:=\min(|S|,M-|S|)\ge|U|/v_0-b_0$.

Fix $\epsilon\in(0,\frac14)$ and put $c_1=\epsilon/(6v_0)$. If $b_0<c_1|U|$, then
$k\ge|U|/(2v_0)>0$ and $3b_0<\epsilon k$. Replacing $S$ by its complement if necessary
(which does not change $|\pi(S)\triangle S|$), there is a set $S$ with $|S|=k$, $1\le k\le M/2$,
and $|\pi_i(S)\triangle S|\le\epsilon k$ for $i=1,2$. For a fixed $S$ of size $k$,
$|\pi(S)\triangle S|=2|\pi(S)\setminus S|$ and the number of permutations with
$|\pi(S)\setminus S|=j$ is $\binom kj\binom{M-k}jk!(M-k)!$. By the union bound over $S$ and the
independence of $\pi_1,\pi_2$, the probability of this event is at most
\[
 \sum_{k=1}^{\lfloor M/2\rfloor}\binom Mk^{-1}\Big(\sum_{j\le\epsilon k}\binom kj\binom{M-k}j\Big)^2
 \le\sum_{k=1}^{\lfloor M/2\rfloor}\Big[\Big(\frac{e^2}{\epsilon^2}\Big)^{2\epsilon}\Big(\frac kM\Big)^{1-2\epsilon}\Big]^k ,
\]
where we used $\sum_{j\le a}\binom Lj\le(eL/a)^a$ for $0<a\le L$ (applied to $L=k$ and
$L=M-k\le M$) and $\binom Mk\ge(M/k)^k$. For $k\le\sqrt M$ the bracket is at most
$C_\epsilon M^{-(1-2\epsilon)/2}\le C_\epsilon M^{-1/4}$, so these terms sum to $O(M^{-1/4})$.
For $\sqrt M<k\le M/2$ the bracket is at most
$\theta_\epsilon=(e/\epsilon)^{4\epsilon}2^{-(1-2\epsilon)}$, which is $<1$ for $\epsilon$
small; these terms sum to at most $\theta_\epsilon^{\sqrt M}/(1-\theta_\epsilon)$. Hence the
probability is $o(1)$. A set $U$ with $\partial_LU=\varnothing$ and $0<|U|\le N_L/2$ would
violate the bound, so $L$ is connected.
\end{proof}

\begin{lemma}[small sets]\label{lem:sc-small}
Let $\Gamma$ be a finite connected loopless multigraph with maximum degree $\Delta$ and let
$L$ be its uniform $M$-lift. For fixed $s$, the expected number of connected vertex sets of
size at most $s$ whose induced subgraph contains a cycle is $O_s(1)$, and the expected
number of those whose induced subgraph has two independent cycles is $O_s(M^{-1})$. The
number of connected vertex sets of size $\ell$ containing a given vertex is at most
$(e\Delta)^\ell$.
\end{lemma}

\begin{proof}
A connected set of size $\le s$ containing a cycle contains a cycle of length $\le s$ and lies
within distance $s$ of it, so it suffices to count copies of fixed connected patterns with $v$
vertices and $e'\ge v$ edges (each edge of the pattern labelled by an edge of $\Gamma$). The
number of placements of the vertices is at most $M^v$ and, revealing the edges one by one,
each prescribed edge is present with probability at most $1/(M-s)$; so the expectation is
$O(M^{v-e'})$, which is $O(1)$ for $e'=v$ and $O(M^{-1})$ for $e'\ge v+1$. The last statement
is the standard bound on the number of subtrees of a graph of maximum degree $\Delta$
containing a given vertex.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:switch-combinatorics}]
\emph{(a), connectivity.} Let $L$ be $H_0$ with all edges over $e$ removed. It is the
uniform $M$-lift of $\Gamma_L=\widehat{G-e}$, the bipartite double cover of $G-e$, because the
permutations of the other edges are untouched. Since $G-e$ is connected and non-bipartite,
$\Gamma_L$ is connected; it has $2n$ vertices, $2m-2$ edges and cycle rank
$2(m-n-1)+1$. Now $m-n=n(d-2)/2\ge2$: for $d=3$ a non-bipartite loopless cubic graph has
$n\ge4$, and for $d\ge4$ we have $n\ge2$. So the cycle rank is at least $3$ and
Lemma~\ref{lem:sc-expansion} applies to $L$; let $\mathcal E$ be the event of that lemma.
On $\mathcal E$, $L$ is connected, hence so is $H_r\supseteq L$, and for $r\ge1$ the colouring
of $H_0$ has a monochromatic edge in $H_r$; since $H_r$ is connected, every proper colouring
would agree with this colouring or its negative on the connected spanning subgraph $L$, so
$H_r$ is not bipartite.

\emph{(a), the bipartization cost.} Let $\chi_0$ be the colouring of $H_0$ and $S_*$ the set
of the $4r$ endpoints of switched edges. By the description of the construction in
Lemma~\ref{lem:sc-orderings} below, $S_*$ consists of four independent uniform $r$-subsets of
the fibres of $u_+,v_-,u_-,v_+$ and is independent of $L$. Every colouring is $\chi_0$ flipped
on a set $U$, and replacing $U$ by its complement we may assume $|U|\le N/2$. The edges
whose status (monochromatic or not) changes are those of $\partial_{H_r}U$; $\chi_0$ has
exactly $2r$ monochromatic edges, the switched ones. Hence the decrease of the number of
monochromatic edges is $2j_U-|\partial_{H_r}U|$, where $j_U$ is the number of switched edges
in $\partial_{H_r}U$. Each vertex of $S_*$ lies on exactly one switched edge (every vertex of
a fibre over $u$ or $v$ has exactly one edge over $e$), so $j_U\le|U\cap S_*|$, and
$|\partial_{H_r}U|\ge j_U+|\partial_LU|$. Thus the decrease is at most
$|U\cap S_*|-|\partial_LU|=\sum_C(|C\cap S_*|-|\partial_LC|)$, the sum running over the
components $C$ of $L[U]$ (distinct components are not joined by edges of $L$). Consequently
\[
 2r-b(H_r)\le\sum_{C}\big(|C\cap S_*|-|\partial_LC|\big)_+ ,
\]
the sum over all connected vertex sets $C$ of $L$ with $|C|\le N/2$. On $\mathcal E$ a
positive term needs $j:=|C\cap S_*|>|\partial_LC|\ge c_1|C|$, so $j\ge2$ and $|C|<j/c_1$. If
$j=2$, then $|\partial_LC|\le1$; since $L$ has minimum degree $d-1\ge2$, the degree sum
$2|E(L[C])|+|\partial_LC|\ge2|C|$ gives $|E(L[C])|\ge|C|$, so $L[C]$ contains a cycle; by
Lemma~\ref{lem:sc-small} the expected number of such sets with $|C|<2/c_1$ is $O(1)$, and each
contains two points of the independent set $S_*$ with probability at most
$\binom{|C|}2(r/M)^2$. If $j\ge3$, the expected number of connected sets of size
$\ell<j/c_1$ is at most $N(ed)^\ell$, and such a set contains $j$ points of $S_*$ with probability
at most $\binom\ell j(r/M)^j$; the term is at most $j$. Therefore
\[
 \EE\big[(2r-b(H_r))\bone_{\mathcal E}\big]\le C(r/M)^2+N\sum_{j\ge3}j\sum_{\ell<j/c_1}(ed)^\ell
 \binom\ell j\Big(\frac rM\Big)^j\le C\Big(\frac rM\Big)^2+CN\Big(\frac rM\Big)^3
\]
for $r/M$ small, since $\sum_{\ell<j/c_1}(ed)^\ell\binom\ell j\le C_0^j$. As $M=N/(2n)$, this is
$O((r/M)^2+r^3/N^2)$, and $b(H_r)\le2r$ always. If $r=o(N^{2/3})$ the bound tends to $0$, so
$b(H_r)=2r$ with high probability; if $r=o(N)$, dividing by $2r$ gives
$\EE[(1-b/(2r))\bone_{\mathcal E}]=O(r/M^2+r^2/N^2)\to0$.

\emph{(b).} Now switches are performed over several base edges. For a vertex $x$ of $H_0$
let $k_x$ be the number of switched edges at $x$, $E_s$ the set of the $2r$ switched edges and
$E_r$ the set of the $2r$ edges of $H_0$ they replace. Over each base edge the four switched
endpoint sets are independent uniform subsets of the four fibres
(Lemma~\ref{lem:sc-orderings}), independent over base edges; so for
a vertex $x$ over $i$ the indicators that $x$ is switched over the different $f\ni i$ are
independent with means $r_f/M$. Hence
$\EE X=\sum_x\sum_{f<f'}r_fr_{f'}/M^2=\frac2M\sum_i\sum_{f<f'\ni i}r_fr_{f'}$. Grouping $X$ by
fibre and pair $(f,f')$, $X$ is a sum of the intersection sizes $|A\cap A'|$ of independent
uniform subsets of one fibre; each is hypergeometric, with variance at most its mean, and two
such sizes sharing at most one subset are uncorrelated, because for independent uniform
$A,B,C$ we have $\EE[|A\cap B||A\cap C|]=\sum_{x,y}\PP(x,y\in A)\frac{|B||C|}{M^2}=\frac{|B||C|}{M^2}\EE|A|^2$.
So $\Var X\le\EE X$.

We first check connectivity even when the switches use every base edge.
With high probability $H_0$ has expansion constant $c_1>0$ by
Lemma~\ref{lem:sc-expansion}. A component of $H_r$ of size $s\le N/2$
would have boundary at most $2r$ in $H_0$, hence $s\le 2r/c_1=o(N)$.
The new matching over each edge is uniform given its colour table, by
invariance under permutations within the four endpoint fibres. Thus any
$\ell=O(r)$ prescribed distinct edges are present with probability at most
$(C/N)^\ell$, by sequential exposure with $M-O(r)$ available labels per colour.
A component of size $s$ requires $\ell=ds/2$ internal edges. For integral
$\ell$ a union bound over the vertices and pairings of their half-edges gives
\[
 \binom Ns(2\ell-1)!!(C/N)^\ell\le C_1^s(s/N)^{(d/2-1)s}.
\]
Summing over $s\le2r/c_1$ gives $o(1)$.

Now condition on $H_0$. In each of its original matchings over $f$ the
$r_f$ removed edges form a uniform subset, independently across matchings.
For a flip on $U$, $|U|\le N/2$, decompose $H_0[U]$ into components $C$.
Write $j_C$ for the number of \emph{distinct} removed edges incident to $C$,
counting an internal removed edge once. The decrease in monochromatic edges is
\[
 |\partial_{H_r}U\cap E_s|+|\partial_{H_0}U\cap E_r|-|\partial_{H_0}U|
 \le\sum_C(2j_C-|\partial_{H_0}C|).
\]
Indeed the first term is at most the number of removed endpoints in $U$.
Adding the second term then counts each incident removed edge twice.
On the expansion event a positive term requires $|C|<2j_C/c_1$.
For a tree, $|\partial_{H_0}C|=(d-2)|C|+2$, so the only positive
tree terms with $j_C\le2$ are cubic singletons with two removed edges.
These contribute at most $X$. For sets containing a cycle with $j_C\le2$,
Lemma~\ref{lem:sc-small} bounds the expected number of candidate sets by
$O(1)$ before selection, and a removed edge hits any given such set
with conditional probability $O(r/M)$. Thus with high probability there
are no such positive terms.

For any $j$ prescribed distinct original edges the conditional probability
that all are removed is at most $(r/M)^j$, by sampling without replacement.
Consequently the sum of positive terms with $j_C\ge3$ on the expansion event
has expectation at most
\[
 N\sum_{j\ge3}2j\sum_{\ell<2j/c_1}(ed)^\ell
 \binom{d\ell}j(r/M)^j=O(r^3/N^2).
\]
This proves the upper bound. For $d=3$ flip all vertices with $k_x\ge2$.
Their singleton gains sum to $X$, since $(2k_x-3)_+=\binom{k_x}2$.
Each internal new monochromatic edge costs two units of this gain, and
each internal bichromatic edge adds two. Expose the wiring and switches
over the base edge of a new monochromatic edge. For both endpoints to be
flipped each needs another switch, with joint probability $O((r/M)^2)$:
even for a parallel base edge the two endpoint subsets are independent
by Lemma~\ref{lem:sc-orderings}. Summing over $2r$ new edges bounds the
expected loss by $O(r^3/N^2)$. Thus
$2r-b(H)=\bone_{\{d=3\}}X+O_\PP(r^3/N^2)$. For $d\ge4$ and $r\asymp N^{3/4}$,
$r^3/N^2\asymp N^{1/4}=o(\sqrt N)$; for a single switched base edge $k_x\le1$, so $X=0$.
In all cases $\EE X=O(r^2/N)=o(r)$, so $b(H)/(2r)\to1$ in probability
and $H_r$ is non-bipartite with high probability.

\emph{(c).} Let $H$ be a uniform $2M$-lift of $G$ and fix a spanning tree $T$ of $G$ with
root $o$; relabel so that the tree permutations are the identity. Let $\chi$ be a colouring
with at most $c_2N$ monochromatic edges, $S_x\subseteq[2M]$ its set of $+$ sheets over $x$, and
$S'_x=S_x$ or $[2M]\setminus S_x$ according as the depth of $x$ in $T$ is even or odd. Over a
tree edge $xy$ the number of monochromatic edges is $|S'_x\triangle S'_y|$, so all $S'_x$ are
within $c_2N$ of $S':=S'_o$. Over a non-tree edge $xy$ with permutation $\pi$, the number of
monochromatic edges is $2M-|\pi(S_x)\triangle S_y|$; hence $|\pi(S')\triangle S'|\le3c_2N$ if the
depths of $x,y$ have different parities, and $|\pi(S')\triangle([2M]\setminus S')|\le3c_2N$ if
they have the same parity. Since $G$ is non-bipartite, some non-tree edge closes an odd cycle
with $T$ and is of the second kind; as $|\pi(S')|=|S'|$, this gives
$\big|2|S'|-2M\big|\le3c_2N$. The cycle rank of $G$ is $m-n+1\ge3$, so there are two non-tree
edges $g_1,g_2$ with independent uniform permutations, and each satisfies
$|\pi_{g_i}(S')\triangle A_i|\le3c_2N$ with $A_i\in\{S',[2M]\setminus S'\}$ determined by $T$.

We bound the probability of this event. Put $\delta=3c_2N$ and $x=\delta/(2M)=3c_2n$. Fix
$S'$ with $|S'|=k$, $|2k-2M|\le\delta$, and $A$ with $|A|\in\{k,2M-k\}$. The set $\pi(S')$ is a
uniform $k$-subset, and $|\pi(S')\triangle A|\le\delta$ implies $|\pi(S')\setminus A|\le\delta$.
The number of $k$-subsets $T'$ with $|T'\setminus A|=j$ is
$\binom{2M-|A|}{j}\binom{|A|}{k-j}$, and $\binom{|A|}{k-j}=\binom{|A|}{|A|-k+j}\le\binom{2M}{|A|-k+j}$
with $0\le|A|-k+j\le2\delta$. Since $\sum_{i\le2\delta}\binom{2M}i\le e^{2M\mathsf h(2x)}$ for
$2x\le\frac12$, where $\mathsf h(y)=-y\log y-(1-y)\log(1-y)$, we get
$\PP(|\pi(S')\triangle A|\le\delta)\le(\delta+1)e^{4M\mathsf h(2x)}\binom{2M}k^{-1}$. By independence
and the union bound over $S'$,
\[
 \PP(\text{event})\le\sum_{|2k-2M|\le\delta}\binom{2M}k\Big[(\delta+1)e^{4M\mathsf h(2x)}\binom{2M}k^{-1}\Big]^2
 \le(2M+1)^4\exp\big(-2M[\log2-4x^2-4\mathsf h(2x)]\big),
\]
using $\binom{2M}k\ge(2M+1)^{-1}e^{2M\mathsf h(k/2M)}$ and $\mathsf h(k/2M)\ge\log2-4x^2$ for
$|k/(2M)-\frac12|\le x/2$. The right side tends to $0$ once $c_2$ (hence $x$) is so small that
$4x^2+4\mathsf h(2x)<\log2$. So $b(H)\ge c_2N$ with high probability.

\emph{(d).} $H_r$ and $H_0$ have the same vertex set and differ in $4r$ edges ($2r$ removed,
$2r$ added). For real parameters each edge factor lies in $[e^{-|J|},e^{|J|}]$ times its
value at $J=0$, so $|\log Z_{H_r}-\log Z_{H_0}|\le4r|J|$ and the pressures agree in the limit by
Theorem~\ref{thm:A}(b) applied to $H_0$, which has law~$\widetilde{\mathrm B}$ after relabelling.
The radius-$R$ neighbourhoods differ only for vertices within distance $R$ of a changed edge,
at most $8rd^R=o(N)$ of them, so the local weak limit is unchanged. In the proof of
Theorem~\ref{thm:A}(c) the $k$-th inverse power sum is $N^{-1}$ times a sum over vertices of a
quantity determined by the $k$-neighbourhood, equal to the tree value $-a_{-k}/k$ when that
neighbourhood is a tree and bounded by $C_k$ in all cases; changing $4r$ edges changes at most
$8rd^k$ terms, so the power sums change by $O_k(r/N)\to0$; positive powers follow by the
symmetry $\zeta\mapsto1/\zeta$.
\end{proof}

\subsection{Block coefficients: proof of Proposition~\ref{prop:switch-integral}}
\label{sec:sc-integral}

Throughout this subsection the allocation $(r_f)_{f\in E(G)}$ is fixed, $\alpha_f=r_f/M=2n\rho_f$,
and every base edge $f$ of $G$ carries a fixed orientation $f=(u\to v)$; its two lifts in $\Gh$
are $u_+v_-$ and $u_-v_+$.

\begin{lemma}[the switched lift as four orderings]\label{lem:sc-orderings}
For each $f=(u\to v)$ let $\sigma^f_{u+},\sigma^f_{v-},\sigma^f_{u-},\sigma^f_{v+}$ be bijections from
$[M]$ to the fibres of $u_+,v_-,u_-,v_+$, all independent and uniform over $f$ and over the
four fibres. For $k\in[M]$ put the \emph{block}
$\beta^f_k=(\sigma^f_{u+}(k),\sigma^f_{v-}(k),\sigma^f_{u-}(k),\sigma^f_{v+}(k))$. Join, for $k>r_f$,
$\sigma^f_{u+}(k)\sigma^f_{v-}(k)$ and $\sigma^f_{u-}(k)\sigma^f_{v+}(k)$, and for $k\le r_f$,
$\sigma^f_{u+}(k)\sigma^f_{v+}(k)$ and $\sigma^f_{u-}(k)\sigma^f_{v-}(k)$. The pair (graph obtained with all
$r_f$ replaced by $0$, graph obtained with the given $r_f$) has the joint law of $(H_0,H_r)$ in
Definition~\ref{def:switch}. In particular the sets of switched endpoints in the four fibres
over $f$ are independent uniform $r_f$-subsets, independent over $f$.
\end{lemma}

\begin{proof}
In Definition~\ref{def:switch} the matching $u_+v_-$ is a uniform bijection $\phi$ and its
edges are listed in a uniform order independent of $\phi$; let $\sigma_{u+}(k)$ and
$\sigma_{v-}(k)$ be the endpoints of the $k$-th edge. The map
$(\phi,\text{order})\mapsto(\sigma_{u+},\sigma_{v-})$ is a bijection between sets of size
$(M!)^2$, so $(\sigma_{u+},\sigma_{v-})$ is uniform; similarly for $u_-v_+$, independently, and
independently over $f$. The $k$-th pair consists of the $k$-th edges of the two matchings,
and switching it means joining $\sigma_{u+}(k)$ to $\sigma_{v+}(k)$ and $\sigma_{u-}(k)$ to $\sigma_{v-}(k)$.
\end{proof}

\paragraph{Block polynomials.} Let $l\in\{1,2\}$, $\Omega=\{\pm1\}^l$, $j=(j_i)\in\{0,1\}^l$ and
parameters $(t_i,h_i)$, $J_i=-\atanh t_i$. For $f=(u\to v)$ and the four endpoint labels
$\epsilon\in\mathcal P=\{u_+,v_-,u_-,v_+\}$ introduce variables $X_{\epsilon,\omega}$,
$\omega\in\Omega$, and put, for $\omega_\epsilon\in\Omega$,
\[
 Q_{0}(X)=\sum_{(\omega_\epsilon)}\prod_iw_i\big(\omega_{u+}\omega_{v-}+\omega_{u-}\omega_{v+}\big)
 \prod_\epsilon X_{\epsilon,\omega_\epsilon},\qquad
 w_i(\cdot)=e^{J_i(\cdot)_i},
\]
where $(\omega\omega')_i=\omega_i\omega'_i$, and let $Q_1$ be the same sum in which, for each
$i$ with $j_i=1$, the factor $e^{J_i(\omega_{u+,i}\omega_{v-,i}+\omega_{u-,i}\omega_{v+,i})}$ is
replaced by $e^{J_i(\omega_{u+,i}\omega_{v+,i}+\omega_{u-,i}\omega_{v-,i})}$. Both depend on $f$ only
through the labels. Every assignment $(\omega_\epsilon)$ occurs in both, with coefficients whose
ratio lies in $[e^{-4\sum_i|J_i|},e^{4\sum_i|J_i|}]$ at real parameters.

For a configuration $X\colon V(H)\to\Omega$ let $n_x\in\Z_{\ge0}^\Omega$ ($x\in V(\Gh)$) be the
type of $X$ on the fibre of $x$, $\operatorname{Mult}(n)=M!/\prod_\omega n(\omega)!$, and for a block
write $X^{n_f}=\prod_{\epsilon\in\mathcal P}\prod_\omega X_{\epsilon,\omega}^{n_\epsilon(\omega)}$.

\begin{lemma}[exact type expansion]\label{lem:sc-types}
With $\theta(\omega)=\sum_ih_i\omega_i$,
\begin{equation}\label{eq:sc-types}
 \EE\prod_{i=1}^lZ_{H_{j_ir}}(t_i,h_i)=\sum_{(n_x)}\prod_{x\in V(\Gh)}\operatorname{Mult}(n_x)^{1-d}
 e^{\langle n_x,\theta\rangle}\prod_{f\in E(G)}\big[X^{n_f}\big]\,Q_{0}^{M-r_f}Q_{1}^{r_f},
\end{equation}
the sum running over all families of types ($n_x$ with total $M$ for each $x$).
\end{lemma}

\begin{proof}
Use Lemma~\ref{lem:sc-orderings}. In replica $i$ the graph is $H_r$ if $j_i=1$ and $H_0$
otherwise, and both are built from the same orderings; so the product of the $l$ partition
functions is
\[
 \sum_X\prod_xe^{\theta(X(x))}\prod_f\prod_kq_{f,k}(X(\beta^f_k)),
\]
where
$q_{f,k}$ is the coefficient function of $Q_0$ for $k>r_f$ and of $Q_1$ for $k\le r_f$. Fix $X$
and $f$. The sequence of states $(X(\sigma_\epsilon(k)))_{k\in[M]}$ along each of the four
orderings is a word of type $n_\epsilon$, and each such word arises from exactly
$\prod_\omega n_\epsilon(\omega)!$ orderings. Hence
\[
 \EE\prod_kq_{f,k}(X(\beta^f_k))=\frac{\prod_\epsilon\prod_\omega n_\epsilon(\omega)!}{(M!)^4}
 \sum_{\text{words}}\prod_{k\le r_f}q_1(\cdot)\prod_{k>r_f}q_0(\cdot)
 =\frac{[X^{n_f}]Q_1^{r_f}Q_0^{M-r_f}}{\prod_{\epsilon}\operatorname{Mult}(n_\epsilon)} .
\]
The orderings over different $f$ are independent, every vertex of $\Gh$ is an endpoint of
exactly $d$ blocks, and the number of configurations with given types is
$\prod_x\operatorname{Mult}(n_x)$.
\end{proof}

For $r_f=0$ the coefficient factorizes over the two edges $u_+v_-$, $u_-v_+$, and
\eqref{eq:sc-types} is the type expansion of Lemma~\ref{lem:lat-types} for the $l$-fold
replica on $\Gh$, with the edge tables summed out.

\paragraph{Reduced coordinates.} Fix $\omega_0=(+1,\dots,+1)$. Since every monomial of $Q_b$
has degree one in the variables of each endpoint, we may set $X_{\epsilon,\omega_0}=1$; the
remaining $b'=4(|\Omega|-1)$ variables are written $X=e^{\xi}$, $\xi\in\C^{b'}$, and the
endpoint marginals $p=(p_\epsilon(\omega))_{\epsilon,\,\omega\ne\omega_0}$ are the coordinates on the
product $\Delta^4$ of four simplices. Put
\[
 L_\alpha(\xi)=(1-\alpha)\log Q_0(e^\xi)+\alpha\log Q_1(e^\xi),\qquad
 \mathcal L^*_\alpha(p)=\inf_{\xi\in\R^{b'}}\big(L_\alpha(\xi)-\langle p,\xi\rangle\big)
\]
at real parameters. For real $\xi$, $\nabla L_\alpha(\xi)$ is the vector of endpoint marginals of
the probability measure $(1-\alpha)\mu_{0,\xi}+\alpha\mu_{1,\xi}$ on $\Omega^{\mathcal P}$, where
$\mu_{b,\xi}$ gives each assignment a weight proportional to its monomial in $Q_b(e^\xi)$, and
$\nabla^2L_\alpha(\xi)$ is the corresponding mixture of covariance matrices of the endpoint
indicators; since $\mu_{b,\xi}$ charges every assignment, these covariances are positive
definite. Hence $\nabla L_\alpha$ is a real-analytic diffeomorphism of $\R^{b'}$ onto the
interior of $\Delta^4$, with inverse $\xi_\alpha(p)$, and
$\mathcal L_\alpha(p):=L_\alpha(\xi_\alpha(p))-\langle p,\xi_\alpha(p)\rangle=\mathcal L^*_\alpha(p)$
there. The function $\mathcal L^*_\alpha$ is concave and continuous on the closed polytope
$\Delta^4$ (it is a Legendre transform of the logarithm of a polynomial with positive
coefficients and Newton polytope $\Delta^4$), and $\nabla_p\mathcal L_\alpha=-\xi_\alpha(p)$. Since
$|\log Q_1-\log Q_0|\le4\sum_i|J_i|$, we have $|L_\alpha-L_0|\le C\alpha$ and hence
$|\mathcal L^*_\alpha-\mathcal L^*_0|\le C\alpha$ on $\Delta^4$. At $\alpha=0$,
\begin{equation}\label{eq:sc-L0}
 \mathcal L^*_0(p)=\Lambda(p_{u+},p_{v-})+\Lambda(p_{u-},p_{v+}),\qquad
 \Lambda(\mu,\nu)=\max\big\{H(\pi)+\langle\pi,\log w\rangle\big\},
\end{equation}
the maximum over tables $\pi$ on $\Omega\times\Omega$ with marginals $\mu,\nu$ and edge weight
$w=\prod_iw_i$: this is the Legendre duality between the logarithm of a positive edge
polynomial and the maximal entropy-plus-energy of edge tables, applied to the two disjoint
edges of $Q_0$.

\begin{lemma}[block coefficients]\label{lem:sc-block}
Let $K\subset(\Delta^4)^\circ$ be compact and $\alpha_0\in(0,\frac12]$. There are a complex
neighbourhood $K'$ of $K$, a complex neighbourhood $\mathcal V$ of the real parameters near
$(\tst,0)$, and constants $C,c>0$ such that, for $0\le r\le\alpha_0M$, $\alpha=r/M$, $p\in K'$
and parameters in $\mathcal V$, the integral
\[
 \mathsf C_M(p)=\frac1{(2\pi)^{b'}}\int_{[-\pi,\pi]^{b'}}Q_0(e^{\xi+\ii\vartheta})^{M-r}
 Q_1(e^{\xi+\ii\vartheta})^re^{-M\langle p,\xi+\ii\vartheta\rangle}\dd\vartheta,\qquad
 \xi=\xi_\alpha(p),
\]
is holomorphic in $p$ and in the parameters, equals $[X^{Mp}]Q_0^{M-r}Q_1^r$ whenever
$Mp$ is integral, and
\[
 \mathsf C_M(p)=(2\pi M)^{-b'/2}\det\nabla^2L_\alpha(\xi_\alpha(p))^{-1/2}e^{M\mathcal L_\alpha(p)}
 \big(1+\epsilon_M(p)\big),\qquad|\epsilon_M|\le CM^{-1/2}.
\]
Here $\xi_\alpha$, $\mathcal L_\alpha$ and the square root are the holomorphic continuations
(positive at real points).
\end{lemma}

\begin{proof}
By compactness of $K\times[0,\alpha_0]$ and the implicit function theorem, $\xi_\alpha(p)$
continues holomorphically to $K'\times\mathcal V$, uniformly in $\alpha\in[0,\alpha_0]$, and
$\operatorname{Re}\nabla^2L_\alpha\ge\lambda I$ on a neighbourhood of the image, for some
$\lambda>0$. For integral $Mp$ the integrand is a Laurent polynomial in
$e^{\ii\vartheta}$ times $e^{\langle n-Mp,\xi\rangle}$ summed over exponents $n$, and only $n=Mp$
survives the integration; so $\mathsf C_M(p)$ is the coefficient. Holomorphy is clear.

Write the integrand as $Q_0^{M-r}Q_1^r(e^\xi)e^{-M\langle p,\xi\rangle}\exp(M\Xi(\vartheta))$ with
$\Xi(\vartheta)=L_\alpha(\xi+\ii\vartheta)-L_\alpha(\xi)-\ii\langle p,\vartheta\rangle$ (logarithms
continued along $\vartheta$ near $0$). Since $\nabla L_\alpha(\xi)=p$,
$\Xi(\vartheta)=-\frac12\vartheta^{\mathsf T}\nabla^2L_\alpha(\xi)\vartheta+O(|\vartheta|^3)$, and for
$|\vartheta|\le\delta$ (with $\delta$ small) $\operatorname{Re}\Xi\le-\lambda|\vartheta|^2/4$.

Away from $0$ we compare with real points. At real parameters and real $\xi'$,
$|Q_b(e^{\xi'+\ii\vartheta})|\le Q_b(e^{\xi'})$ (positive coefficients). Moreover $Q_0$ contains
the constant monomial and, for each $(\epsilon,\omega)$, the monomial $X_{\epsilon,\omega}$ (one
endpoint in state $\omega$, the others in $\omega_0$), with positive coefficients; equality
$|Q_0(e^{\xi'+\ii\vartheta})|=Q_0(e^{\xi'})$ forces all these terms to have the same argument, i.e.\
$\vartheta\in2\pi\Z^{b'}$. By compactness there is $c_\delta>0$ with
$|Q_0(e^{\xi'+\ii\vartheta})|\le(1-c_\delta)Q_0(e^{\xi'})$ for $\vartheta$ at torus distance
$\ge\delta/2$ from $0$ and $\xi'\in\xi_\alpha(K)$. At complex parameters and complex
$\xi=\xi'+\ii\xi''$ the polynomials change by at most $C\varepsilon Q_b(e^{\xi'})$ in modulus,
where $\varepsilon$ bounds the imaginary parts of parameters and of $\xi$, and
$|e^{-\ii M\langle p,\vartheta\rangle}|\le e^{CM\varepsilon}$. Therefore, for torus distance
$\ge\delta$,
\[
 \Big|\frac{\text{integrand}(\vartheta)}{Q_0^{M-r}Q_1^r(e^\xi)e^{-M\langle p,\xi\rangle}}\Big|
 \le\Big(\frac{1-c_\delta+C\varepsilon}{1-C\varepsilon}\Big)^{M-r}
 \Big(\frac{1+C\varepsilon}{1-C\varepsilon}\Big)^re^{CM\varepsilon}\le e^{-c_\delta M/4}
\]
once $\varepsilon$ is small (depending on $\delta$), since $M-r\ge M/2$. Near $0$ substitute
$\vartheta=v/\sqrt M$: using $|e^x-1|\le|x|e^{|x|}$ for the cubic remainder (absorbed into
half of the quadratic decay),
$\int_{|\vartheta|\le\delta}e^{M\Xi}\dd\vartheta=M^{-b'/2}(2\pi)^{b'/2}\det\nabla^2L_\alpha(\xi)^{-1/2}(1+O(M^{-1/2}))$,
uniformly. Since
$Q_0^{M-r}Q_1^r(e^\xi)e^{-M\langle p,\xi\rangle}=e^{M\mathcal L_\alpha(p)}$, the lemma follows.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:switch-integral}]
We follow Section~\ref{sec:lat-proof-two} with the following modifications.

\emph{Step 0: the type functional.} For a family $p=(p_x)_{x\in V(\Gh)}$ of probability vectors
on $\Omega$ (vertex types) put
\[
 \Phi_{l,\boldsymbol\alpha}(p)=\sum_{x}\big[(1-d)H(p_x)+\langle p_x,\theta\rangle\big]
 +\sum_f\mathcal L^*_{\alpha_f}(p_f),
\]
with $p_f=(p_{u+},p_{v-},p_{u-},p_{v+})$ for $f=(u\to v)$. By \eqref{eq:sc-L0}, $\Phi_{l,0}$ is
the $l$-replica Bethe functional of $\Gh$ maximized over the edge tables at fixed vertex
marginals. By Lemma~\ref{lem:sc-types}, \eqref{eq:lat-crude} for the vertex multinomials and the
bound $[X^n]P\le P(e^{\xi})e^{-\langle n,\xi\rangle}$ ($\xi$ real) for polynomials with positive
coefficients, the term of type $n$ in \eqref{eq:sc-types} is at most
$(M+1)^{c}e^{M\Phi_{l,\boldsymbol\alpha}(n/M)}$ at real parameters, and at complex parameters its
modulus is at most the corresponding term at the real parts (each wiring term is bounded by its
modulus). The number of types is polynomial in $M$.

\emph{Step 1: the maximizer and localization.} At the base point $(\tst,0)$ and
$\boldsymbol\alpha=0$, (H1) for $\Gamma=\Gh$ (Section~\ref{sec:critical-framework}) and, for $l=2$,
(H2), say that $\Phi_{l,0}$ has the unique maximizer $p^*$ (uniform vertex marginals,
$p^*=b^*\otimes b^*$ for $l=2$). Fix a small closed box $Q$ around $p^*$ with faces on the
half-lattice, as in Step~3 of Section~\ref{sec:lat-proof-two}, and $\gamma>0$ with
$\Phi_{l,0}\le\Phi_{l,0}(p^*)-2\gamma$ off $Q^\circ$. Since $|\Phi_{l,\boldsymbol\alpha}-\Phi_{l,0}|\le
C\sum_f\alpha_f$ uniformly, and the parameters enter the energy linearly, the types outside $Q$
contribute $O(e^{-\gamma M})$ relative to $e^{M\Phi_{l,0}(p^*)}$ once $\sum_f\alpha_f$ and the
parameter neighbourhood are small. This is where we use that $\boldsymbol\rho$ is small.

\emph{Step 2: interpolation in the box.} On a complex neighbourhood of $Q$,
Lemma~\ref{lem:sc-block} (applied to each block, with $K$ the image of $Q$) and
\eqref{eq:lat-stirling} for the vertex multinomials give a holomorphic interpolation
\[
 T_M(p)=M^{-P/2}B_{\boldsymbol\alpha}(p)e^{M\Phi_{l,\boldsymbol\alpha}(p)}(1+\epsilon_M(p)),\qquad
 |\epsilon_M|\le CM^{-1/2},\qquad P=2n(|\Omega|-1),
\]
where $\Phi_{l,\boldsymbol\alpha}$ now denotes the holomorphic continuation (with $\mathcal L_\alpha$),
$B_{\boldsymbol\alpha}$ is holomorphic and positive at real points, and the power of $M$ is
$\frac{d-1}2\cdot2n(|\Omega|-1)-\frac{b'}2m=(|\Omega|-1)(n(d-1)-2m)=-n(|\Omega|-1)$, as $2m=nd$. The
lattice of types is $(M^{-1}\Z)^P$ (one coordinate per vertex and non-reference state): the
block coefficients impose no further congruence. Steps~4 and~5 of
Section~\ref{sec:lat-proof-two} now apply verbatim, with $\xi$ replaced by $p$, $\Phi_l$ by
$\Phi_{l,\boldsymbol\alpha}$ and $\bz$ by the parameters $(t_i,h_i)_i$ together with
$\boldsymbol\alpha$: the only properties used there are holomorphy of the interpolated term, its
reality at real points (so that $\operatorname{Im}\nabla\Psi=O(|\bz|)$; here $\boldsymbol\alpha$ is
real), the gap of Step~1, the positive definite transverse Hessian at the base point (Step~6
below), and continuity in the parameters. With $s_i$ the staggered magnetization of replica
$i$, $s_i=(2n)^{-1}\sum_x\operatorname{col}(x)\EE_{p_x}\omega_i$, we obtain a holomorphic transverse
stationary point $y_*(\bs;\text{par})$ and
\begin{equation}\label{eq:sc-reduced}
 \EE\prod_iY_{j_i}(t_i,h_i)=N^{l/4}\int_{[-a,a]^l}e^{M\Phi^{\rm red}_{l}(\bs)-N\sum_ip(t_i,h_i)}
 \widetilde A_{l,M}(\bs)\dd\bs+O(e^{-c_3N}),
\end{equation}
where $\Phi^{\rm red}_l(\bs)=\Phi_{l,\boldsymbol\alpha}(\bs,y_*(\bs))$ and
$\widetilde A_{l,M}=\widetilde A_l+O(N^{-1/2})$ is holomorphic. The powers of $M$ and $N$ are
collected exactly as in Step~5 there: $M^{-P/2}M^{P}M^{-(P-l)/2}N^{-l/4}=M^{l/2}N^{-l/4}$, and
$M^{l/2}=(2n)^{-l/2}N^{l/2}$, the constant being part of $\widetilde A_l$.

\emph{Step 3: the one-replica function.} For $l=1$ and $j_1=j$ put
$f_{\boldsymbol\rho}(s;t,h)=-(2n)^{-1}\Phi_1^{\rm red}(s)$ with $\boldsymbol\alpha=j\cdot2n\boldsymbol\rho$
(so $M\Phi^{\rm red}_1=-Nf$). The \emph{colour exchange} $x_\pm\mapsto x_\mp$ maps $\Gh$ to itself,
exchanges the two edges of $Q_0$ and the two edges of $Q_1$, and maps $s$ to $-s$; hence
$\Phi_{1,\boldsymbol\alpha}$ is invariant and, by uniqueness of the transverse stationary point,
$f_{\boldsymbol\rho}$ is even in $s$. Global spin reversal maps $(s,h)$ to $(-s,-h)$, so $f$ is
even in $h$. At real arguments everything is real.

\emph{The value at $s=0$.} Let $p^u$ be the uniform belief-propagation point of the
$d$-regular tree (the holomorphic branch through the base point), placed at every vertex of
$\Gh$; then $s=0$. At $p^u$ all four endpoint marginals of every block are equal, so the
endpoint tilts $\xi_0(p^u_f)$ are equal at the four endpoints, and $Q_0$ and $Q_1$ take the
same value and have the same tilted endpoint marginals there (both consist of two disjoint
edges with the same tilts at all four ends). Hence $\nabla L_\alpha(\xi_0(p^u_f))=p^u_f$, i.e.\
$\xi_\alpha(p^u_f)=\xi_0(p^u_f)$, $\mathcal L_\alpha(p^u_f)=\mathcal L_0(p^u_f)$ and
$\nabla\mathcal L_\alpha(p^u_f)=\nabla\mathcal L_0(p^u_f)$ for every $\alpha$. So $p^u$ is a stationary
point of $\Phi_{1,\boldsymbol\alpha}$ for every $\boldsymbol\alpha$ (it is one for $\boldsymbol\alpha=0$,
being the BP point), with the value $\Phi_{1,0}(p^u)=2n\,p(t,h)$; by uniqueness it is the
transverse stationary point at $s=0$, and $f_{\boldsymbol\rho}(0;t,h)=-p(t,h)$.

\emph{First order: \eqref{eq:switch-first-order}.} By the envelope theorem
$\partial_{\alpha_f}\Phi_1^{\rm red}(s)=\partial_\alpha\mathcal L_\alpha(p_f)|_{\alpha=\alpha_f}$ at the
transverse stationary point, and $\partial_\alpha\mathcal L_\alpha(p)=\log(Q_1/Q_0)(e^{\xi_\alpha(p)})$
(again by stationarity in $\xi$). Since $\partial_{\rho_f}=2n\partial_{\alpha_f}$,
$\partial_{\rho_f}f_{\boldsymbol\rho}(s)|_{\boldsymbol\rho=0}=-\log(Q_1/Q_0)(e^{\xi_0(p_f)})$ at the
$\boldsymbol\rho=0$ transverse stationary point with given $s$. That point is constant on each
colour class: by regularity of $\Gh$ the gradient of $\Phi_{1,0}$ at a point that is constant
on colour classes is constant on colour classes, and the uniform magnetization $v$ can be
adjusted (non-degenerately, by (H1)) so that the gradient is proportional to $\dd s$. Write the
normalized endpoint weights as $(1+a_\pm\sigma)/2$ on the two colour classes. An edge with end
tilts $a,b$ has weight sum $\cosh J(1-tab)$ in this normalization
and end magnetizations
$(a-tb)/(1-tab)$, $(b-ta)/(1-tab)$. Hence
$Q_1/Q_0=(1-ta_+^2)(1-ta_-^2)/(1-ta_+a_-)^2=1-t(a_+-a_-)^2/(1-ta_+a_-)^2$ and
$2s=m_+-m_-=(1+t)(a_+-a_-)/(1-ta_+a_-)$, which gives
$Q_1/Q_0=1-4ts^2/(1+t)^2$.
The identity holds at real points near the base point and extends holomorphically.

\emph{Normal form: \eqref{eq:switch-tau}.} By Steps~1--3, $f_{\boldsymbol\rho}(s;t,h)$ is
holomorphic in $(s,t,h,\boldsymbol\rho)$, even in $s$, with $f=-p+c_0s^4+O(s^6)$ at the base
point. Lemma~\ref{lem:zeros-normal}, with the multi-parameter $z=(t,h,\boldsymbol\rho)$, gives an
odd coordinate $x$ with $\partial_sx=c_0^{1/4}$ at the base point and
$f_{\boldsymbol\rho}(s)-f_{\boldsymbol\rho}(0)=x^4-\tau_{\boldsymbol\rho}x^2$, where $\tau$ is holomorphic,
even in $h$ and real at real points. Its linear part is minus the linear part of
$[s^2]f$ divided by $\sqrt{c_0}$: the contributions of $t$ and $h$ are those of
Section~\ref{sec:critical} ($a\delta-\Dc h^2$), and by \eqref{eq:switch-first-order} the
coefficient of $\rho_f$ in $[s^2]f$ is $\gamma_{\tst}=4\tst/(1+\tst)^2=\gamma$ for every $f$,
which contributes $-\gamma\rho/\sqrt{c_0}=-E\rho$. Since $\tau$ is a holomorphic function of
$(\delta,h^2,\boldsymbol\rho)$ vanishing at $0$, \eqref{eq:switch-tau} follows.

\emph{Step 4: divisibility of the two-replica remainder.} Let $l=2$ and define $\mathcal R$ by
$(2n)^{-1}\Phi^{\rm red}_2(s_1,s_2)=-f_{j_1\boldsymbol\rho}(s_1;t_1,h_1)-f_{j_2\boldsymbol\rho}(s_2;t_2,h_2)
+\mathcal R(s_1,s_2)$. We use coordinates on the two-replica vertex types in which the
marginals of replica $i$ depend only on $(s_i,y^i)$ and the remaining coordinates $y^{12}$
are the correlation coordinates, and work with endpoint tilts modulo additive constants per
endpoint. Call a tilt vector \emph{additive} if
$\xi_{\epsilon,(\omega_1,\omega_2)}=\eta_{\epsilon,\omega_1}+\zeta_{\epsilon,\omega_2}$.

(i) Let $p^1,p^2$ be one-replica block marginals and suppose that
\[
 \text{(A)}\qquad \xi^{(2)}_\alpha(p^1\otimes p^2)=\xi^{1}_{\alpha}(p^1)\oplus\xi^{2}_{\alpha}(p^2)
\]
(additive), where $\xi^i_\alpha$ refers to the one-replica block of replica $i$ (switched in
replica $i$ only if $j_i=1$). Then
$\mathcal L^{(2)}_\alpha(p^1\otimes p^2)=\mathcal L^1_\alpha(p^1)+\mathcal L^2_\alpha(p^2)$ and
$\nabla\mathcal L^{(2)}_\alpha=-\xi^{(2)}_\alpha$ is additive. Entropy and energy terms of
$\Phi_{2,\boldsymbol\alpha}$ have additive gradients at product types as well. An additive gradient
vanishes on the correlation directions and acts on the replica-$i$ marginal directions as the
one-replica gradient. Hence, if (A) holds at every block for the product of the two
one-replica transverse stationary points with given $(s_1,s_2)$, this product is the
two-replica transverse stationary point, $\mathcal R(s_1,s_2)=0$, and
$\partial_{s_i}\mathcal R(s_1,s_2)=0$ for $i=1,2$ (the derivative of the reduced value along $s_i$ is
the pairing of the gradient with the coordinate vector of $s_i$, which in our coordinates has
no component on the other replica's marginals).

(ii) (A) holds at $\boldsymbol\alpha=0$ for all $p^1,p^2$: the tilted law of $Q_0^{(2)}$ at an
additive tilt is the product of the tilted laws of the two one-replica blocks, so its endpoint
marginals are products. Hence $\mathcal R=0$ at $\boldsymbol\rho=0$. Differentiating in $\alpha_f$
at $0$: $\partial_{\alpha_f}\Phi^{\rm red}_2=\log(Q^{(2)}_1/Q^{(2)}_0)$ at the product tilt, and at an
additive tilt $\log Q^{(2)}_b=\log Q^{1}_{b_1}+\log Q^{2}_{b_2}$ with $b_i=bj_i$; so
$\partial_{\rho_f}\mathcal R=0$ at $\boldsymbol\rho=0$.

(iii) (A) holds for every small $\boldsymbol\alpha$ when $s_1=0$. Indeed, at $s_1=0$ replica $1$ is at
$p^u$, where all four endpoint tilts of each block are equal; then $Q^1_0$ and $Q^1_1$ have the
same tilted endpoint marginals $\mu^1$. At the additive tilt $\xi^1\oplus\xi^2_\alpha(p^2)$ the
two-replica mixture $(1-\alpha)\mu^{(2)}_{0}+\alpha\mu^{(2)}_{1}$ has endpoint marginals
$(1-\alpha)\mu^1_\epsilon\otimes\mu^2_{0,\epsilon}+\alpha\mu^1_\epsilon\otimes\mu^2_{1,\epsilon}
=\mu^1_\epsilon\otimes p^2_\epsilon$, i.e.\ $p^1\otimes p^2$. So (A) holds, and by (i)
$\mathcal R=\partial_{s_1}\mathcal R=0$ on $\{s_1=0\}$; similarly on $\{s_2=0\}$.

$\mathcal R$ is holomorphic near $0$ in $(s_1,s_2,\boldsymbol\rho)$ and the parameters. By (iii),
$\mathcal R=s_1^2\mathcal R_1$ with $\mathcal R_1$ holomorphic; since $\mathcal R$ and $\partial_{s_2}\mathcal R$
vanish on $s_2=0$, so do $\mathcal R_1$ and $\partial_{s_2}\mathcal R_1$ (divide by $s_1^2$ off $s_1=0$
and use continuity), whence $\mathcal R=s_1^2s_2^2\mathcal R_2$. By (ii), $\mathcal R_2$ and its first
derivatives in $\boldsymbol\rho$ vanish at $\boldsymbol\rho=0$, whence
$\mathcal R_2=\sum_{f,f'}\rho_f\rho_{f'}\widetilde V_{ff'}$ (Hadamard's lemma). Finally $s_i^2=x_i^2\kappa_i$
with $\kappa_i$ holomorphic and non-vanishing, which gives $\mathcal R_2$ in the form stated.

\emph{Step 5: change of variables and the amplitude.} In \eqref{eq:sc-reduced} substitute
$x_i=x(s_i;t_i,h_i,j_i\boldsymbol\rho)$. For complex parameters the image of $[-a,a]$ is a curve
from $x_-$ to $x_+$ near the real interval $[x(-a),x(a)]$; choose $b_1<x(a)|_{\rm base}$ and
deform the contour to $[-b_1,b_1]$ plus two short segments near $\pm b_1$, on which
$\operatorname{Re}(-x^4+\tau x^2)+|\mathcal R|\le-b_1^4/2$ for small parameters; their contribution is
$O(e^{-cN})$. The Jacobian is absorbed into $U_{l,M}$, which is holomorphic with
$U_{l,M}=U_l+O(N^{-1/2})$. This proves \eqref{eq:switch-moments}. At the base point
$\boldsymbol\rho=0$ the representation coincides with that of Lemma~\ref{lem:two-replica} for
$\Gamma=\Gh$ after the change of variables $s\mapsto x$ and the change of normalization from $M$
to $N=2nM$; hence $U_l(0)=\kappa^lu_l$ with a constant $\kappa>0$ depending only on these
normalizations, independent of the $j_i$, and $U_2(0)/U_1(0)^2=u_2/u_1^2
=\det(I-\tst^2\mathcal B_{\Gh})^{-1/2}$. (In Section~\ref{sec:switch} we write $u_l$ for $U_l(0)$.)

\emph{Step 6: the transverse Hessian.} Used in Step~2: at the base point and
$\boldsymbol\alpha=0$, $\Phi_{l,0}$ is the Bethe functional of $\Gh$ with the edge tables eliminated,
and its Hessian on $\{s_1=\dots=s_l=0\}$ is negative definite by Step~1 of
Section~\ref{sec:lat-proof-two} and Lemma~\ref{lem:lat-gauss} (elimination of the edge
interiors is the Schur complement, which preserves definiteness).
\end{proof}

\subsection{Zero measures of switched lifts: proof of Theorem~\ref{thm:switch-measures}}
\label{sec:sc-measures}

We use the notation of the proof of Theorem~\ref{thm:zeros-even}. Throughout, $t=t_N\to\tst$
is real, $\boldsymbol\rho$ is the density vector, $\rho=\sum_f\rho_f$, and $Y_1(h)=Y_{H_r}(t,h)$,
$Y_0=Y_{H_0}(\tst,0)$, $W_N=Y_0/F(0)$. For $h$ in a small disc put $T(h)=\sqrt N\tau_{\boldsymbol\rho}(t,h)$.

\begin{lemma}[one- and two-point bounds]\label{lem:sc-twopoint}
Assume $N\rho^2\le C_0$. In \eqref{eq:switch-moments} the factor $e^{N\mathcal R_2}$ is a bounded
holomorphic function, equal to $1+O(|x_1|^2|x_2|^2)$ uniformly, and may be absorbed into
$U_{2,M}$ without changing $U_2(0)$. Consequently the following hold uniformly for $h$ in a
small fixed disc.
\begin{enumerate}
\item[(i)] For every $\epsilon>0$,
$\EE|Y_1(h)|^2\le C_\epsilon(1+|T|)^Ce^{2\Ucal(T)+2\epsilon|T|^2}$.
\item[(ii)] In every closed sector of $T$ at positive angular distance from $\arg T=\pm\pi/4$,
for $T=0$ or $|T|\ge L$ with $L$ large,
\[
 \EE\Big|\frac{Y_1(h)}{F(T)}-W_N\Big|^2\le C\big(|h|+|t-\tst|+\rho+|\tau_{\boldsymbol\rho}(t,h)|^{1/2}
 +N^{-1/4}\big)+o(1),
\]
where $o(1)$ is uniform and depends only on $N$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first statement holds since $|N\rho^2V_{ff'}x_1^2x_2^2|\le C_0C|x_1x_2|^2$ and the
integration variables are bounded. (i) is the bound in the proof of
Theorem~\ref{thm:zeros-even} (upper bound) applied to \eqref{eq:switch-moments} with the
conjugate pair $(h,\bar h)$: only the one-variable exponents $-x^4+\tau x^2$ enter the
rotation of contours, and the amplitude is bounded. For (ii) expand
\[
 \EE\Big|\frac{Y_1}{F(T)}-W_N\Big|^2=\frac{\EE Y_1(h)Y_1(\bar h)}{|F(T)|^2}
 -2\operatorname{Re}\frac{\EE Y_1(h)Y_0}{F(T)F(0)}+\frac{\EE Y_0^2}{F(0)^2},
\]
using $Y_1(\bar h)=\overline{Y_1(h)}$ for real $t$. Each term is given by \eqref{eq:switch-moments}
with $l=2$ and amplitude $U_2(0)+O(|x_1|+|x_2|+|t-\tst|+|h|+\rho+N^{-1/2})$; with
$u=N^{1/4}x$ and the rotated contours of the proof of Theorem~\ref{thm:zeros-even}, the integrals
with the constant amplitude $U_2(0)$ are $U_2(0)$ times the products of the corresponding
values of $F$, and the corrections are bounded by $C(|t-\tst|+|h|+\rho+N^{-1/2})$ plus the
contribution of $|x_i|=N^{-1/4}|u_i|$, which on the rotated contour is at most
$C(N^{-1/4}+|\tau|^{1/2})$ times the absolute integral, itself $O(|F(T)|)$ in the sector
(by \eqref{eq:zeros-F-asym}). The leading terms cancel: $U_2(0)(1-2+1)=0$. The $o(1)$ accounts
for $\EE Y_0^2/F(0)^2-U_2(0)\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:switch-measures}]
\emph{(a).} Here $r=O(\sqrt N)$, so $N\rho^2=O(1)$ and Lemma~\ref{lem:sc-twopoint} applies.
Let $\tau_*(h)=\tau_0(\tst,h)$ and $u(h)=\operatorname{Re}p(\tst,h)+\Ucal(\tau_*(h))$. Since
$\tau_{\boldsymbol\rho}(t,h)-\tau_*(h)=O(|t-\tst|+\rho)\to0$ uniformly and $\Ucal$ is locally
Lipschitz, $N^{-1}\cdot2\Ucal(T(h))=2\Ucal(\tau_{\boldsymbol\rho}(t,h))\to2\Ucal(\tau_*(h))$ uniformly;
also $\operatorname{Re}p(t,h)\to\operatorname{Re}p(\tst,h)$ uniformly. By (i), the sub-mean-value inequality
for $|Y_1|^2$ on discs of radius $\eta$, a finite covering of a compact set, Markov's inequality and
$\epsilon\downarrow0$ (note $|T|^2/N=|\tau|^2$ is bounded on the disc and $\epsilon$ is arbitrary), the
functions $g_N=Z_{H_r}(t,\cdot)$, $K_N=N$, satisfy hypothesis (i) of
Lemma~\ref{lem:zeros-logconv} with $u$; the factor $N^{-1/4}e^{Np(t,h)}$ contributes
$\operatorname{Re}p(t,h)+o(1)$.

For hypothesis (ii) we argue as in the proof of Theorem~\ref{thm:zeros-even}(a). The curves
$\arg\tau_*(h)=\pm\pi/4$ divide a punctured small disc into four sectors-like components
$\Omega_1,\dots,\Omega_4$ (use the coordinate $\zeta$ with $\tau_*=-\Dc\zeta^2$). Fix a compact
$Q\subset\Omega_j$. On $Q$, $|\tau_*|\ge c_Q>0$ and $\arg\tau_*$ stays at positive distance from
$\pm\pi/4$, so for large $N$ the same holds for $\tau_{\boldsymbol\rho}(t,h)$ (with constants halved)
and $|T|\ge\sqrt Nc_Q/2\ge L$. By (ii), $V_N(h)=Y_1(h)/F(T(h))$ satisfies
$\EE|V_N(h)-W_N|^2\le C(|h|+|\tau_*(h)|^{1/2})+o(1)$ on $Q$; in particular
$\EE|V_N|^2\le C$ on $Q$ and, by the sub-mean-value inequality on a slightly larger compact,
the family $(V_N)$ is tight in the space of holomorphic functions on $Q^\circ$. The variables
$W_N$ converge in law to a positive limit and $1/W_N$ is tight
(Section~\ref{sec:switch-window}). Given a subsequence, extract a further one along which
$(V_N|_{\Omega_1},\dots,V_N|_{\Omega_4},W_N)\Rightarrow(V^1,\dots,V^4,W)$ jointly (in the topology of
locally uniform convergence) with $W>0$ almost surely. Each $\Omega_j$ contains points $h_k\to0$
at fixed angular distance from the boundary curves, and by lower semicontinuity of the second
moment under convergence in law, $\EE|V^j(h_k)-W|^2\le C(|h_k|+|\tau_*(h_k)|^{1/2})\to0$; hence
$V^j\not\equiv0$ almost surely and, by Fubini, $V^j(h)\neq0$ almost surely for almost every $h$.
At such $h$, $N^{-1}\log|Y_1(h)|=N^{-1}\log|V_N(h)|+N^{-1}\log|F(T(h))|$, the first term tends to
$0$ in probability along the subsequence, and the second tends to $\Ucal(\tau_*(h))$ by
\eqref{eq:zeros-F-asym}, because $|T|^{-2}\log|F(T)|-\Ucal(T)/|T|^2\to0$ off the rays and
$\Ucal(T)/N=\Ucal(\tau_{\boldsymbol\rho}(t,h))$. This is hypothesis (ii) along the subsequence, on a dense
set (a full-measure set). Lemma~\ref{lem:zeros-logconv} and the subsequence principle give the
convergence of $N^{-1}\log|Z_{H_r}(t,\cdot)|$ in $L^1_{\rm loc}$ and of $N^{-1}n_{H_r}$; the harmonic
term $\operatorname{Re}p(\tst,h)$ does not contribute to the Laplacian. The limit is the same as for
law~B in Theorem~\ref{thm:C} because $\tau_*$ is the same function.

\emph{(b).} Put $h=Rw$, $x_i=Rv_i$. Then $N(-x^4+\tau x^2)=K(-v^4+S_Nv^2)$ with
$S_N(w)=\tau_{\boldsymbol\rho}(t,Rw)/R^2$, $N\mathcal R_2=K\rho^2v_1^2v_2^2V$, and the prefactor
$N^{l/4}\dd\mathbf x=K^{l/4}\dd\mathbf v$. Since $\tau_{\boldsymbol\rho}(t,Rw)=\tau_{\boldsymbol\rho}(t,0)-\Dc R^2w^2
(1+O(R^2+|t-\tst|+\rho))$ (the $h^2$-coefficient is $-\Dc+O(|t-\tst|+\rho)$ and higher terms are
$O(h^4)$), $S_N(w)\to S(w)=b_*-\Dc w^2$ locally uniformly. Because $K\rho^2\to0$, the factor
$e^{K\rho^2v_1^2v_2^2V}$ is $1+o(1)$ uniformly on $|v_i|\le L$, and for larger $|v_i|$ it is
dominated by the quartic decay on the contours used: on a contour rotated by an angle
$|\gamma|\le\pi/8-\eta$ the real part of the exponent is at most
$K\sum_i(C|v_i|^2-c_\eta|v_i|^4)+K\rho^2C|v_1|^2|v_2|^2$, and $\rho\to0$. Hence the analogue of
Lemma~\ref{lem:sc-twopoint} holds with $(N,T)$ replaced by $(K,\sqrt KS_N(w))$: (i) gives
$\EE|Y_1(Rw)|^2\le C_\epsilon(1+K)^Ce^{2K(\Ucal(S_N)+\epsilon|S_N|^2)}$, and (ii) gives, in closed
sectors of $S$ at positive angle from $\arg S=\pm\pi/4$ and for $|S|\ge c>0$,
$\EE|Y_1(Rw)/F(\sqrt KS_N)-W_N|^2\le C(R+|t-\tst|+\rho+R|S|^{1/2}+K^{-1/4})+o(1)=o(1)$. Then
Lemma~\ref{lem:zeros-logconv} applies to $g_K(w)=Y_1(Rw)$, $K_N=K$ and $u=\Ucal(S)$ exactly as in
the proof of Theorem~\ref{thm:zeros-even}(b): the upper bound follows from (i) (the polynomial
factor is $e^{o(K)}$), and the lower bound at every $w$ off the preimages of the two rays and of
$0$ follows from (ii), $1/W_N$ tight and \eqref{eq:zeros-F-asym}. This gives the convergence of
$K^{-1}\sum\delta_{h/R}$ to $(2\pi)^{-1}\Delta_w\Ucal(b_*-\Dc w^2)$.

\emph{The mass formula.} The measure $(2\pi)^{-1}\Delta_S\Ucal(S)$ is $y\dd y/(4\pi)$ on each of the
half-lines $S=ye^{\pm\ii\pi/4}$, $y>0$ (the jump of the normal derivative of $\Ucal$ across a ray
at radius $y$ is $y/2$), and its pull-back under the two-to-one map $w\mapsto S=b_*-\Dc w^2$
counts both preimages. A point $S=ye^{\pm\ii\pi/4}$ has preimages with
$\Dc|w|^2=|b_*-S|$, and $|b_*-ye^{\pm\ii\pi/4}|^2=(y-b_*/\sqrt2)^2+b_*^2/2$. So the mass of
$\{|w|<s\}$ is $2\cdot2\int y\dd y/(4\pi)$ over $\{y>0:(y-b_*/\sqrt2)^2<\Dc^2s^4-b_*^2/2\}$, which
is the stated formula. The limit measure gives no mass to circles, so the counts converge.

\emph{The nearest zero.} Let $s_*=\sqrt{|b_*|/\Dc}$ for $b_*<0$, $s_*=0$ for $b_*=0$ and
$s_*=\sqrt{b_*/(\sqrt2\Dc)}$ for $b_*>0$; by the mass formula every disc $\{|w|<s\}$ with $s>s_*$
has positive limiting mass, so $\limsup R_H/R\le s_*$ in probability. For the lower bound
($b_*\ne0$) fix $s<s_*$. If $b_*<0$ and $|w|\le s$, then $|\Dc w^2|\le\Dc s^2<|b_*|$, so
$\operatorname{Re}S(w)\le-(|b_*|-\Dc s^2)<0$ and $\arg S$ is at distance at least $\pi/4$ from
$\pm\pi/4$. If $b_*>0$ and $|w|\le s$, then $S(w)$ lies in the closed disc of radius
$\Dc s^2<b_*/\sqrt2$ around $b_*$, on which $|\arg S|\le\arcsin(\Dc s^2/b_*)<\pi/4$ and
$|S|\ge b_*-\Dc s^2>0$. In both cases (ii) above holds uniformly on a neighbourhood of
$\{|w|\le s\}$ with $|\sqrt KS_N|\to\infty$; by the sub-mean-value inequality,
$\sup_{|w|\le s}|Y_1(Rw)/F(\sqrt KS_N(w))-W_N|\to0$ in probability. By \eqref{eq:zeros-F-asym},
$F(\sqrt KS_N)\ne0$ there for large $K$, and $W_N$ is bounded below in probability, so $Y_1(Rw)$
has no zero in $|w|\le s$ with high probability. Hence $R_H/R\to s_*$.
\end{proof}

\subsection{Allocations and optimal colourings: proofs of Propositions~\ref{prop:cuts-lattice},
and~\ref{prop:cuts-multiplicity}}\label{sec:sc-lattice}

Throughout, $k\to\infty$ and $k=O(\sqrt N)$ unless said otherwise. An allocation is
$a=(z,f)$ with $f=(f^+,f^-)\in\Z_{\ge0}^{2m}$, $z\in\Z^n$, $z_i+z_j=f^+_e-f^-_e$ for $e=ij$ and
$\sum_e(f_e^++f_e^-)=k$; $z$ is determined by $f$ because $S^{\mathsf T}$ is injective
($SS^{\mathsf T}=dI+A_G$ is non-singular as $G$ is connected and non-bipartite). Put
$x=(f-\frac k{2m}\bone)/\sqrt k\in U$.

\begin{lemma}[weight of an allocation]\label{lem:sc-alloc}
Let $\Pi(a)$ be the expected number, under $\lawA$, of colourings with allocation $a$. Then
\[
\begin{gathered}
 \Pi(a)\binom{2M}{M}^{m-n}=\frac{M^k}{\prod_{e,\pm}f_e^\pm!}\,e^{\Xi(a)},\\
 \Xi(a)=\frac{d-1}M\sum_iz_i^2-\frac1{2M}\sum_{e=ij}\big[(z_i-f_e^+)^2+(z_j-f_e^+)^2\big]+O\Big(\frac{k}M+\frac{k^3}{M^2}\Big),
\end{gathered}
\]
uniformly over all allocations. In particular $\Xi\le C$, and $\Xi=-k^2/(dN)+o(1)$ uniformly on
$\{|x|\le A\}$ for every fixed $A$.
\end{lemma}

\begin{proof}
The number of colourings with class sizes $M\pm z_i$ over $i$ is $\prod_i\binom{2M}{M+z_i}$. Given
the colouring, the uniform permutation over $e=ij$ realizes $f_e^+$ edges $++$ and $f_e^-$ edges
$--$ (and then $M+z_i-f_e^+$ edges $+-$ and $M-z_i-f_e^-$ edges $-+$) with probability
\[
 \frac{(M+z_i)!(M-z_i)!(M+z_j)!(M-z_j)!}{(2M)!\,f_e^+!\,f_e^-!\,(M+z_i-f_e^+)!\,(M-z_i-f_e^-)!},
\]
and the permutations over distinct edges are independent. Each vertex $i$ lies on $d$ edges, so
$\Pi(a)=\prod_i(2M)!\,[(M+z_i)!(M-z_i)!]^{d-1}\prod_e[(2M)!f_e^+!f_e^-!(M+z_i-f_e^+)!(M-z_i-f_e^-)!]^{-1}$.
Dividing by $\binom{2M}M^{n-m}=(2M)!^{n-m}M!^{2(m-n)}$ and using $2(d-1)n-2(m-n)=2m$ (as
$dn=2m$), we get the product over $i$ of $[(M+z_i)!(M-z_i)!/M!^2]^{d-1}$ and over $e$ of
$M!^2/((M+a_e)!(M+b_e)!f_e^+!f_e^-!)$ with $a_e=z_i-f_e^+$, $b_e=-z_i-f_e^-=z_j-f_e^+$. For an
integer $|c|\le M/2$, $\log((M+c)!/M!)=c\log M+c(c+1)/(2M)+O(|c|^3/M^2)$. Since
$-(a_e+b_e)=f_e^++f_e^-$, the powers of $M$ give $M^k$, and the quadratic terms give $\Xi$; the
linear terms $\pm c/(2M)$ add up to $O(k/M)$, and $|a_e|,|b_e|,|z_i|=O(k)$. As $k^2/M=O(1)$, $\Xi$ is
bounded above. On $\{|x|\le A\}$, $f^\pm_e=\frac k{2m}+O(\sqrt k)$ and $z=O(\sqrt k)$, so
$\Xi=-\frac1{2M}\sum_e2(\frac k{2m})^2+O(k^{3/2}/M+k/M)=-\frac{k^2}{4mM}+o(1)=-\frac{k^2}{dN}+o(1)$.
\end{proof}

\begin{lemma}[multinomial local limit]\label{lem:sc-llt}
Let $F$ be multinomial with $k$ trials and $2m$ equally likely cells, and
$x=(f-\frac k{2m}\bone)/\sqrt k$. Then uniformly on $|x|\le A$,
$\PP(F=f)=\sqrt{2m}\,(m/(\pi k))^{(2m-1)/2}e^{-m|x|^2}(1+o(1))$; for $|x|\le k^{1/6}$,
$\PP(F=f)\le Ck^{-(2m-1)/2}e^{-c|x|^2}$; and $\PP(|x|>k^{1/6})\le e^{-ck^{1/3}}$.
\end{lemma}

\begin{proof}
Stirling's formula, when all $f_\ell\ge k/(4m)$, gives
$\log\PP(F=f)=\log\frac{k!}{\prod_\ell f_\ell!}-k\log(2m)=-k\,\mathrm{KL}(f/k\,\|\,\mathrm{unif})
-\frac{2m-1}2\log(2\pi k)-\frac12\sum_\ell\log(f_\ell/k)+O(1/k)$, and
$k\,\mathrm{KL}=m|x|^2+O(|x|^3/\sqrt k)$, $-\frac12\sum_\ell\log(f_\ell/k)=m\log(2m)+O(|x|/\sqrt k)$; since
$(2m)^m(2\pi k)^{-(2m-1)/2}=\sqrt{2m}(m/(\pi k))^{(2m-1)/2}$, this is the first claim. The relative
entropy is also at least $c|x|^2/k$, which gives the second. The tail bound is Hoeffding's inequality for each cell.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:cuts-lattice}]
Any two feasible allocations differ by an element of
$\Lambda=\{y\in\Z^{2m}:\bone^{\mathsf T}y=0,\ y^+-y^-\in S^{\mathsf T}\Z^n\}$, and conversely a point of
$f_0+\Lambda$ with non-negative entries is feasible (its $z$ is integral, and the bichromatic
counts $M\pm z_i-f^\pm$ are positive for large $M$). So the feasible $f$ form the non-negative part
of one coset $f_0+\Lambda$, and in the variable $x$ they form a translate of $k^{-1/2}\Lambda$ in $U$.
The lattice $\Lambda$ has rank $m+n-1=\dim U$: the map $(b,z)\mapsto(b+S^{\mathsf T}z,b)$ from $\Z^{m+n}$
onto $\Lambda'=\{y\in\Z^{2m}:y^+-y^-\in S^{\mathsf T}\Z^n\}$ is injective, and $\Lambda$ is the kernel of the
non-zero functional $\bone^{\mathsf T}$ on $\Lambda'$.

By Lemma~\ref{lem:sc-alloc},
\[
 \EE W_k\binom{2M}M^{m-n}=\sum_{f}\frac{M^k}{\prod f!}e^{\Xi}=
\frac{(2mM)^k}{k!}\EE\big[e^{\Xi(F)}\bone_{\{F\in f_0+\Lambda\}}\big]
\]
with $F$ as in
Lemma~\ref{lem:sc-llt}. Split according to $|x|\le A$, $A<|x|\le k^{1/6}$, $|x|>k^{1/6}$. On the
first set, Lemmas~\ref{lem:sc-alloc} and~\ref{lem:sc-llt} and a Riemann sum over the translate of
$k^{-1/2}\Lambda$ (fundamental volume $\operatorname{vol}_U(\Lambda)k^{-(m+n-1)/2}$; the summand varies by
$O(k^{-1/2})$ relative over a cell) give
\[
 e^{-k^2/(dN)}\sqrt{2m}\Big(\frac m{\pi k}\Big)^{\frac{2m-1}2}\frac{k^{(m+n-1)/2}}{\operatorname{vol}_U(\Lambda)}
 \Big(\int_{U,|x|\le A}e^{-m|x|^2}\dd x+o(1)\Big).
\]
On the second set Lemma~\ref{lem:sc-llt} and $\Xi\le C$ bound the sum by
\[
 Ck^{-(m-n)/2}\int_{|x|>A}e^{-c|x|^2}\dd x .
\]
The third set contributes $e^{-ck^{1/3}}$. Letting
$A\to\infty$ and using $\int_Ue^{-m|x|^2}\dd x=(\pi/m)^{(m+n-1)/2}$ gives \eqref{eq:cuts-EW} with
$\kappa_G=\sqrt{2m}/\operatorname{vol}_U(\Lambda)$. The same computation with a bounded continuous test
function $\varphi(x)$ inserted shows that under $\mathbb Q_k$ (whose allocation law is proportional
to $\Pi(a)$) $\EE\varphi(x)\to\int_U\varphi e^{-m|x|^2}/\int_Ue^{-m|x|^2}$, i.e.\ the first limit in
\eqref{eq:cuts-clt}. For the second, $v_0=(\bone_m,-\bone_m)\in U$ (as $2\bone_m=S^{\mathsf T}\bone_n$ and
$\bone^{\mathsf T}v_0=0$), $|v_0|^2=2m$, and
\[
 \langle v_0,x\rangle=k^{-1/2}\sum_e(f_e^+-f_e^-)=k^{-1/2}\sum_{e=ij}(z_i+z_j)
=d\iota/\sqrt k.
\] under $\mathcal N_U(0,(2m)^{-1}I_U)$ this has variance $|v_0|^2/(2m)=1$.

For \eqref{eq:cuts-kappa}: the Gram matrix of the basis $(e_\ell,e_\ell)_{\ell\le m}$,
$(S^{\mathsf T}e_i,0)_{i\le n}$ of $\Lambda'$ is $\begin{psmallmatrix}2I&S^{\mathsf T}\\S&SS^{\mathsf T}\end{psmallmatrix}$, with
determinant $2^m\det(SS^{\mathsf T}/2)=2^{m-n}\det(dI+A_G)$. On $\Lambda'$,
$\bone^{\mathsf T}y=2\sum_\ell b_\ell+d\sum_iz_i$ takes exactly the values $\gcd(2,d)\Z$, and
$\bone_{2m}\in\Lambda'$, so consecutive level sets are at distance $\gcd(2,d)/\sqrt{2m}$ and
$\operatorname{vol}(\Lambda')=\operatorname{vol}_U(\Lambda)\gcd(2,d)/\sqrt{2m}$. Hence
$\kappa_G=\gcd(2,d)/\operatorname{vol}(\Lambda')=\gcd(2,d)2^{-(m-n)/2}\det(dI+A_G)^{-1/2}$.
\end{proof}

The proof also gives the \emph{uniform local estimate} used below: uniformly over feasible $f$
with $|x|\le A$,
\begin{equation}\label{eq:sc-local}
 \mathbb Q_k(\text{allocation}=a)=\frac{\operatorname{vol}_U(\Lambda)k^{-(m+n-1)/2}}{(\pi/m)^{(m+n-1)/2}}\,
 e^{-m|x|^2}(1+o(1)).
\end{equation}

\paragraph{The law given an allocation.} Given an allocation, $\mathbb Q_k$ chooses a colouring with
the prescribed class sizes uniformly, and then, independently over $e$, a uniform bijection with
the prescribed colour table (this is the law $\PP_*$ of Section~\ref{sec:cuts}). Revealing edges
one at a time, as long as $O(1)$ edges have been revealed, the next half-edge at a given vertex
over $e$ is marked with conditional probability $f_e^\pm/(M\pm z)+O(1/M)$, and a prescribed
edge to a prescribed vertex is present with conditional probability $O(1/M)$ if bichromatic and
$O(k/M^2)$ if marked. Hence, for a fixed connected pattern with $v$ vertices, $e'$ edges and $j$
marked edges, the expected number of copies is $O(N^{v-e'}(k/N)^j)$, uniformly over
allocations. We also use the following two events, established in Step~1 of the proof of
Theorem~\ref{thm:cut-sqrt} uniformly over allocations with $k\le C\sqrt N$: (E1) every vertex set
$U$ with $|U|\le N/2$ and $|\partial U|\le3k$ has $|U|\le C_1k$; (E2) every $U$ with
$1\le|U|\le C_1k$ has $|\partial U|\ge(d-2-\frac15)|U|$. (In Step~1, (E1) is stated with $2k$;
the coupling argument there gives any fixed multiple of $k$ after enlarging $C_1$.)

\begin{proof}[Proof of Proposition~\ref{prop:cuts-multiplicity}]
\emph{Poisson limits.} Fix an allocation sequence with $f_e^\pm\sim k/(2m)$ for all $e,\pm$ (this
holds with $\mathbb Q_k$-probability $1-o(1)$ by \eqref{eq:cuts-clt}). The marking probability of
a half-edge is $p=\frac{k}{2mM}(1+o(1))=\frac{2k}{dN}(1+o(1))$. The number of pairs of marked
edges at a common vertex has mean $N\binom d2p^2(1+o(1))\to\frac{2(d-1)}d\lambda$, and the number
of simple paths marked--unmarked--marked has mean $\frac{Nd}2(d-1)^2p^2(1+o(1))\to
\frac{2(d-1)^2}d\lambda$ (choose the middle edge, then one further edge at each end). For joint
factorial moments of $(A,B')$ of fixed orders, the contribution of tuples of pairwise
vertex-disjoint copies is the product of the means up to $1+o(1)$ (sequential revealing).
In any overlapping tuple consider a connected component of the union containing
at least two copies. Let it have $v$ vertices, $e'$ edges and $j$ distinct marked
edges. The pattern estimate applies component by component, with a bounded
factor for every isolated copy. Thus if this component contains a cycle, $e'\ge v$ and $j\ge1$, so the expected number is $O(k/N)$;
if it is a tree, then $j\ge3$, because in a tree two marked edges determine whether they form an
$A$-pair (sharing a vertex) or a $B'$-path (at distance one, with a unique middle edge) and the
copy is determined by them; the expected number is $O(N(k/N)^3)=O(k^3/N^2)=o(1)$. Hence
$(A,B')$ converges to the product of the two Poisson laws, along every such allocation
sequence, with the same limit. Therefore the conditional law of $(A,B')$ given the allocation
converges in probability to this limit, which gives the asymptotic independence from $x$.

\emph{Classification of non-increasing flips.} Flipping a set $U$ (we may assume $|U|\le N/2$)
changes the number of marked edges by $\sum_C(|\partial C|-2j_C)$ over the components $C$ of
$H[U]$, $j_C$ being the number of marked edges in $\partial C$. Let $C$ be a component with
$|\partial C|\le2j_C$. Then $|\partial C|\le2k$, so $|C|\le C_1k$ by (E1), and by (E2)
$(d-2-\frac15)|C|\le2j_C$, i.e.\ $|C|\le\frac52j_C$. For $j\ge3$: the expected number of connected
sets $C$ of size $s\le\frac52j$ with $j$ marked boundary edges is at most
$Nd^{2s}\binom{ds}j(Ck/N)^j$ (a spanning tree of $C$ is specified by a root and a closed walk;
then $j$ of the $ds$ half-edges at $C$ are required to be marked, each with conditional
probability $O(k/N)$ uniformly, as at most $k$ marked edges and $M-O(k)$ unrevealed vertices per
class are involved); summed over $j\ge3$ this is $O(N(k/N)^3)=o(1)$. For $j\le2$, $|C|\le5$; if
$H[C]$ contains a cycle and $C$ has a marked boundary edge, the expected number is
$O(k/N)$. If $H[C]$ is a tree, $|\partial C|=(d-2)|C|+2\le4$ forces: for $d=3$, $|C|\le2$; for
$d=4$, $|C|=1$; for $d\ge5$, impossible. The cases are: ($d=3$, $|C|=1$, $j=2$) increment $-1$,
a vertex with two marked edges, i.e.\ $A>0$; ($d=3$, $|C|=2$, $j=2$) increment $0$, and, as two
marked edges at one vertex are excluded when $A=0$, each of the two vertices has exactly one
marked boundary edge and the inner edge is unmarked, i.e.\ a $B'$-path (simple, since a closing
cycle has a marked edge on a cycle); ($d=4$, $|C|=1$, $j=2$) increment $0$, an $A$-pair. Two such
candidates that intersect or are adjacent form a connected union with three marked edges or with
a cycle carrying a marked edge, which is absent with high probability.

Hence with high probability: for $d=3$, $b=k$ iff $A=0$, and then the optimal colourings are
the flips of arbitrary subfamilies of the $B'$-candidates and their global exchanges; for
$d=4$, $b=k$ and the same holds with the $A$-candidates; for $d\ge5$, $b=k$ and the only optimal
colourings are $\chi$ and $-\chi$. A flip of a subfamily never coincides with the global
exchange composed with another one, since the candidates involve $O_\PP(1)$ vertices and
$N/2\to\infty$. So $W_k=2\cdot2^{B'}$, $2\cdot2^A$, $2$ respectively, which is
\eqref{eq:cuts-weight}.

\emph{The probability of $b=k$.} For every $H$,
$\bone_{\{b=k\}}=W_k\cdot\bone_{\{b=k\}}/W_k$, so
$\lawA(b=k)=\EE W_k\cdot\EE_{\mathbb Q_k}[\bone_{\{b=k\}}/W_k]$. The weight is at most $\frac12$ (on
$\{b=k\}$, $W_k\ge2$), and by \eqref{eq:cuts-weight} and the Poisson limits its expectation tends to
$\frac12e^{-a_0-b_0/2}$, $\frac12e^{-a_0/2}$, $\frac12$ with $a_0=\frac{2(d-1)}d\lambda$,
$b_0=\frac{2(d-1)^2}d\lambda$. With \eqref{eq:cuts-EW}, the exponent is
$-(\frac1d+\frac{2(d-1)}d+\frac{(d-1)^2}d)\frac{k^2}N=-3\frac{k^2}N$ for $d=3$
($\frac13+\frac43+\frac43$) and $-(\frac14+\frac34)\frac{k^2}N$ for $d=4$. Since this holds along every
subsequence with $k^2/N$ convergent, \eqref{eq:cuts-Pbk} follows.
\end{proof}

\subsection{Zeros on the imaginary axis: proofs of Theorems~\ref{thm:cuts-counting}
and~\ref{thm:cuts-joint}}\label{sec:sc-imaginary}

\begin{lemma}[two oscillating terms]\label{lem:sc-oscillation}
Let $I=[a_0,b_0]\subset\R$ be compact, $\mathcal D$ a connected neighbourhood of $I$ symmetric under
complex conjugation, $B_n\to B\not\equiv0$ locally uniformly on $\mathcal D$, $B_n^\#(u)=\overline{B_n(\bar u)}$,
each $B_n$ holomorphic on $\mathcal D$, and $l_n\to+\infty$ real. Then $f_n(u)=e^{\ii l_nu}B_n(u)+e^{-\ii l_nu}B_n^\#(u)$ is real on $I$ and, with
$n_n(a,b]$ the number of zeros of $f_n$ in $(a,b]$ counted with multiplicity,
\[
 \sup_{a_0\le a<b\le b_0}\Big|n_n(a,b]-\frac{l_n(b-a)}\pi\Big|=O(1).
\]
\end{lemma}

\begin{proof}
On $I$, $f_n=2\operatorname{Re}(e^{\ii l_nu}B_n(u))$. Let $u_1,\dots,u_q$ be the zeros of $B$ in a
neighbourhood of $I$ (with multiplicity). By Hurwitz's theorem, for large $n$, $B_n=P_ng_n$ on a
fixed neighbourhood of $I$, where $P_n$ is the monic polynomial of degree $q$ whose roots are the
zeros of $B_n$ near the $u_j$, and $g_n\to g$ locally uniformly with $g$ zero-free.
\emph{Lower bound.} Split $(a,b)$ at the real roots of $P_n$. On each of the at most
$q+1$ resulting intervals choose a continuous argument
$\psi_n=l_nu+\arg P_n+\arg g_n$, so that $f_n=2|B_n|\cos\psi_n$.
The sum of the variations of $\arg P_n$ within these intervals is at most $q\pi$:
each non-real root contributes at most $\pi$, and the real factors have constant
argument on each interval. Also $g_n'/g_n$ is uniformly bounded there.
On each interval the intermediate value theorem gives at least the net increase
of $\psi_n$ divided by $\pi$, less one, distinct zeros in its interior.
Thus $n_n(a,b]\ge l_n(b-a)/\pi-C'$ uniformly, without any assumption on the
multiplicities at the splitting points. The argument works on a slightly
longer interval as well. \emph{Upper bound for
$I$.} Choose $\delta>0$ such that $B$ has no zero on the lines $\operatorname{Im}u=\pm\delta$ over
$[a_0-\eta,b_0+\eta]$ and none on the vertical segments
$\operatorname{Re}u\in\{a_0-\eta,b_0+\eta\}$, $|\operatorname{Im}u|\le\delta$, where $\eta>0$ is small. On the
upper side $|e^{\ii l_nu}|=e^{-l_n\delta}$ and the second term dominates, on the lower side the first
one does; so along these sides the argument of $f_n$ changes by $2l_n(b_0-a_0+2\eta)+O(1)$ in total.
Move each vertical
side by $O(1/l_n)$, staying in a fixed zero-free neighbourhood for $B_n$
and $B_n^\#$, to an abscissa $x$ with $l_n x+\arg B_n(x)\in\pi\Z$.
This is possible since the derivative of this phase is $l_n+O(1)$.
The horizontal contribution changes by $O(1)$. On that vertical side write
$f_n=e^{-\ii l_nu}B_n^\#(1+R_n)$ with
$R_n=e^{2\ii l_nu}B_n/B_n^\#$. We have $R_n(x)=1$ and
$\partial_y\log|R_n(x+\ii y)|=-2l_n+O(1)$, while the argument of $R_n$
has bounded derivative in $y$. For $|y|\le 1/l_n$ the real part of $R_n$
is positive. Above this strip $|R_n|<1/2$, and below it $|1/R_n|<1/2$.
Factoring out $R_n$ on the lower part shows that $f_n$ never vanishes
on the side and its net argument change is $O(1)$. By the argument principle the rectangle contains
$l_n(b_0-a_0+2\eta)/\pi+O(1)$ zeros, hence $n_n(I)\le l_n|I|/\pi+C''$ after subtracting the lower bound
for the two short end intervals. \emph{Conclusion.} For $(a,b]\subset I$, $n_n(a,b]=n_n(I)-n_n(I\setminus
(a,b])\le l_n|I|/\pi+C''-l_n(|I|-(b-a))/\pi+2C'$.
\end{proof}

\begin{lemma}[holomorphic two-term decomposition]\label{lem:sc-twoterm}
Fix an allocation with $s=|\iota|\to\infty$, $k\le C\sqrt N$, and put
$Q_N(y)=Y(\tst,\ii y)/F(T(\ii y))$. For small $r$ with $N^{1/4}r$ large, on each of a fixed number of
discs with real centres covering $[r,2r]$ and radius proportional to $r$, there is a random
holomorphic function $B_N$ with
\[
 Q_N(y)=e^{\ii s\varphi(y)}B_N(y)+e^{-\ii s\varphi(y)}B_N^\#(y),\qquad
 \EE_*\sup|B_N-V_N/2|^2\le C(r+N^{-1/4}),
\]
where $C$ does not depend on $s$.
\end{lemma}

\begin{proof}
In the one- and two-replica integrals of Section~\ref{sec:switch-cut-sqrt}, split each
integration variable $x$ into its positive and negative half-lines before rotating the contour.
Use fixed half-contours for holomorphy and rotate only to estimate the integrals.
Work first on discs of four times the stated radius, still in a narrow sector
about the positive axis. There $|T(\ii y)|\asymp\sqrt N r^2$ and
$|\arg T(\ii y)|\le\pi/4-\delta_0$ for some fixed $\delta_0>0$,
so $F(T)$ is nonzero by \eqref{eq:zeros-F-asym}.
By Lemmas~\ref{lem:cut-odd} and~\ref{lem:cuts-phase} the odd exponents at the
two stationary points are, in some order,
$\pm\ii s\varphi(y)+O(r^2)$. The estimates preceding \eqref{eq:cut-cosh}
apply separately to each half. After division by $F(T)$ and its own
phase $e^{\pm\ii s\varphi(y)}$, the even integral with the odd exponential
included is $\tfrac12+O(r+N^{-1/4})$. The bound holds before adding
the two halves, even at a cancellation. The same estimates for an
insertion of $|x|$ control the smooth amplitude and the factor
$e^{N\mathcal R_2}-1$ in the two-variable integral.
Exponentially small contour errors stay exponentially small after
division by the phases, whose inverses are bounded by $e^{O(k)}$.
Such holomorphic errors can be assigned to any one of the phase terms.

Put $\delta=r+N^{-1/4}$ and $\psi_\sigma(y)=e^{\ii\sigma s\varphi(y)}$.
In $\EE_* Q_N(y)Q_N(z)$ the coefficient of each pair of phases is
$u_2/4+O(\delta)$. At the reference point $T(0)$ is bounded and real
and the odd part vanishes, so in $\EE_* Q_N(y)V_N$ each coefficient is
$u_2/2+O(\delta)$ and $\EE_*V_N^2=u_2+O(N^{-1/4})$. The constant terms
therefore cancel for $D_N=Q_N-V_N\cos(s\varphi)$, giving
\[
 \EE_*D_N(y)D_N(z)=
 \sum_{\sigma,\eta=\pm1}\psi_\sigma(y)\psi_\eta(z)K_{\sigma\eta}(y,z),
 \qquad |K_{\sigma\eta}|\le C\delta ,
\]
with holomorphic kernels on the enlarged bidisc.

Scale the desired disc to $|u|\le1$ by a real affine coordinate.
The Taylor coefficients of each kernel are bounded by
$C\delta\, 2^{-p-q}$ by Cauchy's estimate at radius two. Write
\[
 v(y)=(2^{-p/2}\psi_\sigma(y)u(y)^p)_{\sigma=\pm1,\,p\ge0}.
\]
Setting $z=\bar w$ interchanges the signs
in the second factor under conjugation. Hence for any finite linear
combination of evaluations,
\[
 \Big\|\sum_j c_j D_N(y_j)\Big\|_{L^2(\PP_*)}^2
 \le C'\delta \Big\|\sum_j c_j v(y_j)\Big\|_{\ell^2}^2 .
\]
Indeed the rescaled coefficient matrix has entries bounded by
$C\delta\,2^{-(p+q)/2}$ and thus Hilbert--Schmidt norm $O(\delta)$.
The map $v(y)\mapsto D_N(y)$ extends by continuity and by zero on the
orthogonal complement to an operator $A$ of norm $O(\sqrt\delta)$.
Define $b_\sigma(y)=\sum_{p\ge0}2^{-p/2}u(y)^p A e_{\sigma,p}$ for
the coordinate vectors $e_{\sigma,p}$. The triangle inequality gives
$\|\sup |b_\sigma|\|_2\le C\sqrt\delta$ and absolute uniform convergence
almost surely. Thus $D_N=\sum_\sigma\psi_\sigma b_\sigma$ on the disc
(first on a countable dense set, then by continuity). Averaging with
the reflected identity since $D_N^\#=D_N$ gives the claimed formula
with $B_N=V_N/2+(b_++b_-^\#)/2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cuts-counting}]
Fix any sequence of allocations with $s=|\iota|\to\infty$. Work under
$\PP_*$ until the transfer step. For each dyadic interval $[r,2r]$ use a fixed
number of discs as in Lemma~\ref{lem:sc-twoterm}, with centres and radii
fixed after rescaling by $r$. Choose them so their concentric half-discs
still cover the interval. We use the amplitudes separately on these discs.

\emph{Shrinking intervals.} As in Theorem~\ref{thm:cuts-nearest}, with high
probability there is no zero on $\ii(0,a_N]$, where $a_N=L_NN^{-1/4}$
and $L_N$ grows sufficiently slowly. Take $sa_N^4=o(1)$, possible since
$s=O(\sqrt N)$. Let $R_N\to0$ with $s\varphi(R_N)\to\infty$.
Cover $[a_N,2R_N]$ by the indicated dyadic intervals, starting at $a_N$.
The sum over the discs of the $L^2$ norms of $\sup|B_N-V_N/2|$ is
$O(\sqrt{R_N}+N^{-1/8}\log N)$. Since $1/V_N$ is tight, the largest of
the relative errors $\sup|2B_N/V_N-1|$ tends to zero in probability.
Consequently on the union of the discs, in the coordinate $u=s\varphi(y)$,
\[
 \left|2Q_N(y)/V_N-2\cos u\right|\le o_\PP(1)e^{|\operatorname{Im}u|}.
\]
This bound concerns the same function $Q_N$ on all overlaps.

By Lemma~\ref{lem:cuts-phase} we may restrict the discs to a sector of
injectivity. The image contains a disc of radius $\epsilon u_0$ about
each $u_0=s\varphi(y_0)$ with $a_N\le y_0\le 2R_N$, for a fixed $\epsilon>0$.
Indeed the cover contains $|y-y_0|<c y_0$ with fixed $c>0$, and
$\varphi(y_0 z)/\varphi(y_0)\to z^4$ uniformly near $z=1$.
Thus discs of a sufficiently small fixed radius about the positive
$p_j=\pi(j+\tfrac12)$ up to $s\varphi(R_N)+1$ lie inside the image,
since $s\varphi(a_N)=o(1)$ and $\varphi(2R_N)/\varphi(R_N)\to16$.
Use
\[
 |2\cos u|\ge c'\min\{1,\operatorname{dist}(u,\pi(\Z+\tfrac12))\}
 e^{|\operatorname{Im}u|}.
\]
With high probability, Rouch\'e's theorem gives one simple zero in each
disc, and the bound excludes all other real zeros in the range through
$s\varphi(R_N)$. Reflection puts each of these zeros on the real $u$-axis.
The same inequality at the zeros gives a uniform $o_\PP(1)$ displacement.
Truncating the count at any intermediate endpoint can split at most one
disc. For any $J_N=o(s)$ choose $R_N$ with $s\varphi(R_N)\to\infty$ and
$s\varphi(R_N)>\pi(J_N+2)$. This proves \eqref{eq:cuts-index} with $s$ in
place of $s_H$.

\emph{Fixed interval.} First fix a probability tolerance. Bound $1/V_N$
outside an event of smaller probability and repeat the dyadic estimate
through $2a_0$ for a sufficiently small fixed $a_0>0$. The sum of the
norms is now $O(\sqrt{a_0}+N^{-1/8}\log N)$, so the relative errors
can all be made smaller than the fixed Rouch\'e threshold with the
desired probability. The preceding disc argument bounds the counting
error simultaneously for $0\le r\le a_0$ by an absolute constant.

To extend the estimate to a small fixed $r_*$ independent of the
tolerance, use a finite chain of overlapping discs covering $[a_0,r_*]$,
beginning with a disc about $a_0$ from the preceding cover. The first
disc can be included in that cover at a cost $O(\sqrt{a_0}+N^{-1/8})$.
Keep this disc fixed as $N$ varies. By Lemma~\ref{lem:sc-twoterm} and
tightness of $V_N$, we can also bound all the amplitudes on this finite
chain by a deterministic constant, losing arbitrarily little probability.
On the resulting event the first amplitude is bounded away from zero
at $a_0$, since its relative error is small and $1/V_N$ is bounded.

We claim a uniform deterministic counting bound on these events for
all large $N$. Otherwise choose realizations along a subsequence with
unbounded error on $[a_0,r_*]$. By Montel's theorem pass to a further
subsequence on which the amplitude on each disc converges locally
uniformly. On an overlap the difference $\Delta_N$ of two amplitudes
satisfies
$e^{\ii s\varphi}\Delta_N+e^{-\ii s\varphi}\Delta_N^\#=0$.
Where $\operatorname{Im}\varphi<0$ we have
$|\Delta_N|=e^{2s\operatorname{Im}\varphi}|\Delta_N^\#|\to0$
by local boundedness. Each overlap contains such an open set, so the
identity theorem gives a single limit on the connected union. Its
value at $a_0$ is nonzero. In particular no local limit vanishes
identically.

Partition $[a_0,r_*]$ into finitely many intervals each compactly
contained in one disc. On each apply Lemma~\ref{lem:sc-oscillation}
with coordinate $\varphi(y)$ and $l_n=s$, using only that disc's
amplitude. The finite sum gives a bounded error along the subsequence,
uniformly for all partial intervals, a contradiction. Combining with
the estimate at the origin proves \eqref{eq:cuts-count} for the fixed
allocations.

\emph{Transfer.} Under $\mathbb Q_k$, $c\sqrt k\le s\le C'\sqrt k$ with probability close to $1$ by
\eqref{eq:cuts-clt}, the fixed-allocation statements hold uniformly in that range
(otherwise a violating sequence would still satisfy $s\to\infty$ and $J_N=o(s)$),
and the transfer to $\PP_k$ is as in the proof of Theorem~\ref{thm:cuts-nearest} (bounded density
by \eqref{eq:cuts-weight}; the zeros depend on $H$ only, and $s_H$ differs from $|\iota(\chi)|$ by
$O_\PP(1)$, which changes $s\varphi$ by $O_\PP(\varphi(r))=O_\PP(1)$ on $(0,r_*]$, and by $o_\PP(1)$ at the
zeros with $\varphi(y_j)\to0$).

\emph{Corollaries.} (i) By \eqref{eq:cuts-count}, $n_I(R_N)=s_H\varphi(R_N)/\pi+O_\PP(1)$ and
$\varphi(R_N)\sim\alpha R_N^4$; with \eqref{eq:cuts-zeta-law} and $\sqrt kR_N^4\to\infty$ this gives the
limit $\alpha|Z|/(\pi d)$. The planar count is Theorem~\ref{thm:cut-sqrt}(c). (ii) By
\eqref{eq:cuts-index} applied to $j$ and $j+1$, $s_H(\varphi(y_{j+1})-\varphi(y_j))=\pi+o_\PP(1)$; since
$j\to\infty$ and $j=o(\sqrt k)$, $y_j\to0$ and $(y_{j+1}-y_j)/y_j\to0$, so the mean value theorem
and $\varphi'(y)=4\alpha y^3(1+O(y^2))$ give the first statement, and $y_j/(y_{j+1}-y_j)\sim
4\alpha s_Hy_j^4/\pi\sim4(j+\frac12)$. (iii) Put $p=p_j$, $s=s_H$. From
$\alpha sy^4(1+b_6y^2+O(y^4))=p+o_\PP(1)$ and $y^2\sim\sqrt{p/(\alpha s)}$ we get
$\alpha sy^4-p=-b_6\,p\,y^2(1+o(1))+O(sy^8)+o_\PP(1)=-b_6p^{3/2}(\alpha s)^{-1/2}(1+o_\PP(1))+o_\PP(1)$,
because $sy^8\asymp p^2/s=o(p^{3/2}s^{-1/2})$ for $p=o(s)$. With $ds/\sqrt k\Rightarrow|Z|$ and $p\sim\pi j$ for $j\to\infty$,
the three regimes follow.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cuts-joint}]
\emph{Fractional parts.} First work under $\mathbb Q_k$ with $s_H$ replaced by $|\iota|$, so that
$H_N=|\langle v_0,x\rangle|$ and $\xi_{i,N}=H_Nv_{i,N}\bmod1$. For a bounded continuous $\phi$ and
$q\in\Z^{m'}$ consider $\EE[\phi(H_N)e^{2\pi\ii q\cdot\xi_N}]=\EE[\phi(H_N)e^{2\pi\ii\lambda_NH_N}]$,
$\lambda_N=q\cdot v_N$. Since $v_{i,N}=\sqrt k\varphi(r_{i,N})/(\pi d)$ and $\varphi(r_{i,N})\to0$, we have
$\lambda_N/\sqrt k\to0$. If $q\notin\mathcal R$, then $|\lambda_N|\to\infty$; the phase
$2\pi\lambda_N|\langle v_0,x\rangle|$ varies by $O(\lambda_N/\sqrt k)=o(1)$ over a cell of the lattice
$k^{-1/2}\Lambda$, so by \eqref{eq:sc-local} (and the tail bounds in its proof) the expectation equals
$\int_U\phi(|\langle v_0,x\rangle|)e^{2\pi\ii\lambda_N|\langle v_0,x\rangle|}\gamma(x)\dd x+o(1)$, $\gamma$ the
density of $\mathcal N_U(0,(2m)^{-1}I_U)$; this is the Fourier transform at $\lambda_N$ of an integrable
function of one variable (the law of $|\langle v_0,x\rangle|$ has a density), which tends to $0$ by
the Riemann--Lebesgue lemma. If $q\in\mathcal R$, $\lambda_N\to\eta_q$ and the expectation tends to
$\EE[\phi(H_\infty)e^{2\pi\ii\eta_qH_\infty}]$. On the other hand, for $\xi=U+\beta H_\infty$ with $U$ Haar on
$T_{\mathcal R}$ independent of $H_\infty$, $\EE[\phi(H_\infty)e^{2\pi\ii q\cdot\xi}]=\EE[e^{2\pi\ii q\cdot U}]\,
\EE[\phi(H_\infty)e^{2\pi\ii(q\cdot\beta)H_\infty}]$, and $\EE e^{2\pi\ii q\cdot U}=\bone_{\{q\in\mathcal R\}}$ because
$\mathcal R$ is saturated ($jq\in\mathcal R$ with $j\ne0$ implies $q\in\mathcal R$, as $q\cdot v_N$ converges iff
$jq\cdot v_N$ does), so that the annihilator of $T_{\mathcal R}$ is $\mathcal R$. Since characters times
bounded continuous functions of $H$ determine the joint law, $(H_N,\xi_N)\Rightarrow(H_\infty,\xi)$.

\emph{Transfer to $\PP_k$.} The density of $\PP_k$ (with a uniform optimal colouring) with respect to
$\mathbb Q_k$ is, up to $o(1)$ in total variation, a bounded function of $(A,B')$ whose conditional
law given the allocation converges to a fixed product of Poisson laws along
each subsequence on which $k^2/N$ converges, uniformly over typical allocations
(proof of Proposition~\ref{prop:cuts-multiplicity}). Thus the conditional expectation
of the normalized density given the allocation converges to $1$ in $L^1$ along
each such subsequence, and hence along the full sequence. Replacing $|\iota(\chi)|$ by $s_H$
changes $H_N$ by $O_\PP(k^{-1/2})$ and $\xi_{i,N}$ by $O_\PP(\varphi(r_{i,N}))=o_\PP(1)$.

\emph{Point measures and counting errors.} Fix $i$ and write $r=r_{i,N}$. Choose deterministic
$J_N=o(\sqrt k)$ with $J_N/(\sqrt k r^4)\to\infty$. By \eqref{eq:cuts-count},
$n_I(2r)\le J_N$ with high probability. Thus \eqref{eq:cuts-index} gives
$s_H\varphi(y_j)=\pi(j+\frac12)+o_\PP(1)$ uniformly for all relevant indices.
Restrict first to $c\sqrt k\le s_H\le C\sqrt k$, with arbitrarily small
probability loss by \eqref{eq:cuts-zeta-law}. On this event
$s_H\varphi(r)\to\infty$, so indices with bounded phase difference from
$s_H\varphi(r)$ have $y_j/r\to1$ in probability, and the mean value theorem
puts them within $O_\PP(1/(s_H\varphi'(r)))$ of $r$. For
$|y-r|\le C'/(s_H\varphi'(r))$ the Taylor error
$s_H|\varphi(y)-\varphi(r)-\varphi'(r)(y-r)|$ is at most
$C''s_Hr^2|y-r|^2=O(1/(\sqrt k r^4))=o(1)$. Hence $s_H\varphi'(r)(y_j-r)/\pi=j+\frac12-s_H\varphi(r)/\pi+o_\PP(1)$, and since
$s_H\varphi(r)/\pi=H_Nv_{i,N}$, the points of $X_{i,N}$ in any compact set are, up to $o_\PP(1)$, the
points $\ell+\frac12-\xi_{i,N}$, $\ell\in\Z$; this is vague convergence. Similarly
$n_I(r)=\#\{j:j+\frac12-H_Nv_{i,N}\le o_\PP(1)\}=\lfloor H_Nv_{i,N}+\frac12\rfloor$ unless $H_Nv_{i,N}+\frac12$ is
within $o_\PP(1)$ of an integer. The limit $\xi_i$ has a continuous law: $e_i\notin\mathcal R$ (as
$v_{i,N}\to\infty$), hence by saturation no non-zero multiple of $e_i$ lies in $\mathcal R$, and $\xi_i$ is
uniform and independent of $H_\infty$. So the exceptional event has vanishing probability, and
$E_{i,N}=g(\xi_{i,N})+o_\PP(1)$ with $g$ continuous off $\frac12+\Z$. All statements are joint.

\emph{Two radii.} With $r_1=R$, $r_2=cR$ and $\varphi(y)=\alpha y^4(1+b_6y^2+O(y^4))$,
$q_1v_1+q_2v_2=\frac{\alpha\sqrt kR^4}{\pi d}\big[(q_1+q_2c^4)+b_6R^2(q_1+q_2c^6)+O(R^4)\big]$. If
$q_1+q_2c^4\ne0$ this diverges; so $\mathcal R=\{0\}$ if $c^4\notin\mathbb Q$. If $c^4=a/b$ in lowest terms,
$q=j(-a,b)$ gives $q\cdot v_N=j\frac{\alpha b_6}{\pi d}(bc^6-a)\sqrt kR^6(1+O(R^2))$ with
$bc^6-a=a(c^2-1)\ne0$, which diverges if $\sqrt kR^6\to\infty$ and tends to $j\eta$ if $\sqrt kR^6\to
\lambda$ (then $\sqrt kR^8\to0$). In case (ii), $\mathcal R=\Z(-a,b)$ (saturated since $\gcd(a,b)=1$),
$T_{\mathcal R}=\{b\xi_2-a\xi_1=0\}$ and $b\xi_2-a\xi_1=\eta H_\infty\bmod1$. For the covariance take finite Fourier sums of $g$ first.
Since both marginals are uniform, $L^2$ convergence and Cauchy--Schwarz
justify passage to the limit in the product. The Fourier coefficients are $\hat g(0)=0$ and $\hat g(n)=(-1)^n/(2\pi\ii n)$, so
$\Cov(g(\xi_1),g(\xi_2))=\sum_{n_1,n_2\ne0}\hat g(n_1)\hat g(n_2)\EE e^{2\pi\ii(n_1\xi_1+n_2\xi_2)}$, and only
$(n_1,n_2)=j(-a,b)$ survive, with $\EE e^{2\pi\ii j\eta H_\infty}$; pairing $j$ with $-j$ and using
$\EE\cos(2\pi j\eta|Z|)=e^{-2\pi^2j^2\eta^2}$ gives \eqref{eq:cuts-cov}.

\end{proof}

\subsection{Maximum cut versus maximum bisection: proof of Theorem~\ref{thm:cuts-bisection}}
\label{sec:sc-bisection}

\begin{proof}[Proof of Theorem~\ref{thm:cuts-bisection}]
\emph{(i), a per-component inequality.} Work under $\mathbb Q_k$ with the colouring $\chi$; call
the colour of $\operatorname{sgn}\iota$ the majority ($s=|\iota|$). For a connected vertex set $C$ with
$a$ vertices, $q$ of them of the minority colour, cycle rank $\ell$ of $H[C]$, $i$ marked inner
edges and $j$ marked boundary edges, $|\partial C|=da-2(a-1+\ell)$, hence
\begin{equation}\label{eq:sc-bis-identity}
 |\partial C|-2j-(d-2)(a-2q)=2\big(1+(d-2)q-j-\ell\big).
\end{equation}
Inner edges joining two majority vertices are marked, so the number of inner unmarked edges is
at most $dq$ and $a-1+\ell\le i+dq$. If the right side of \eqref{eq:sc-bis-identity} is negative,
then $j+\ell\ge2+(d-2)q\ge2+(d-2)(a-1+\ell-i)/d$, which implies $d(i+j+\ell)\ge
dj+2\ell+(d-2)i>d+(d-2)(a-1)$, i.e.
\begin{equation}\label{eq:sc-bis-viol}
 i+j+\ell>1+\tfrac{d-2}d(a-1).
\end{equation}
If $i+j+\ell\le2$, the negativity condition forces $j+\ell=2$ and
$i=q=0$. All vertices are then of the majority colour and no internal
edge is marked. Connectivity forces $a=1$, hence $\ell=0$ and $j=2$.
This is a single majority vertex with two marked edges, with right
side $-2$. The other cases have vanishing probability: bounded
connected patterns with $i+j+\ell\ge3$ have expected number $O(k^3/N^2+k/N)$, and for
$a_0<a\le C_1k$ (with $a_0$ fixed large) (E2) gives $\ell\le\frac1{10}a+1$, so \eqref{eq:sc-bis-viol}
requires $i+j\ge(\frac{d-2}d-\frac1{10})a-1\ge\frac15a$ marked edges incident to $C$.
Specify a root and a depth-first traversal of a spanning tree using local
edge IDs. For each new tree edge reveal its status and endpoint, then
expose the remaining incident edges, skipping previously exposed ones.
There are at most $da$ fresh exposures, each marked with conditional
probability at most $Ck/N$ since $a=O(k)$. Summing over walks and sets of
exposure indices gives at most $\sum_{a>a_0}NC^a(Ck/N)^{a/5}=o(1)$ for
$a_0$ large.

\emph{Lower bound for $\Delta$.} We now pass to $\PP_k$ with a uniformly chosen
optimal colouring $\chi$. This joint law has bounded density relative to
$\mathbb Q_k$ by \eqref{eq:cut-compare} and $W_k\ge2$ on $\{b=k\}$.
All the preceding high-probability estimates therefore still hold.
A bisection is obtained from $\chi$ by flipping a set $U$ with
$\#\{\text{majority in }U\}-\#\{\text{minority in }U\}=s$; replacing $U$ by its complement and $\chi$ by
$-\chi$ we may assume $|U|\le N/2$ (this does not change $s$). The increment is
$\sum_C(|\partial C|-2j_C)$ over the components of $H[U]$, and each term is $\ge0$ because $\chi$ is
optimal. If some component has more than $C_1k$ vertices, then by (E1) its boundary has more than
$3k$ edges and its increment exceeds $k$, which is larger than $(d-2)s$ with high probability (as
$s=O_\PP(\sqrt k)$). Otherwise, with high probability every component satisfies
$|\partial C|-2j_C\ge(d-2)(a_C-2q_C)-2\bone_{\{C\text{ exceptional}\}}$, and summing,
$\Delta_U\ge(d-2)s-2A_{\rm maj}$, since the exceptional components are distinct majority vertices with two
marked edges.

\emph{Upper bound.} With high probability the $A_{\rm maj}$ majority vertices with two marked edges
are pairwise non-adjacent and at distance $\ge3$ (otherwise a bounded pattern with three marked
edges or a cycle occurs), and no vertex has three marked edges. Flip them (each flip lowers the
imbalance by one and has increment $d-4$), then flip $s-A_{\rm maj}$ further majority vertices with
exactly one marked edge, pairwise at distance $\ge3$ and at distance $\ge3$ from the previous ones
(increment $d-2$ each). Such vertices exist: the majority colour carries
$f^{\rm maj}=(k+ds)/2$ marked edges (since $f^{\rm maj}-f^{\rm min}=\sum_e(f_e^+-f_e^-)=d\iota$ up to sign),
so there are $k+ds-2A_{\rm maj}$ majority vertices with exactly one marked edge, and each chosen vertex
excludes $O(d^3)$ others; since $A_{\rm maj}=O_\PP(1)$ and $s=O_\PP(\sqrt k)=o(k)$, the greedy choice
succeeds. The total increment is $(d-4)A_{\rm maj}+(d-2)(s-A_{\rm maj})=(d-2)s-2A_{\rm maj}$, and the result is a
bisection. This proves \eqref{eq:cuts-Delta} for the sampled optimal colouring (with $s\ge A_{\rm maj}$, which
holds with high probability as $s\to\infty$).

\emph{All optimal colourings.} By Proposition~\ref{prop:cuts-multiplicity}
and the same bounded density, $W_k=O_\PP(1)$ under $\PP_k$. The probability
that any optimal colouring violates \eqref{eq:cuts-Delta} is at most
$\PP_k(W_k>L)$ plus $L$ times the failure probability for a uniform optimal
colouring. Take $N\to\infty$ and then $L\to\infty$. This simultaneous
identity does not make its two terms individually independent of the
colouring. In degree four, flipping a majority vertex with two marked edges
can lower both $s_H$ and $A_{\rm maj}$ by one.

\emph{Distribution for a uniform optimal colouring.} For $d=3$, $A_{\rm maj}\le A=0$ under $\PP_k$ with high probability. The count $A$ under $\mathbb Q_k$ splits
according to the colour of the centre; as the two colour classes have the same density
$\frac12+O(\sqrt k/N)$, the same factorial-moment computation gives independent Poisson limits of mean
$\frac{d-1}d\lambda$ for both, independent of $|Z|$. Reweighting by \eqref{eq:cuts-weight}: for $d\ge5$ the
weight is constant; for $d=4$ it is $2^{-A}$, which turns each $\operatorname{Pois}(\mu)$ into
$\operatorname{Pois}(\mu/2)$; for $d=3$ it contains $\bone_{\{A=0\}}$.

\emph{(ii)} By (i), $\Delta/\sqrt k=(d-2)s_H/\sqrt k+O_\PP(k^{-1/2})$, which with
\eqref{eq:cuts-zeta-law} and Theorem~\ref{thm:cuts-nearest} (jointly, through the same $Z$) gives the
joint limit; $y_{0,H}^4\Delta=(d-2)s_Hy_{0,H}^4+o_\PP(1)\to(d-2)\pi/(2\alpha)$ because
$\alpha s_Hy_{0,H}^4\to\pi/2$. For fixed $r\le r_*$, \eqref{eq:cuts-count} gives
$(d-2)\pi n_I(r)/\varphi(r)=(d-2)s_H+O_\PP(1)$.

\emph{(iii).} In a bisection the two classes have the same size and the same degree sum, so the
numbers of $++$ and $--$ edges agree and $k$ is even; for odd $k$, $\Delta\ge1$. Let $k$ be even. Since
$b\le b_0$, $\PP_k(\Delta=0)=\lawA(b=b_0=k)/\lawA(b=k)$. Let $\mathbb Q^0_k$ be the law of pairs $(H,\chi)$ with
$\chi$ balanced ($\iota=0$) and exactly $k$ marked edges, $W_{k,0}$ the number of such colourings of
$H$; then, as in the proof of Proposition~\ref{prop:cuts-multiplicity},
$\lawA(b_0=k)=\EE W_{k,0}\cdot\EE_{\mathbb Q^0_k}[\bone_{\{b_0=k\}}/W_{k,0}]$ and
$\lawA(b=b_0=k)=\EE W_{k,0}\cdot\EE_{\mathbb Q^0_k}[\bone_{\{b=b_0=k\}}/W_{k,0}]$, and
$\EE W_{k,0}=\EE W_k\cdot\mathbb Q_k(\iota=0)$.

\emph{The layer.} On the coset of $\Lambda$, $\iota$ changes by $\sum_iz_i$ along $\Lambda$, and on
$\Lambda$ the constraint $2\sum_\ell b_\ell+d\sum_iz_i=0$ allows exactly $\sum_iz_i\in g_d\Z$. In the
coordinate $y=\langle v_0,x\rangle/|v_0|=d\iota/\sqrt{2mk}$ the layers $\{\iota=\text{const}\}$ are at distance
$dg_d/\sqrt{2mk}$, the layer $\iota=0$ is present for even $k$, and the marginal density of $y$ under
$\mathcal N_U(0,(2m)^{-1}I_U)$ at $0$ is $\sqrt{m/\pi}$. Summing \eqref{eq:sc-local} over the layer (a Riemann
sum over a translate of $k^{-1/2}(\Lambda\cap\{\sum z=0\})$, whose covolume in $U\cap v_0^\perp$ is
$\operatorname{vol}_U(\Lambda)k^{-(m+n-1)/2}$ divided by the layer spacing
$dg_d/\sqrt{2mk}$) gives
$\mathbb Q_k(\iota=0)\sim\sqrt{m/\pi}\cdot dg_d/\sqrt{2mk}=dg_d/\sqrt{2\pi k}$.

\emph{The weights.} Under $\mathbb Q^0_k$ the allocations are those of the layer, with the same local
estimates, and the factorial-moment computation of Proposition~\ref{prop:cuts-multiplicity} gives
asymptotically independent Poisson counts $A_+,A_-,B'$ with means $a,a,b'$,
$a=\frac{d-1}d\lambda$, $b'=\frac{2(d-1)^2}d\lambda$; the events (E1), (E2) hold uniformly over
allocations, hence also under $\mathbb Q^0_k$, and so does the classification of non-increasing
flips. For $d\ge5$: with high probability $b=b_0=k$ and the balanced colourings with $k$ marked
edges are $\pm\chi$, so both weights tend to $\frac12$. For $d=4$: $b=k$, and the balanced optimal
colourings are obtained by flipping $j$ candidates of each colour, $0\le j\le\min(A_+,A_-)$, together
with the global exchange; their number is $2\sum_j\binom{A_+}j\binom{A_-}j=2\binom{A_++A_-}{A_+}$, and
$\EE\binom{X+Y}X^{-1}=e^{-2a}\sum_n\frac{a^n(n+1)}{n!}=(1+a)e^{-a}$ for independent $X,Y\sim\operatorname{Pois}(a)$; the expectations of both
weights tend to $\frac12(1+a)e^{-a}$. For $d=3$: if $A=0$, the balanced optimal colourings are the
flips of $B'$-candidates (each preserves $\iota$) and both weights equal $\frac122^{-B'}$; if $A>0$, then
$b<k$, so the second weight vanishes, and for the first, either $b_0<k$ or the balanced colourings with
$k$ marked edges include, for a vertex with two marked edges, all flips of that vertex together with a non-adjacent
vertex of the other colour with one marked edge (net increment $(d-4)+(d-2)=0$ for $d=3$, and
$\iota$ is restored), of which there are $\ge ck$, so the weight is $O(1/k)$. Thus for $d=3$ the
expectations of both weights tend to $\frac12e^{-2a-b'/2}$. Dividing by the corresponding limits
$\frac12e^{-2a-b'/2}$, $\frac12e^{-a}$, $\frac12$ in degrees $3,4,\ge5$
respectively for $\lawA(b=k)/\EE W_k$
(Proposition~\ref{prop:cuts-multiplicity}, with $a_0=2a$) gives \eqref{eq:cuts-Pbis}, and also
$\lawA(b_0=k)\sim\lawA(b=b_0=k)$.
\end{proof}

\phantomsection

\end{document}